\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{microtype,amsmath,amssymb,amsthm,mathtools,enumitem,booktabs}
\usepackage{graphicx,xcolor,tikz,fancyhdr,needspace,caption}
\usetikzlibrary{arrows.meta,calc,positioning,patterns,decorations.pathreplacing}
\definecolor{navy}{HTML}{163C57}
\definecolor{ink}{HTML}{12635B}
\definecolor{copper}{HTML}{984222}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=ink,urlcolor=ink,
pdftitle={Necklace Splitting with Optimal Cut Budgets and Limited Information},
pdfauthor={Mohammad Hajiaghayi}]{hyperref}
\usepackage{bookmark}
\makeatletter
\g@addto@macro\normalsize{%
 \@setfontsize\normalsize\@xipt{13.2pt}% 11pt article: 10.95pt type, 13.2pt baseline
 \abovedisplayskip=8pt plus 2pt minus 2pt
 \belowdisplayskip=8pt plus 2pt minus 2pt
 \abovedisplayshortskip=3pt plus 1pt minus 1pt
 \belowdisplayshortskip=5pt plus 2pt minus 1pt
}
\normalsize
\renewcommand\section{\@startsection{section}{1}{\z@}%
 {-2.2ex plus -.7ex minus -.3ex}{.9ex plus .2ex}{\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
 {-1.8ex plus -.6ex minus -.2ex}{.7ex plus .2ex}{\normalfont\normalsize\bfseries}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
 {-1.5ex plus -.5ex minus -.2ex}{.5ex plus .2ex}{\normalfont\normalsize\bfseries}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}%
 {1.4ex plus .5ex minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\renewcommand\@maketitle{%
 \newpage
 \begingroup
 \centering
 {\LARGE\@title\par}
 \vskip .75em
 {\normalsize\lineskip .4em
  \begin{tabular}[t]{c}\@author\end{tabular}\par}
 \ifx\@date\@empty\else\vskip .5em {\normalsize\@date\par}\fi
 \endgroup
 \par\vskip .8em
}
\makeatother
\renewenvironment{abstract}{%
 \par\addvspace{.5\baselineskip}\normalfont\normalsize
 \begin{list}{}{%
  \setlength{\leftmargin}{.05\textwidth}%
  \setlength{\rightmargin}{\leftmargin}%
  \setlength{\labelwidth}{0pt}\setlength{\labelsep}{0pt}%
  \setlength{\itemindent}{0pt}\setlength{\listparindent}{0pt}%
  \setlength{\topsep}{0pt}\setlength{\partopsep}{0pt}%
  \setlength{\parsep}{0pt}%
 }%
 \item\relax
 {\centering\bfseries\abstractname\par}%
 \nobreak\vspace{.35\baselineskip}\noindent\ignorespaces
}{\par\end{list}\addvspace{.8\baselineskip}}
\newtheoremstyle{compactplain}
 {6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}
 {\itshape}{}{\bfseries}{.}{.5em}{}
\newtheoremstyle{compactremark}
 {6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}
 {\normalfont}{}{\itshape}{.}{.5em}{}
\theoremstyle{compactplain}

\usepackage[breakable,skins]{tcolorbox}
\newcounter{algorithm}
\makeatletter
\newtcolorbox[use counter*=algorithm]{procedure}[1]{
    before upper={\setlength{\parindent}{0pt}\protected@edef\@currentlabel{\p@algorithm\thealgorithm}},
    nameref={#1},
    enhanced,breakable,lines before break=5,
    title={Algorithm \thealgorithm. #1},
    title after break={Algorithm \thealgorithm. #1 (continued)},
    fonttitle=\normalfont\bfseries,fontupper=\normalfont,
    colback=white,colbacktitle=white,coltitle=navy,colframe=black,
    boxrule=0pt,leftrule=0pt,rightrule=0pt,toprule=.5pt,bottomrule=.5pt,
    frame hidden,
    overlay={\draw[navy,line width=.7pt]
      ([yshift=-.25pt]frame.north west)--([yshift=-.25pt]frame.north east);},
    borderline south={.5pt}{0pt}{black},
    arc=0pt,outer arc=0pt,boxsep=0pt,
    left=0pt,right=0pt,top=4pt,bottom=4pt,
    lefttitle=0pt,righttitle=0pt,toptitle=4pt,bottomtitle=3pt,titlerule=0pt,
    before skip=7pt plus 2pt minus 1pt,after skip=7pt plus 2pt minus 1pt}
\makeatother
\setlist[enumerate]{itemsep=1.5pt plus .5pt minus .5pt,topsep=4pt plus 1pt minus 1pt,parsep=.5pt,partopsep=1pt}
\setlist[itemize]{itemsep=1.5pt plus .5pt minus .5pt,topsep=4pt plus 1pt minus 1pt,parsep=.5pt,partopsep=1pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\shorttitle}{Necklace splitting}
\newcommand{\parttitle}[1]{\par\Needspace{11\baselineskip}\renewcommand{\shorttitle}{#1}}
\makeatletter
\renewcommand{\@part}[2][]{%
 \refstepcounter{part}\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}%
 \par\addvspace{1.2em}\begingroup\color{navy}\noindent\rule{\linewidth}{.8pt}\par\nobreak
 \noindent{\Large\bfseries\thepart\quad #2\par}\endgroup\nobreak\medskip}
\makeatother
\title{\color{navy}\bfseries Necklace Splitting with Optimal Cut Budgets\\
and Limited Information}
\author{Mohammad Hajiaghayi\\
University of Maryland, College Park\\
\href{mailto:hajiagha@umd.edu}{\texttt{hajiagha@umd.edu}}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How much of each color can every recipient obtain efficiently if a
necklace must be divided with the fewest cuts that always suffice?
For $n$ colors and $k$ recipients, we give a deterministic
polynomial-time algorithm that uses at most $n(k-1)$ cuts and gives
everyone a constant fraction of the fair share of every color
present at least $k$ times. The same guarantee holds for $n$
nonatomic probability measures, answering a question of Alon and
Graur. For two recipients each side gets at least $1/25$ of each
measure. This gives an $n$-cut algorithm for consensus halving
with constant discrepancy strictly below one.

For this same two-recipient guarantee on measures, the optimal
number of quantile queries
drops from quadratic to order $n\log n$ when a small probability
of failure is allowed. We also determine the cost of exact necklace
halving for deterministic algorithms when the multiplicities are
known in advance and assignments are irrevocable online. If $m$ is the largest multiplicity, the tight orders are
$\Theta(\sqrt m)$ for two colors and $\Theta(nm^{2/3})$ for at least
three colors. We obtain the corresponding tight bounds for online
consensus halving.
\end{abstract}

\section{Introduction}

Consider a necklace with $n$ colors laid out on a line. A cut may be
made between any two consecutive beads. Each resulting piece goes
to one of $k$ recipients, and a recipient can take several pieces.
If each color occurs in a single run and everyone is to receive
even one bead of each color, every run needs at least $k-1$ cuts.
Remarkably, the same total of $n(k-1)$ cuts always suffices for
\emph{exact equality} whenever every multiplicity is divisible by
$k$, however the colors are interleaved~\cite{Alon}. For two
recipients, finding such a division is complete for the complexity
class PPA~\cite{FG}.

What remains possible in polynomial time at this sharp cut bound?
Write $m_i$ for the multiplicity of color $i$. Its fair share is
$m_i/k$. There is a natural continuous formulation in which each
color is a nonatomic probability measure on the unit interval and
a share is the measure of the union assigned to one recipient.
Here the fair share is $1/k$. Alon and Graur~\cite[Theorem~3.1]{AGfull}
gave a polynomial-time algorithm guaranteeing every recipient
$1/(nk)$ of every measure. They asked whether any positive guarantee
depending only on $k$ is possible~\cite[Section~6.2]{AGfull}.
We obtain the optimal order in $k$.

\begin{theorem}[A fraction of every fair share]\label{thm:main}
For any $n\ge1$ nonatomic probability measures
$\mu_0,\ldots,\mu_{n-1}$ on $[0,1]$ and any $k\ge2$ recipients, a single uniform deterministic algorithm makes at most
$n(k-1)$ cuts and gives every recipient at least
\[
 b_k=\max\left\{25^{-\lceil\log_2 k\rceil},\,2^{-64}/k\right\}
\]
of each measure. The maximum chooses the better of two constructions,
repeated halving and a direct division among all recipients.
Against every valid adaptive single-measure quantile oracle the
algorithm takes at most $C(n+k)^d$ steps in the model below, for
absolute positive integers $C,d$. For explicit rational
piecewise-constant densities a deterministic multitape Turing machine
computes the same division as a run with a suitable stateless
oracle, with rational cuts and bit complexity polynomial in the
input length and $k$ (given in unary).
\end{theorem}

A quantile query specifies a measure $\mu_i$ and a cumulative
probability $q\in(0,1)$. It returns any $x\in[0,1]$ with
$\mu_i([0,x])=q$, equivalently $\mu_i([0,x))=q$ by nonatomicity.
An adaptive oracle can use the previous transcript to choose among
valid answers, even on repeated queries. A stateless oracle fixes
one answer per pair $(i,q)$. The algorithm needs no information about the
density between the returned points. Since the shares under a
measure sum to one, a uniform lower bound cannot exceed $1/k$.

A division uses consecutive half-open intervals, closed on the
left, with the last also containing $1$. The controller is a
deterministic multitape Turing machine given $n,k$ in unary,
with initially empty real registers. It can load rational constants,
query a measure, perform exact $+,-,\times,/$ with nonzero divisors
and compare registers by $\le$. Only comparison bits return to the
controller, with no floor or rounding operation on reals. Each
such operation and every controller step through halting counts
toward the bound. The output lists the labels and references the
cut points by their final register indices. Explicit densities have
strictly increasing binary rational breakpoints from $0$ to $1$
and nonnegative binary rational values integrating to one.
For these inputs we may always use the leftmost quantiles obtained
by exact interpolation. Fix an index order to break ties, and
take the earlier mark as a separator between consecutive marks.

\paragraph{A constant discrepancy with one cut per measure.}
For two recipients and $n\ge1$, the theorem uses at most $n$ cuts
and guarantees $1/25$ on each side.
The absolute difference of the shares is at most $23/25$, by
subtracting twice the smaller share from one. The same uniform algorithm takes
$O(n^d)$ steps against every valid adaptive oracle. The rational
implementation agrees with a run against a stateless oracle and
retains both guarantees. This answers the
question of Deligkas, Fearnley, Hollender and
Melissourgos~\cite[Section~6]{DFHM} about obtaining \emph{any}
constant discrepancy below one in polynomial time with $n$ cuts.
Their PPA-completeness theorem covers fixed discrepancies below
$1/5$. The interval between the two bounds remains substantial.

\begin{theorem}[Indivisible beads]\label{thm:discrete}
For an explicitly listed necklace with $n\ge1$ colors and $k\ge2$
recipients, suppose every color occurs at
least $k$ times. With at most $n(k-1)$ cuts a single deterministic
polynomial-time algorithm gives each recipient at least
$\max\{1,2^{-64}m_i/k\}$ beads of every color $i$. For two recipients
it guarantees at least $\max\{1,m_i/25\}$. The guarantees apply
without divisibility assumptions.
\end{theorem}

Rounding fractional shares independently can leave a recipient
with no bead of a rare color. With three or more recipients our algorithm
reserves distinct representatives for such colors \emph{before} it divides the others.
The central combinatorial problem is to give each set of representatives
distinct labels while spending only $k-1$ cuts per color. The
solution uses a forest that limits how far a prescribed label can
constrain the choices counted in the proof. For two recipients one
prescribed label already determines the other. Here we use a
different principle. We search over short lists of signings, and use
topology to certify that the search retains a solution. The algorithm
never has to locate a topological zero.

\paragraph{The cost of information.}
The same measures can be presented in very different ways. When
the algorithm chooses its queries adaptively, we give matching
deterministic and randomized query bounds for the two-recipient
guarantee. When it sees a stream and must commit at every cut, we
determine how many cuts it needs to meet exact bead quotas and
prescribed continuous accuracy. Together these results answer the
offline share question and the four online halving questions
in~\cite[Section~6.2]{AGfull}. The degree of the polynomial in
our algorithm at the optimal cut bound is large. The query bounds count only access
to measures, separately from the work performed between queries.

\paragraph{Guide to the proofs.}
Section~\ref{sec:overview} develops the common ideas.
Part~\ref{part:shares} proves the two theorems above. The
many-recipient construction in Section~\ref{sec:optimal} can be
read independently of the binary construction. For a shorter
proof that a fixed positive share is possible for two recipients,
one can start with Section~\ref{sec:switch}. Part~\ref{part:queries}
gives the query bounds and the tradeoff with extra cuts. Its lower
bounds and the exact bead algorithm of Section~\ref{sec:relaxed} are
independent of Part~\ref{part:shares}. Part~\ref{part:online}
is self-contained and starts with the tight halving bounds.

\section{Results and related work}\label{sec:background}

\subsection{The cut budget and the accuracy of a division}
The bisection theorem of Alon and West~\cite{AW} uses the
Borsuk--Ulam theorem to find a signing of the line with at most
one change per color. Alon~\cite{Alon} extended the result to
arbitrarily many recipients, using a reduction to prime numbers of
recipients and a topological argument for primes. The order of
the quantifiers in the algorithmic question matters. Even with
many recipients, a division must give every recipient the promised
amount of \emph{each} color. A guarantee on the total number of beads
received gives no such control.

Filos-Ratsikas and Goldberg~\cite{FG} obtained PPA-completeness
for exact necklace splitting with two recipients via approximate
consensus halving. The division problem for a prime number $p$
of recipients is in the corresponding class PPA-$p$, and this
containment extends to powers of $p$~\cite[Theorem~6.4]{Modulo}.
For consensus halving, Filos-Ratsikas, Hollender, Sotiraki and
Zampetakis~\cite{FHSZ} gave a polynomial-time algorithm of
discrepancy $1/2$ for measures uniform on a single interval, and
proved hardness at inverse-polynomial accuracy already for
two intervals. The later constant-error hardness of~\cite{DFHM}
allows three uniform blocks per measure. It persists when a fixed
sublinear power of the number of measures is added to the cut
budget. Theorems~\ref{thm:main} and~\ref{thm:discrete} impose no
restriction on interleaving or on the number of density pieces.

Allowing more cuts changes the tradeoff. Let $m$ denote the maximum
of the multiplicities. Alon and Graur~\cite{AG,AGfull} give an
offline algorithm using $O(nk\log m)$ cuts for exact quotas when
the multiplicities are divisible by $k$. When divisibility fails,
the quotas for each color are its fair share rounded up or down.
For the continuous problem, let $\varepsilon$ be a positive tolerance
at most one. Alon and Graur obtain pairwise discrepancy at most
$2\varepsilon/k$ with $O(nk\log(k/\varepsilon))$ cuts.
Theorem~\ref{thm:relaxed} uses
$O(nk\log(2/\varepsilon))$ cuts and places each share within
$\varepsilon/k$ of $1/k$. For exact bead quotas its bound is
\[
 O\left(k\sum_{i=1}^n\log(1+m_i/k)\right).
\]
Here the sum charges each color only for the refinement scales at
which one of its beads could still fit in a fractional
interval containing several beads. In particular, the logarithmic dependence on the largest
multiplicity need not be paid by every color.

\subsection{Which queries are necessary?}
Our upper bounds use quantiles of individual measures. The lower
bounds allow the stronger operations of measuring intervals and
finding a point at a prescribed mass from a given starting point.
Both operations may be applied to an individual measure or their sum.
For a randomized algorithm, the lower bounds count worst-case expected
queries and allow arbitrary computation. Table~\ref{tab:queries}
summarizes regimes in which the orders match.

\begin{table}[htb]
\centering
\caption{Query complexity. The randomized column allows probability
of error at most one third. In the first two rows the cut budget is
$n(k-1)$. The last row permits a constant multiple of $nk$ cuts.
The positive constant $c$ in the second row can be any sufficiently
small absolute constant. The tolerance in the last row is fixed
strictly between zero and one.}\label{tab:queries}
\begin{tabular}{@{}lll@{}}
\toprule
Required share & Deterministic & Randomized\\ \midrule
Two recipients, at least $1/25$ & $\Theta(n^2)$ & $\Theta(n\log(n+1))$\\
Fixed $k$, at least $c/k$ & $\Theta_k(n^2)$ & $\Theta_k(n\log(n+1))$\\
Within $\varepsilon/k$ of $1/k$ & $\Theta_\varepsilon(n^2k)$ &
$\Theta_\varepsilon(nk\min\{n,\log(nk+2)\})$\\
\bottomrule
\end{tabular}
\end{table}

The first two rows follow from Theorems~\ref{thm:main},
\ref{thm:tradeoff}, \ref{thm:randomqueries} and~\ref{thm:randomlower}.
For fixed $k$, the deterministic implementation in
Section~\ref{sec:transfer} needs a linear number of marks per
measure. The randomized algorithm needs only logarithmically many
queries per measure on average. For growing $k$ the deterministic tradeoff is more
delicate. For a fixed positive parameter $\eta$ at most one,
$O_\eta(n^2+n^{1+\eta}k)$ queries suffice for a constant times
$\eta/k$ of every measure. Conversely, each fixed positive fraction
of the fair share forces a strictly positive excess over one in
the exponent of $n$ multiplying $k$. With computation unrestricted,
Theorem~\ref{thm:exponent} identifies this exponent between successive
reciprocal integers. The randomized algorithm takes
$O(nk\log(nk+2))$ queries for all $k$. This order is tight whenever
$k$ grows at most polynomially with $n$.

The last row is Theorem~\ref{thm:twoqueries}, which also determines
the dependence on the failure probability. Its lower bounds extend
to any fixed positive lower and finite upper multiples of the fair
share. For any fixed positive $\sigma$, Theorem~\ref{thm:slack}
achieves such bounds with at most $(1+\sigma)n(k-1)$ cuts. The
upper multiple depends on $\sigma$.

\subsection{The online problem}
In the online model of Alon and Graur~\cite{AG,AGfull}, the total
multiplicities are known but the order is revealed one bead at
a time. Upon seeing the next bead, an algorithm may cut immediately
before it. It must then assign the completed piece irrevocably.
For measures, cells of a fine grid take the place of beads.
Section~\ref{sec:online} specifies the grid and accuracy conventions.

For two recipients and two colors, Theorem~\ref{thm:online-orders}
improves the upper bound from $O(m^{2/3})$ to $\Theta(\sqrt m)$.
For three or more colors, it removes the factor $(\log n)^{1/3}$
from the upper bound, giving $\Theta(nm^{2/3})$. The corresponding
continuous orders are $\Theta(1/\varepsilon)$ for two measures and
$\Theta(n/\varepsilon^2)$ for at least three. These match the
lower bounds of~\cite{AGfull}. The distinction between two and
three colors persists for any fixed number of recipients.
Theorems~\ref{thm:two-k}, \ref{thm:two-measures-k}
and~\ref{thm:growing} also give matching orders in ranges where
the number of recipients grows with the input. All online
comparisons are for deterministic algorithms.

Table~\ref{tab:online} gives the matching orders, including their
dependence on the number of recipients. In the two continuous rows
the online algorithm is given the masses of successive grid cells.
The grid assumptions are specified in Section~\ref{sec:online}.
The bounds for two recipients also hold on the coarser halving grid.

\begin{table}[htb]
\centering
\caption{Optimal deterministic online cut counts in the indicated
ranges. The bead bounds use maximum multiplicity $m$ at least two.
The measure bounds require pairwise discrepancy at most
$2\varepsilon/k$ for positive $\varepsilon$ at most one quarter.
The second and fourth rows give the ranges with matching bounds
when there are at least three colors or measures.}
\label{tab:online}
\begin{tabular}{@{}lll@{}}
\toprule
Input & Recipient range & Optimal order\\
\midrule
Two colors & All & $\Theta(\min\{m,\sqrt{km}\})$\\
At least three colors & $k\le\log_2(n+1)$ &
$\Theta(n\min\{m,k^{1/3}m^{2/3}\})$\\
Two measures & All & $\Theta(k/\varepsilon)$\\
At least three measures & $k\le n$ &
$\Theta(nk\log k/\varepsilon^2)$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof tools}
We use the resampling procedure and witness trees of Moser and
Tardos~\cite{MT}. Two different properties of the resulting law
are useful. Haeupler, Saha and Srinivasan~\cite{HSS} bound the
probability of an additional event after resampling. We use this
to control contributions that an algorithm cannot observe. In
the proof for two recipients we need to \emph{prescribe} the
marginal law of each variable and control the variance of other
sums at the same time. Lemma~\ref{lem:round} obtains this property
for small coefficients by adjusting the input distribution and
coupling executions on disjoint neighborhoods.

For the deterministic constructions we use the conditional
probability algorithm of Chandrasekaran, Goyal and
Haeupler~\cite{CGH}. Its use with many labels depends on exact
conditional probabilities after \emph{arbitrary} partial
assignments. For two labels we give a separate derandomization
that exploits conflicts between opposite assignments to a bit.
It permits a quantitative improvement over the shorter construction
of Section~\ref{sec:switch}.
\section{Our Approach and Techniques}\label{sec:overview}

The first step in each algorithm at the optimal cut bound is to distinguish
measures that can be served on a few short intervals from measures
whose mass is spread thinly over the pieces we are about to assign.
There is a circularity in this description. Serving one measure
changes the partition on which we judge all the others. Worse,
allocating its intervals separately can use up the cuts reserved
for everyone else. We describe how to choose the partition and
how to recover the cost of the boundaries it creates.

\subsection{Passing labels along a forest}

Imagine first that every color has exactly $k$ beads. Each recipient
must get one copy of each color. Assigning a separate label to every
bead could cost $nk-1$ cuts. To save the missing $n-1$ cuts, join
the colors of consecutive beads by edges and select a spanning tree.
Require equal labels across the selected adjacencies. Starting at a
root color, permute its labels and pass the label at each selected
adjacency to the incident child. A child has only one prescribed
label, and can complete a permutation. Figure~\ref{fig:permutations}
illustrates this elementary case.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.08cm,y=0.64cm,font=\small]
\node[anchor=east] at (-.58,1.45){color};
\node[anchor=east] at (-.58,.38){recipient};
\foreach \i/\s/\a/\h in {0/A/1/ink,1/B/1/ink,2/B/2/navy,3/C/2/navy,4/A/3/copper,5/C/1/ink,6/B/3/copper,7/A/2/navy,8/C/3/copper}{
 \node[font=\bfseries] at (\i,1.45){\s};
 \fill[\h!12] (\i-.495,0) rectangle (\i+.495,.78);
 \node[text=\h] at (\i,.39){\a};
}
\foreach \x in {1.5,3.5,4.5,5.5,6.5,7.5}
 \draw[black,line width=.75pt] (\x,-.1)--(\x,.88);
\foreach \x in {0,2}
 \draw[ink,thick] (\x,1.8)--(\x,2.04)--(\x+1,2.04)--(\x+1,1.8);
\node[font=\small,anchor=west,text=ink] at (3.45,2.01){two selected adjacencies};
\node[anchor=east] at (-.58,-1.05){tree};
\foreach \i/\s in {0/A,2/B,4/C}
 \node[draw=navy,circle,inner sep=2.4pt] (p\i) at (\i,-1.05){\s};
\draw[-{Stealth},ink,thick] (p0)--node[above]{1}(p2);
\draw[-{Stealth},navy,thick] (p2)--node[above]{2}(p4);
\node[anchor=west,align=left] at (4.8,-1.05){each color sees\\all three labels};
\end{tikzpicture}
\caption{The upper row specifies the necklace and the lower row a
division. The first selected adjacency passes label 1 from $A$ to
$B$. The second passes label 2 from $B$ to $C$. The six vertical
strokes are the only cuts.}\label{fig:permutations}
\end{figure}

\paragraph{Choosing which intervals to reserve.}
For general measures, stop a scan of the line whenever some active
measure has contributed a small fixed multiple of $1/k$, or their
sum has contributed $2/k$. If one measure stops the scan $k$ times,
keep $k$ of its intervals. These play the role of its beads in the
preceding example. Remove the measure from consideration and scan
the remaining gaps again. Importantly, a removed interval may
still carry mass for the other measures. For those measures its
individual and aggregate contributions are bounded by the two
thresholds at the time of removal.

Let $q$ be the number of measures left when no further reservation
is possible. At most $q(k-1)$ internal gap boundaries then come
from individual measures, since none has triggered $k$ times.
The aggregate threshold adds at most $qk/2$ more. Pairing successive
blocks in each gap at least halves the number of these boundaries,
leaving at most $q(k-1)$ in total. We can therefore afford all changes
\emph{within} gaps. The tree argument pays for the changes between
reserved intervals and their adjacent gaps.

\paragraph{Why the tree needs a second property.}
If many successive adjacencies are selected, a long consecutive
run of intervals can be forced to have one label. A remaining
measure might put most of its mass in that run. Partition the
adjacencies into disjoint consecutive triples, leaving a final
remainder of at most two. We show that one can omit one edge
per complete triple while preserving connectivity. This is an independent
transversal problem in a cographic matroid. It yields a tree
in which no five consecutive adjacencies are selected. Identifying
the intervals forced to agree produces groups of at most five
reserved intervals. Their incidence graph with the colors is a forest.
Each group thus has a unique color responsible for choosing its
label. Each remaining measure assigns small mass to every group.

\paragraph{Local decisions despite inherited labels.}
A random permutation at each color, conditioned on its inherited
label, would make the label at one position depend on all its
ancestors. Instead, divide the labels into two nearly equal sets.
At a color with one inherited position, pair that position with a
spare position. Put the two in opposite sets. When there is an
odd position left over, give it to the larger set. Split all other
pairs by independent coins. This meets the counts exactly, whatever
the inherited label.

For a lower bound, \emph{ignore} the contribution of the spare
and the unpaired position. We choose these positions by a random
cyclic shift. A remaining position then depends only on this shift
and two possible coins. This locality allows the deterministic
local lemma to control every remaining measure simultaneously.
The permissible relative loss decreases with the number of labels
in the current division. Its sum along any root-to-leaf path is
bounded by an absolute constant, which preserves a constant fraction
of the fair share through all divisions.

We stop with a bounded number of labels, at least three. At this
point a uniform cyclic shift of a fixed permutation followed by at
most one transposition suffices.
To protect a desired label at one position, ask that the label be
there initially and that the one or two relevant positions of
the parent, when present, avoid that label. No earlier ancestor can now invalidate this request. With
only two labels this last event can be impossible.

\subsection{A finite search certified by topology for two recipients}

For two recipients, a division is a signing of the line. We may
reverse all signs of a block without changing how evenly any
measure supported in that block was divided. The aim is to have
enough reversals left to serve the measures that were never
concentrated on a single block.

\paragraph{One change per local requirement.}
Merge consecutive cells in passes, limiting the total mass of the
active measures in a block. When one measure accumulates a little
more than eight percent of its mass in the current block, designate
a subinterval on which we will give almost half of that mass to
each side. We can then remove the measure. If no more passes are
needed, there are enough remaining measures to pay for a controlled
fraction of all block boundaries. Otherwise the number of active
measures decreases geometrically.

Suppose a final block contains the designated intervals of $d$
measures. By the bisection theorem they can be halved with $d$ cuts
within that block. Finding such a division directly presents the
original computational difficulty. We exploit two consequences
of the passes. In one pass only a constant number of designated
intervals can cross any point. At the start of a pass the mass
in any one cell, summed over all measures still active, is bounded.

\paragraph{Two precisions.}
A direct dynamic program would remember a rounded contribution
for each interval crossing a boundary. Logarithmically many
intervals can cross, and even logarithmically many values per
interval could give a superpolynomial number of states.
We group consecutive passes into levels. At a node of the resulting
hierarchy we check the measures first designated at that level.
Only for a child carrying a substantial fraction of one such
measure do we require the construction below that child to track
the measure at high precision. The aggregate bound limits the
number of these requests reaching a child. The many lighter
contributions are controlled jointly when we combine children.
Figure~\ref{fig:hierarchy} illustrates this distinction for one
designated interval.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.05cm,y=.59cm,font=\small]
\fill[navy!7] (0,1.35) rectangle (9,2.3);
\draw[navy] (0,1.35) rectangle (9,2.3);
\node at (4.5,1.83){one parent block};
\foreach \a/\b in {0/1.1,1.1/2.8,2.8/5.8,5.8/7.2,7.2/9}{
 \draw[navy!70] (\a,.1) rectangle (\b,1);
}
\fill[ink!18] (2.8,.1) rectangle (5.8,1);
\draw[ink] (2.8,.1) rectangle (5.8,1);
\node[text=ink] at (4.3,.55){heavy child};
\draw[copper,very thick] (.4,-.3)--(8.45,-.3);
\foreach \a in {.4,8.45}\draw[copper,thick] (\a,-.5)--(\a,-.1);
\node[anchor=west,copper] at (8.56,-.3){$I$};
\draw[ink,thick,-{Stealth}] (4.3,-.53)--(4.3,-1.14);
\node[ink] at (4.3,-1.6){retain the contribution throughout this subtree};
\end{tikzpicture}
\caption{A measure is normalized on its designated interval $I$.
Here only the central child has large normalized mass. That child
retains detailed information about the measure. The other children
need only support the simultaneous choice made at the parent.
Heaviness depends on mass, independently of length.}
\label{fig:hierarchy}
\end{figure}

\paragraph{Why lists suffice.}
The dynamic program keeps one signing for each state, including
the two endpoint signs and the exact number of changes. How can
we know that these particular representatives will work together?
Parameterize all signings with at most $d$ changes by a sphere of
dimension $d$. In a sufficiently fine subdivision, the choices
at neighboring vertices have a useful compatibility property.
We may select a different vertex for each subinterval and still
spend at most $d$ changes in total.

Proceed up the hierarchy. Interpolate the recorded masses between
vertices and impose one odd equation per newly designated measure.
Borsuk--Ulam ensures that the successive zero sets are nonempty.
At a point of the next zero set, interpolation gives a distribution
on the list of each child. Its marginals encode precisely the sums
that have to be retained. A rounding lemma gives a joint choice that
keeps every sum of light contributions close to its mean. It also
preserves the one-child marginals and bounds the variance of
other sums. The latter property allows us to honor the high-precision
requests from higher levels under the \emph{same} choice. A table
representative can replace each resulting concatenation because
it preserves the endpoints and the number of changes. This is where
the compatibility property pays for the cuts. Only the tables
are computed.

\paragraph{Choosing the final orientations.}
It remains to orient the final blocks. In each remaining measure
the signed differences of the two shares in individual blocks
determine how much a reversal can change the outcome. Sort the
absolute differences. To certify enough mass on both sides it
suffices to control unweighted prefix sums in this order. Charging
only the first failed prefix produces
a summable bound proportional to the difference at a given block.
At the same time, the indicators of disagreement at consecutive
block boundaries are independent under independent fair reversals.
These two observations allow a single choice of the reversals
that meets both the mass and cut constraints.

\subsection{Information and irrevocable decisions}
\paragraph{What the quantiles certify.}
The simplest discretization loses up to one quantile interval
of each measure at every cut. For two recipients this leads to a
quadratic query count, even though there are only linearly many cuts.
To see why a deterministic algorithm cannot avoid this cost, consider
two identical uniform measures. Between consecutive points queried in
either measure, we can redistribute the density of the first measure
and compensate with an opposite change in the second. Each measure
keeps its original mass on that interval, and their sum stays fixed
pointwise. If a recipient occupies at most half of
every such interval, the first measure can put essentially all its
mass elsewhere. Hence each recipient needs strict majorities on
some of the intervals. Arranging copies of this example on several
length scales forces many of these majorities to occur on short
intervals. The deterministic upper bound uses the converse idea.
Group consecutive quantile marks by their separation in the joint
order, then choose blocks that enclose both ends of many quantile
intervals for every measure. Those intervals contribute their
full mass, regardless of the positions of the output cuts between
blocks.

\paragraph{Why a small error probability helps.}
Randomization lets us use even mass whose position the queries
leave undetermined. On a contiguous block we subtract the mass of
the complete quantile intervals. The remainder may be unknown in
every block, yet each remainder is small. We resample only violations
of constraints that we can evaluate. A witness-tree estimate bounds
how much this changes the probability of a violation involving the
unknown masses. For two recipients a more precise argument credits
each side with nearly a quarter of the residual mass. In the reverse
direction, a random permutation in each of many disjoint intervals
hides the location of each measure's mass while keeping the sum
density fixed. After revealing the cells that contain the output
cuts, we can still find many pairs of a recipient and a measure for
which the recipient may miss too much mass. This gives the matching
query order for a fixed number of recipients.
\paragraph{The price of an irrevocable cut.}
The online algorithm sees the next bead, or the masses of the next grid
cell, before it decides whether to cut. Once it cuts, it must assign
the whole interval just completed. It knows the total quantity of
each color or measure. Two coordinates admit a particularly effective
use of that information. Give each of two recipients a sign. The vector
of signed amounts already assigned has a component proportional to the
vector of amounts still to come. A final interval can cancel this
component once its magnitude is close to the remaining supply. The
other component has just one degree of freedom. Each time the algorithm
closes an interval, it can choose its sign to move this error toward
zero or across zero by at most the size of one step. For beads we leave
enough final occurrences of each color to correct this last error
exactly.

\paragraph{Controlling the total cost.}
With many colors, the cost of correcting all counts is what matters.
When one recipient nearly fills its quota for a color, we give out
the remaining beads of that color individually. We keep the discrepancy
at that instant in a sum of squares, even as the other colors continue
to arrive. Thus a single bound controls the sum of the costs incurred
at different stopping times. For measures, a small remaining mass can
still occupy many cells. We instead shorten the next interval as a
discrepancy approaches its allowed limit. The same coordinate that
forces the cut ensures enough decrease in a potential to pay for it.
These rules attain the four lower bounds of Alon and Graur
\cite[Section~5]{AGfull}. With many recipients, the lower bounds in
Part~\ref{part:online} use auxiliary colors and measures to account for
all possible owners of an interval before the algorithm selects one.
\parttitle{Polynomial-time division}
\part{A constant fraction of every fair share}\label{part:shares}
An assignment on a line can be described by the sequence of its
recipient labels. We count changes in this sequence, merging consecutive
pieces of the same label. Discard zero-length pieces and use
intervals $[t_j,t_{j+1})$, closing the last at $1$. If we sample
one point from each of finitely many pairwise disjoint intervals
in $[0,1]$ in strict left-to-right order (allowing singletons
and the empty family), the new label sequence has no more
changes than the old one. Each new change requires a distinct old
change between the two sampled points. This elementary observation
will let us pass from measures to beads without paying for another cut.
The proof first treats explicit densities. Section~\ref{sec:transfer}
handles queries and indivisibility.

\section{Three or more recipients}
\label{sec:optimal}

The argument in this
section needs only ordinary matroid intersection, elementary
probability, and a deterministic algorithm for the local lemma.
The running time is polynomial even when the number of recipients
is part of the input, with the recipients listed explicitly.

\begin{theorem}\label{thm:ports}
Let $k\ge3$ and $\theta=2^{-63}/k$. Consider $m\ge0$ nonatomic
probability measures on $[0,1]$ given by rational piecewise-constant densities.
Optionally, there are also $s_0\ge0$ additional colors with $k$
specified positive-length subintervals of $[0,1]$ with rational endpoints per color. Assume $m+s_0\ge1$. All $s_0 k$ intervals have pairwise
disjoint interiors and zero measure for all
$m$ measures. A deterministic polynomial-time algorithm outputs a rational
partition using at most
$(m+s_0)(k-1)$ cuts, gives every recipient at least $\theta$ of
every measure, and assigns the $k$ specified intervals of each
color intact to distinct recipients. Each open interior receives
one label. We count changes after discarding zero-length pieces
and merging adjacent pieces of the same label. Time is polynomial
in the input bit length and $k$, with $k$ in unary.
\end{theorem}

The additional intervals allow one to protect rare colors in the
discrete problem. We first reserve intervals for those measures
which can be served locally. For every remaining measure, each
individual interval will be light. The rest of the proof assigns
labels to these intervals while respecting the required permutations.

\subsection{Reserving intervals}

Call the specified intervals \emph{ports}. Each color with ports
already has exactly $k$ of them. Initially the $m$ measures are
active. At every stage keep the ports in physical order, with
gaps between them and two exterior gaps. When there are no ports
there is just one gap.
Retain zero-length gaps in the list, although they yield no blocks.
Scan each gap separately from left to right. End a block at the
first point where some active measure reaches $\theta$ in the block,
or the sum of active measures in the block reaches $2/k$, or the
gap ends. Begin a new block if the gap continues. Attribute a
block ended by an individual threshold to one of its triggering
measures. Charge simultaneous individual and aggregate hits to an
individual measure, breaking ties by least row index. Threshold
hits take priority over a simultaneous gap end. In that case stop
without creating a trailing empty block.

If some measure has at least $k$ attributed blocks, take the
first such measure in index order. Reserve its first $k$ attributed
blocks as ports, remove the measure from the active set,
and scan the new gaps from scratch. The added color now has $k$
ports each worth $\theta$ to it. Every measure still active has
mass at most $\theta$ on any port, and the total active mass
there is at most $2/k$, because these bounds held when the port
was created.

Otherwise stop. Say $q$ measures remain active, and let
$s=m+s_0-q$ be the number of colors with ports. Before any merging,
the number of boundaries strictly inside gaps is at most
\[
 q(k-1)+qk/2 .
\]
Indeed each measure triggered at most $k-1$ attributed blocks,
and boundaries charged to the aggregate threshold each consumed
$2/k$ out of total mass $q$. Within each gap merge consecutive
blocks in pairs, with the last one left alone if necessary.
A gap with $a$ internal boundaries retains $\lfloor a/2\rfloor$.
Thus at most $q(k-1)$ internal boundaries remain, since
$k/2\le k-1$. Each remaining block has individual active masses
at most $2\theta$ and total active mass at most $4/k$.

The ports and the remaining gap blocks will be called units.
Each gets a single recipient label. Zero-length gaps need no
unit. The number of scans is at most $m+1$ and the number
of blocks per scan is at most $m/\theta+mk/2+k(m+s_0)+1$.
The two thresholds charge the first two terms to the active mass,
and at most one unfinished block remains per gap. This bound is
polynomial in $k+m+s_0$, independently of the number of density
pieces. For exact arithmetic, within a fixed scan
the relevant threshold equations are linear on the original
density pieces. Their solutions are rational, obtained from a
previous endpoint by an affine map with coefficients of polynomial
bit length. This adds only polynomially many bits over all scans.
Thus every port and scanned-block endpoint has reduced rational
bit length polynomial in the input size, counting $k$ in unary.

\subsection{The constraints on the labels}
\label{sec:tree}

If $s=0$ all units are free, and we skip directly to the assignment
below. Suppose $s\ge1$. The internal gaps give $ks-1$ edges
of a connected multigraph on the $s$ colors, with an edge joining
the colors of the two incident ports. Include empty gaps, parallel
edges, and loops.

For any such sequence of $ks$ ports with exactly $k$ per color,
we can select a spanning tree with no five consecutive internal
gaps all selected. On the binary-encoded sequence of color indices,
a uniform deterministic algorithm outputs a bit vector of length
$ks-1$ marking the $s-1$ tree edges in time polynomial in $s+k$.
In particular the selected edges contain neither loops nor parallel
pairs. Divide the ordered
list of internal gaps into disjoint successive triples, leaving
at most two final gaps. Omit one edge of each complete triple
so that connectivity is preserved. To justify this choice use
the cographic matroid, whose independent sets can be deleted
without disconnecting the multigraph. For any $d$ triples
delete all their $3d$ edges temporarily. On the line of ports
there are at most $d+1$ segments outside the $2d$ middle ports
of these triples. Each such segment is connected by undeleted
edges. A component of colors not represented on any such segment
uses at least $k$ of the $2d$ middle ports. The remaining
multigraph thus has at most $2d+1$ components. The cographic
rank of the union of the $d$ triples is at least $3d-2d=d$,
since reconnecting the components requires exactly their
number minus one edges. Rado's theorem~\cite[Chapter~41]{Schrijver}
now gives the required omissions. Matroid intersection with the
partition matroid of capacity one on each complete triple and zero on leftover edges finds them in polynomial time
using connectivity tests. Take any spanning tree on the remaining
edges. Every five consecutive gaps contain a complete triple.
This proves the claim.

Allow at most one endpoint disagreement in every gap outside
the tree, and none in a tree gap or at an exterior port. This
costs at most $(ks-1)-(s-1)=s(k-1)$ cuts, since exactly $s-1$
internal gaps belong to the spanning tree. These cuts are in addition to the
$q(k-1)$ internal gap boundaries already budgeted.
Here are precise rules ensuring these conditions.
\begin{itemize}[leftmargin=1.7em]
\item On a tree gap with at most one block, impose equality of
the two port labels. Attach the block, if present, to both ports
and give it their common label. Call these tree edges retained.
\item A tree gap with at least two blocks attaches its end blocks
to the respective ports. An attached block gets the port's label.
\item For a non-tree gap with at least one block, attach its first
block to the left port. For a nonempty exterior gap attach the
incident block to its only port. All remaining gap blocks are free.
\end{itemize}
A non-tree gap with no block gives at most one disagreement directly
between the two ports. Thus all cases meet the cut budget.

The argument that follows applies to any such tree and any
configuration satisfying the unit mass and internal boundary bounds
proved above. For $s=0$ use the empty forest. Otherwise group ports
joined by retained edges, including singleton ports as groups. A group contains at most five ports, as its edges are
consecutive in physical order. The incidence graph between colors
and groups, with one edge per port, is a forest. Indeed a group
of $d$ ports is a path of $d-1$ retained edges on distinct colors,
since a repeated color would yield a closed trail in the tree.
Replacing each such path by a star with a new center preserves
connectivity within each component and increases the vertex and
edge counts by the same amount. Singleton groups simply add leaves.

Every component contains a color, so we can root it at any
one of its colors. Under every such rooting each group has a unique parent
color, called its source. A nonroot color has one entering port
in its parent group. All its other ports are called outgoing,
as are all ports at a root. Thus each group corresponds to exactly
one outgoing port, and each group can transmit a label to at most
four child colors.

Combine every group of ports with its attached blocks, including
any blocks in the retained gaps, into one set of units that will
receive a common label. Refer to this set by its outgoing port.
We call such a set, or a single free block, an \emph{item}.
These nonempty items partition the units. In particular a block
attached twice belongs to just one group. An item contains at most
fifteen units because each of its at most
five ports has only two neighboring gaps. Consequently, writing
$w_{iu}$ for the mass of item $u$ in remaining measure $i$, we have
\begin{equation}\label{eq:item}
 \sum_u w_{iu}=1,\qquad 0\le w_{iu}\le30\theta,\qquad
 \sum_i w_{iu}\le60/k .
\end{equation}
The task is to label items so that the $k$ ports at each color
receive distinct labels and every residual measure is shared.
Here each unit contributes its mass just once, including a unit that
is attached to more than one port. This explains the row sum
in~\eqref{eq:item}. The other two bounds multiply the individual
and aggregate bounds for one unit by fifteen.

\begin{procedure}{From intervals to items}\label{alg:reserve}
\textbf{Input.} The unary integer $k\ge3$, $m$ measures, and
$s_0$ additional colors with specified intervals as in
Theorem~\ref{thm:ports}, with all rationals in binary.
\textbf{Output.} The $q$ active rows, $s=m+s_0-q$ port colors,
ordered ports and merged gap blocks, tree edges and rooted incidence
forest, and the items with their exact residual masses.
\begin{enumerate}
\item Scan the gaps using the individual and aggregate thresholds
$\theta$ and $2/k$. Give an individual hit priority over an aggregate
hit and both priority over a gap end. Break row ties by least index.
If any row triggers at least $k$ blocks, take the first such row,
reserve its first $k$ blocks, deactivate it, and repeat. Otherwise pair and merge
the blocks in each gap from the left, leaving a final odd block alone.
\item If no ports are present, return all blocks as free items and
an empty forest. Otherwise form the multigraph, omit exactly one edge per
complete triple by matroid intersection and none from the leftover
edges, and take a spanning tree of the remaining graph.
\item Apply the three attachment rules, counting a doubly attached
block only once. Contract retained runs of
ports into groups and root each component of the resulting incidence
forest at a color. Record each group's source, outgoing port and
child colors. Return
one item per group and per free block, recording the masses of the
active rows on them.
\end{enumerate}
\end{procedure}

With fixed tie rules the algorithm is uniform and deterministic.
For any labeling $L$ the cut count is at most $(s+q)(k-1)$ by
the gap and endpoint bounds. Each residual row $i$ gives label
$y$ exactly $\sum_{u:L(u)=y}w_{iu}$. If each color's ports get
distinct labels, every recipient gets a port of mass $\theta$
from each deactivated measure, and each specified interval goes
intact to its assigned recipient.

Each step implements the corresponding construction above. In
particular a spanning tree alone would meet the cut budget. The
omissions before taking the tree will also bound the number of
variables that can depend on one local choice.

\subsection{Dividing the recipient labels recursively}
\label{sec:recurse}

Start with all items and all $k$ labels. An instance with $r$
labels has a subset of items, and at every color exactly $r$
port positions belong to these items. If $r\ge32$ divide the
labels into children of sizes $\lfloor r/2\rfloor,\lceil r/2\rceil$
and partition the items to maintain this count at each color.
Otherwise finish the labeling directly. Every terminal instance
has $3\le r<32$.
An entering port may or may not be among the $r$ positions of
its color. If it is present, its item has an outgoing port at
the parent color in this same instance. Thus processing colors
from the roots down is valid in every instance.

Write $W_i$ for the mass of the items in the instance in residual
row $i$. At a split take
\[
 \rho=2^{-\lfloor(\log_2 r)/4\rfloor}.
\]
Assume~\eqref{eq:item}, so $W_i=1$ at the root. Suppose that
at every split on a path from the root the child with $r'$ labels
on this path receives mass at least $(1-\rho)(r'/r)W_i$ in every
residual row. Then at the reached instance $3\le r\le k$, since
a split leaves at least sixteen labels per child, and
\begin{equation}\label{eq:weight-invariant}
 W_i\ \ge\ 2^{-12}r/k .
\end{equation}
Indeed the factors $r'/r$ telescope to $r/k$. A descending path visits each range
$[16^a,16^{a+1})$, $a\ge1$, at most five times. After five
descents a size less than $16^{a+1}$ is at most
$\lceil 16^{a+1}/32\rceil<16^a$. Thus the sum of the
losses $\rho$ at splits is at most $5\sum_{a\ge1}2^{-a}=5$.
Use $\ln(1-\rho)\ge-1.5\rho$ for $0\le\rho\le1/2$
and $e^{-7.5}>2^{-12}$.
Use $\rho=1$ for a terminal instance, where a different guarantee
will apply.

\paragraph{Grouping the weights.}
For each residual row group the items of positive weight into
classes $(h_j/2,h_j]$ where $h_j=32\theta\,2^{-j}$, $j\ge0$.
The bound $w_{iu}\le 30\theta< h_0$ ensures unique membership.
Retain precisely the nonempty classes whose total weight is at
least $\rho W_i/(16(j+1)^2)$. The retained and discarded masses
sum to $W_i$, and the discarded mass is at most $\rho W_i/8$
since $\sum_{j\ge0}(j+1)^{-2}<2$. Under~\eqref{eq:weight-invariant}
a retained class has size at least
\begin{equation}\label{eq:class-size}
 2^{42}\rho r\,2^j/(j+1)^2 ,
\end{equation}
by dividing its minimum weight by $h_j$ and
using~\eqref{eq:weight-invariant}. Put $n=m+s_0$ and
\[
 F=2^{29}/\rho^2,\qquad T=100 F\lceil\log_2(nk+2)\rceil.
\]
Split a class of size greater than $2T$ into batches of sizes
between $T$ and $2T$. Otherwise the class itself is a single
batch. We give tests on each batch of $t$ items. Their simultaneous
avoidance will be proved in Section~\ref{sec:derand}.

\subsection{The split when \texorpdfstring{$r\ge32$}{r is large}}

Assume $32\le r\le k$ in the rooted incidence forest above,
with $k$ ports per color and $r$ presently in the instance.
For a color with its entering port present, reserve this position
and one outgoing position to go to opposite children. The entering
one will follow its parent's assignment. If the entering port
is absent there is no need to reserve a pair. If $r$ is odd,
set aside one additional outgoing position for the larger child.
At each color, choose the outgoing positions to be set aside by
an independent uniform cyclic shift of a fixed ordering of its outgoing positions
in this instance. Use the first one or two of the shifted order
as needed. If none are set aside, use a fixed order.

Pair the remaining outgoing positions consecutively in that order.
Toss an independent fair coin per pair to assign them to different
children. Free items use separate independent fair coins. All shifts
and coins are mutually independent. Given these choices, complete
the reserved pairs from the roots down. The required child counts
hold at every color, since the paired positions split evenly,
the reserved pair does the same, and the extra position takes care
of odd $r$.

For purposes of the lower bounds, count only the free items and
the items corresponding to paired outgoing positions.
The mass of an item is counted only at its unique source, so
it is harmless if it also supplies an entering position elsewhere.

For the product probability space, prepare a coin at each outgoing
position, using the coin at the first position of each pair.
Because the set-aside positions are an initial segment of the
cyclic order, the coin determining an included position is either
its own or its cyclic predecessor's. Thus one item's counted
contribution depends on at most three independent variables,
including the shift. A coin can affect at most two items, and
a shift at most $r$.

\paragraph{The batch test.}
For any subset $B$ of size $t$ of class $j$ in row $i$, put $z_u=w_{iu}/h_j\in(1/2,1]$ and
$\widehat z_u=(\rho/128)\lfloor 128 z_u/\rho\rfloor$.
A bad event occurs if, for some child, the sum of $\widehat z_u$
on counted items sent to it is below
\[
 \frac12\sum_{u}\widehat z_u-\rho t/8 .
\]
Here and in this test the sum on the right is over the whole
batch $B$. For nonempty $B$, in the absence of a bad event the fraction of the
batch's true weight guaranteed to each child is at least
\[
 \frac12-
 \frac{\rho t/8+\rho t/256}{\sum_u z_u}
 \ \ge\ \frac12-3\rho/10
 \ \ge\ (1-3\rho/4)\frac{r'}r .
\]
The first error is the test allowance, the second is half the
rounding loss, and $r'/r\le1/2+1/(2r)$ with $1/(2r)\le\rho/16$.
The multiplicative mass guarantee is trivial if $B$ is empty.
Since $w_{iu}\le32\theta$ for every item, the classes cover all
positive mass. Summing over retained batches, the factor $1-\rho/8$ for discarded
mass gives the promised $(1-\rho)r'/r$ bound.

To bound the failure probability, each outgoing position is
set aside with probability at most $2/(r-1)\le0.13\rho$.
The number set aside in this batch is a sum of at most $t$
independent variables in $[0,2]$, one per participating color.
By Hoeffding's inequality it exceeds $\rho t/5$ with probability
at most $\exp(-\rho^2t/512)$. Condition on the shifts when
this does not happen. For either child the expected counted sum
is at least half the whole rounded sum minus $\rho t/10$.
Each independent pair or free coin changes the sum by at most
one. There are at most $t$ relevant coins. A downward deviation
larger than $\rho t/64$ has probability at most
$\exp(-\rho^2t/2048)$, again by Hoeffding. Consequently
\begin{equation}\label{eq:splitprob}
 \Pr(A)\le e^{-\rho^2t/512}+2e^{-\rho^2t/2048}
 \le e^{-\rho^2t/2^{16}} .
\end{equation}
The first inequality holds for every such $B$. The last needs
$t\ge F$, which follows for a retained batch from
\eqref{eq:weight-invariant}, \eqref{eq:class-size} and the batch
rule, as quantified in Section~\ref{sec:derand}.

Under any partial assignment of positive probability, condition at
one color on its
shift by trying the at most $r$ possibilities if it is unfixed.
For that shift, convolve the contributions of the independent
coins, respecting any that are fixed. Average over the possible
shifts, then convolve across colors and free items. Both child
sums are tracked in units of $\rho/128$, with each integer
coordinate at most $128t/\rho$. This gives one uniform polynomial-time
algorithm for the exact conditional probability even if some coins
are fixed before the shift. Here $r$ is unary, $k,j$ and the rational
weights are binary, and we use duplicate-free lists covering the
source colors and free items of $B$. For nonempty $B$, the bit
length of any represented positive weight bounds $j$ up to a
constant by the class definition. The empty test is immediate.

\subsection{The terminal assignment}
\label{sec:terminal}

Consider a terminal instance $3\le r<32$, with $r\le k$ and
$\rho=1$. Use the rooted forest above, in particular its bound
of four child colors per group. For the share guarantee we need
\eqref{eq:weight-invariant}, unit row sums and
$0\le w_{iu}\le30\theta$, but no aggregate mass bound.
Independently for each color, cyclically shift a fixed bijection
from its $r$ current positions to the $r$ labels, uniformly over
the shifts along any fixed cyclic order of these positions. Give each free item an independent uniform label.
Process colors from the roots down. If an entering port is present
in this instance,
put the prescribed label there by transposing the two relevant
entries of the bijection, doing nothing if it already has the
prescribed label. All labels on outgoing positions are now fixed
and prescribe the entering labels at the next generation.
Thus the choices uniquely determine a labeling of the items
consistent with a valid permutation at every color.

For any one item and desired label $y$ we give a sufficient event
of probability at least $1/(3r)$, depending on at most two
independent variables whose identities do not depend on $y$.
Ask for the desired initial label on the
free item or the outgoing port representing the item. In the
latter case, if its source color has an entering port in this
instance, we also need to ensure that its prescribed label is
different from $y$. That label comes from an outgoing port of
the parent color. In the parent's initial bijection require
that this transmitting port, and also the parent's own entering
position if present here, both avoid $y$. After any transposition the
transmitting port still has one of those initial labels. The
exclusion therefore suffices irrespective of all other choices,
and has probability at least $(r-2)/r\ge1/3$, independently of
the first request. Call this sufficient event a witness.

A given variable can be involved in witnesses for at most
$5r^2$ items, counting each item once over all possible requests.
Indeed a color has at most $r$ outgoing positions here, transmitting
to at most $4r$ children, each with at most $r$ outgoing positions
of its own. A free variable has only its own item. This reasoning
uses the bounded length of the retained runs of tree edges.

For any subset $B$ of $t$ items, process the items in any order,
selecting a witness whenever its variables are disjoint from those
already selected. Any maximal selection $S$ has $|S|\ge t/(10r^2)$,
since each selected witness excludes at most $10r^2$ candidates,
including itself. For each label $y$ we may use any disjoint
selection of this size or larger. The number realized has mean
at least $t/(30r^3)$ by the individual probability bound and is
a sum of independent indicators. The bad event $A$ that fewer
than $t/(60r^3)$ are realized depends only on the selected variables.
The multiplicative Chernoff bound gives
\begin{equation}\label{eq:terminalprob}
 \Pr(A)\le e^{-t/(240r^3)}\le e^{-t/2^{23}} .
\end{equation}
Under any partial assignment of positive probability the selected
indicators remain independent. For each indicator enumerate the
unfixed choices among its at most two variables to obtain its exact
conditional Bernoulli law. Convolve these laws and sum the rational
masses at counts strictly below $t/(60r^3)$.

For every valid partition into batches and every such selection,
which may vary with the row, class, batch and label, avoiding the
event for $y$ gives it at least $1/(120r^3)$ of the batch mass.
Indeed every realized witness supplies an item of weight greater
than $h_j/2$ and the batch has weight at most $th_j$.
By~\eqref{eq:weight-invariant} and the discarded mass bound,
avoiding all the events gives each label, from this instance
alone, a share in every original residual measure of at least
\[
 \frac{7}{8}\cdot\frac{2^{-12}r}{k}\cdot\frac1{120r^3}
  \ \ge\ 2^{-30}/k>\theta .
\]
The numerical inequality uses $r\le31$. The bound survives any
extension of the labeling outside this instance.
The use of $r\ge3$ at this step explains why the two-recipient
case requires a separate argument.

\subsection{Avoiding the tests in polynomial time}
\label{sec:derand}

Fix an instance with $3\le r\le k$ and $q\le n=s+q$ residual
rows, where $n\ge1$. Assume~\eqref{eq:item} and
\eqref{eq:weight-invariant} and, at terminal instances, the
four-child bound. Index batches by triples $(i,j,B)$ so equal
subsets in different rows or classes have distinct tests.
Apply the deterministic variable form of the local lemma
of Chandrasekaran, Goyal and Haeupler~\cite[Theorem~5]{CGH}
at one instance at a time. For a bad event $A$ on a batch of
size $t$, take $x(A)=(1-1/F)^t\in(0,1)$. We have $t\ge F$
by the size estimates below and $x(A)\le e^{-t/F}$ by
$1-z\le e^{-z}$. By~\eqref{eq:splitprob}
and~\eqref{eq:terminalprob},
\[
 \Pr(A)\le e^{-64t/F}.
\]
Each event uses at most $3t$ variables, at most three per item.
One may use the stated variable sets or any subsets that still
determine the events. A prescribed entering label
in the eventual assignment is never queried by these tests.

For a fixed variable at most $5r^2$ items can involve it,
at either a split or a terminal instance. Each item participates
in at most $120/(kh_j)=120\cdot2^{58+j}$ residual rows at scale $j$,
by $w_{iu}>h_j/2$ there and the
aggregate bound in~\eqref{eq:item}. There are at most $r$ tests
per batch. Thus at scale $j$ at most
$600r^3\,2^{58+j}$ events from unsplit classes involve the
variable. Their individual weights are at most $\exp(-t/F)$, with
\[
 t/F\ \ge\ 2^{13}\rho^3 r\,2^j/(j+1)^2
 \ \ge\ 2^{9}r^{1/4}(j+1) ,
\]
by~\eqref{eq:class-size}, the definition of $F$ and the estimates
$\rho\ge r^{-1/4}$ and $(j+1)^3\le16\cdot2^j$.
The first follows by rounding the logarithm down at a split and
by the terminal convention. For the second, the ratio of successive
values of $(j+1)^3/2^j$ drops below one at $j=3$, where the value
is eight.
For split classes there are at most $5nr^3$ incident events,
since an item occurs only once per row. Each such batch has
$t\ge T\ge F$ and event weight at most $e^{-T/F}$. Thus the total
incident weight is below $1/(100F)$. Indeed
\[
 \sum_{j\ge0}600r^3 2^{58+j}
 e^{-2^{9}r^{1/4}(j+1)}
   +5nr^3 e^{-T/F}<\frac1{100F}.
\]
We record the slack for later applications with extra tests.
Write $u=r^{1/4}$ and $U=nk+2$ for the two scales. Even after
multiplication by sixteen the first sum is at most
$2^{73}r^3 e^{-512u}$. Its geometric ratio is
$2e^{-512u}<1/2$, since $u$ is at least one. Multiplication by
$200F$ now gives at most $2^{110}e^{-498u}<1$, using
$200F\le 2^{37}\sqrt r$ by the definition of $F$ and
$\ln r=4\ln u\le4u$ by the logarithm bound. For twice the
second term we obtain
\[
 200F\cdot10nr^3 e^{-T/F}
 \le 2^{40} n r^{7/2} U^{-100}
 \le 2^{40}U^{-96}<1 .
\]
The first bound uses the same estimate for $F$ and the definition
of $T$, with the binary logarithm at least the natural logarithm.
The second uses $r\le k$ since the instance contains a subset of
the labels, and the last uses $U\ge5$ by the input range. Each
enlarged term is therefore below half the available bound.
In particular, sixteen times the convergent series plus twice
the split-class term is still less than $1/(100F)$.

Writing $B\sim A$ for distinct events with a common variable,
we get
\[
 x'(A)=x(A)\prod_{B\sim A}(1-x(B))\ge e^{-3t/F},
 \qquad \Pr(A)\le x'(A)^{3/2}.
\]
Indeed $-\ln(1-x)\le2x$ for $x\le1/2$, and each of the
at most $3t$ variables contributes at most $2/(100F)$ in
negative logarithms from the neighboring factors, while
$-\ln x(A)\le2t/F$. This argument applies to any finite
family of batch events with the same incidence, size, and
probability bounds.

Every domain has size at most $r$. The number of events and
variables is polynomial, and $1/x'(A)$ is polynomial since
$t\le2T$. Also $-\log x'(A)$ is bounded below by a positive
constant since $t\ge F$. These bounds imply a polynomial
parameter $M$ in~\cite[Theorem~5]{CGH}, since the dependence on the
number of variables in each event is linear in the defining sum.
The exact conditional probability calculations above have
polynomial bit complexity, since the random choices have
polynomial domains with uniform probabilities and the
convolutions use a polynomial number of variables.
Thus the choices avoiding all events can be made deterministically
in polynomial time. If there are no tests use arbitrary choices.

\begin{procedure}{Labeling the items}\label{alg:many}
\textbf{Input.} The combinatorial output of
Algorithm~\ref{alg:reserve} and an explicit list of $k\ge3$
distinct labels. Use the row and color counts, ordered port
colors, roots, unit lists, forest pointers and exact rational
residual masses. Geometric endpoints are unnecessary.
\textbf{Output.} A label per item, distinct at the $k$ ports
of each color, giving each label at least $2^{-30}/k$ per residual
row.
\begin{enumerate}
\item Keep $n=s+q\ge1$ fixed and order ports from left to right and
labels by input order. At the current instance form the retained batches in each
residual row. Use the split tests with at least 32 labels and the
disjoint witness tests otherwise, selecting at least a $1/(10r^2)$
fraction per batch.
\item Fix the variables by the deterministic local lemma with
the conditional probabilities computed above. With no tests, use
the first value (index zero) in each domain.
\item In a split, assign the free items and the ordinary pairs.
Use shift zero if nothing is set aside. Send any odd extra position
to the larger child, then complete the set-aside positions in root-to-leaf order.
Recurse separately on the two child instances.
\item At a terminal instance, apply the chosen shifts. Correct the
entering positions in root-to-leaf order by transposing the current
and prescribed labels unless they agree. Return the labels
of the outgoing ports and free items.
\end{enumerate}
\end{procedure}

Every execution avoiding the tests has the stated output guarantee.
The split counts and terminal permutations ensure distinct labels
at each color, and each recipient belongs to one terminal instance,
where its share bound follows from Section~\ref{sec:terminal}.
No two recursive calls at the same depth label the same item,
because a split partitions the items. The recursion is a full binary
tree with at most $k$ leaves, so there are fewer than $2k$ instances.
All weights used in a call are sums of the original rational masses.
The initial bit sizes and numbers of pieces were polynomial. The residual
guarantee $2^{-30}/k>\theta$ together with Algorithm~\ref{alg:reserve}
proves
Theorem~\ref{thm:ports}.
\hfill$\square$

\section{Two recipients}

For the binary case we write the labels as signs. An entering
sign in a two-position permutation forces the other sign, so
the terminal witness calculation of Section~\ref{sec:terminal}
does not give a positive probability. We use a different strategy.

For explicit rational densities, consecutive blocks are merged
in passes. A measure concentrated enough in one of these blocks
is assigned a shorter interval there on which it must be served.
Those measures still unassigned at termination are handled by
flipping whole blocks. The assigned measures have only logarithmic
interval overlap. Directly tracking that many shares at inverse
logarithmic precision gives a quasipolynomial bound on the number
of states.

We group passes into levels. At each level a row can have large
mass in only a bounded number of children. Those contributions are
tracked to high precision in the lower levels. For small
contributions a simultaneous rounding argument controls their sum.
To prove that lists of candidate signings suffice, we interpolate
over a sphere of cut configurations. At successive zero sets of odd
tests we replace interpolated candidates by actual signings on the
lists. The key is to control both the newly tested measures and
those whose values matter at a later level.

\begin{theorem}[Two signs on explicit densities]\label{thm:explicit}
Let $n\ge1$ probability densities on $[0,1]$ be given explicitly.
Each is specified by strictly increasing rational breakpoints
$0=b_0<\cdots<b_m=1$ and nonnegative rational values on the
successive intervals, with integral one. A uniform deterministic
algorithm gives each of the signs $-1,+1$ at least $0.04002$
of every measure. It outputs rational endpoints
$0=t_0<\cdots<t_{r+1}=1$ with $r\le n$, and a sign on each
$[t_j,t_{j+1})$, closing the last interval at $1$. Its running
time on a multitape Turing machine and its output bit length
are polynomial in the input bit length, with rationals encoded
as binary numerator and denominator pairs.
\end{theorem}

The gain over $1/25$ in this statement pays for discretization.
The proof occupies Sections~\ref{sec:round}--\ref{sec:flips}.
The computational steps are the passes, the finite search, and the
choice of reversals. The probability law in Section~\ref{sec:round}
is used only to prove that the search succeeds.

\section{A rounding lemma with prescribed marginals}
\label{sec:round}

The proof that the search succeeds will need to round distributions
over lists of candidate divisions. Most constraints involve many
variables with small coefficients. A few additional quantities must
be preserved to much higher accuracy. We give the probabilistic
argument separately. Its distribution need never be computed.

\begin{lemma}\label{lem:round}
Fix $D\ge 1$ and $0<\xi\le 1/6$. There is a nonnegative integer
$M=M(D,\xi)$ for which the following holds for every finite set
of rows $i$ and every finite set of variables $X_j$. For each $j$
prescribe a law $p_j$ on a finite nonempty state space. Suppose $a_{ij}\ge 0$ satisfy
\[
 \sum_j a_{ij}\le1,\qquad
 \sum_i a_{ij}\le D,\qquad
 a_{ij}\le 2^{-M}.
\]
For arbitrary $f_{ij}(X_j)\in[0,a_{ij}]$, there is a joint law
with the prescribed one-variable marginals such that every row obeys
\[
 \left|\sum_j f_{ij}(X_j)-\sum_j\mathbb E_{p_j}f_{ij}(X_j)\right|
 \le \xi
 \quad\text{almost surely}.
\]
Under this same law, for arbitrary real functions $g_j(X_j)$ with
oscillations $b_j=\max g_j-\min g_j$, we have
\[
 \operatorname{Var}\!\left(\sum_j g_j(X_j)\right)\le2\sum_j b_j^2.
\]
\end{lemma}

\begin{proof}
If there are no variables, use the point mass on the empty tuple.
Otherwise discard values of probability zero and take $M\ge1$.
Set
$\beta=\xi^2/100$, $\lambda=\beta/1000$, and $\rho=\xi/100$.
For each row group its nonzero entries by scale
$[2^{-\ell-1},2^{-\ell})$, $\ell\ge M-1$. Drop groups of total
mass below $\xi/(20(\ell+1)^2)$, losing less than $\xi/10$ per row.
For a remaining group of size $s$ and total mass $w$, let $A$
be the event that the sum of its functions differs from the
prescribed expectation by more than $\xi w/2$. Avoidance of all
events implies the required row estimates.

Indeed the deviation on discarded entries is at most their
mass, and summing the permitted deviations over retained groups
costs at most $\xi/2$ by the row sum hypothesis.

The set of variables in an event is its scope. Write $s_A$ for
its cardinality, and $A\ni j$ for membership of $j$ in that scope.
At scale $\ell$ we have
\[
  s_A\ge \frac{\xi 2^\ell}{20(\ell+1)^2},
  \qquad
  \#\{A\ni j\text{ at scale }\ell\}\le D2^{\ell+1}.
\]
By increasing $M$, we ensure $2/s_A\le \rho$ and
\begin{equation}\label{eq:incidence}
 \sum_{A\ni j} (s_A+1)\exp(-\lambda s_A)
      \le \beta/10^5
 \qquad\text{for every }j.
\end{equation}
Indeed the exponential decay in $2^\ell/(\ell+1)^2$ dominates
the factor $2^\ell$. We also require the smallest possible scope
to be large enough for the elementary exponential bounds below.
All estimates below hold uniformly when the
input laws $q_j$ satisfy
\begin{equation}\label{eq:qdomain}
 (1-\rho)p_j(u)\le q_j(u)\le(1+\rho)p_j(u).
\end{equation}
Under the product of these laws each event has probability at most
$\exp(-\beta s_A)$, even if one variable is fixed arbitrarily.
The change in expectation is at most $(\rho+2/s_A)w$,
each term has range at most $2w/s_A$, and Hoeffding's inequality
bounds the probability by $2\exp(-\xi^2s_A/18)$, which suffices
for large $M$. In fact the expectation shift leaves a deviation
of at least $\xi w/3$, and the sum of squared ranges is at most
$4w^2/s_A$. This gives the stated exponent by substitution.

\paragraph{Resampling estimates.}
Run the Moser--Tardos algorithm~\cite{MT} with an independent
table of samples from the $q_j$, one infinite stream per variable.
Start at the first entry of each stream. Scan all events repeatedly
in a fixed order, advancing all variables of an event by one entry
whenever the event holds. A full scan without resampling ends the
algorithm. The same procedure can be used with any subset of events
by skipping the other slots of the schedule.

For any finite set $\mathcal S$ of event labels,
\begin{equation}\label{eq:all-resample}
 \Pr(\text{every }A\in\mathcal S\text{ is resampled at least once})
 \le \exp\!\left(-\frac{\beta}{3}\sum_{A\in\mathcal S}s_A\right).
\end{equation}
This estimate holds also conditional on any single prescribed table
entry. Here are the witness-tree details. Scan a finite resampling
log backwards, starting with a dummy root adjacent exactly to
the labels in $\mathcal S$. Attach each resampled event to a deepest
previously inserted node with a conflicting label, skipping it
if there is none. Two real labels conflict when their scopes intersect,
including a label with itself. Siblings have distinct labels.
Nodes using a given variable have distinct depths, earlier uses
being deeper. All uses of that variable earlier than a retained use
are retained. Thus each real node certifies a bad event on specified
table entries, indexed in each relevant stream by one plus the number
of deeper nodes using that variable. Entries for different nodes are
disjoint. The probability that a fixed tree occurs is consequently
at most the product of $\exp(-\beta s_A)$ over its real nodes, even
after one table entry has been fixed.

Inflate the weight of each node to $\exp(-\beta s_A/2)$.
The sum of inflated weights of trees rooted at real label $A$ is
at most $\exp(-\beta s_A/3)$, by induction on height. Indeed the
factor from all children is at most
\[
 \prod_{B\text{ conflicts with }A}
  \bigl(1+\exp(-\beta s_B/3)\bigr)
 \le \exp(\beta s_A/10^5)
\]
by~\eqref{eq:incidence}. At the dummy root the corresponding sum
is at most $\exp(\sum_{A\in\mathcal S}\exp(-\beta s_A/3))$.
Every resampling of a label in $\mathcal S$ is retained.
Use $\exp(-\beta s_A/3)\le\beta s_A/6$ for these large scopes. Removing the inflation therefore proves~\eqref{eq:all-resample},
first for a finite horizon and then in the limit. Taking $\mathcal S$
to contain all event labels and removing the inflation according to
the total resampling count gives a uniform exponential tail for this
count for each fixed finite instance. Thus the algorithm terminates
almost surely, and its output probabilities are continuous in $q$,
by uniform approximation by finite scans.

\paragraph{Prescribing the marginals.}
Let $T_j(q)(u)$ be the output probability of value $u$ at $j$. Then
\[
  (1-\rho/10)q_j(u)\le T_j(q)(u)\le(1+\rho/10)q_j(u).
\]
For the lower bound, condition on the initial entry being $u$
and exclude all resamplings touching $j$, using
\eqref{eq:all-resample} and~\eqref{eq:incidence}. For the upper
bound use a dummy root testing final value $u$, with direct children
restricted to events touching $j$. The final entry tested at the root
is independent of the earlier entries certified by any fixed tree.
The same sum is at most
$q_j(u)\exp(\sum_{A\ni j}\exp(-\beta s_A/3))$.

On the product of the probability simplices constrained
by~\eqref{eq:qdomain}, apply Brouwer's theorem to the continuous map
\[
 q_j(u)\longmapsto
 \frac{p_j(u)q_j(u)/T_j(q)(u)}
      {\sum_v p_j(v)q_j(v)/T_j(q)(v)} .
\]
The estimates just proved show that the map takes this compact convex
set into itself. Indeed after division by $p_j(u)$ the new entry
lies between $(1-\rho/10)/(1+\rho/10)$ and its reciprocal, by
bounding numerator and denominator separately. This interval lies
inside $[1-\rho,1+\rho]$ by multiplication of positive denominators.
At a fixed point $T_j(q)=p_j$ for every $j$. Use the
output law for such a choice of $q$. To see the fixed point identity,
cancel the positive $q_j(u)$ in the fixed point equation and use
that both $T_j(q)$ and $p_j$ sum to one.

\paragraph{Concentration.}
Give each event length $s_A$ for travel between any two of its
variables and take shortest-path distances $d(j,k)$, allowing
infinite distances. For every $j$,
\[
 \sum_{k\ne j}e^{-\lambda d(j,k)}\le\frac{a}{1-a},
 \qquad a=\max_j\sum_{A\ni j}s_A e^{-\lambda s_A}\le\beta/10^5.
\]
Indeed sum the weights $\exp(-\lambda\sum_A s_A)$ of nonempty
walks from $j$. With repetitions allowed, each additional choice
of an incident event and a next variable multiplies the sum by
at most $a$. A shortest walk to each reachable $k\ne j$ is counted.

For a ball of radius $R$ compare the output at its center with the run on the same table
using only events wholly inside the ball. The probability of a
difference is at most $2\exp(-3\lambda R)$. Indeed continue both
schedules with inactive slots after termination. A discrepancy
requires a slot touching the center where exactly one run resampled.
Unless the slot was skipped in the restricted run, some input
variable at that slot had different table indices in the two runs.
Trace back to an earlier slot touching that variable where exactly
one run resampled. Continuing backwards reaches a skipped event.
This gives a path of touching events from the center to a variable
outside the ball. Erase loops to obtain distinct event labels whose
total size exceeds $R$.

Every label on this path was resampled by at least one run.
For a fixed designation of one witnessing run per label,
Cauchy--Schwarz and~\eqref{eq:all-resample} give probability at most
$\exp(-(\beta/6)\sum_A s_A)$. Sum over the two choices per label
and the at most $s_A$ choices of the next variable at each step.
After extracting the factor $\exp(-3\lambda R)$, the sum is bounded
by a geometric series with ratio at most
\[
  \max_j\sum_{A\ni j}2s_A\exp\bigl(-(\beta/6-3\lambda)s_A\bigr)<1/2
\]
by~\eqref{eq:incidence}. This proves the comparison.

For two distinct variables at finite distance take $R=d(j,k)/3$.
The restricted runs on their balls are independent. Subtracting
the minima of the functions, the comparison bounds the absolute
covariance by $8 b_j b_k \exp(-\lambda d(j,k))$. Indeed each
expectation of a product changes by at most the failure probability
of either comparison times $b_j b_k$, and the same bound applies
to the product of expectations. For infinite distance the covariance
vanishes by taking $R$ arbitrarily large. Using $2b_j b_k\le b_j^2+b_k^2$
and the walk bound yields
\[
 \operatorname{Var}\!\left(\sum_j g_j(X_j)\right)
 \le \left(1+\frac{8a}{1-a}\right)\sum_j b_j^2
 \le 2\sum_j b_j^2.
\]
\end{proof}

\section{A hierarchy of intervals}
\label{sec:hierarchy}

For the two-recipient construction assume rational piecewise-constant
densities on the unit interval. We use the terms \emph{row} and
\emph{measure} interchangeably. Fix $C=1.4$ and $\delta=0.0803$.
Use Lemma~\ref{lem:round} with $D=2C/\delta$ and $\xi=1/10000$.
For these inputs $1\le D<36$ and $0<\xi\le1/6$ by substitution.
We verify that $M=1000$ suffices, so any larger integer also
suffices by restriction of the coefficient range. In the proof
of the lemma $\beta=\xi^2/100=10^{-10}$,
$\lambda=\beta/1000=10^{-13}$ and $\rho=\xi/100$.
The scope size lower bound $s_\ell=\xi 2^\ell/(20(\ell+1)^2)$
satisfies $s_{999}>2^{900}$ by substitution and
$s_{\ell+1}/s_\ell=2((\ell+1)/(\ell+2))^2\ge3/2$ for
$\ell\ge999$. For real $s\ge2^{900}$ we have
$(s+1)e^{-\lambda s}\le e^{-\lambda s/2}$ since
$\ln(s+1)/s$ is strictly decreasing for $s>0$ by strict concavity
of the logarithm and is already below $\lambda/2$ at $2^{900}$.
For a fixed variable the scale-$\ell$ contribution to
\eqref{eq:incidence} is therefore at most
$36\cdot2^{\ell+1}e^{-\lambda s_\ell/2}$. At $\ell=999$ this is
below $\beta/(2\cdot10^5)$, and successive ratios are bounded by
$2e^{-\lambda s_\ell/4}<1/2$ by the growth estimate. Summing the
geometric bound verifies~\eqref{eq:incidence}. The same minimum
size gives $2/s\le\rho$ and $2e^{-\xi^2s/18}\le e^{-\beta s}$
for every $s\ge2^{900}$, as required in that proof.

We give the hierarchy and precision bounds for any integer
$M\ge0$, using $M=1000$ for the algorithm. Put
\[
 \tau=\delta 2^{-M-2},\qquad B=\lceil C/\tau\rceil .
\]
Begin with a grid of positive-length cells of aggregate measure
at most $\tau\eta_0/2$ each. The precision $\eta_0$ specified below
has polynomial reciprocal. This grid can be formed with
$O(n/(\tau\eta_0))$ cells by using quantiles of the sum measure.

\subsection{Passes}
The argument applies to any $n\ge1$ nonnegative probability rows
on a nonempty finite sequence of ordered cells satisfying the
following initial mass bounds.
All rows are initially active. At the beginning of each pass the
current cells have aggregate active mass at most $C$ each and
each individual active mass is less than $\delta$. Scan the cells
from left to right to form larger consecutive blocks. If appending
a cell would make the current block's mass under the currently
active rows exceed $C$, close that block first and start a new one.
After appending a cell remove all active rows whose mass in the
current block has reached $\delta$. For each such row $i$ designate
the interval $I_i$ starting with the first cell of this block at
whose end its cumulative mass reached $\delta/1000$, and ending with
the cell where it was removed. Thus $\mu_i(I_i)\ge999\delta/1000$.
Continue forming the same block after these removals.

The mass bound follows because the part of the block before
$I_i$ has mass less than $\delta/1000$ in row $i$, while by
removal the block has accumulated at least $\delta$.
At any cell, each row whose designated interval in this pass contains
that cell was still active immediately after the cell was appended
and before the simultaneous removals there. Each had already
accumulated at least $\delta/1000$. The active mass in the block
is then at most $C$, so at most $1000C/\delta$ intervals of this
pass contain the cell. If there were $m_0$ active rows at the
beginning of the pass, the combined mass of any two successive
blocks under those $m_0$ rows strictly exceeds $C$, by the rule
for closing the first of them. Summing over consecutive pairs
counts each block at most twice, bounding the number of interior
block boundaries by $2m_0/C$.

Let $q$ be the number of remaining active rows, and $b_0$
the number of interior block boundaries.
If $q<1000$, append one consolidation pass merging all blocks
into a single block and designating the entire line for every
remaining row. Set $q=b_0=0$ and stop. This exceptional pass
adds depth at most $1000\le1000C/\delta$ and retains the full
mass of each newly designated row. It begins with the same bounds on
active mass per cell and ends with no active measures.
If $q\ge1000$ and $q\ge0.696b_0$, stop immediately.
Otherwise take the new blocks as the cells of the next pass.
Each surviving row stayed below $\delta$ on every completed
block, and removing rows can only reduce its aggregate active mass.
The initial mass conditions therefore hold again, and
$q<0.696\cdot 2m_0/C=174m_0/175$.
In particular $P=3+130\lceil\log_2(n+2)\rceil$ passes suffice,
since $(174/175)^{130}<1/2$.
After stopping, pad to $P$ passes by retaining the same blocks
with no new designations, so each padding pass adds depth zero.
By nesting, each $I_i$ belongs to a unique final block. For a
positive-length grid on $[0,1]$ this also holds for the closed
physical intervals. Endpoints have zero mass, and the cell depth
bound applies to overlap of open interiors, since intervals
containing a common interior point also contain a common cell. We will spend one cut per designated row in total
inside final blocks and at most $q$ more cuts between them.

\subsection{Levels and row placement}
Set $b=1/6$, the fraction that determines how many levels we use.
Partition the $P$ passes into $J$ consecutive groups of sizes
differing by at most one, where
\[
 J=\max\{1,\lfloor b\log_2 P\rfloor\}.
\]
The maximum provides at least one level. Our algorithm puts the
$P\bmod J$ longer groups first. The bounds hold for every balanced
partition of this kind, in any order of group lengths.
Level zero consists of the initial cells. At level $r$, for
$1\le r\le J$, take the blocks at the end of group $r$.
Each node is the ordered union of its children, the nodes one
level below whose cell ranges it contains. The roots at level
$J$ are the final blocks. We include a node among its own descendants. A group contains at most
$h=\lceil P/J\rceil=O(\log(n+2)/\log\log(n+3))$ passes.

If $I_i$ was designated in group $r$, place $i$ as a \emph{local}
row at the unique level-$r$ node $v$ containing its cell range.
No row is local at a leaf. Write
$\widetilde\mu_i(E)=\mu_i(E\cap I_i)/\mu_i(I_i)$ for its
normalized mass, using cell sums for a matrix and interval masses
for densities. Set $\widetilde\mu_i=0$ for undesignated rows.
Local intervals at $v$ have depth at most $1000Ch/\delta$ by
summing the per-pass bounds. Each has original mass at least
$999\delta/1000$.

For a local row $i$ call a child $w$ of $v$ \emph{heavy} if
$\widetilde\mu_i(w)>2^{-M}$ and \emph{light} otherwise.
The row is \emph{incoming} at every descendant of each heavy
child, including the child itself. It is never passed to a light
child. The normalization is unchanged throughout.

Each local row has at most $2^M$ heavy children by its unit mass.
At any child the sum of normalized masses over the local rows of
its parent is at most $C/(0.999\delta)\le 2C/\delta$. Indeed
these rows were active when the group began, and their original
aggregate mass on the child was at most $C$. Hence at most
$2^M(2C/\delta)\le B$ rows become incoming at any one child,
by the definitions of $B$ and $\tau$. Along a path of at most
$J$ levels this gives at most $BJ$ incoming rows at any node.
For each parent, set the heavy entries in its local-row by child
matrix to zero. The resulting entries lie in $[0,2^{-M}]$, with
row sums at most one and column sums at most $D=2C/\delta$,
as needed for Lemma~\ref{lem:round} at a sufficient scale.

\subsection{Precisions}
We use the exponent $A=3$ and the scaling constant $K=10^4B$.
Take $\eta_J=2^{-M}/10000$ as the final precision and define
the preceding precisions in reverse level order, for $r=J,\ldots,1$,
\[
 \eta_{r-1}=\left(\frac{\eta_r}{K(J+1)}\right)^A .
\]
For every $n\ge0$ and $M\ge0$ these parameters satisfy
$\tau>0$, $B,P,J\ge1$ and $K\ge10^4$ by definition. The
recurrence gives $0<\eta_0\le\cdots\le\eta_J<1$. The cubic
decrease ensures that for $1\le r\le J$
\begin{equation}\label{eq:precision}
  2\eta_{r-1}B(J+1)<(\eta_r/100)^2.
\end{equation}
After substitution, the ratio of the left side to the right
side is $2\cdot 10^4 B\eta_r/(K^3(J+1)^2)$, by cancellation.
It is below one by the choice of $K$ and the fact that all
precisions are below one. Also $A^J=O(P^{1/3})$ since
$\log_2 3$ is less than two and $b$ is one sixth. This
implicit constant is absolute. Taking natural logarithms, we get
\[
 0<\ln(1/\eta_0)=O(P^{1/3}\ln(J+1)),\qquad
 B(J+1)\ln(1/\eta_0)=O(\ln(n+2)).
\]
Indeed the recurrence gives a geometric sum of multiples of
$\ln(K(J+1))$ plus $A^J\ln(1/\eta_J)$. The second bound follows
since $J=O(\ln P)$, $P=O(\ln(n+2))$, and $B$ is fixed. Thus
both $1/\eta_0$ and $n/(\tau\eta_0)$ are bounded by
$C_0(n+2)^{d_0}$ for constants $C_0,d_0$ depending only on
$C,\delta,M$, by exponentiating and increasing the exponent by
one for the second expression.

For $n\ge1$, take $m=\lceil 2n/(\tau\eta_0)\rceil$ cells.
Then $m\le 3n/(\tau\eta_0)$ since $\tau\eta_0<1$.
Let $F(x)=\sum_i\mu_i([0,x])$. Choose $x_0=0$, $x_m=1$
and interior endpoints with $F(x_j)=jn/m$. Continuity ensures
existence. Distinct target values force increasing endpoints,
even when $F$ has flat portions. Each cell has aggregate mass
$n/m\le\tau\eta_0/2$. This implies the initial pass bounds,
since $\tau\le\delta/4$. For any grid or cell matrix satisfying
this aggregate bound, normalization gives
\[
 0\le\widetilde\mu_i(\text{cell})
 \le\frac{\tau\eta_0/2}{999\delta/1000}\le\eta_0.
\]
Here the denominator uses the retained mass estimate, and the
last step again uses $\tau\le\delta/4$. This applies in particular
to every incoming row at a leaf, for any balanced partition.

\section{The finite search}
\label{sec:search}

Fix any scale $M\ge0$ and balanced partition as above.
A signing is constant on each initial cell. At a leaf store both
constant signs $-1$ and $+1$. At a level-$r$ node $v$ concatenate one stored
candidate from each child, keeping lists by the following dynamic
program. Throughout, the number of cuts is the number of actual
sign changes. Discard counts above $n$.

Build a height-balanced binary tree on the ordered children of
$v$. At each join the two subtree heights differ by at most one.
Count nodes on a longest root-to-leaf path to obtain the height
$H$. Our implementation recursively splits a list of $d>1$ children
after the first $\lfloor d/2\rfloor$, giving
$H=1+\lceil\log_2 d\rceil$ for $d\ge1$ by induction.
The key at a binary node $u$
contains the signs of its first and last cell and its number of
changes. This number is additive at a join, with one extra change
if the signs on either side disagree. Use the following additional
entries in the key, with masses under the normalized rows.
\begin{itemize}[leftmargin=1.8em]
\item For local rows track their positive mass until the
binary node first contains the designated interval. This is a
leaf containing the interval, or a join whose span contains it
while neither son's span does. There check that the computed
mass lies in $[0.4995,0.5005]$ and drop the entry. Ignore disjoint
ranges. Overlap requires a common initial cell, so contact at
a boundary point does not count. An interval crossing either endpoint of
a binary node contributes one entry, so only $O(h)$ are needed.
\item Track positive mass for all incoming rows
to the top of the binary tree.
\end{itemize}
At the bottom take the exact masses of the nonempty signings
from the child lists. At a join add the two computed masses,
using zero for a disjoint son without a local entry. At either
kind of node let $a=\widetilde\mu_i(u)$ and use the step
$s=a/(10000H)$ for local rows or $s=a\eta_r/(10000H)$ for
incoming rows. Round a mass $x$ down to $s\lfloor x/s\rfloor$
if $s>0$ and record zero otherwise. Apply the containment tests
after rounding, even at the bottom. Keep one witness per surviving
key. The list at $v$ consists of the witnesses at the top of the
binary tree and their full sign reversals.

The analysis allows every height-balanced ordered tree, every
choice of a witness per surviving key, and any ordering of the
reversal-closed list, with or without duplicate removal.
Algorithm~\ref{alg:lists} uses the following deterministic choices.

\begin{procedure}{Lists of signings}\label{alg:lists}
\textbf{Input.} The forest of intervals and the row placement
of Section~\ref{sec:hierarchy}. \textbf{Output.} A signing of
each final block.
\begin{enumerate}
\item Initialize each cell with its two signs in order $-1,+1$. Process levels in
increasing order, treating the nodes at each level separately.
\item At a node, build the binary tree by midpoint splitting.
At each leaf of this tree take the full list at the corresponding
child. At each join take all ordered pairs of surviving keys from
the two sons, in left-list order and then right-list order.
\item For each candidate compute the change count, endpoint signs
and rounded masses. Apply the cut test and the tests on newly
contained intervals. Drop completed local entries, keeping a
witness at the first occurrence of each distinct surviving key,
in order of encounter.
\item Append the reversals in list order at the top, keeping only
first occurrences. For each final block return a candidate
with the fewest changes, breaking ties lexicographically with
$-1<+1$. Report failure for an empty final list. Section~\ref{sec:certificate}
will exclude this case for our chosen scale and grid.
\end{enumerate}
\end{procedure}

For example, suppose one child ends in a positive cell. Replacing
the child by a signing ending in a negative cell could change the
cost at the next join even if the two signings have identical
masses and internal costs. This explains the need for both endpoint
signs in the key.

The next lemma uses only the structure of the hierarchy and
positive precisions. It applies to both the cell matrices and
the densities of Section~\ref{sec:hierarchy}, and more generally
to $n\ge0$ rows on $m\ge1$ cells with $J\ge1$ positive levels.
At each level the nodes partition the cells into nonempty
consecutive ranges, starting with singleton cells at level zero.
Each parent is the ordered union of its children. A designated
row has nonnegative normalized masses of sum one supported on
its nonempty interval within its local node at a positive level.
Undesignated rows have normalized mass zero. All incoming rows
are designated.

\begin{lemma}\label{lem:lists}
For every valid choice of lists and every node $v$ at level
$0\le r\le J$, each stored candidate gives both signs at least
$0.499$ of every normalized row placed in the subtree rooted at
$v$, including $v$ itself. For $r\ge1$ suppose the left-to-right
concatenation of one stored candidate per child has at most $n$
changes and gives each sign at least $0.4998$ of every normalized
local row at $v$. Then the list at $v$ contains a candidate with
the same signs on its first and last cells and the same number
of changes between adjacent cells inside $v$. On each incoming
row at $v$ its positive mass within $v$ differs from that of
the given concatenation by at most $\eta_r/50$.
\end{lemma}
\begin{proof}
For any fixed concatenation the rounding loss summed over the binary
levels is at most $1/10000$ per local row and $\eta_r/10000$ per
incoming row, since the masses at one depth sum to at
most one. Every accepted witness therefore satisfies the asserted
share bounds at $v$, and also inherits all bounds below $v$.
These bounds survive full reversal. The proposed concatenation
passes the tests, and every key determines the information for all
later tests and merges. Replacing a witness by another with the same
key thus preserves the final key. Comparing the two incoming masses
through this common key proves the claim.
\end{proof}

\paragraph{Table size.}
Return to the hierarchy of Section~\ref{sec:hierarchy}, with
$n,m\ge1$. Only local intervals extending beyond one end of the
current range and meeting that range remain in the key. Each
contains one of the two extreme cells. By the depth bound at most
$c_{\mathrm{loc}}h$ entries remain, where
$c_{\mathrm{loc}}=\lceil 2000C/\delta\rceil$ is absolute.
There are at most $BJ\le B(J+1)$ incoming entries.
Every stored approximation lies between zero and its row mass on
the current range, by addition on disjoint sons and downward
rounding. Thus its integer multiplier is at most $10000H$ for a
local row and at most
$\lfloor10000H/\eta_r\rfloor\le10000H/\eta_0$ for an incoming
row, taking multiplier zero for zero mass. The set of tracked
rows depends only on the range. Counting the four endpoint
pairs and $n+1$ possible costs, the number of keys is at most
\[
 4(n+1)\,(10000H+1)^{c_{\mathrm{loc}}h}
       (10000H/\eta_0+1)^{B(J+1)}.
\]
For fixed $M$ and $C_H>0$, whenever $1\le H\le C_H\ln(n+2)$
the logarithm of the local factor is $O(h\ln(H+1))=O(\ln(n+2))$
by the group size bound. The incoming factor contributes
$O(B(J+1)(\ln(H+1)+\ln(1/\eta_0)))=O(\ln(n+2))$ by the
precision estimates and $J=O(\ln P)$. Thus the number of keys
is at most $Q=C_{\mathrm{key}}(n+2)^{d_{\mathrm{key}}}$ for
constants depending only on $M,C_H$.

For fixed $C_g>0$, the grid bound $m\le C_g n/(\tau\eta_0)$
makes $m$ polynomial in $n+2$. Every allowed binary tree then
has $H\le C_H\ln(n+2)$ for a constant depending only on $C_g,M$.
Indeed a height-balanced tree of height $H\ge3$ has two subtrees
of heights at least $H-2$, so induction gives at least
$2^{(H-1)/2}$ leaves. A tree on $d$ children has $2d-1$ nodes.
There are at most $(J+1)m$ forest nodes and at most $2Jm$
binary nodes summed over all parents, by counting children once
per level. Each table has at most $Q$ witnesses, each list at most
$2Q$ signings and each join at most $Q^2$ pairs. Since a signing
has length at most $m$, these counts bound all list operations
by a polynomial in $n+2$.

\paragraph{Bit complexity.}
Let $L$ be the bit length of the explicit densities in
Theorem~\ref{thm:explicit}. For each interior target $y=jn/m$,
find the unique interval $[a,b]$ of consecutive combined breakpoints
with $F(a)<y\le F(b)$. Linear interpolation gives
\[
 x_j=a+(y-F(a))\frac{b-a}{F(b)-F(a)}.
\]
The denominator is positive by the choice of interval. The
cumulative values are sums of polynomially many products of input
rationals. Their bit lengths are polynomial in $L$ by taking
products of the denominators as common denominators. This argument
also applies to exact masses of ranges and positive cells, before
and after restriction and normalization, since the grid is polynomial
in size and normalization divides by a positive interval mass.
All precisions have integer reciprocals by the recurrence, of
polynomial bit length by the estimate for $1/\eta_0$. Rounding
steps use these precisions and exact range masses, and stored
approximations multiply the steps by the bounded integers above.
Thus every such rational in reduced form has bit length at most
$C_{\mathrm{bit}}(L+1)^{d_{\mathrm{bit}}}$ for constants depending
only on $M$. In particular a deterministic multitape Turing machine
can compute the grid and record the complete run of
Algorithm~\ref{alg:lists} in polynomial time, including the
original and normalized cell masses, midpoint trees in preorder,
tables, lists and final choices.

\section{Why the search retains a solution}
\label{sec:certificate}

Fix a final block and now let $m\ge0$ denote its number of
designated rows. We show that every valid run of
Algorithm~\ref{alg:lists}, including the deterministic one, stores
a signing of its initial cells with at most $m$ changes.
Take $M\ge1000$, or any nonnegative integer scale valid in
Lemma~\ref{lem:round} for $D=2C/\delta$ and $\xi=1/10000$.

We state the hypotheses separately to allow the learned masses
of Section~\ref{sec:random-binary}. In the general hierarchy of
Lemma~\ref{lem:lists} assume that every incoming row has mass at
most $\eta_0$ at each leaf where it is incoming. For the induction
steps assume the following.
\begin{itemize}[leftmargin=1.8em]
\item Each designated row is placed locally just once. Send it
to every child of its local node with normalized mass strictly
greater than $2^{-M}$, and propagate incoming rows to every child.
\item At each node the light entries of the local rows have column
sums at most $2C/\delta$, and at most $BJ$ rows are incoming.
\item For $1\le r\le J$, use $\eta_{r-1}\le2^{-M}/10000$ and
\eqref{eq:precision}.
\end{itemize}
Section~\ref{sec:hierarchy} verifies these conditions for cell
matrices and continuous densities on a grid with aggregate cell
mass at most $\tau\eta_0/2$, for every balanced group partition.
That grid bound is used only to initialize the induction.

If $m=0$, the constant signings survive at every level. Indeed
there are no local tests in the subtree, and a key of cost zero
with a prescribed initial sign admits only that constant signing.
Suppose $m>0$. Use the sphere
\[
 X=\left\{t\in\mathbb R^{m+1}:\ \sum_{j=1}^{m+1}|t_j|=1\right\}
\]
with antipodal involution $t\mapsto-t$. The coordinates give
successive portions of the block, of relative lengths $|t_j|$ and
signs $\operatorname{sgn}t_j$. Zero-length portions are omitted.
We will construct one continuous odd real test per designated row.
The Borsuk--Ulam theorem guarantees a common zero of any $m$ such
tests on $X$, since radial projection identifies this boundary of
the cross-polytope with the usual sphere equivariantly. The tests are used only to prove nonemptiness of the
algorithm's lists.

\paragraph{Invariant.}
At level $0\le r\le J$, let $X_r\subseteq X$ be the common
zero set of the continuous odd tests $g_i\colon X\to\mathbb R$
introduced for the rows placed at levels $1,\ldots,r$ in this
block. Initially there are no tests, so $X_0=X$. We realize $X_r$
as a finite antipodally invariant geometric simplicial complex
in $\mathbb R^{m+1}$, hence compact and closed. At each vertex
$x$ assign a stored candidate $\alpha(x,v)$ to each level-$r$
node $v$ in the block, with $\alpha(-x,v)$ its full sign reversal.
Require two properties on every simplex $\sigma$ of this complex.
\begin{enumerate}[leftmargin=1.8em]
\item For each such $v$ choose any vertex $x_v$ of $\sigma$.
Concatenating the $\alpha(x_v,v)$ from left to right gives at
most $m$ actual sign changes on the block.
\item For every incoming row $i$ at $v$ and every two vertices
$x,y$ of $\sigma$, the exact positive masses of $i$ on $v$ under
$\alpha(x,v)$ and $\alpha(y,v)$ differ by at most $\eta_r$.
\end{enumerate}
The first assertion allows a different vertex in every node.
This freedom is essential because the rounding at one parent can
favor a different child distribution from the rounding at another.
The second assertion allows the tolerance to increase as we move
up the forest. Only vertex assignments are required. Whenever we use their masses
on an entire simplex we interpolate affinely.

Figure~\ref{fig:old} shows how the two levels of the argument fit
together. A new vertex selects from a face of an old simplex. Two
vertices used in different blocks may have different supporting
faces, provided they lie in one old simplex.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.94cm,y=.78cm,font=\small]
\coordinate (a) at (0,0);\coordinate (b) at (4,0);\coordinate (c) at (1.6,2.6);
\draw[draw=navy,fill=navy!5] (a)--(b)--(c)--cycle;
\foreach \x/\pos in {a/below,b/below,c/above} {\fill[navy](\x)circle(1.7pt) node[\pos]{$\x$};}
\coordinate (x) at (.8,1.3);\coordinate (y) at (2.6,0);
\draw[ink,very thick](x)--(y);
\fill[ink](x)circle(2pt) node[left]{$x$};\fill[ink](y)circle(2pt) node[below]{$y$};
\node[ink,rotate=-31] at (1.95,.94) {new edge};
\node[anchor=west] at (4.9,2.32){child choices at $x$};
\node[anchor=west] at (4.9,.65){child choices at $y$};
\foreach \i/\l/\r in {0/a/b,1/c/b,2/c/a,3/a/b,4/c/a}{
 \draw[navy] (5+\i,1.25) rectangle (6+\i,1.98);
 \node at (5.5+\i,1.61){$\l$};
 \draw[navy] (5+\i,-.39) rectangle (6+\i,.34);
 \node at (5.5+\i,-.02){$\r$};
}
\draw[copper,very thick] (5,1.25) rectangle (7,1.98);
\draw[copper,very thick] (7,-.39) rectangle (10,.34);
\end{tikzpicture}
\caption{The old simplex has vertices $a,b,c$. At $x$ we may use
child candidates from $a,c$, and at $y$ from $a,b$. Taking the first
two children from the top row and the last three from the bottom
still uses only $a,b,c$. The old cut guarantee applies to this
combination. Replacing each highlighted block by a stored candidate
preserves its endpoints and internal cut count.}
\label{fig:old}
\end{figure}

\paragraph{Initial level.}
Use the positive-length grid of the block, assigning equal
auxiliary lengths to abstract cells if needed. Subdivide each
closed face of $X$ with fixed coordinate signs by the hyperplanes
where a partial sum of the $|t_j|$ equals a relative grid endpoint
in $[0,1]$. The subdivisions agree on common faces and form a finite
antipodally invariant polytopal complex covering $X$. Triangulate
by barycentric subdivision, using the centroid of the vertices of
each cell or any equivariant choice of relative-interior points.

At each vertex and each initial cell choose the sign of a portion
intersecting the cell in positive length. Such a portion exists
since the cell has positive length, and both signs are stored at
each leaf. Make the choices in antipodal pairs, reversing the
signs. Every such choice works. On a simplex, every portion chosen at any vertex for any
cell still intersects that cell in positive length at a common
relative interior point. This follows from the strict linear
inequalities for positive overlap and the subdivision by cell
endpoints, with positive coordinates remaining positive in the
relative interior. Thus independent choices of vertex signs along
the cells are obtained by taking signs of portions in nondecreasing
index order at this common point. There are at most $m$ changes.
The oscillation bound follows from the assumed leaf mass bound.

\paragraph{One induction step.}
Fix $1\le r\le J$ and assume the invariant at level $r-1$.
On $X_{r-1}$ and for each level-$r$ node $v$, let $F_i$ be the sum
of the interpolated positive masses in the children of $v$ for
row $i$, for every local and incoming row there. This uses the
actual stored candidates, even for a local row that the
children did not track. For each newly local row take
$F_i-1/2$ as its test. The support of that normalized row is inside
$v$, so this is odd. Extend it to a continuous odd test on $X$,
using the Tietze extension theorem and taking the odd part.
Indeed the previous zero set is closed and antipodally invariant,
so subtracting the extension at the antipode and dividing by two
recovers the test there. Previous tests remain in force and exclude
any extraneous common zeros outside this set.
For every such choice of extensions, $X_r$ is exactly the
zero set of the new tests inside $X_{r-1}$. It is nonempty by
Borsuk--Ulam, padding the tests by zero functions to reach $m$
if necessary. There are at most $m$ tests because the local rows
at different nodes and levels are disjoint.

Inside $X_{r-1}$ the new tests are piecewise linear. Intersect
the old simplices with their zero sets and triangulate these
polytopes compatibly and antipodally. Subdivide further so that
on each new simplex every incoming $F_i$ varies by at most
$\eta_r/100$. This is possible by uniform continuity of the finite
family and repeated barycentric subdivision. Each new simplex
lies in an old one, and the intersection of each old simplex
with $X_r$ is the union of all new simplices contained in it.

Fix a vertex $x$ of this new triangulation and a parent node $v$.
The barycentric coordinates of $x$ in its minimal old face give
one probability distribution on vertex candidates per child of
$v$. Their expected positive masses sum to $F_i(x)$ for each
local or incoming row. For all local rows this is $1/2$.
Apply Lemma~\ref{lem:round} to these child variables. For each
local row use as coefficients the normalized masses of its light
children, those of mass at most $2^{-M}$, setting heavier entries
to zero. The row sums are at most one by normalization and the
column sums at most $D$ by assumption. The functions are the
corresponding positive contributions on light children and zero
elsewhere. Under the resulting joint law every such light sum
differs from its expectation by at most $1/10000$. Each heavy
contribution varies by at most $\eta_{r-1}$ by the old invariant,
since the row was incoming there. Their total deviation is at most
$2^M\eta_{r-1}\le1/10000$ since at most $2^M$ children are
heavy. Hence every local row gives each sign
at least $0.4998$.

For each incoming row the terms in the full sum have oscillation
at most $\eta_{r-1}$, since it was incoming at every child.
The oscillations sum to at most one by normalization, since the
variation for a child is at most the mass of that child.
Thus the sum of squared oscillations is at most $\eta_{r-1}$,
by bounding one factor in each square by the maximum. The prescribed
marginals give expectation $F_i(x)$, and the lemma gives variance
at most $2\eta_{r-1}$. By Chebyshev's inequality and
\eqref{eq:precision}, some choice has all these at most $BJ$
sums within $\eta_r/100$ of their expectations simultaneously.
Indeed the union bound on failure is at most
$2BJ\eta_{r-1}/(\eta_r/100)^2<1$.

This concatenation at $v$ has at most $m$ changes, since we can
extend its child choices to all other nodes and use the old
invariant. Use Lemma~\ref{lem:lists} to label $x$ at $v$ with its
retained representative. Do so for each node and each antipodal
vertex pair, assigning the sign reversal at the antipode.
The incoming contributions differ from $F_i(x)$ by at most
$3\eta_r/100$. Their oscillations on a new simplex are therefore
at most $7\eta_r/100$. To check the cut bound, allow independent
choices of the new simplex's vertices at different nodes. All the
child candidates used to obtain these choices were supported on
one common old simplex. Hence before replacement their combined
signing has at most $m$ changes. Each replacement preserved the
two endpoint signs and the internal change count, so it preserves
the total change count as well. This proves both invariants.

At the last level $X_J$ is nonempty. Any vertex certifies the
presence of a candidate using at most $m$ changes at the root.
The algorithm finds one by inspecting the stored list.
This argument requires no computation of the triangulations,
the test extensions, or the probability laws.

\section{Orienting the final blocks}
\label{sec:flips}

Flipping all signs in a block preserves every guarantee for
designated rows. We choose the flips to serve the remaining
active rows within the cut budget. If there are no remaining
rows, consolidation has produced a single block and we need
no flips. Otherwise let $a_{ij}$ be the mass of block $j$ in
active row $i$. Thus
\[
 \sum_j a_{ij}=1,\qquad a_{ij}<\delta=0.0803,\qquad
 \sum_i a_{ij}\le C=1.4 .
\]
There are $q\ge1000$ remaining rows and $b_0$ seams between
consecutive final blocks, with $q\ge0.696 b_0$.
Flip the blocks independently with probability one half.

\paragraph{Separating the deterministic and random contributions.}
In a fixed active row let $b_j$ be the absolute difference of
the two masses in block $j$ before flipping, and put
$V=\sum_j b_j$. For a given side let $X_j$ indicate that after
flipping this side receives strictly more of block $j$ than the
other side. Its mass after flipping is exactly
\begin{equation}\label{eq:bit-sum}
 \frac{1-V}{2}+\sum_j b_j X_j ,
\end{equation}
and the other side receives $(1-V)/2+\sum_j b_j(1-X_j)$.
After omitting zero differences the $X_j$ are independent fair
bits, and the other side's win indicators are $1-X_j$.
Indeed the smaller of the two masses in block $j$ goes to
both sides as a guaranteed contribution. Their excess on one side
is exactly $b_j$. The smaller masses therefore sum to half of
$1-V$. A single flip may give different winning sides in different
rows. Independence in this calculation is only across blocks of
one row. This identity will let us use integral prefix sums.
Set
\[
 c=0.04002,\quad A=0.5,\quad \lambda=2,\quad
 \beta=0.066,\quad D=0.627,\quad B=6.329 .
\]
Order positive differences nonincreasingly, breaking ties in
block order.
Let $m$ be the number of differences at least $c$. Call these major,
and write $a_1,\ldots,a_u$ for the other differences in order.
A side that wins any major bit already has mass at least $c$.

If $m\ge11$, require both sides to win among the first eleven
bits. If $m=10$ and the tenth difference is at least $0.043$,
require both to win among the first ten. In either of these
cases no further test is needed for this row.
In the remaining cases $m\le10$ and $B-Dm>0$, since ten is
the largest unhandled number of major bits and $10D$ is below $B$.

\paragraph{Prefix conditions.}
For each side which misses every major bit let $S_p$ be the
number of its wins among the first $p$ minor bits. Require
\begin{equation}\label{eq:prefix}
 \lambda S_p\ge A p-B+Dm-R_p \qquad(1\le p\le u),
\end{equation}
where $R_p$ is rational with
$\ln(c/a_p)\le R_p\le\ln(c/a_p)+0.001$.
These bounds are computable in polynomial time by scaling by
powers of two and using the logarithm series for
$\ln((1+z)/(1-z))$ on $0\le z\le1/3$.

For $0<y\le c$ put $p(y)=\#\{j:a_j\ge y\}$ and
$x=B-Dm+0.001$. Since $\lambda=4A$ and $S_p$ is integral,
\[
 \lambda S_{p(y)}\ge
 A p(y)-A\left\lfloor\frac{x+\ln(c/y)}{A}\right\rfloor .
\]
Indeed $a_{p(y)}$ is at least $y$ for a nonempty prefix, and
$p(y)-4S_{p(y)}$ is integral. This permits rounding down its
upper bound. The inequality remains valid for $p(y)=0$, with
$S_0=0$ by the empty sum convention.
For $U$ uniform on $(0,1)$, $A=0.5$ and $x=A\ell+z$ with
$\ell$ an integer and $0\le z<A$, we have
\begin{align*}
 \mathbb E\left[A\left\lfloor\frac{x-\ln U}{A}\right\rfloor\right]
 &= A\ell+\frac{Ae^z}{e^A-1}\\
 &\le x+\frac{A}{e^A-1}< x+0.771 .
\end{align*}
The equality sums the geometric series of tail probabilities
$e^{z-jA}$ for $j\ge1$. The excess over $x$ is convex in $z$
and equal at $0$ and $A$, proving the inequality.

Let $H_m$ be the sum of the major differences.
Integrating the prefix bound over $y\in(0,c)$ and adding the
deterministic part of~\eqref{eq:bit-sum}, the side's mass
times $\lambda$ is at least
\[
 \lambda(1-V)/2+A(V-H_m)-c(x+0.771)
 \ \ge\ A(1-H_m)-c(x+0.771).
\]
Integration counts each minor win with its weight, since it
appears for an interval of thresholds of that length. This gives
the first expression. The inequality uses $\lambda/2\ge A$ by
the constants and $1-V\ge0$ since each difference is at most its
block mass. For $m\le9$ use $H_m\le m\delta$ by the individual
mass bound. Then
$A(1-m\delta)/c-(x+0.771)$ is minimized at $m=9$,
where it exceeds $2.005$. Indeed its slope $D-A\delta/c$ is
negative, and the value there is $0.13865/c-0.687-0.771$ by
substitution. For the remaining ten-bit case the tenth difference
is below $0.043$ by the major test. Hence $H_m\le9\delta+0.043$
by adding the ten bounds. Substituting gives at least
$0.11715/c-0.060-0.771>2.09$ for the same expression with
$H_m$ in place of $m\delta$, by division. Both exceed $\lambda$, proving mass at least $c$.

\paragraph{First violations.}
With $n\ge q\ge1000$ set $T=2000\lceil\log_2(n+2)\rceil$.
For a major-only row use one bad event for failure on its first
eleven major bits when $m\ge11$, or its first ten when $m=10$.
These flips are its scope. In a prefix row, for each
$1\le p<T$ with $p\le u$, take the bad event that at least one
required side violates~\eqref{eq:prefix} at $p$ and neither
required side has violated it earlier. Its scope is the $m$
major and first $p$ minor flips. These and the major-only events
are the \emph{short} events.

In each prefix row take every contiguous subarray of minor bits
of length $T\le t\le2T$. Its \emph{long} bad event is that one
side wins strictly fewer than $t/4$ bits, without conditioning on
the major bits. It uses only those $t$ flips and has probability
at most $2e^{-t/8}$ by Hoeffding's inequality. Every prefix of
length at least $T$ can be partitioned into such subarrays by
appending any short remainder to the last complete subarray of
length $T$. Thus avoiding long events gives $S_p\ge p/4$ for
$p\ge T$, sufficient for~\eqref{eq:prefix} since $\lambda=4A$,
$B-Dm>0$ and $R_p\ge0$.

Let $d(E)$ denote the size of the scope of a short event $E$.
For a given block with difference $b_j>0$ in this row we claim
\begin{equation}\label{eq:first-viol}
 \sum_{\substack{E\text{ short in this row}\\j\text{ in scope of }E}}
 \Pr(E)e^{\beta d(E)}
 \le 2 e^{-B} b_j/c .
\end{equation}
For a major-only test on $l$ bits its left side is at most
$2e^{-Dl}$ since $D<\ln2-\beta$.
Use $11D>B$ or $ce^{B-10D}<0.043$, respectively.

For the other rows fix a side and condition on it missing all
$m$ major bits, of probability $2^{-m}$. On the minor bits
\[
 Z_p=\exp((A+\beta)p-\lambda S_p)
\]
is a nonnegative supermartingale starting at one, since
$A+\beta<-\ln((1+e^{-\lambda})/2)$.
Stop at this side's first short violation or the last short
prefix, using time zero if none are tested. The expected stopped
value is at most one by iterated conditional expectation. On a
violation at $p$ it exceeds $\exp(B-Dm+\beta p)c/a_p$.
If the block in question is in scope then $a_p\le b_j$, since
all major and earlier minor differences are at least $a_p$.
Consequently, for this side, summing its conditional first failure
probabilities over the relevant prefixes with weights $e^{\beta p}$
costs at most $e^{-B+Dm}b_j/c$. This follows by dividing the
bound on the expected stopped value by the common lower factor.
After multiplying by $2^{-m} e^{\beta m}$, the extra factor
$e^{Dm}$ is canceled since $D+\beta<\ln 2$.
Summing over sides proves~\eqref{eq:first-viol}. A first violation
by either side is a first violation for at least one specific side.

\paragraph{Seams.}
Fix the initial endpoint signs of the $b_0+1$ consecutive blocks.
A seam disagrees if its incident endpoint signs differ after
flipping. Under independent uniform flips the disagreement indicators at consecutive seams are independent
fair bits. Indeed the first flip and the seam indicators
determine all flips bijectively. If $b_0\le q$ there is no seam
condition. Otherwise $b_0>q\ge1000$. Partition the seams in
their physical order into chunks of sizes $t$ between $1000$
and $2000$, for example by appending the remainder to the last
full chunk of size $1000$. For any such partition require each chunk to have at most $0.696t$
disagreements. The failure event depends on $t+1$ block
variables and has probability at most $e^{-0.076832t}$
by Hoeffding's inequality, since $2(0.696-1/2)^2=0.076832$.
Avoiding these events gives at most $0.696b_0\le q$ disagreements
when $b_0>q$, and otherwise there are at most $b_0\le q$.

\paragraph{Conflicting assignments.}
Expand each bad event into all the individual assignments to
the flips in its scope that make it occur. Call each such
assignment an atom, retaining its event of origin as part of
its label. There are polynomially many atoms with absolute
constants, uniformly over admissible $R_p$ and chunk partitions.
Indeed $b_0\le q/0.696\le n/0.696$, so each of the $q$ rows has
$O(n)$ prefixes and $O(n^2)$ contiguous subarrays, and there are
at most $b_0$ chunks. Every scope has size at most
$\max\{11,10+T,2T,2001\}=O(\log(n+2))$ and the tests are rational. Every event
is unchanged by complementing all its flips. This exchanges the
two sides in a row and leaves the seam indicators unchanged.
Consequently exactly half of its atoms prescribe each possible
value at any specified flip in its scope.

An atom $E$ conflicts with itself and with any atom prescribing
a different value at a shared flip. Write $\Gamma^+(E)$ for
these labels, including $E$ itself. Let $d(E)$ be its scope size
and put $x_E=(1.068/2)^{d(E)}$. For a fixed flip and a fixed
prescribed value, the sum of $x_E$ over short atoms prescribing
that value is at most
\[
 \frac{Ce^{-B}}{c}<0.0626.
\]
Indeed $\ln(1.068)<\beta$, the sum over the atoms from one
event is its probability times $1.068$ to the power of its
scope size, and we use half of~\eqref{eq:first-viol} with
$b_j\le a_{ij}$ in each row. Long atoms add at most
$4nT^2e^{-(1/8-\beta)T}<0.00001$ by counting subarrays containing
that flip. Indeed each row has at most $4T^2$ choices of length
and offset. For the numerical bound use $T\ge4000$ from its
logarithmic definition and $n\le2^{T/2000}$ by the same definition.
The resulting quadratic times a decaying exponential decreases
throughout this range and is already below the claimed bound at
the left endpoint. Seam atoms add at most
$1.068e^{-(0.076832-\beta)1000}<0.00003$ since there are at most
two incident chunks. Every atom has $d(E)\ge10$ since a prefix
failure requires $D(m+p)\ge Dm+Ap>B$ and $10D<B$.
Thus $x_E\le0.534^{10}<0.002$. Including the self-conflict once,
\begin{equation}\label{eq:atom-sum}
 \sum_{F\in\Gamma^+(E)} x_F
 \le 0.0627 d(E)+0.002 <0.063d(E).
\end{equation}
In particular for $\nu=0.999$ we have
\begin{equation}\label{eq:atom-rec}
 2^{-\nu d(E)}\prod_{F\in\Gamma^+(E)}(1+x_F)
 \le 2^{-\nu d(E)}e^{0.063d(E)}\le x_E ,
\end{equation}
using $0.063+(1-\nu)\ln 2<\ln(1.068)$.

\paragraph{A deterministic choice of the flips.}
We give the algorithm to justify the use of conflicts even when
many atoms share a variable. We use the commutation argument
of Moser and Tardos~\cite[Section~6]{MT} and the idea of
derandomizing bounded witnesses by conditional expectations
as in Chandrasekaran, Goyal and Haeupler~\cite{CGH}.

For each of the $b_0+1$ flips prepare an infinite stream of bits
indexed from zero, initially at position zero. An atom is present
if the current bits on its scope equal its prescriptions. Whenever an atom is present, resample it by advancing
all its streams by one position. We will fix a short initial
segment of each stream so that every choice of present atoms
leads to termination in polynomial time.

Consider any finite log of legal resamplings on these streams,
meaning that each atom is present at its resampling. The conflict
digraph has one vertex per occurrence. Direct an edge
from each occurrence to every later conflicting occurrence,
including later occurrences of the same atom. A topological
order lists each occurrence once with each edge directed forward.
Two consecutive nonconflicting resamplings can be interchanged.
On shared flips their required values coincide, so the current
and next stream bits both have that value. All other requirements
are unaffected by the interchange, and it leaves the same final
stream positions. Thus any topological ordering is legal with
the same final positions, by
bringing the desired occurrences to the front successively
with adjacent swaps. In particular any set closed under
predecessors can be placed first in any topological order
of the induced subgraph. This gives a legal log on its own, since
no edge enters the set from outside.

Let $M_*$ be the number of atoms and $L$ their maximum scope
size. If there are none, use any flips. Otherwise set
\[
 R=10000\bigl(L+\lceil\log_2(M_*+2)\rceil\bigr).
\]
Give each occurrence weight equal to its scope size.
The closure of an occurrence consists of that occurrence and
all of its ancestors. Consider the first occurrence whose
closure has weight at least $R$, if any, and call its label $E$.
Its strict ancestors have total weight at least $R-L\ge R/2$.
They form the union of the closures of its direct predecessors,
each of weight below $R$. Add these closures one at a time
until their union first reaches weight $R/2$. The resulting
set is closed under predecessors, has weight in $[R/2,2R]$,
and each of its maximal occurrences conflicts with $E$.

Encode the selected set by a tree with a dummy root labeled
$E$ of weight zero. Insert the selected occurrences in reverse
log order, attaching each to a deepest already inserted node
with a conflicting label. Such a node exists by maximality
for the maximal occurrences, and by a later conflicting
occurrence for all others. Siblings have distinct labels
since a label conflicts with itself. In each conflicting pair
of real occurrences, the earlier one is strictly deeper.
Hence reading the real nodes in decreasing depth with fixed
tie breaking is a topological ordering. This order can start
the log by the swap argument.

Consider all trees with such a dummy root in which children
have distinct labels conflicting with their parent. Keep siblings
sorted by label. Test a tree by starting all streams at the
beginning and reading its real nodes in decreasing depth as
above. Require each atom to be present and advance its streams.
On independent fair streams the probability of passing is
$2^{-w}$ for a tree of weight $w$, because exactly $w$ distinct
stream entries have specified values. This formula applies
even to trees that did not arise from a log.

For trees with a real root of fixed label $E$, the sum of
$2^{-\nu w}$ is at most $x_E$. Indeed this holds at any
bounded height by induction using~\eqref{eq:atom-rec}, with
the choice of no child or one subtree for each possible child
label. For all dummy roots combined the sum is at most
$M_*e^{0.063 L}$ by~\eqref{eq:atom-sum}. Therefore the number
of dummy-root trees of weight at most $2R$ is at most
$M_*e^{0.063 L}2^{2\nu R}$, polynomial since $R=O(\log(n+2))$.
List all of them by adding one permissible leaf at a time in
increasing order of total weight, discarding duplicates by
their sorted encodings. Each intermediate tree is in the same
list and has polynomially many extensions by one leaf.

The expected number of passing trees with $R/2\le w\le2R$ is
at most
\[
 M_*e^{0.063 L}2^{-(1-\nu)R/2}<1.
\]
Fix the first $2R$ entries of each stream one at a time to
keep the conditional expectation below one. Each conditional
probability is zero or a power of two determined by the number
of still unspecified required bits, so this takes polynomial
time with exact rational arithmetic. No tree in the specified
range passes. To verify the strict expectation bound, the last
power of two is at most $2^{-5L}(M_*+2)^{-5}$ by the choice of
$R$. These factors dominate $e^{0.063L}$ and $M_*$ respectively.
Complete the streams with zeros. By the log
argument no occurrence can have closure of weight at least $R$.
All earlier occurrences of the same label belong to its closure,
so there are fewer than $M_*R$ resamplings. Choosing the first
present atom in a fixed order therefore yields the desired
assignment deterministically in polynomial time.

\begin{procedure}{Choosing the block reversals}\label{alg:flips}
\textbf{Input.} The block signings of Algorithm~\ref{alg:lists}
and the remaining rows. \textbf{Output.} One signing of the line.
\begin{enumerate}
\item If no row remains, return the only block. Otherwise construct
the short, long and seam events and list their violating assignments.
With an empty list return the current signing.
\item Form the conflict graph and enumerate the dummy-root trees
up to weight $2R$. For each tree in the test range, record its
required bits in the fixed decreasing-depth order.
\item Fix the table bits successively. At each bit use the value
giving the smaller expected number of passing trees, taking zero
on a tie. Fill any remaining stream entries with zeros.
\item Use the initial table entries as flips. While a violating
assignment is present, take the first one and advance the streams
of all its flips. Return the final signing after applying the flips.
\end{enumerate}
\end{procedure}

Each designated row receives at least
$0.499\cdot0.999\delta>0.04002$ on either side. The first
factor comes from Lemma~\ref{lem:lists} and the rest from the
retained mass on the designated interval. Their product is
$0.0400296303$ by multiplication.
The other rows also receive at least $0.04002$ by the prefix and
major tests. There are at most $n-q$ internal changes in final
blocks and at most $q$ seam disagreements. This gives the
explicit two-recipient guarantee $c=0.04002$ with at most $n$ cuts,
proving Theorem~\ref{thm:explicit}.
\hfill$\square$

\section{Quantile queries and indivisible beads}
\label{sec:transfer}

\paragraph{The guarantee by binary division.} Write $c=0.04002$ and
$d=\lceil\log_2 k\rceil$ and take
$N=\lceil 10000(n(k-1)+1)c^{-d}\rceil$, a polynomial in $n,k$.
For each measure take the $N$ quantile marks $j/N$ for
$1\le j\le N$, using the right endpoint for $j=N$ as the last mark.
This convention saves the query for that mark. Sort all
$nN$ marks by position, breaking ties arbitrarily.
Make an auxiliary line with one unit cell per mark in this order.
On the cell of a mark of $\mu_i$ put mass $1/N$ uniformly for row
$i$ and zero mass for all other rows.

Take a binary tree of $k$ recipients by splitting each group
into two groups of sizes as equal as possible. It has height $d$
and $k-1$ internal nodes. At each internal node concatenate the
auxiliary cells currently held by that group in their original
order. Normalize each row on this concatenation, rescale the line
to the unit interval, and apply the explicit two-recipient algorithm.
Give each cell to the group receiving its leftmost positive-length
portion. Taking one such point per cell in order cannot increase
the number of changes. At most $n$ cells contain cuts in their
interiors, so on the original auxiliary scale each child receives
at least $cy-n/N$ of a row if its parent held mass $y$.
At depth $j\le d$ induction gives a lower bound of
\[
 c^j-\frac{n}{N}\sum_{\ell=0}^{j-1}c^\ell
 \ \ge\ c^d-2n/N>0,
\]
justifying all normalizations. Each split introduces at most $n$
new boundaries on the auxiliary line. A new boundary inside an
existing piece is also a boundary in the concatenation.
Thus there are at most $n(k-1)$ cuts in total.

Put each cut on the original interval between the positions of
the corresponding consecutive marks, allowing equality.
If $a$ marks of a given row precede that cut in sorted order, its
cumulative mass there is between $a/N$ and $\min(1,(a+1)/N)$.
Thus the error in cumulative mass at each boundary is at most
$1/N$, even for coincident marks. Remove empty intervals and
redundant cuts. Each recipient retains at least
\[
 c^d-\frac{2n+2(n(k-1)+1)}{N}\ \ge\ 0.9996 c^d\ \ge\ 25^{-d}
\]
of every original measure. The first deduction accounts for
cell rounding and two endpoint errors per piece. For the next
inequality use $k\ge2$ by the input assumption, so the numerator
of the loss is at most $4(n(k-1)+1)$ by addition. For the last
inequality multiply to obtain $0.9996c=0.040003992>1/25$ and use
that the tree has positive height. Each binary invocation starts with
at most $nN$ cells of equal length and rational masses whose
denominators after normalization are at most $N$.
All operations after sorting therefore have polynomial bit
complexity. For rational piecewise-constant densities the original
marks can be found and sorted using exact interpolation and comparison.

\paragraph{The guarantee of order $1/k$.}
For $k\ge3$ use the same auxiliary line with
$N=\lceil 8(n(k-1)+1)/\theta\rceil$. On this line use
Theorem~\ref{thm:ports} with $m=n$ and $s_0=0$.
Rescale it to $[0,1]$ first. When assigning a whole auxiliary
cell its leftmost label, the loss per recipient for each measure
is at most $n(k-1)/N$ because each cut affects at most one cell.
The subsequent cumulative mass comparison on the original line
loses at most $2(n(k-1)+1)/N$ by the bound above.
The share therefore remains at least $\theta/2=2^{-64}/k$.
Indeed the total loss is bounded by $3\theta/8$ by the choice of
$N$, and halving $\theta$ gives the stated constant.
Using the better of the two guarantees proves Theorem~\ref{thm:main}.

\paragraph{Rounding to individual beads.}
Represent each bead by a unit interval, with mass $1/m_i$
distributed uniformly for its own color $i$ and zero for every
other color. Rescale the line to the unit interval. Given a
continuous assignment, for each color we can assign its beads
to recipients having positive-length support on those beads,
rounding every recipient's count in bead units to its floor or
ceiling. This follows by integral flow on the bead--recipient
incidence graph, since the fractional assignment witnesses
feasibility of these integral lower and upper bounds. More explicitly,
send one unit through every bead vertex, allow an edge to a recipient
precisely for a positive-length intersection, and put the rounded
bounds on each edge from a recipient to the sink. The integral
flow theorem with lower bounds applies because all capacities and
demands are integral. Reading
one point of the chosen label per bead in order cannot increase
the cut count.

For two recipients first use Theorem~\ref{thm:main}.
In each color round the smaller bead count up and the larger
down, with ties broken arbitrarily. This can be done on the
given support since the number of whole beads of the smaller
side is at most the target and the number of beads meeting that
side is at least the target. The rounded smaller count is at
least $m_i/25$, while the other is at least $\lfloor m_i/2\rfloor$.
Both are positive since $m_i\ge2$.

For $k\ge3$ call a color small if $m_i<2/\theta$.
Specify $k$ distinct representative beads of each small color
as its ports, omitting this color from the measures. All other
colors remain as measures. Apply Theorem~\ref{thm:ports} with
these specified ports. The other beads of small colors need
no constraint and can take any label supported on them.
Each recipient has at least one representative of every small
color, which suffices since $\theta m_i/2<1$. For every other
color each recipient has at least $\theta m_i\ge2$ bead units,
so the supported rounding retains at least $\theta m_i/2$.
This proves Theorem~\ref{thm:discrete}.

\begin{procedure}{Returning to the input necklace}\label{alg:transfer}
\textbf{Input.} Normalized measures with quantile access or an
explicit bead sequence as in Theorem~\ref{thm:discrete}.
\textbf{Output.} A division with at most $n(k-1)$ cuts.
\begin{enumerate}
\item For measures, choose the larger applicable share bound.
Build the corresponding auxiliary line of marks. Use binary
division with whole-cell rounding at each split, or the many-label
algorithm with whole-cell rounding at the end. Move each change to
a point between its consecutive marks and discard redundant changes.
\item For beads, use uniform density on each bead of its color.
For two labels apply the measure algorithm and round the smaller
share up in each color.
\item For at least three labels protect the representative beads
of small colors and use Algorithms~\ref{alg:reserve}
and~\ref{alg:many}. Round each remaining color by integral flow
on its support. Merge consecutive equal labels.
\end{enumerate}
\end{procedure}

\section{A shorter combinatorial proof for two recipients}
\label{sec:switch}

We include an independent route to the constant-factor conclusion.
It replaces the search on a hierarchy and its topological certificate
by contractions on a chain. In this section an atom denotes a
set of cells, independently of the assignments used in
Section~\ref{sec:flips}. The numerical guarantee is weaker.
Only the deterministic local lemma and elementary probability
are needed for the final choice of signs.

\begin{proposition}\label{prop:chain}
For two recipients, $n\ge1$ probability measures given by rational
piecewise-constant densities admit a deterministic polynomial-time
division using at most $n$ cuts and giving each side at least $2^{-19}$
of every measure.
\end{proposition}

\begin{proof}
Set $\epsilon=1/64$, $a=1/1024$, and $g=2048$.
Begin with a grid of aggregate mass at most $a$ per cell, formed
by quantiles of the sum measure. Each cell is initially an atom.
Throughout the reduction an atom is a set of cells with a fixed
sign pattern up to a common reversal. Its cells need no longer
be contiguous. The current atoms form an ordered chain.
Each edge specifies a preferred relative orientation of its two
atoms, costing zero if obeyed and one otherwise. Initially every
edge prefers equal signs.

All rows are initially active. Maintain total active mass at most
$a$ per atom. While two adjacent atoms have combined active mass
at most $a$, merge them with their preferred relative orientation.
This leaves a single free reversal, and we translate the two
exterior edge preferences into its orientation convention.
Expanding this merger preserves total edge cost. After exhaustive
merging, if $q$ rows are active and $b$ atoms remain, then
$b-1\le2q/a$, by summing the combined masses of adjacent pairs.

\paragraph{Serving one row.}
If some window of at most $g$ consecutive atoms has mass at least
$\epsilon$ in an active row, take a shortest such window
over all active rows, and one triggering row $i$. Every active
row has mass at most $\epsilon+a$ there, by deleting the last
atom and using minimality. Indeed a shorter window cannot reach
the threshold in any active row, and the deleted atom has mass at
most $a$ by the aggregate bound. At least seven atoms in the window
carry $i$-mass at least $\epsilon/(2g)$, since
$6a+\epsilon/2<\epsilon$.

Choose sign conventions on this window so equality of signs
satisfies each internal preference. In any of the seven atoms
with positive orientation, one physical sign receives at least
$\epsilon/(4g)=2^{-19}$ in row $i$. Select four of the seven
with the same such sign, naming them $L,A,B,R$ in order.
Keep $L,R$ and retire the atoms strictly between them in two
consecutive nonempty groups, one containing $A$, the other $B$.
Each group is to have constant orientation in the chosen convention.
Replace the subchain by a single edge from $L$ to $R$ preferring
opposite orientations. Remove $i$ from the active set.
Record a choice of one of the two retired groups and a prescribed
orientation for it. Both choices will be determined later.
Then resume merging and searching for a new window.

To expand this edge obey the recorded prescription, using the
following two rules.
\begin{itemize}[leftmargin=1.7em]
\item If $L,R$ have opposite orientations, give both retired groups
the prescribed orientation. There is exactly one disagreement,
and $L,R$ ensure both shares of row $i$.
\item If $L,R$ have equal orientations, give the groups opposite
orientations as dictated by the record. There are exactly two
disagreements, and $A,B$ ensure both shares of row $i$.
\end{itemize}
The expansion thus costs exactly one plus the cost of the new
edge. This holds for every endpoint assignment and every record.
For opposite endpoints, one endpoint disagrees with the common
orientation of the two groups. For equal endpoints the two groups
disagree, and exactly one of the endpoints disagrees with its
neighboring group. In both cases the four selected atoms guarantee
the row because opposite orientations on two of them give the two
different physical signs. Each retired cell belongs to just one record. Expanding in reverse
order never changes the physical sign of an already assigned cell.

Figure~\ref{fig:chain} shows why the orientation of one retired
group can be left open. It has no effect on the accounting and
later serves as an independent random choice.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.1cm,y=.63cm,font=\small]
\foreach \i/\t in {0/L,1/A,2/B,3/R}{
 \node[navy] at (\i,0){$\t$};
}
\foreach \i/\t in {0/+,1/-,2/-,3/-}{
 \node[draw=navy,fill=navy!5,minimum width=8mm,minimum height=4.9mm] at (\i,-1){$\t$};
}
\foreach \i/\t in {0/+,1/-,2/+,3/+}{
 \node[draw=navy,fill=navy!5,minimum width=8mm,minimum height=4.9mm] at (\i,-2.3){$\t$};
}
\foreach \a/\b in {.5/-1,.5/-2.3,1.5/-2.3}
 \draw[thick,copper] (\a,\b-.5)--(\a,\b+.5);
\foreach \j/\t in {-1/{opposite},-2.3/{equal}}
 \node[anchor=east] at (-.55,\j){\t\ ends};
\node[anchor=west] at (3.85,-1){one change, new edge costs zero};
\node[anchor=west] at (3.85,-2.3){two changes, new edge costs one};
\draw[ink,very thick] (.62,-.46) rectangle (1.38,-2.85);
\end{tikzpicture}
\caption{Expansion in the convention in which internal preferences
favor equality. Each middle column represents a whole retired
group. The group containing $A$ has prescribed negative orientation
in both rows. The vertical strokes mark disagreements.}
\label{fig:chain}
\end{figure}

\paragraph{Finishing the chain.}
When no such window exists, group the chain into consecutive
sets of $g$ atoms, with a possibly shorter last set.
Satisfy all edge preferences within each set, retaining one
free sign per set. At most $\lfloor(b-1)/g\rfloor\le q$ edges
cross between sets. As each reduction served one row and costs
one extra change on expansion, the total cost is at most $n$.
There are at most $n$ reductions and at most the initial number
of cells many mergers. All sets and preferences can be stored
explicitly.

Each record and each final set is now one item. Their disjoint
cells partition the original line. On each item every remaining
row has mass at most $\epsilon+a<0.017$, and the total over
remaining rows is at most $ga=2$. Choose independently each
final sign and both bits of each record uniformly. Regard the two
bits of a record as one variable of domain size four. For each
row and each side, on each item of positive row mass let $X$
be the fraction of its row mass guaranteed to this side by
the chosen sign. On a record count only the prescribed group,
ignoring the other group completely. Thus $X\in[0,1]$, and
$\mathbb E X\ge1/4$ because each cell is prescribed with probability
at least $1/2$ and its prescribed sign is fair. These lower bounds
are independent across items for a fixed row and side,
even though the other groups' actual orientations can be dependent.

\paragraph{Choosing the record values.}
We give the details to make the shorter proof self-contained.
In each row order the positive masses $a_j$ by decreasing size.
Put $\delta=0.017$, and take rational $r_p$ between
$\ln(\delta/a_p)$ and $\ln(\delta/a_p)+0.001$, by scaling by
powers of two and using the convergent logarithm series.
For both sides require
\[
 4\sum_{j\le p} X_j\ge0.25p-10-r_p
 \quad\text{for all prefixes }p.
\]
Integrate the lower bound at $p=\#\{j:a_j\ge y\}$ from $0$
to $\delta$. Since $r_p\le\ln(\delta/y)+0.001$ when $p>0$
and the bound with this substitution is vacuous for $p=0$,
we obtain
\[
 \sum_j a_j X_j\ \ge\
 (0.25-11.001\delta)/4>2^{-19}.
\]

Take $T=1000\lceil\log_2(n+2)\rceil$. For short prefixes
$p<T$ let $A_p$ be the first failure at $p$ on either side
in the row. Convexity gives
$\mathbb E e^{-4X}\le(3+e^{-4})/4<e^{-0.28}$.
Stop the sum of the two nonnegative supermartingales
$\exp(0.28p-4\sum_{j\le p}X_j)$ at the first failure or
the last short prefix. Its expectation is at most two.
On $A_p$ it exceeds $e^{10+0.03p}\delta/a_p$, so at any
item of rank $d$ in this row,
\[
 \sum_{d\le p<T} \Pr(A_p)e^{0.03p}\le 2e^{-10}a_d/\delta .
\]
For long prefixes it suffices that every contiguous subarray
of length $t$ between $T$ and $2T$ has sum at least $t/16$
on each side, since every such prefix can be tiled by these
subarrays. Hoeffding bounds each subarray failure by
$2e^{-0.07t}$.

Discard zero-probability events. Give the first failures weights
$x(A_p)=\Pr(A_p)(1.025)^p$ and the subarray failures weights
$x(A)=(0.96)^t$. By the aggregate bound the sum of weights at
any variable is at most
\[
  4e^{-10}/\delta+4nT^2(0.96)^T<0.011 .
\]
Thus the sum of $-\ln(1-x)$ there is below $0.012$.
In the variable dependency graph put
$x'(A)=x(A)\prod_{B\sim A}(1-x(B))$.
For first failures $\Pr(A_p)\ge4^{-p}$ and
$\ln x'(A_p)\ge\ln\Pr(A_p)+0.012p$. For subarray failures
$-\ln x'(A)\le0.053t$. Thus $\Pr(A)\le x'(A)^{1.005}$
in both cases. For the first, the logarithmic gain of $0.012p$
dominates $0.005p\ln4$ by multiplication. For the second, the
exponential tail with rate $0.07$ absorbs the initial factor of
two and still has rate greater than $1.005\cdot0.053$ on the
specified range of lengths. Each event uses $O(\log(n+2))$ variables of
domain size at most four, so enumeration gives exact conditional
probabilities. The reciprocals of $x'$ are polynomially bounded
and $-\log x'$ is bounded away from zero. The deterministic local
lemma algorithm~\cite[Theorem~5]{CGH} gives the required choices
in polynomial time. Expand the chain to obtain the division.
\end{proof}

\begin{procedure}{The chain construction}\label{alg:chain}
\textbf{Input.} Explicit densities as in Proposition~\ref{prop:chain}.
\textbf{Output.} One signing of the grid.
\begin{enumerate}
\item Initialize the cell chain with equality on every edge. Merge
eligible adjacent atoms until none remain.
\item Find a shortest eligible window, breaking ties from the left.
If one exists, choose the four ordered atoms, record the two groups,
replace them by the edge preferring opposite signs, remove the
triggering row, and repeat the merge step.
\item Group the remaining chain, construct the first-failure and
subarray tests, and apply the deterministic local lemma to the
record choices and the signs of the final sets.
\item Undo the contractions in reverse order, applying the recorded
prescription and the two expansion rules. Read the resulting signs
in the original order of the grid cells.
\end{enumerate}
\end{procedure}

\parttitle{Quantile queries}
\part{The number of queries and the cost of accuracy}\label{part:queries}

\section[Deterministic query complexity]{How many quantiles must a deterministic algorithm know?}
\label{sec:queries}

For a fixed number of recipients, Theorem~\ref{thm:main} uses
$O_k(n^2)$ queries. The discretization in Section~\ref{sec:transfer}
queries each row finely enough to absorb a loss at every cut.
We show that the quadratic cost is necessary even if we ask only
for an arbitrarily small fixed fraction of the fair share. With
many recipients, the dependence on that fraction becomes important.

\paragraph{Oracle model.}
As before, the $n\ge1$ rows are nonatomic Borel probability measures
on $[0,1]$ and the $k\ge2$ labels denote recipients. The upper bounds use
only single-row quantiles. In the pure comparison model a uniform
multitape Turing machine computes rational probabilities in $(0,1)$
on its tapes. It can compare answers with one another and with
$0,1$ using $\le$ and output these points by index. No arithmetic
on real registers is used. All controller steps, queries and
comparisons count toward time. Only queries count toward query
complexity. Throughout, one can choose the earlier mark whenever
a separator between consecutive marks is needed. For the lower bounds we allow a stronger
oracle. An algorithm may query an individual measure or the sum
of all measures, asking for the value of an interval $[a,b]\subseteq[0,1]$ or, given
$a\in[0,1]$, for the leftmost $x\in[a,1]$ at which $[a,x]$
attains a prescribed mass. An unattainable target gives a failure report.
The algorithm has no other access to the measures. In particular,
when the lower-bound instances have rational piecewise-constant
densities, the algorithm does not receive the list of pieces.
Throughout this part, a division is specified by a finite list of
nondecreasing cuts and labels. A query asking for an endpoint need not yield
an output cut. In expected query bounds we assume that on each
instance with the leftmost oracle the query count and, when relevant,
the success event are measurable up to null sets. A nonterminating
run has infinite cost and counts as a failure.

\begin{theorem}\label{thm:tradeoff}
For each fixed $\eta\in(0,1]$ there is a deterministic algorithm
in the pure comparison model, running in polynomial time in $n,k$,
that for all $n\ge1$ and $k\ge2$ gives every recipient at least
$2^{-71}\eta/k$ of every row with at most $n(k-1)$ cuts and
\[
 O_\eta(n^2+n^{1+\eta}k)
\]
single-row quantile queries. Conversely, for each fixed $c\in(0,1]$,
guaranteeing at least $c/k$ per share requires
\[
 \Omega_c(n^2+n^{1+1/\lfloor 1/c\rfloor}k)
\]
queries in the worst case, with a positive constant depending only
on $c$, uniformly over $n\ge1$ and $k\ge2$. This holds even with
the stronger oracle and an unrestricted finite number of cuts.
It applies to deterministic algorithms and to the worst-case
expected cost of zero-error randomized algorithms that terminate
almost surely and whose query count is measurable up to a null set
on each instance with the specified leftmost oracle.
\end{theorem}

In particular, quadratic cost suffices for $k$ up to $n^{1-\eta}$
with a share constant depending on $\eta$. In contrast, no fixed
positive fraction of the fair share is attainable with
$O(n^2+nk\,\mathrm{polylog}(n))$ queries uniformly in $k$.
The second term in the lower bound dominates this expression for
sufficiently large $k$, since every fixed positive power of $n$
eventually exceeds every polylogarithm.

\paragraph{Two steps of the upper bound.}
We want to count a mass only if we know it reaches the desired
recipient. To do so we will construct blocks of consecutive marks
and count whole quantile intervals contained in each block.
The price is that we must now assign each block intact.
The next lemma identifies two alternative bounds on the entries
of a block that make such an assignment possible.
The subsequent construction gives precisely this alternative.

\subsection{Assigning indivisible blocks}
\label{sec:coarse-query}

Let $u_{ij}$ be the nonnegative rational mass in row $i$ of
ordered block $j$. The $n$ rows each sum to one.
Let $H=\lceil\log_2(n+2)\rceil$, the integer logarithm used to
control simultaneous deviations across the rows.

\begin{lemma}\label{lem:coarse}
Suppose there are at least three labels. For each block $j$ assume
at least one of the two bounds
\[
 \max_i u_{ij}\le 2^{-77}/(kH)
 \qquad\text{or}\qquad
 \sum_i u_{ij}\le 2^{-77}/k .
\]
The first hypothesis limits individual entries and the second
limits the whole column. A deterministic polynomial-time algorithm
assigns each block to a single label, giving every label at least
$2^{-65}/k$ of every row with at most $n(k-1)$ changes of label.
\end{lemma}

\begin{proof}
The two types of columns require different arguments. When the
column sum is bounded, the labeling procedure from
Theorem~\ref{thm:ports} controls all rows by the local lemma.
One block with a large column sum can affect a great many rows.
We will show that the blocks that still have this property after
removing some rows are few enough to pay for their cuts individually.

\paragraph{Separating the rows.}
Initially every row is present. Call a block light when its total
over present rows is at most $8/k$, and heavy otherwise.
While some present row has at least half its mass on light blocks,
keep its entries on those blocks alone and remove the row.
Recompute the column sums after each removal.
Lightness persists, and each block contributes at most $8/k$
over all the rows that keep its entries. Indeed, at its first such
use the block is light and all rows using it later are still present.

Let $q$ be the number of remaining rows. Each has more than half its
mass on the final heavy blocks. If any rows remain, there are fewer
than $qk/8$ such blocks, by summing their masses over the $q$ rows.
Otherwise all blocks are light. No removed row kept a positive
entry of a final heavy block.

\paragraph{Light blocks.}
Concatenate these blocks in order and normalize the removed rows
on their kept entries. Each normalization multiplies by at most
two, so the column sums are at most $16/k$. Both alternatives of
the lemma bound the original entries by $2^{-77}/k$, so the
normalized entries are at most $2^{-76}/k$. If there are no
removed rows, give all light blocks one label.

Otherwise use Theorem~\ref{thm:ports} on the normalized rows,
with $\theta=2^{-63}/k$ as defined there. End each piece at the first
block end at which an individual mass reaches $\theta/2$ or the
aggregate reaches $16/k$, or at the end of the gap.
Thus a port supplies its defining row at least $\theta/2$.
The last block contributes an overshoot of at most $2^{-76}/k$
per entry and at most $16/k$ in total. Hence a piece has masses at
most $\theta$ individually and $32/k$ in aggregate on the active rows.

Let $q'$ be the number of active rows at the stopping scan.
Before pairwise merging there are at most $q'(k-1)+q'k/16$
internal gap boundaries, by counting fewer than $k$ individual
triggers per row and charging each aggregate trigger its threshold.
Pairing leaves at most $q'(k-1)$ of them because $k/16$ is no
larger than $k-1$. Each resulting item contains at most fifteen units,
each formed from at most two pieces. The entry bound
in~\eqref{eq:item} is unchanged and the aggregate bound becomes
$960/k$, from thirty times the preceding aggregate limit.
The factor of sixteen is covered by the incidence estimate of
Section~\ref{sec:derand}. The recursive tests therefore give each
normalized residual row at least $2^{-30}/k$ per label.
Together with the port guarantee and the factor of at most two from
normalization, the original rows that were removed get at least
$\theta/4$ per label. This uses at most $(n-q)(k-1)$ changes.

\paragraph{Heavy blocks.}
When rows remain, normalize them on the heavy blocks.
None of these blocks satisfies the aggregate alternative in the
lemma, since even its remaining mass exceeds $8/k$. Thus the
normalized entries are at most $a=2^{-76}/(kH)$, twice the
individual bound. We may ignore the order of these blocks in
assigning labels. Reinsertion in the original order costs at most
two changes per block, hence fewer than $qk/4$ and within the
remaining budget of $q(k-1)$ changes.

Split each set of labels into two as equally as possible, down to
singletons. At a node with $r$ labels, let $W_i$ be the current mass
of normalized row $i$. For a nonsingleton node put
\[
 \alpha=2^{-3-\lfloor(\log_2 r)/4\rfloor}.
\]
This choice gives a loss summable along every path. Send each
block independently to one of the children with probabilities
proportional to their numbers of labels. Require each child to
receive at least $1-\alpha$ times the corresponding proportion
of $W_i$ for every $i$. At any node reached after successful
splits,
\[
 W_i\ge 2^{-12}r/k .
\]
Indeed the proportions telescope. Each size range
$[16^\ell,16^{\ell+1})$ for a nonnegative integer $\ell$ contains
at most eight nonsingleton nodes on the path, by repeated halving
with upward rounding. Thus the sum of the losses is at most
$8\sum_{\ell\ge0}2^{-3-\ell}$, which is two by the geometric series.
The product estimate of~\eqref{eq:weight-invariant} applies with
room to spare.

To make the choices deterministically, fix a row and a child.
Let $p$ be its probability, at least one third by balanced division,
$z_j$ the normalized row entry of current block $j$ divided by $a$,
and $S$ the sum of these scaled entries. For each $j$ let $X_j$
indicate that this block goes to the child. Put $\lambda=\alpha/2$,
the step size used in the following product, and define
\[
 Y=\prod_j\frac{1-\lambda z_jX_j}{1-\lambda pz_j}.
\]
The denominator of each factor is the expected numerator. Thus
the product is positive and has expectation one by independence.
Whenever the child fails the requirement in this row,
\[
 \ln Y\ge \lambda p S-(\lambda+\lambda^2)\sum_j z_jX_j
       \ge \frac{\alpha^2}{4}pS>\ln(2n).
\]
The first inequality uses the lower bound $-x-x^2$ for
$\ln(1-x)$ on $[0,1/2]$ in each numerator, and the upper bound
$-x$ in each denominator. We also used that the square of a number
in $[0,1]$ is no larger than the number itself.
For the second inequality, substituting the failed threshold
$(1-\alpha)pS$ for the sum gives coefficient
$\alpha^2(1+\alpha)/4$ of $pS$. For the strict bound, $S$ is at
least $2^{64}rH$ by dividing the lower bound on $W_i$ by $a$.
Together with the lower bounds $r^{-1/4}/8$ on $\alpha$ and
$1/3$ on $p$, this gives at least $2^{64}\sqrt r\,H/768$,
larger than $\ln(2n)$ by the choice of $H$.

The conditional expectation of $Y$ is simply the product over
the assigned blocks, as every unfixed factor has mean one.
Thus the following algorithm uses rational products of polynomial
bit length.

\begin{procedure}{Assigning the heavy blocks}\label{alg:query-heavy}
\textbf{Input.} The remaining normalized rows on the heavy blocks
and the full label set.
\begin{enumerate}
\item At a singleton label set, assign this label to every current
block and return.
\item Split the labels as evenly as possible. Form the products
$Y$ for every remaining row and both children.
\item For each current block, fix the child that minimizes the sum
of the conditional expectations of these products. Break ties by
the order of the children.
\item Recurse independently on the two lists of assigned blocks
with their respective label sets. Return their combined labeling.
\end{enumerate}
\end{procedure}

The sum starts at most $2n$ because there are two products per
remaining row. The assignment in Algorithm~\ref{alg:query-heavy}
never increases the sum, since its current value averages the
two alternatives. A failure would make a single
product larger than the entire budget, so every split succeeds.
At a leaf the resulting share in each remaining normalized row
is at least $2^{-12}/k$. Undoing normalization retains more than
half, hence more than $\theta/4$. The two lists of blocks together
meet the change budget. Since $\theta/4$ is $2^{-65}/k$ by the
definition of $\theta$, this proves the lemma.
\end{proof}

\subsection{Protecting whole quantile intervals}
\label{sec:packet}

Consecutive quantiles of a single measure need not be close
in the joint order of all marks. Large blocks are more likely to
enclose both ends of a quantile interval, but they can carry too much
mass for Lemma~\ref{lem:coarse}. We use several length scales. At
the shortest scale we bound the total mass by counting indices. At
each longer scale the minimum separation of the two marks of the
same row limits that row's contribution.

\begin{lemma}\label{lem:packet}
Fix a positive integer $d$ and rationals $\delta,a\in(0,1/2)$.
There is a deterministic polynomial-time construction using
\begin{equation}\label{eq:cost}
 O_{d,\delta,a}\bigl(n^2+n^{1+1/d}kH^{1-1/d}\bigr)
 \quad\text{quantile queries}.
\end{equation}
It gives ordered blocks whose normalized row weights $u_{ij}$
satisfy at least one of the bounds
\begin{equation}\label{eq:atoms}
 \sum_i u_{ij}\le a/k \qquad\text{or}\qquad
 \max_i u_{ij}\le a/(kH)
\end{equation}
for each block $j$. The sum bound is for the shortest scale and
the entry bound is for all longer scales.
Each row uses a common number $N$ of equal quantile intervals,
of order $O_{d,\delta}(a^{-1}(n+k n^{1/d} H^{1-1/d}))$.
Every positive entry is at least $1/N$.
Any assignment of whole blocks yields a physical division with
no more cuts than changes of label. Every original share is at
least $(1-\delta)/d$ times the corresponding normalized share.
\end{lemma}

\begin{proof}
Choose the parameters
\[
 P=\lceil16/\delta\rceil,\quad
 D=\lceil(Pn/H)^{1/d}\rceil,\quad
 N=\lceil16P^2d(n+kDH)/a\rceil.
\]
Here $P$ controls boundary losses, $D$ is the growth factor
that reaches span $Pn$ in $d$ steps starting at $H$, and $N$
will pay for rounding and for the bounds in~\eqref{eq:atoms}.
Since $H$ is at most $2n$, the ceiling in $D$ increases the
unrounded value by at most a factor of two. Thus $N$ has the
claimed order. The ceiling can be found by integer power comparisons.

\paragraph{Indexing the marks.}
Query each row at multiples of $1/N$ strictly between zero and one.
Use both endpoints as additional marks of every row.
Sort all $n(N+1)$ marks together, keeping a distinct index for
each tied occurrence. Call the interval between consecutive marks
of a single row a \emph{packet} of that row. It carries exactly
$1/N$ by construction. Its \emph{span} is the difference of the
indices of its ends in the joint order. The spans of any one
row sum to at most $n(N+1)$ by telescoping.

Divide the ordered indices into chunks of size $Pn$, allowing a
shorter last chunk. A packet is eligible if it has span at most
$Pn$ and both ends lie in one chunk. In a given row at most $2N/P$
packets exceed this span, by the sum of spans. At most another
$2N/P$ packets cross a chunk boundary, since each boundary separates
the ends of at most one packet of the row and there are at most
$n(N+1)/(Pn)$ boundaries. Thus at least $(1-4/P)N$ packets of
each row are eligible.

\paragraph{A distribution over partitions.}
For each class index $j$ from one to $d$, let $L_j=HD^j$,
the upper limit on span in that class. Assign each eligible packet
to the first class that can hold it. Such a class exists since
$HD^d$ is at least $Pn$. In each chunk independently choose a
uniform class $j$, then partition the chunk into blocks by grid
lines spaced $PL_j$ indices apart with a uniform integer offset
modulo this spacing. Truncate at the ends of the chunk. Protect
a packet if it belongs to the chosen class and both ends are in
the same block. Its probability of protection is at least
$(1-1/P)/d$, since at most $L_j$ offsets separate its ends once
its class is selected. Figure~\ref{fig:query-marks} illustrates the
distinction between span and mass.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.54cm,y=.65cm,font=\small]
\fill[ink!9] (-.5,-.55) rectangle (8.5,2.35);
\fill[navy!6] (8.5,-.55) rectangle (17.5,2.35);
\fill[ink!9] (17.5,-.55) rectangle (24.5,2.35);
\foreach \i in {-.5,8.5,17.5,24.5}{
  \draw[dashed,navy!65] (\i,-.65)--(\i,2.50);}
\draw[navy!70] (0,0)--(24,0);
\foreach \i in {0,...,24}{\fill[navy!55] (\i,0) circle (1.2pt);}
\foreach \i in {1,5,9,13,17,21}{
   \draw[ink,thick] (\i,-.18)--(\i,.18);
   \fill[ink] (\i,0) circle (2.3pt);}
\foreach \i/\j in {1/5,9/13,13/17}{
  \draw[ink,very thick] (\i,.29)--(\i,.96)--(\j,.96)--(\j,.29);}
\foreach \i/\j/\h in {5/9/.99,17/21/.29}{
  \draw[copper,thick,densely dashed] (\i,.99)--(\i,1.72)--(\j,1.72)--(\j,\h);}
\node[ink] at (3,1.38) {intact};
\node[copper] at (6.4,2.08) {separated};
\node[ink] at (13,1.38) {two intact packets};
\node[copper] at (19.6,2.08) {separated};
\node at (4,-.98) {block};
\node at (13,-.98) {block};
\node at (21,-.98) {end block};
\end{tikzpicture}
\caption{A schematic chunk in the joint order. The larger marks
belong to one row. Its packets have equal mass. Solid brackets mark
the packets preserved by this offset, assuming their class has been
chosen. Dashed brackets cross block boundaries.}
\label{fig:query-marks}
\end{figure}

\paragraph{Choosing the partitions deterministically.}
The expected number protected in each row is at least
$(1-5/P)N/d$, by multiplying the eligible count by the protection
probability and discarding the positive cross term.
For each chunk, use a probability vector on its class and offset
choices. The expected protected counts are linear in these vectors.
A chunk is undecided while its vector has more than one positive
coordinate. A row's count can change by at most the number of
starts of its packets in the undecided chunks, because all other
packets have fixed status or are ineligible. Use this number as
its variation bound.

\begin{procedure}{Choosing the blocks from the quantile marks}
\label{alg:query-grid}
\textbf{Input.} The ordered marks, their row indices, and the
parameters of Lemma~\ref{lem:packet}.
\begin{enumerate}
\item Form the chunks and classify the eligible packets by span.
Initialize each chunk's vector by the uniform class and offset rule.
\item While some chunk is undecided, keep fixed the expected counts
of all rows with variation bound greater than $2Pn$.
Preserve each vector's sum and all its zero coordinates.
\item[]\hspace{1em}Find a nonzero direction satisfying these
equalities by elimination. Move until a positive coordinate first
vanishes. Update the variation bounds and repeat.
\item Use the unique remaining choice in each chunk. In each row
return the counts of protected packets in the blocks, divided by
the total number protected in that row.
\end{enumerate}
\end{procedure}

With $b$ undecided chunks there are at least $b$ degrees of freedom
after preserving the simplex constraints, one per undecided chunk.
The sum of the variation bounds is at most $Pnb$, because starts
have distinct indices. Fewer than $b$ rows therefore need to be
kept fixed, so a direction exists. Every nonzero direction has a
negative coordinate since each vector's sum is fixed.
The bounds only decrease. From the time a row is released, the
protected count in it can thus change by at most $2Pn$ in total.
Its final count is at least
\[
 (1-5/P)N/d-2Pn\ \ge\ (1-\delta)N/d .
\]
Indeed the extra loss as a fraction of $N/d$ is at most $a/(8P)$,
by the term proportional to $n$ in the definition of $N$.
Together with $5/P$ this is less than $\delta$ by the choice of $P$.

There are polynomially many choices per chunk and every iteration
eliminates at least one choice permanently. Integer directions of
polynomial bit length follow from minors of the constraint matrix,
whose entries are packet counts or simplex coefficients. At each
step a common denominator of the current point grows by at most
the absolute entry of the direction at the blocking coordinate.
This proves polynomial bit complexity.

\paragraph{Mass bounds and transfer.}
In a chunk assigned the first class each block protects at most
$PHD$ packets over all rows by counting distinct starts.
In a higher class $j$ every protected span exceeds $L_{j-1}$,
and packets within one row have disjoint interiors in the index
order. Thus a block of at most $PL_j$ indices holds at most $PD$
protected packets per row. The normalizing denominator in each
row is at least $N/(2d)$ because $\delta$ is below one half.
Dividing the two count bounds by this denominator gives at most
$a/(8Pk)$ and $a/(8PkH)$ respectively, by the term proportional
to $kDH$ in $N$. This proves~\eqref{eq:atoms}. A positive normalized
entry is at least $1/N$ since the row contains only $N$ packets.

Place a cut between the corresponding consecutive marks whenever
a block label changes. At ties, cuts can coincide. Each protected
packet lies entirely in its assigned piece up to null endpoints,
so it supplies $1/N$ of true mass to that label. The retained
fraction in every row is at least $(1-\delta)/d$, as proved above.
Removing empty pieces cannot increase the number of changes.
The $n(N-1)$ oracle calls meet~\eqref{eq:cost}.
\end{proof}

\paragraph{Choice of parameters for polynomial time.}
To prove the upper bound in Theorem~\ref{thm:tradeoff} for three
or more labels, take
\[
 a=2^{-77},\qquad \delta=1/4,\qquad d=\lceil2/\eta\rceil .
\]
The first choice meets Lemma~\ref{lem:coarse}, the second guarantees
retention of at least $3/(4d)$ of each row, and the last leaves
room to absorb the logarithm in~\eqref{eq:cost}.
Apply Algorithm~\ref{alg:query-grid} and then the assignment of
Lemma~\ref{lem:coarse}. The guaranteed share is at least
$3\cdot 2^{-67}/(dk)$ by multiplying the two factors.
This implies the stated bound since $d$ is at most $3/\eta$.
The factor $n^{1/d}$ is at most $n^{\eta/2}$, so the remaining
$H^{1-1/d}$ can be absorbed in another factor $O_\eta(n^{\eta/2})$.
For two recipients Theorem~\ref{thm:main} already gives the stronger
share $1/25$ in quadratically many queries.

\subsection{Lower bounds by changing densities between queries}
\label{sec:querylb}

First consider a deterministic algorithm. The hard instances use
uniform measures on rational subintervals, with piecewise-constant
densities as alternative inputs. For a measurable set $E$ write
$|E|$ for its length. For a label $y$ write $Y$ for the union of
the output intervals carrying that label.

\paragraph{Why copies require individual queries.}
Take $h$ identical copies of the uniform probability measure on
an interval $I$, with $h$ at least two. Mark the ends of $I$ and
every endpoint in $I$ specified or returned in a query to an
individual member of this group. Each such query contributes
at most two new points. Ignore all aggregate queries. For the cells
$J$ between successive marks we claim
\begin{equation}\label{eq:certificate}
 \sum_{J:\ |Y\cap J|>(1-1/h)|J|}|Y\cap J|\ \ge\ c|I|/k .
\end{equation}
The strict condition selects cells where the complement of $Y$ is
too short to hold one copy's entire mass at the group's density.
The lower bound follows from the following change of densities.

In each unselected cell concentrate the first copy uniformly on
the complement of $Y$. This is possible because the complement has
length at least $|J|/h$. Split the unused density of the group
equally among the other copies. Leave all selected cells unchanged.
Finally mix in a small positive fraction of the original densities
so that every copy has positive density throughout $I$.
The total of each copy on every marked cell is unchanged and the
sum density is unchanged pointwise. Thus each individual query
retains its answer, including the leftmost answer for a cut, since
the cumulative function is strictly increasing on $I$ and its
values at the marks are unchanged. Every aggregate query retains
its answer as well. Induction over the queries therefore gives
the same output. A strict failure of~\eqref{eq:certificate} would
leave the first copy with less than $c/k$ assigned to $y$ for
sufficiently small mixing fraction. This argument applies separately
to each label.

\paragraph{The quadratic lower bound.}
Let $b=\lfloor n/2\rfloor$, the number of rows reserved to force
all labels to occur throughout the line. Use these rows on successive
intervals of length $1/b$ partitioning the line, each uniform on
its own interval. Among the remaining rows use disjoint groups
of $h=\lceil4/c\rceil$ whole-line copies, choosing this group size
so that $1/h$ is at most $c/4$. Fill any unused positions by
whole-line uniform rows. For sufficiently large $n$ there are
$\Omega_c(n)$ groups.

In each group sum~\eqref{eq:certificate} over labels. Since the
actual assigned sets are disjoint, qualifying cells cover length
at least $c$. Such a cell cannot be longer than $4/b$. A longer
one contains full partition intervals covering more than half
its length, because at most its two ends meet partial intervals.
The other labels occupy at least a fraction $c(k-1)/k$ in each
full interval by the share requirement, hence at least $c/2$
since there are at least two labels. This contradicts the maximum
complement fraction $1/h$. The group therefore needs
$\Omega_c(n)$ cells and hence $\Omega_c(n)$ individual queries.

For bounded $n$ instead take all rows uniform on the line.
Include the endpoints of \emph{all} queries among the marks.
Each label needs at least one entire cell up to null sets.
Otherwise, in every cell we could concentrate one row off that
label and mix in a small positive fraction of uniform density.
All cumulative masses at marks, even for the aggregate, would
be unchanged. Thus at least $k$ cells are necessary, giving the
required $\Omega(k)$ lower bound for bounded $n$.

\paragraph{Counting a length at several scales.}
The following observation will serve both here and in the
randomized lower bound. Let $B$ be an integer at least two and
$d$ a positive integer. For each level $\ell$ from zero through
$d-1$ partition the line into $B^\ell$ equal intervals $I$.
Fix positive constants $A,U$. Say $y$ is eligible in $I$ when
$|Y\cap I|\le A|I|/k$, the cutoff excluding labels with large
local shares.

\begin{lemma}\label{lem:query-repeat}
In each $I$ select interior-disjoint intervals $J$ of length at
least $U|I|/(kB)$, assigning to each such $J$ a single label $y$
eligible in $I$. Let $S_I$ be the sum of the lengths $|Y\cap J|$
for these choices. Suppose each intersection has length at least
a fraction $\lambda\in(0,1]$ of its interval $J$. Then
\[
 \left(1-\frac{A/k+2A/U}{\lambda}\right)\sum_I S_I\le1.
\]
The factor discounts all portions that might be counted again
at a finer scale.
\end{lemma}
\begin{proof}
Fix $J$ selected in $I$ for label $y$. If a point of $Y\cap J$
is counted again in a descendant of $I$, it must still be counted
for $y$, since the actual output sets are disjoint up to endpoints.
Thus it lies in one of the inclusion-maximal proper descendant
intervals where $y$ is eligible. These intervals are disjoint up
to endpoints. Those wholly inside $J$ contribute at most
$A|J|/k$ in total. At most two others meet $J$ in positive length,
each with length at most $|I|/B$. Hence the portion of $Y\cap J$
counted again has length at most
\[
 A|J|/k+2A|I|/(kB)
 \ \le\ (A/k+2A/U)|J|
 \ \le\ \frac{A/k+2A/U}{\lambda}|Y\cap J|.
\]
The first bound substitutes the minimum length of $J$. The second
uses its required fraction of label $y$. Remove all portions counted
again. The remaining portions across all levels are pairwise
disjoint up to endpoints and have total length at most one.
\end{proof}

\paragraph{Choice of scales.}
For the lower bound in Theorem~\ref{thm:tradeoff} take
\[
 d=\lfloor1/c\rfloor+1,\quad \gamma=c-1/d,\quad
 A=\lceil8/\gamma\rceil,\quad U=\lceil128A/\gamma\rceil .
\]
The first choice makes the total demand $dc$ across all levels
strictly larger than one. The second records the positive excess
per level. The last two choices bound the losses from ineligible
labels and from repeated lengths, respectively.
It suffices to treat $k$ at least $64A/\gamma$, because the
quadratic lower bound covers smaller values. Take
$B=\lfloor(n/(4d))^{1/(d-1)}\rfloor$, the branching factor
ensuring that even the smallest interval gets a pair of rows.
We may assume $n$ sufficiently large that $B$ is at least two.

In each interval $I$ take $\lfloor n|I|/(2d)\rfloor$ disjoint
pairs of uniform measures on $I$. The unfloored quantity is at
least two by the choice of $B$, so there are at least $n|I|/(4d)$
pairs. This uses at most $n$ rows because each level has unit
total length. Fill unused positions by whole-line uniform rows.

There are at least $(1-1/A)k$ eligible labels in $I$ by summing
their lengths. In any pair of copies on $I$, equation~\eqref{eq:certificate}
requires each such label to occupy at least $c|I|/k$ within the
cells where it has a strict majority. Thus these lengths together
sum to at least $(c-\gamma/8)|I|$, since $c/A$ is at most
$\gamma/8$. Call a cell long if its length exceeds $U|I|/(kB)$.
In each $I$ select a pair maximizing the sum $S_I$ of these
majority lengths in long cells alone. The strict majority makes
the label of any selected cell unique.

Apply Lemma~\ref{lem:query-repeat} with $\lambda=1/2$, the
minimum fraction supplied by a majority. We obtain
\[
 \sum_I S_I\ \le\ (1-\gamma/16)^{-1}\le1+\gamma/8 .
\]
For the first inequality, each of $A/k$ and $2A/U$ is at most
$\gamma/64$ by the choices of $k$ and $U$. For the second,
multiply by the positive denominator and use that $\gamma$ is
at most one. The intervals with $S_I$ at least $(c-\gamma/2)|I|$
therefore have total length at most
\[
 \frac{1+\gamma/8}{c-\gamma/2}<d .
\]
Indeed, multiplying the denominator by $d$ gives
$1+d\gamma/2$, strictly larger than the numerator.
The gap below $d$ depends only on $c$. All intervals on the $d$
levels have combined length $d$, so the remaining intervals
contain $\Omega_c(n)$ pairs.

For each such pair, maximality of $S_I$ implies that short cells
with eligible majority labels account for at least $3\gamma|I|/8$
of actual assigned length. This is the difference between the
required total and the bound on the long cells. Each short cell
has length at most $U|I|/(kB)$. Thus $\Omega_c(kB)$ individual
queries per pair are needed. The groups are disjoint and $B$
has order $n^{1/\lfloor1/c\rfloor}$ up to factors depending only
on $c$. Adding the costs proves the second lower bound term.

\paragraph{Zero-error randomization.}
The distinction between one input and a family of indistinguishable
inputs matters for random tapes. For $n\ge1$ restrict first to $n$-tuples
of nonnegative rational piecewise-constant probability densities
on $[0,1]$ with rational breakpoints $0=q_0<\cdots<q_m=1$,
constant on each $[q_j,q_{j+1})$ and zero off $[0,1)$. Almost
every tape yields correctness and termination on \emph{every}
member of this countable set. Fix such a tape. The preceding
perturbations may involve irrational query positions, but a strict
failure can always be witnessed within this rational family.

Specifically, partition a rational interval $[a,b)\subseteq[0,1]$
by arbitrary real marks $a=t_0<\cdots<t_r=b$, $r\ge1$. Let
$u=1/(b-a)$ and let a piecewise-constant density $g$ with finitely
many jumps on this interval have mean $u$ in each cell. Suppose
its values away from breakpoints lie in $[\delta,M-\delta]$ for
some $\delta>0$. For any $\varepsilon>0$ there is a rational
piecewise-constant probability density $g_{\rm rat}$ on $[a,b)$
with the same cell integrals, $0<g_{\rm rat}<M$ there and
$\int_a^b|g_{\rm rat}-g|<\varepsilon$. Extend both by zero elsewhere.
Thus every nonempty half-open subinterval has positive mass and
the mass of any measurable set changes by less than $\varepsilon$.
For $M=hu$ with integer $h\ge2$, the complementary density
$(hu-g_{\rm rat})/(h-1)$ on $[a,b)$ has the same positivity and
cell integrals, and the $h$ densities sum to $hu$ there.

To see this, in each cell choose a rational-endpoint subinterval
strictly inside it, omitting arbitrarily little length. Keep the
original uniform density $u$ on the rest of the cell. On a fine equal
partition of the subinterval take the average of the first copy's
desired mixed density on each step. Correct its overall mean to the
original density by a constant shift, then approximate by rationals
of that same mean. The shift can be made arbitrarily small by
enlarging the subinterval, since the desired density has the
original mean on the whole cell. The rational approximation can
preserve the mean by rounding all but the last step with sufficient
accuracy and determining the last by subtraction. The margins $\delta$ from zero and $M$ allow both
the shift and the rounding error to be taken below $\delta/3$. The target has finitely many jumps, so the
approximation can be made arbitrarily accurate in integral distance
while retaining positive margins. Divide the complementary density
as before. In the bounded-$n$ perturbation only the margin from
zero is required.

These changes preserve all individual answers. The sum density
is unchanged in the group construction, and in the bounded-$n$
case we marked all aggregate endpoints. Any strict deficit would
persist on a rational input for this tape. Thus the lower bounds
hold almost surely on the same fixed uniform instances. Taking
expectations completes Theorem~\ref{thm:tradeoff}.
\hfill$\square$

\subsection{The exponent when only queries are charged}

The preceding upper bound loses a large constant in assigning
the protected blocks. If we charge only for queries, we can
recover nearly the full normalized fair share. The use of
unrestricted computation enters at one point, a search for an
integral labeling whose existence we prove by rounding an exact
continuous split.

\begin{theorem}\label{thm:exponent}
Fix a positive integer $d$ and $0<c<1/d$.
There is one deterministic, computable algorithm in the pure
comparison model that halts on every valid oracle for every
$n\ge1$ and $k\ge2$. It gives each recipient at least $c/k$ of
each row with at most $n(k-1)$ cuts and at most
\[
 C_{d,c}\bigl(n^2+n^{1+1/d}kH^{1-1/d}\bigr)
 \quad\text{single-row quantile queries},\qquad
 H=\lceil\log_2(n+2)\rceil .
\]
Here $C_{d,c}$ depends only on $d,c$ and there is no time bound.
If $1/(d+1)<c<1/d$, every deterministic algorithm guaranteeing
these shares requires at least $C'_{d,c}(n^2+n^{1+1/d}k)$ queries
in the worst case, even with the stronger oracle and unrestricted
finite cuts, for a constant $C'_{d,c}>0$. In particular, for
$1/2<c<1$ the deterministic complexity is $\Theta_c(n^2k)$ in
both models.
\end{theorem}
\begin{proof}
Choose a rational $\delta\in(0,1/2)$ with $(1-\delta)^2>cd$.
This choice is possible since $cd$ is strictly below one, and
allows one factor $1-\delta$ each for protection and rounding.
Apply Lemma~\ref{lem:packet} with a sufficiently small positive
rational $a$ depending only on $d,\delta$.
Regard the normalized block weights as uniform densities on
successive unit intervals and rescale to $[0,1]$. By the exact
continuous splitting theorem~\cite{Alon}, there exists a division
with at most $n(k-1)$ cuts and all normalized shares exactly $1/k$.
Let $x_{jy}$ be the fraction of block $j$ assigned to label $y$.
Any integral choice from the positive support of each block uses
at most this many changes. Indeed, picking one point of its chosen
label inside each block in order gives a subsequence of the original
sequence of labels.

\paragraph{Blocks with small aggregate.}
Consider first all blocks satisfying the aggregate alternative
in~\eqref{eq:atoms}. We move their probability vectors within their
supports until they are integral, leaving the other blocks fixed.
For a fixed row and label, bound the possible variation of their
total by summing the row entries of the undecided blocks still
supporting the label. Let $s_j$ be the size of the positive support
of each such undecided block $j$, counting here all labels.
Summing variation bounds over all rows and labels gives at most
\[
 (a/k)\sum_j s_j \ \le\ (2a/k)\sum_j(s_j-1).
\]
Each column sum is counted once per supported label, giving the
left expression. The inequality uses support size at least two
on every undecided block. The last sum counts the available degrees
of freedom. Fewer than that many constraints have variation bound
above $2a/k$. Keep just those totals fixed and move to the next
boundary, deleting one or more coordinates. The variation bounds
only decrease as in Algorithm~\ref{alg:query-grid}, so the final
error in each contribution is at most $2a/k$.

\paragraph{The other blocks.}
Their entries are at most $a/(kH)$. Approximate their
probability vectors within the same supports by dyadic vectors
with common denominator $2^m$, choosing the integer $m$ so that
$2^{-m}$ is at most $\delta/(8k)$. Round down and distribute
the missing integer units to distinct fractional coordinates.
The entrywise error is at most $2^{-m}$, so the change in each
row and label is at most $\delta/(8k)$ since row sums are at most
one.

For $b$ decreasing from $m$ to one, pair odd numerators within
each block. There are evenly many because they sum with the even
numerators to $2^b$. For each pair independently transfer $2^{-b}$
in a uniformly random direction. Both numerators become even.
This reduces the denominator to $2^{b-1}$ without enlarging a
support. At a fixed row and label, the change is a sum of
independent signs with coefficients at most $2^{-b}a/(kH)$.
Their absolute values sum to at most the current contribution
from these blocks, since each participating entry has probability
at least $2^{-b}$. Keep the absolute change below the tolerance
\[
 t_b=\frac{\delta\,2^{-b/4}}{40k}.
\]
This choice sums to less than $\delta/(4k)$ over all steps,
by the geometric sum $1/(2^{1/4}-1)$ for the powers. Thus the
current contribution is at most $2/k$ along any successful
sequence, starting from at most $1/k$ before dyadic approximation.
Hoeffding's inequality gives a violation probability of at most
\[
 2\exp\!\left(-\frac{\delta^2 2^{b/2}H}{6400a}\right).
\]
Indeed, the sum of squared coefficients is at most the largest
coefficient times $2/k$. The exponent is the squared tolerance
divided by twice this bound.

Each participating block contributes at least $2^{-b}/N$
to the current total, by the positive-entry bound of
Lemma~\ref{lem:packet}. Thus a test uses at most $2^{b+1}N/k$
independent signs. Each sign can affect at most two labels
in each of $n$ rows. The dependency degree is therefore at most
$2^{b+2}nN/k$, of order $O_{d,\delta}(2^b n^2/a)$ by the bound
on $N$ and the fact that $H$ is at most $2n$.
The logarithm of $e$ times one plus this degree is
$O_{d,\delta}(1+b+H+\log(1/a))$. The negative logarithm of the
probability bound grows as $\Omega(\delta^2 2^{b/2}H/a)$ for
sufficiently small $a$. The exponential in $b$ dominates its linear
term uniformly, and the reciprocal of $a$ dominates its logarithm.
We can therefore fix $a$ depending only on $d,\delta$ so that the
symmetric local lemma gives a successful choice at every step.

\paragraph{Recovering the output.}
Choose $a$ also at most $\delta/8$ so that the aggregate rounding
cost is at most $\delta/(4k)$. Together the three errors leave
every normalized share at least $(1-\delta)/k$. The algorithm
enumerates integral block labelings, stopping at the first meeting
this rational bound and the change budget. The argument proves
that the search terminates. All choices of fixed parameters can
be encoded by the rational constants $\delta,a$ together with $d$.
To make the controller total, check that the reported comparisons
give a consistent order with the required within-row orders, and
reject any invalid discrete history. A default division can be used
if the finite enumeration is exhausted. No oracle for exact
splitting or further quantile information is needed. Multiplication by the
protected fraction gives at least $c/k$ by the choice of $\delta$.
In the stated open range of $c$, the integer part of $1/c$ is
$d$, so Theorem~\ref{thm:tradeoff} gives the matching exponent.
When $d$ is one the logarithmic factor in~\eqref{eq:cost}
disappears altogether.
\end{proof}

For fixed $\eta\in(0,1]$ with nonintegral reciprocal, the
supremum of coefficients $c>0$ for which a deterministic algorithm
guarantees $c/k$ per share with unrestricted computation and
$O_{c,\eta}(n^2+n^{1+\eta}k)$ queries is $1/\lceil1/\eta\rceil$.
This holds both for single-row quantile queries with at most
$n(k-1)$ cuts and for the stronger oracle with unrestricted finite
cuts. A coefficient above one is impossible since the shares
sum to one. For any larger $c\le1$ the integer part of $1/c$ is smaller than $1/\eta$, contradicting
Theorem~\ref{thm:tradeoff} for sufficiently large $k$.
For the matching supremum choose $d=\lceil1/\eta\rceil$, the
smallest integer strictly above $1/\eta$ in this case. Then the
strict exponent slack absorbs the logarithm in~\eqref{eq:cost}.
The stronger oracle can simulate a quantile query by a cut query
from zero. This does not assert attainability at the endpoint.

\section[Randomized quantile queries]{A randomized algorithm with fewer queries}
\label{sec:randomqueries}

For fixed $k$, allowing even a small probability of error reduces
the query bound from quadratic to nearly linear. The crucial
distinction is that a randomized algorithm can distribute mass
without first identifying where it lies.

\begin{theorem}\label{thm:randomqueries}
There is a uniform randomized algorithm in the pure comparison model
with the following guarantee for every $n\ge1$, $k\ge2$ and every
family of $n$ nonatomic Borel probability measures on $[0,1]$. The
oracle may choose any valid quantile answer based on the current
query and the preceding queries and answers, without access to the
algorithm's private random bits. On every run the algorithm uses
time and a number of fair bits polynomial in $n,k$, makes
$O(nk\log(nk+2))$ single-measure quantile queries with an absolute
implied constant, and returns a division with at most $n(k-1)$
cuts among the stored points. With probability at least
$1-(nk+2)^{-10}$, every recipient receives at least $2^{-66}/k$
of every measure. For $k=2$ this improves to $1/25$.
\end{theorem}

We will divide each remaining measure into a part for which the
algorithm has information and a part which need never be queried.
For $k\ge3$ it suffices to handle the larger part. For two
recipients we use both parts to obtain the stronger constant.
For the unknown parts we prove that even after resampling to
satisfy the known constraints, the probability of failure is small.

\subsection{An output bound and a grid of marks}

We use the output distribution bound of Haeupler, Saha and
Srinivasan~\cite[Theorem~2.2]{HSS}. For an event $A$ in independent
variables, denote its variable set by $\operatorname{vbl}(A)$
and its probability in the original product distribution by
$\Pr_{\rm ind}(A)$. Run Moser--Tardos resampling~\cite{MT} on a
family of events satisfying
$\Pr_{\rm ind}(A)\le x(A)\prod_{B\sim A}(1-x(B))$ with
$0<x(A)<1$. Here $B\sim A$ ranges over other events with a common
variable. For any additional event $E$, the probability that $E$
holds at termination is at most
\begin{equation}\label{eq:unseen}
 \Pr_{\rm ind}(E)
 \prod_{A:\ \operatorname{vbl}(A)\cap\operatorname{vbl}(E)
                  \ne\varnothing}(1-x(A))^{-1}.
\end{equation}
To see this, use a dummy root testing $E$ on the final table entries
and build its witness tree as in Lemma~\ref{lem:round}.
The probability of a fixed tree is bounded by the product of
the probabilities of the root test and its real nodes, since
their certified table entries are disjoint. The sum of these
product bounds for trees rooted at a real label $A$ is at most
$x(A)/(1-x(A))$, by induction on height. Indeed, each possible child label, including $A$ and each of its
neighbors, occurs at most once. Accounting for either no child
or one subtree of label $B$ costs a factor
$1+x(B)/(1-x(B))=1/(1-x(B))$. Multiplying by the root probability
cancels all neighbor factors, leaving $x(A)/(1-x(A))$ as claimed.
The same sum over child labels at the dummy root
gives~\eqref{eq:unseen}.
We also use the usual bound on the expected number of
resamplings, $\sum_A x(A)/(1-x(A))$~\cite{MT}.

Set
\[
 L=\lceil\log_2(nk+2)\rceil,\qquad N=2^{110}kL .
\]
Use the $N$ marks per measure from Section~\ref{sec:transfer}.
Order all $nN$ marks with a separate index for each tied occurrence,
giving each mark weight $1/N$ in its own row only.
Order ties by row index and then mark number. Use the earlier mark
of each successive pair as their physical separator, with exterior
endpoints $0,1$.
These specify cells, possibly empty, one per mark.
We only make output cuts where labels change.
A consecutive sequence of cells with $h$ marks of a row has
true mass between $\max(0,h-1)/N$ and $(h+1)/N$ in that row.
Indeed, at each separator the true cumulative mass lies between
the number of preceding marks divided by $N$ and that number plus
one divided by $N$, counting marks of this row only. At ties the
order still gives these bounds, as the marks of any single
nonatomic measure are distinct.
Throughout, a mark count divided by $N$ is called the empirical
mass. A cut at a repeated separator is allowed. Discarding
zero-length pieces never increases the cut count.

We first analyze each algorithm with exact independent draws and
uncapped resampling. Section~\ref{sec:query-caps} specifies the
global resampling and sampling limits that give worst-case
polynomial time. At a premature stop, including a failed draw,
return a constant label on the entire line, using zero cuts.

\subsection{At least three recipients}

Use the port construction on these indivisible cells, with
individual threshold $\tau=2^{-65}/k$ and aggregate threshold
$2/k$. As in Lemma~\ref{lem:coarse}, stop at the first cell end
reaching or exceeding a threshold, or at the gap end.
The overshoot in either mass is at most $1/N$.
Thus every reserved port gives its served row true mass
at least $\tau-1/N\ge\tau/2$. The number of internal boundaries
before and after pairing is bounded as in Theorem~\ref{thm:ports},
since the count uses the aggregate threshold and the maximum
number of individual triggers at the stopping scan.
Each final gap block has empirical entries at most $4\tau$
and aggregate mass at most $6/k$ on residual rows.
With at most fifteen units per item as in Section~\ref{sec:tree},
the corresponding item bounds are $60\tau$ and $90/k$.

Every item here is a consecutive sequence of cells.
Indeed its retained tree edges join consecutive ports,
including the intervening gaps, and any other attachments
are immediately adjacent blocks at the two exposed ends.
A free block is a separate item by itself.
Write $h_{iu}$ for the number of marks of residual row $i$ on
item $u$ and $w_{iu}$ for its true mass. Put
\[
 a_{iu}=\max(0,h_{iu}-1)/N,\qquad b_{iu}=w_{iu}-a_{iu}.
\]
The $a_{iu}$ are known and $0\le b_{iu}\le2/N$. In row $i$ use
the $a$ part if its total is at least $1/2$, otherwise the
$b$ part, in both cases normalized to sum one. Call the
resulting rows known and hidden, respectively. This classification
uses only the marks. Each guaranteed share in a normalized row
loses a factor of at most two on the original row.

Algorithm~\ref{alg:query-resample} uses only the known part of the
input. The unknown part enters the proof through~\eqref{eq:unseen}.

\begin{procedure}{Resampling with partial mass information, $k\ge3$}
\label{alg:query-resample}
\textbf{Input.} The $nN$ ordered marks, indexed separately at ties,
including the last mark $1$ of each measure.
\begin{enumerate}
\item Run Algorithm~\ref{alg:reserve} on the indexed cells with
empirical thresholds $\tau$ and $2/k$. Charge a simultaneous hit
to the smallest-index triggering row, giving individual hits priority.
When several rows qualify for reservation, take the first $k$
attributed blocks of the smallest-index qualifying row and rescan.
After pairing the final gap blocks, if there are ports, choose the
spanning tree omitting at least one edge of each complete disjoint
triple of internal gaps. Form the items and order the colors from
the roots down.
\item Compute $a_{iu}$ on residual rows. Retain and normalize
just the rows with $\sum_u a_{iu}\ge1/2$.
\item At a node with $r$ labels, use the parameters of
Section~\ref{sec:recurse} with $\theta=2^{-63}/k$. Draw all the
fresh variables even if there are no retained tests. While a
retained test fails, resample the variables of the first failing
test in a fixed order, subject to the global cap.
\item If $r\ge32$, split the sorted labels after the first
$\lfloor r/2\rfloor$, send any odd-$r$ extra position to the larger
child, complete the split as in Algorithm~\ref{alg:many}, and visit
both children. For $r<32$, use the terminal assignment. Cut at
the separators where consecutive cell labels differ, before
removing any empty pieces. On a premature stop use the constant
default label throughout.
\end{enumerate}
\end{procedure}

\paragraph{Resampling known events.}
For every valid construction of the items in Step~1 the normalized
known rows have entries at most $120\tau=30\theta$ and column sums
at most $180/k$, since normalization costs at most a factor of two.
At each node with $3\le r\le k$ labels there are $r$ port positions
per served color and $W_i\ge 2^{-12}r/k$ for every known row by
\eqref{eq:weight-invariant}, provided the ancestor tests passed.
Use Sections~\ref{sec:recurse}--\ref{sec:derand} with
$\rho=2^{-\lfloor(\log_2 r)/4\rfloor}$ at a split and $\rho=1$ at
a terminal node. Thus $F=2^{29}/\rho^2$, the batch threshold is
$100FL$, and an event $A$ on a batch of size $t$ has weight
$x(A)=(1-1/F)^t$. Use independent uniform choices for all fresh
variables and for each resampling. In the incidence estimate of
Section~\ref{sec:derand} the first summand is multiplied by three,
still giving total incident weight below $1/(100F)$ per variable.
The sum of $-\ln(1-x(A))$ at each variable is therefore at most
$2/(100F)$, since each $x(A)\le1/2$. The local lemma conditions
continue to hold. Hence the uncapped resampling terminates almost
surely by the finite expectation bound.

\paragraph{Bounding unobserved failures.}
To analyze the hidden rows, condition on all preceding choices,
assuming the share requirements have held so far.
For any hidden row $i$ at a node with $3\le r\le k$ labels,
we then have $W_i\ge 2^{-12}r/k$ by~\eqref{eq:weight-invariant}. The normalized hidden entries
are bounded by $4/N$. Use classes $(h_j/2,h_j]$ with
$h_j=(4/N)2^{-j}$, $j\ge0$, discarding classes below
$\rho W_i/(16(j+1)^2)$ as before. For these rows use the whole
retained class as one batch, without any splitting.
We only analyze these events. The algorithm never computes them.
Each retained batch size $t$ satisfies
\[
 \frac{t}{F}\ge
 2^{-47}\rho^3 r\,\frac Nk\frac{2^j}{(j+1)^2}
 \ge 2^{-51}\frac Nk .
\]
The first bound follows by dividing the minimum retained mass
by $h_jF$ and using $F=2^{29}/\rho^2$. The second uses
$\rho\ge r^{-1/4}$ and $(j+1)^2\le16\cdot 2^j$.
In particular $t/F\ge2^{59}L$, by the choice of $N$.
Apply the split test for $r\ge32$ or the terminal test for
each desired label for $3\le r<32$, greedily selecting disjoint
witnesses in item order. The probability of each bad event in
independent variables is at most $e^{-64t/F}$, with at most
$3t$ variables. By~\eqref{eq:unseen}, after resampling the known
events it is at most $e^{-63t/F}$. Indeed the logarithm
of the correction factor is at most $3t\cdot 2/(100F)$.

There are fewer than $2k$ recursive instances, and each has at most
$n(nN)k$ such hidden tests, since every nonempty class contains
an item and every item contains at least one mark.
A union bound, conditioning up to the first failure, bounds
the probability of nontermination or any hidden failure by
\[
 2^{111}n^2k^3 L\exp(-63\cdot2^{59}L)<(nk+2)^{-20}.
\]
Here the prefactor is $2k\cdot n(nN)k$, and the inequality
uses $nk+2\le2^L$ and $L\le2^L$.
If all nodes terminate without hidden failure, the same draws
suffice under any global cap at least the finite total number of
resamplings. The proof of Theorem~\ref{thm:ports} then gives every
recipient at least $2^{-30}/k$ of each normalized residual row,
known or hidden, hence at least $2^{-31}/k$ of its true mass.
Each served row gives every recipient a port of true mass at least
$\tau/2=2^{-66}/k$ on every completed run, even if a hidden test
fails. The combinatorial count of at most $n(k-1)$ label changes
is independent of these tests and holds also for the constant
fallback.

\subsection{Two recipients}
\label{sec:random-binary}

Even the $1/25$ guarantee can be achieved with
$O(n\log(n+2))$ queries. We need fine resolution only in an
auxiliary problem. On the true measures we learn the masses of
selected intervals of coarse cells to high accuracy. For a row
without such an interval, we will credit each sign with a
quarter of its unknown mass. Algorithm~\ref{alg:query-two} separates
the deterministic signing inside each block from the two random
steps, estimating the known shares and choosing the final flips.

Here $k=2$, so $L=\lceil\log_2(2n+2)\rceil$ and $N=2^{111}L$.
Set $a=2^{-40}$, $C=1.4$, $\delta=0.0803$, $M=1000$ and
$P=3+130\lceil\log_2(n+2)\rceil$ as the pass budget.
Use a fixed convention for physical endpoints, for example assigning
each boundary to the positive-length cell on its right, with $1$
assigned to the last positive-length cell. Retain empty cells in
the indexed order.

\begin{procedure}{Learning the binary signing and choosing flips}
\label{alg:query-two}
\textbf{Input.} The $N$ marks of each row and access to its quantile oracle.
\begin{enumerate}
\item Group the $nN$ ordered marks into $n/a$ coarse cells of
$aN$ consecutive marks each. Run the passes of
Section~\ref{sec:hierarchy} with the empirical masses and the same
consolidation and stopping rules.
\item For each designated row $i$ with $t_i$ coarse cells in $I_i$,
take $K_i=2^{30}t_i$ new quantile marks ending at $1$. Give a cell
in $I_i$ with $h$ such marks learned mass $(h-1)_+/K_i$ and give
all other cells zero. Normalize each learned row. Use
Algorithm~\ref{alg:lists} on the auxiliary hierarchy below, with
$P+1$ passes grouped evenly and $\lceil1/\eta_0\rceil$ leaves per
coarse cell. Round to one sign per cell by elimination, preserving
rows of mass greater than $2^{-35}$ on the fractional cells.
If consolidation occurred, skip Steps 3 and 4 and use no flips.
\item For each remaining row, take $2^{60}$ independent samples
per complete quantile packet in a final block, using the interior
grid of $Q=2^{30}(n+1)$ probabilities defined below. Estimate the
two known shares in each block using the rounded signs.
\item Generate independent fair bit streams for the block flips.
Use the major, prefix, long and seam events of
Section~\ref{sec:flips} on these estimates, with the specified
rational logarithm bounds and seam partition. Resample the first
present atom in a fixed order until none remains, subject to the cap.
\end{enumerate}
\textbf{Output.} On a premature stop return the constant signing.
Otherwise apply the final flips, omit zero-length cells, and cut
where consecutive nonempty cells have opposite signs.
\end{procedure}

\paragraph{Localizing the rows.}
Group the ordered marks into consecutive coarse cells of $aN$
marks each, with $a=2^{-40}$. There are $n/a$ cells.
Use the passes of Section~\ref{sec:hierarchy} with the empirical
masses on these cells, constants $C=1.4$ and $\delta=0.0803$,
and the same consolidation and stopping criterion.
Every designated interval and every block is a union of consecutive
coarse cells. Nesting puts each designated interval in a unique
final block. The number of passes is at most
$P=3+130\lceil\log_2(n+2)\rceil$, and the depth of the designated
intervals on any coarse cell is at most
\[
 D_*=P(1000C/\delta+1000)\le 2^{23}L .
\]
Indeed the arguments used only the upper bounds on the active
masses at the beginning of a pass. The empirical aggregate on
a coarse cell is at most $a<\delta$. The displayed inequality
uses $P\le132L$ and the values of $C$ and $\delta$.

Suppose a designated interval $I_i$ contains $t_i\ge1$ coarse cells.
Take a fresh grid of $K_i=2^{30}t_i$ quantile marks of row $i$
on the entire line, using the right endpoint as its last mark.
Such grids exist by continuity. For any such grid,
count these in the physical coarse cells, breaking ties
consistently in order. If $h$ marks fall on a cell inside $I_i$,
give it learned mass $(h-1)_+/K_i$, using zero outside $I_i$.
This is a lower bound on its actual mass, even for a cell with
coincident endpoints. The total $s_i$ learned is at least
\[
 0.999\delta-1/N-2t_i/K_i\ge0.999\delta-2^{-28}.
\]
The first two terms bound the true mass of $I_i$ from below,
and the last term bounds the loss on its cells. At most $2/K_i$
of the mass on a cell can escape the lower estimate by the
cumulative bounds. The numerical inequality follows from
$2t_i/K_i=2^{-29}$ and $1/N\le2^{-29}$. Counting incidences of cells and designated intervals gives
\[
 \sum_i t_i\le(n/a)D_*\le2^{63}nL,\qquad
 \sum_i K_i\le 2^{93}nL ,
\]
using $a=2^{-40}$ and $K_i=2^{30}t_i$. This bounds both the
number of fine marks and the number of fine-grid queries.

\paragraph{Computing the internal signings.}
Divide each learned row by $s_i$. The resulting rational entries
are ratios of packet counts with numerators and denominators at
most $K_i\le 2^{93}nL$. They are supported
on the designated interval, and the total over all normalized
rows on a single coarse cell is at most
\[
 \frac{a+D_*/N}{0.999\delta-2^{-28}}<2^{-35}.
\]
Each true cell mass is bounded by its original empirical mass
plus $1/N$. Thus only the $D_*$ designated intervals meeting
the cell can incur the extra $1/N$ term. We used $D_*/N\le2^{-88}$
for the numerical inequality.

An analogous check applies to the children of any
level in Section~\ref{sec:hierarchy}. For a node $v$, the rows
placed at $v$ were active at the beginning of its group of passes.
On a child $w$ their total empirical mass was at most $C$.
Of the rows whose intervals meet $w$, at most $D_*$ extend across
each of its two ends. Each remaining such interval is contained
in $w$ and has empirical mass at least $0.999\delta$, so there are
at most $C/(0.999\delta)$ of these. Thus the sum of normalized
learned masses on $w$ from the local rows of $v$ is at most
\[
 \frac{C+(2D_*+C/(0.999\delta))/N}{0.999\delta-2^{-28}}
 <2C/\delta.
\]
The numerator charges only one $1/N$ error per row, since the
child is an interval of coarse cells. The inequality again uses
$D_*/N\le2^{-88}$. These arguments use the order of cell indices,
including any zero-length physical cells.

Give all coarse cells equal positive auxiliary length
and distribute their learned masses uniformly. Subdivide
each into $\lceil 1/\eta_0\rceil$ equal leaves. Insert an
initial pass reassembling the coarse cells without designating
anything. Compute the levels and precisions with $P+1$ passes.
This choice is noncircular since $\eta_0$ depends on the pass
count alone once the constants are fixed. The reciprocal precision
is polynomial in $n+2$ by the same estimate as in
Section~\ref{sec:hierarchy}, so the total number of leaves is
polynomial. For any balanced partition of the passes into the
prescribed number of groups, at the first level
the children are leaves and the normalized column bound above
suffices. At higher levels the preceding child bound applies.
Every incoming leaf entry is at most $\eta_0$, and the local
interval depth remains $O(h)$ per level. These are precisely
the hypotheses used in Sections~\ref{sec:search}
and~\ref{sec:certificate}. Thus Algorithm~\ref{alg:lists} can be
run on this hierarchy. In every valid run, a final block with
$m$ designated rows receives a signing with at most $m$ changes
and both shares at least $0.499$ on each normalized learned row.

We now choose one supported sign in each coarse cell. The
elimination procedure works for any nonnegative rational matrix
on $s$ columns with a subset of designated rows, provided
each column sums to at most $2^{-35}$ over this subset. It allows
any starting rational vector in $[0,1]^s$.
Here the starting value of a cell is its fraction of positive
auxiliary leaves. Interpret a coordinate as the fraction assigned
to the positive sign. Keep the positive totals of all designated
rows whose mass on the strictly fractional variables exceeds
$2^{-35}$. With $f>0$ fractional variables, fewer than $f$ rows
qualify by the column bound. Move along a nonzero null vector of
their restricted matrix until a variable reaches zero or one and
fix that variable. Once a row is dropped, its subsequent change in
total is at most the mass still fractional at that time.

This procedure gives at most $s+1$ successive vectors including
the starting point, since each step fixes at least one coordinate.
It can be implemented deterministically in polynomial time by
clearing denominators and using integer elimination. A nonzero
direction of polynomial bit size is obtained from minors. A common
denominator for the current point need only be multiplied by the
absolute integer entry of the direction at the newly tight
coordinate. Thus the bit length grows by a polynomial amount over
all steps.

Here $s=n/a$. In every such rounding each cell receives a sign
present among its leaves, since coordinates integral at the start
are fixed. The rounded signs therefore form a subsequence of the
auxiliary signs. Each block retains at most $m$ internal changes,
hence at most $n-q$ in total, where $q$ counts the remaining rows.
On each designated row both normalized learned shares within its
block, and thus globally, are at least $0.499-2^{-35}$ by the
elimination bound. Every designated row gives either side true
mass at least
\[
 (0.499-2^{-35})(0.999\delta-2^{-28})>1/25 .
\]
This multiplies the normalized guarantee by the lower bound on
the learned mass and substitutes $\delta=0.0803$. Both the share
and the internal change bounds survive arbitrary whole-block
flips. In the consolidated case $q=0$ there is only one block,
so all rows are served and there are at most $n$ changes.

\paragraph{Estimating complete packets.}
Fix the history through Step~2, any coarse signing with at most
$n$ internal sign changes per final block, and a consistent rule
at physical endpoints. For each remaining row $i$, on a final block $u$ with $h_{iu}$
original marks, use known mass $a_{iu}=(h_{iu}-1)_+/N$.
When $h_{iu}\ge2$, take the part between its first and last
mark in the block. It consists of $h_{iu}-1$ full quantile
packets, each lying entirely within this block.
The residual mass in the block, and hence its absolute residual
sign difference, is at most $2/N$.
Write $H_i=1-\sum_u a_{iu}$ for the total residual mass.
The known entries are bounded by the empirical ones, hence
are each below $\delta$ and have column sums at most $C$.

In each complete packet make $2^{60}$ independent quantile
queries at probabilities uniformly chosen from a grid of
$Q=2^{30}(n+1)$ interior points of its probability interval,
at relative positions $j/(Q+1)$ for $1\le j\le Q$.
Divide its mass $1/N$ between the signs in proportion to the
observations. Use any consistent rule at physical endpoints.
This gives nonnegative rational estimates $\widehat m^+_{iu}$ and
$\widehat m^-_{iu}$ summing to $a_{iu}$. Each row has at most
$N-1$ complete packets, so the query cost is at most
$2^{60}n(N-1)\le2^{60}nN$, even if all rows are sampled.

For any subset $\mathcal R$ of sampled rows it suffices that
the grid indices within each row be independent and uniform.
With probability at least $1-(nk+2)^{-20}$ each such row's total
known share on either side is estimated within $2^{-19}$ for
\emph{all} choices of block flips, uniformly over valid answers.
Indeed, fix one row, one side and one such choice. For a queried probability bound
the observation below by the indicator that every valid answer
has the desired sign, and above by the indicator that some
answer does. Each family of indicators is independent even if
the oracle selects answers adaptively. Every answer at an interior probability lies strictly between
the packet endpoints. Within that packet the sign set is a union
of at most $n+1$ intervals because the packet lies inside one
block with at most $n$ internal changes. This argument does not
require a bound on disagreements at the seams. For either indicator
the difference between its grid average and the correct packet
fraction is at most $4(n+1)/Q$, by counting grid points between
the cumulative probabilities of endpoints, including or
excluding ties. In particular, at a plateau meeting a cut only the
grid point at that cumulative value can be ambiguous.

Fill missing packets with zero observations,
so there are $2^{60}N$ terms averaged for the known share.
Hoeffding's inequality gives combined tail at most
$2\exp(-2\cdot 2^{20}N)$ at deviation $2^{-20}$.
This follows from $2^{60}N(2^{-20})^2=2^{20}N$.
Adding the grid bias $4(n+1)/Q=2^{-28}$ keeps the error below
$2^{-19}$. There are at most $N$ blocks with positive known mass
for this row, since each contains a complete packet. Thus at
most $2^N$ choices of flips affect its estimated share.
The resulting union bound over flip choices, rows and signs is
$4|\mathcal R|\,2^N\exp(-2\cdot2^{20}N)\le
4n\,2^N\exp(-2\cdot2^{20}N)<(2n+2)^{-20}$ by $N=2^{111}L$.
In particular, we may choose the flips using the observations.

\paragraph{Flipping and charging the residual.}
Fix any such nonnegative known-share estimates for $1000\le q\le n$
remaining rows and $b_0+1$ blocks, where $q\ge0.696 b_0$.
We need only that $a_{iu}=\widehat m^+_{iu}+\widehat m^-_{iu}$
has row sums at most one, entries below $\delta$, and column sums
at most $C$. In each row let
$b_u=|\widehat m^+_{iu}-\widehat m^-_{iu}|$ and $V=\sum_u b_u$.
Use the major, prefix, long and seam events of
Section~\ref{sec:flips}, with any admissible rational logarithm
approximations for the prefix tests and any valid seam partition.
All incidence bounds there apply since $b_u\le a_{iu}$.
On avoiding the events, each estimated known share \emph{plus}
$H_i/4$ is at least $c=0.04002$. Indeed a major win suffices.
Otherwise in the integrated prefix estimate the deterministic
part of the share, including the credit, is
\[
 (1-H_i-V)/2+H_i/4\ \ge\ (1-V)/4.
\]
The difference between the two sides is $(1-H_i-V)/4$,
nonnegative because $V$ is at most the known mass. This suffices
since $A/\lambda=1/4$ in Section~\ref{sec:flips}, so multiplying
by $\lambda$ contributes the required $A(1-V)$ to the integrated
bound. This argument also covers the case of no positive differences.

\paragraph{A distribution bound for the flips.}
The atom analysis in Section~\ref{sec:flips} counts conflicts
between opposite prescriptions for a bit. Using all shared bits
as in~\eqref{eq:unseen} would discard this saving.
Expand the known events into atoms with weights
$x_E=(1.068/2)^{d(E)}$, where $d(E)$ is the scope size.
Use mutually independent fair bit streams. The following bounds
hold for any measurable rule that resamples a present atom whenever
one exists and stops otherwise. Even a rule that examines the
streams in advance must produce a legal log, and the witness bounds
below hold simultaneously for all legal logs. The witness sum in
Section~\ref{sec:flips} bounds the expected number of
resamplings of atom $E$ by $x_E$. Indeed the predecessor
closure at each occurrence gives a passing real-root tree,
and trees for successive occurrences of $E$ have strictly
increasing total weights, since repeated occurrences conflict
with one another. Thus the number of occurrences is bounded
pointwise by the number of passing real-root trees of that label.
Summing the finite expectation bounds over all labels proves
almost-sure termination with no known bad event. For any prescribed
partial assignment of $t\ge0$ block flips, including the empty
assignment, the probability that it holds at termination is at most
\[
 2^{-t}\exp(0.0627t).
\]
To see this, use a dummy occurrence at the end requiring that
assignment. Attach earlier atoms conflicting on a literal,
and all their predecessors, as in the tree argument.
The same swaps apply to the final test, since an earlier
compatible resampling leaves the required common bits equal
to the same values. The test can therefore be read immediately
after its predecessors, before all other resamplings.
In the tree sum the root test costs $2^{-t}$. For each bit,
the possible child labels prescribing its opposite value have
total subtree weight at most $0.0627$, as proved directly
before~\eqref{eq:atom-sum}. Each possible child label $E$ contributes a
factor at most $1+x_E\le e^{x_E}$. Summing the exponents over
opposite prescriptions gives the desired $0.0627t$.
There is no self-conflict needed for this extra test.

\paragraph{Paying for the residual credit.}
Fix the estimates and the corresponding coarse signing before
drawing the independent streams in Step~4. In each remaining row
sort the positive \emph{true} absolute differences of the residual
sign masses by nonincreasing size, breaking ties by block index.
Each is at most $2/N$. A side wins a block if it receives strictly
more of the residual mass there than the other side after flipping.
For a prefix of $t\ge T=2000\lceil\log_2(n+2)\rceil$ positive
differences, up to their number in this row, the chance at
termination that either side wins fewer than $t/4$ is at most $2e^{-t/8+0.0627t}$ by summing the preceding bound
over the offending assignments and applying Hoeffding's
inequality under fair independent flips. These tests are only
for the analysis. The differences are fixed before the random
streams are drawn. A union bound over the rows and all lengths
gives failure probability at most
\[
 \frac{2n e^{-0.0623T}}{1-e^{-0.0623}}
 \le 34n e^{-0.0623T}<(2n+2)^{-20}.
\]
The first expression sums the geometric tail using
$1/8-0.0627=0.0623$. The two inequalities use the value of its
denominator and the choice of $T$, respectively.
By integrating the prefix counts up to $2/N$, the weighted
wins on either side are at least one quarter of the sum of
differences minus $T/(2N)$, the loss from prefixes shorter
than $T$. Indeed, for each threshold the prefix of differences
above it contributes a win count at least one quarter of its
length minus $T/4$. The threshold interval has length $2/N$.
The remaining deterministic part contributes half
of the residual mass not in these differences. Thus the residual
supplies at least $H_i/4-T/(2N)$ on each side whenever no such
prefix fails. If also all known events are avoided and the two
estimated known shares are within $2^{-19}$ of their true values,
the resulting true share on either side is at least
\[
 0.04002-2^{-19}-T/(2N)>1/25.
\]
We used $T/(2N)\le1000/2^{111}$ and the uniform estimation
guarantee. For any pre-flip signing with at most $n-q$ internal
changes, avoiding the known events ensures at most $q$ seam
disagreements by Section~\ref{sec:flips}. Thus there are at most
$n$ coarse changes. Omitting empty cells takes a subsequence, so
there are at most $n$ physical cuts as well. No residual data are
queried.

\subsection{Running time}\label{sec:query-caps}

Recall $L=\lceil\log_2(nk+2)\rceil$, $N=2^{110}kL$ and set
$U=nk+2$. Algorithm~\ref{alg:query-resample} uses $n(N-1)$
quantile queries. For Algorithm~\ref{alg:query-two} the three
grids cost at most
\[
 nN+2^{93}nL+2^{60}n(N-1)\le (2^{60}+2)nN
\]
queries, since $N=2^{111}L$ for $k=2$. Both estimates are $O(nN)$
with absolute constants. Once its random choices are fixed,
Algorithm~\ref{alg:query-resample} uses only the ordered row
indices of the marks. Algorithm~\ref{alg:query-two} also uses
the relative order of the finer marks and the sampled responses
to form its rational estimates. Neither evaluates hidden masses
or hidden tests.

The empirical and learned entries, known masses and sampled
estimates have polynomially bounded numerators and denominators.
Indeed the marks are counted on grids of polynomial size, the
normalized entries are ratios of counts, and each sampled packet
contributes multiples of $1/(2^{60}N)$. For the split tests the
positive normalized entries are at least $1/N$, so only logarithmically
many classes occur. The rounded entries use multiples of $\rho/128$.
For the logarithms in the prefix tests, compute an approximation
with absolute error at most $0.0001$, add $0.0001$ and round up
to a multiple of $0.0001$. This gives an upper bound with error
at most $0.0003<0.001$.
Thus the input numbers for testing the events have logarithmic
bit length. The auxiliary search and elimination use polynomial
bit complexity by the arguments above.

\paragraph{Resampling limits.}
At each node of Algorithm~\ref{alg:query-resample} there are at
most $nN$ items. In a row the batches are disjoint and each has
one split event or fewer than $32$ terminal events. Thus at most
$32n^2N$ events occur in the list. Given the preceding history
with successful known tests at the ancestors, the expected number
of resamplings at that node is at most $32n^2N$, since
$x(A)\le1/2$ gives $x(A)/(1-x(A))\le1$. Summing over fewer than
$2k$ nodes bounds the expectation by $64kn^2N$. Allow
$R_9=64kn^2N U^{20}$ resamplings across the tree. By Markov's
inequality the probability of needing another is at most $U^{-20}$,
or at most $2U^{-20}$ for this failure or a hidden failure.

For Algorithm~\ref{alg:query-two} there are at most $2n$ blocks
in the active case by $b_0\le q/0.696$ and $n\ge1000$. Thus at
most $16n^3$ events suffice, counting at most $2n$ short events
and $(2n)^2$ subarrays per row and at most $2n$ seam events.
Each event has scope at most $2T+10$ and each atom has scope
at least ten, so $x_E\le1/2$. With $T=2000\lceil\log_2(n+2)\rceil$,
the number of atoms is bounded by
\[
 16n^3\,2^{2T+10}\le B_{10}(n):=2^{4014}(n+2)^{4003},
\]
since $2^{\lceil\log_2(n+2)\rceil}\le2(n+2)$. This also bounds the
event count and the expected number of resamplings for any valid
measurable selection rule by the real-root tree bound. Allow
$R_{10}=B_{10}(n)U^{20}$ resamplings. Conditional on the history
through sampling, Markov's inequality gives probability at most
$U^{-20}$ of needing another, or at most $2U^{-20}$ for this
failure or a residual prefix failure.

\paragraph{Fair bits.}
In Algorithm~\ref{alg:query-resample} a node uses at most $3nN$
variables, counting at most $n$ shifts, $nk$ position coins and
$nN$ free items. Including the initial choices, there are at most
$3nN(2k+R_9)$ draws from sets of size at most $k$. In
Algorithm~\ref{alg:query-two} there are at most $2^{60}n(N-1)$
sample draws of size $Q=2^{30}(n+1)$ and at most $2n(1+R_{10})$
initial and resampled bits.

Let $D$ be the corresponding total draw bound. For a draw from
$d\ge1$ possibilities take $\ell=\lceil\log_2 d\rceil$ fresh
bits, interpreted as an integer starting at zero. Accept an
integer below $d$, repeating at most $t=\lceil\log_2(DU^{20})\rceil$
trials in all. For $d=1$ use zero bits and return the unique value.
Conditional on the past the probability of exhausting all trials
is $(1-d/2^\ell)^t\le2^{-t}$, and conditional on acceptance the
result is uniform by symmetry. Couple to exact independent draws
by continuing any exhausted trial sequence with fresh bits.
The probability that the two procedures diverge is at most
$D2^{-t}\le U^{-20}$, including for adaptive choices of domains.
The algorithm uses at most $t\ell$ bits per draw and hence
polynomially many bits in total.

If either limit is exceeded the constant fallback uses no cuts.
Including estimation, unobserved failures, resampling and sampling,
the failure probability is at most $4U^{-20}<U^{-10}$ since
$U\ge4$. This proves Theorem~\ref{thm:randomqueries}.
\hfill$\square$

\section[Lower bound with error]{A lower bound with a probability of error}
\label{sec:randomlower}

The randomized upper bound in Theorem~\ref{thm:randomqueries}
is tight up to constant factors whenever $k$ grows polynomially
with $n$. The following proof uses the cut budget.
It permits queries to the sum of the measures as well.

\begin{theorem}\label{thm:randomlower}
Fix $0<c\le1$. Suppose that on every input a randomized algorithm,
with probability at least $2/3$, uses at most $n(k-1)$ cuts and
gives every recipient at least $c/k$ of every measure.
With interval-value and cut queries to individual measures
or to their sum, the worst-case expected number of queries is
\[
 \Omega_c\!\left(nk\min\left\{\log(nk+2),
                         n^{1/\lfloor 1/c\rfloor}\right\}\right).
\]
The lower bound holds for piecewise-constant densities with rational
data and allows arbitrary computation between queries.
\end{theorem}

\begin{proof}
To hide a measure at one scale, we randomly permute its support
with the supports of many other measures. The sum density remains
fixed. An output can hit a hidden support either by cutting a cell
or by guessing its label. We first account for all cut cells,
then bound the probability of enough correct guesses. The argument
uses several length scales because an output that gives a label
nearly all the cells in a slot can avoid guessing altogether.

Put $K=nk+2$ and define
\[
 d=\lfloor1/c\rfloor+1,\qquad
 \alpha=(c-1/d)/20,\qquad
 L=\min\{\ln K,n^{1/(d-1)}\}.
\]
In the main construction a group of $h$ rows is supported on
an interval $I$. Divide $I$ into $M$ consecutive equal slots.
In each slot make $h$ equal consecutive cells. Distribute
these cells to the $h$ rows by a uniform random permutation,
independently across slots and groups. Each row puts mass $1/M$
uniformly on its cell in each slot. The sum density of the group
is the constant $h/|I|$ on $I$, so all aggregate answers are
known in advance.

Give the algorithm the group and slot locations and a stronger
oracle revealing the cell of a specified row in a specified slot.
Two revelations suffice to simulate an ordinary query. A cumulative
mass at a point requires at most one revelation, since whole-slot
masses are known. For a cut from a prescribed point the resulting
target cumulative mass determines the slot needed for its answer.
Use the leftmost possible answer in case of ties. In particular
for a target at a whole-slot mass one may need the end of the
preceding occupied cell. For target increment zero the starting
point itself suffices. The simulation uses one slot at the starting
point and at most one for the target.
Deterministic rows are given for free.
Fix the random tape. Conditional on any terminating transcript,
each slot's unexposed assignments form a uniform permutation of its
remaining cells among the remaining rows. These permutations are
still independent across slots and groups. This follows inductively
because the next request is fixed by the past.

\paragraph{Revealing cells that contain cuts.}
Consider an output respecting the cut budget. After seeing this
output expose for the analysis the owner of every cell containing
a cut in its interior. If there is at most one group over each
point at each of at most $d$ levels, this requires at most $dnk$
further revelations. In any slot where more than $\alpha h$
assignments have now been revealed, expose the entire permutation.
Let $R$ be the number of oracle revelations. The total number
of revelations including the earlier queries is at most
\[
 (1+1/\alpha)(R+dnk).
\]
Indeed a permutation exposed in full has fewer than $1/\alpha$
times as many entries as were exposed there before this step.
The remaining permutations still have the conditional distribution
just stated, even though the second round of revelations asks
for owners of cells. Each remaining cell is monochromatic up to
endpoints. Each slot with a hidden assignment retains at least
$(1-\alpha)h$ cells.

For a label $y$ write $Y$ for its portion of the output.
Let $p_{Jy}$ be the fraction of the remaining cells in slot $J$
assigned label $y$, with value zero if there are none.
This is the hit probability for every still hidden row in $J$.
In particular
\begin{equation}\label{eq:slot-hit}
 (1-\alpha)p_{Jy}|J|\le |Y\cap J|.
\end{equation}
To see this, count $y$-labeled cells among the at least
$(1-\alpha)h$ remaining cells and use their common length
$|J|/h$. Figure~\ref{fig:query-slot} illustrates why revealing
the owners of cut cells makes this count sufficient.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,x=.96cm,y=.9cm]
\fill[ink!13] (0,.75) rectangle (4.6,1.37);
\fill[navy!11] (4.6,.75) rectangle (8,1.37);
\fill[ink!13] (8,.75) rectangle (10,1.37);
\draw[thin,navy] (0,.75) rectangle (10,1.37);
\foreach \x/\s in {2.3/y,6.3/z,9/y}
 \node at (\x,1.06) {$\s$};
\draw[navy] (0,0) rectangle (10,-.72);
\foreach \x in {1,...,9} \draw[navy] (\x,0)--(\x,-.72);
\foreach \x in {.5,2.5,3.5,5.5,6.5,7.5,8.5,9.5}
 \node[text=navy] at (\x,-.36){?};
\fill[ink!14] (1.03,-.69) rectangle (1.97,-.03);
\node[text=ink] at (1.5,-.36){$i$};
\fill[copper!12] (4.03,-.69) rectangle (4.97,-.03);
\node[text=copper] at (4.29,-.36){$i'$};
\foreach \x in {4.6,8}
 \draw[copper,very thick] (\x,1.5)--(\x,-.85);
\node[left] at (0,1.06){output};
\node[left] at (0,-.36){owners};
\draw[ink,->] (1.5,-1.13)--(1.5,-.78);
\draw[copper,->] (4.6,-1.13)--(4.6,-.89);
\node[text=ink] at (1.5,-1.44){query};
\node[text=copper] at (4.6,-1.44){interior cut};
\node[text=copper] at (8,-1.44){boundary cut};
\draw[copper,->] (8,-1.13)--(8,-.89);
\end{tikzpicture}
\caption{One slot before the decision to reveal it in full.
A query has located row $i$. The first cut reveals row $i'$ for
the analysis, while the boundary cut requires no revelation.
Each remaining cell belongs entirely to one label up to endpoints.
Conditionally, the owners of the eight remaining cells form a uniform
permutation.}
\label{fig:query-slot}
\end{figure}

\paragraph{Many labels.}
Put $A=\lceil10/\alpha\rceil$ and $U=\lceil200A/\alpha\rceil$.
Assume first that $k\ge200A/\alpha$ and that $n$ is sufficiently
large in terms of $c$.
Use $d$ levels $\ell=0,\dots,d-1$, dividing the line into
$B^\ell$ equal intervals at level $\ell$, where
\[
 B=\left\lfloor(n/(2d))^{1/(d-1)}\right\rfloor\ge2.
\]
On each interval $I$ put one random group of
$h=\lfloor n|I|/d\rfloor\ge n|I|/(2d)$ rows.
The construction uses at
most $n$ rows. Fill unused positions by deterministic uniform rows.
Take $M=\lfloor\delta kL\rfloor$ with $\delta>0$ sufficiently
small in terms of $c$. Specifically, since
$B\ge b_d n^{1/(d-1)}$ for some constant $b_d>0$, we can ensure
\[
 M\le kB/U,\qquad 2A\delta/\alpha\le1/4.
\]
For large $n$ we have $M\ge1$.

Call $y$ eligible in $I$ if $|Y\cap I|\le A|I|/k$.
At most $k/A$ labels are ineligible.
Call a slot $J$ heavy for $y$ if $p_{Jy}>1-\alpha$.
A slot is heavy for at most one label.
Let $S_I$ be the sum of $|Y\cap J|$ over slots heavy for
eligible labels in $I$.

We can now use Lemma~\ref{lem:query-repeat}. By~\eqref{eq:slot-hit},
a heavy slot satisfies $|Y\cap J|\ge(1-2\alpha)|J|$. Its length
is $|I|/M\ge U|I|/(kB)$. Thus the lemma with
$\lambda=1-2\alpha$ yields
\[
 (1-\alpha/20)\sum_I S_I\le1,\qquad
 \sum_I S_I\le1+\alpha.
\]
For the first inequality use
$(A/k+2A/U)/(1-2\alpha)\le\alpha/20$ by our choices of $k,U$
and $\alpha<1/20$. The second uses
$(1+\alpha)(1-\alpha/20)\ge1$.

Call $I$ deficient if $S_I<(c-10\alpha)|I|$.
The other intervals have total length at most
$(1+\alpha)/(c-10\alpha)<d$, since
$d(c-10\alpha)=1+10d\alpha$.
All levels have combined length $d$. Hence deficient intervals
contain at least
$\beta n$ random rows for a constant $\beta=\beta(c)>0$.
Indeed the lower bound $n|I|/(2d)$ on each group size permits
$\beta=(d-(1+\alpha)/(c-10\alpha))/(2d)$.

Choose $\varepsilon_c>0$ so small that whenever
$R<\varepsilon_c nM$ the total number of revelations, including
the extra ones in the analysis, is at most $\alpha\beta nM/2$.
This holds for all sufficiently large $n$, since $M/k$ grows
without bound as $n$ grows. In such a transcript at least
$\beta n/2$ rows on deficient intervals have at most $\alpha M$
revelations each. For such a row and an eligible label, add
its revealed mass on that label to the entire mass of the slots
hidden for this row and heavy for the label. Summed over eligible
labels this is at most
\[
 \alpha+\frac{S_I}{(1-2\alpha)|I|}
 \le \alpha+\frac{c-10\alpha}{1-2\alpha}\le c-6\alpha.
\]
For the first bound the revealed mass totals at most $\alpha$,
and heaviness charges a slot's full mass to its counted length
divided by $(1-2\alpha)|I|$. The remaining inequalities use
deficiency and $c\le1$. Therefore at least $\alpha k$ eligible labels have amount
strictly below $c/k$. Indeed at most $(1-6\alpha/c)k$ labels
can reach that threshold, and at most $k/A$ are ineligible.

For each such row and label $y$, consider the event that all
hidden slots of the row not heavy for $y$ miss that label.
This implies failure. In those slots $p_{Jy}\le1-\alpha$ and
$\sum_J p_{Jy}\le2AM/k$ by eligibility and~\eqref{eq:slot-hit}.
The conditional probability of this miss event is at least
\[
 \prod_J(1-p_{Jy})\ge
 \exp\!\left(-\frac1\alpha\sum_J p_{Jy}\right)
 \ge\exp(-2AM/(\alpha k))\ge K^{-1/4}.
\]

The product uses conditional independence across slots.
Next use $\ln(1-p)\ge-p/(1-p)\ge-p/\alpha$, the sum of the hit
probabilities, and finally $M\le\delta k\ln K$ with
$2A\delta/\alpha\le1/4$.

\paragraph{A negatively correlated subfamily.}
There are at least $\alpha\beta nk/2$ miss events.
By averaging, a subfamily of at least
$\alpha\beta\max(n,k)/2$ of them either has a common row
or has a common label. The selected events have pairwise
nonpositive conditional covariance. In the same row, a common
slot misses two distinct labels with probability
$1-p-q\le(1-p)(1-q)$, where $p,q$ are the hit probabilities.
For distinct rows avoiding the same label in the same group,
sampling without replacement also gives at most the product.
Indeed, with $v$ non-$y$ cells among $u\ge2$ remaining cells,
the joint probability is $v(v-1)/(u(u-1))\le(v/u)^2$.
Multiply over independent slots, including those tested by only
one event. Different groups are independent.

Thus the number of selected miss events occurring has conditional
mean $\mu\ge\alpha\beta\max(n,k)K^{-1/4}/2$ and variance at most
$\mu$. Since $\max(n,k)\ge\sqrt{nk}$, Chebyshev's inequality
bounds the conditional probability of success by $1/\mu<1/3$
for all sufficiently large $n$.

\paragraph{Bounded numbers of labels.}
For $2\le k<200A/\alpha$ and $n$ sufficiently large, take
$b=\lfloor n/2\rfloor$ deterministic rows uniform on consecutive
intervals of length $1/b$ partitioning the line. The other
$h=n-b$ rows are one random group on the union of the first
$M=\lfloor ck\ln K/64\rfloor\le b$ intervals, with these
intervals as its slots. The same revelation procedure applies.
If the deterministic rows are served then $p_{Jy}\le1-c/3$
for every label in every slot. Indeed the other labels occupy
at least $c(k-1)/k\ge c/2$ of its length, so use
\eqref{eq:slot-hit} and $\alpha<c/20$.

If $R<\varepsilon'_c nM$ for a sufficiently small positive
constant $\varepsilon'_c$, fewer than $hcM/16$ assignments have
been revealed even after the extra revelations, since again
$M/k$ tends to infinity. At least $h/2$ random rows thus have
at most $cM/8$ revelations each. For every such row some label
has revealed mass at most $c/(2k)$ and sum of hit probabilities
over its hidden slots at most $4M/k$. Each condition excludes
at most a quarter of the labels by summation. The probability
that every hidden slot of the row misses this label is at least
\[
 \exp(-12M/(ck))\ge K^{-3/16}.
\]
Here $1-p_{Jy}\ge c/3$ gives a logarithmic loss at most
$3p_{Jy}/c$ per slot. Summing and substituting the choice of $M$
gives the two displayed bounds. Choose a common such label for at least $h/(2k)$ rows by
pigeonholing. Their miss events are pairwise negatively correlated
by the same-label case above. Since $k$ is bounded, the expected
number of misses tends to infinity. The conditional probability
of success therefore tends to zero by Chebyshev's inequality.

\paragraph{Bounded numbers of measures.}
For bounded $n$ take one random row with
$M=\lfloor k/2\rfloor$ slots on the line. In this case divide each
slot into $T=100K^4$ cells and place its mass $1/M$ uniformly
on one independently chosen uniform cell. Give all other rows
the uniform density on the line.
The aggregate is no longer fixed, but an aggregate query can
still be simulated with two revelations. The mass up to any
slot boundary is known, so only the slots of the queried
endpoints need to be revealed.

At a transcript with fewer than $cM/4$ revelations their total
mass in the random row is below $c/4$. Conditional on this
transcript the probability that any selected hidden cell has
a cut in its interior is at most $Mnk/T<1/10$, by a union bound over the slots and cuts.
Otherwise the hidden cells serve at most $M$ labels. The remaining
labels would need combined mass at least $c/2$, so the output
cannot succeed.

\paragraph{Averaging.}
In each case a transcript below the stated revelation threshold
has conditional success probability at most $1/3$, also after
averaging out the extra revelations used for the analysis.
These estimates hold for each fixed random tape.
Averaging over the tape and the random input, success probability
at least $2/3$ forces a probability bounded away from zero
of reaching the threshold. In fact this probability is at least
$1/2$, since a cheaper transcript succeeds with probability
at most $1/3$. Since each ordinary query needs at
most two revelations, the expected number of queries under the
input distribution is $\Omega_c(nkL)$ in the first two cases
and $\Omega_c(k)$ for bounded $n$. Some input has at least this
expected cost, as claimed.
\end{proof}

\section[Accuracy and exact bead counts]{Nearly equal shares and exact bead counts with extra cuts}
\label{sec:relaxed}

The preceding share theorems impose the sharp cut limit. We now
allow additional cuts. Alon and Graur~\cite[Section~6.1]{AGfull}
give $O(nk\log(k/\varepsilon))$ cuts for consensus splitting
and $O(nk\log m)$ for discrete splitting with maximum multiplicity
$m$. We adapt their refinement of fractional intervals to handle
all labels at once. This removes the extra dependence on $k$
inside the logarithm and gives a separate charge to each color.

\begin{theorem}\label{thm:relaxed}
For $n\ge1$ measures or colors and $k\ge2$ recipients, the
following bounds hold with absolute implied constants. Each
algorithm is uniform and deterministic.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item Given $n$ nonatomic probability measures on $[0,1]$ and a
rational tolerance $0<\varepsilon\le1$, one can give every label
between $(1-\varepsilon)/k$ and $(1+\varepsilon)/k$ of every
measure with $O(nk\log(2/\varepsilon))$ cuts and
$O(n^2 k/\varepsilon^2)$ single-measure quantile queries.
The algorithm uses only comparisons on real data and works
against any valid adaptive oracle. Its time, including the
Turing machine's work, is polynomial in $n,k,1/\varepsilon$ and
the bit length of $\varepsilon$.
\item For $n$ rational piecewise-constant probability densities
on $[0,1]$, allow different rational tolerances
$0<\varepsilon_i\le1$ in the preceding share bounds. One can
compute a division with rational endpoints and
$O(k\sum_{i=1}^n\log(2/\varepsilon_i))$ cuts in time polynomial
in the input bit length and $k$.
\item For an explicitly listed necklace of $n$ colors with positive
multiplicities $m_i$, one can give each recipient either
$\lfloor m_i/k\rfloor$ or $\lceil m_i/k\rceil$ beads of each color with
\[
 O\left(k\sum_{i=1}^n\log(1+m_i/k)\right)
\]
cuts. The counts are exact when $k$ divides each $m_i$.
With $n,k$ and the bead colors encoded in binary, the time is
polynomial in the input bit length, hence in the number of beads
and $\log k$.
\end{enumerate}
\end{theorem}

\begin{proof}
All three algorithms perform exactly the same fractional operation.
They differ in the scale at which a subinterval no longer needs
refinement. In the continuous case the stopping criterion depends
on accuracy. In the discrete case an isolated bead can already be
left to integral flow.

\paragraph{Floating assignments.}
Let $J$ be a finite set of intervals. Interval $j$ has nonnegative
weights $w_{ij}$ for the $n$ rows and a probability vector $x_j$
over the $k$ labels. Initially each vector is uniform. An interval
is fractional if its positive support $S_j$ has size $s_j\ge2$.
Splitting an interval into a nonempty finite family of subintervals
divides each row weight into nonnegative parts summing to the
original weight. Copy the vector to all children. This preserves
every row-label total $\sum_{j\in J}w_{ij}x_{jy}$ by additivity.

Fix a set $F\subseteq J$ of intervals on which the vectors may move
and a set $\mathcal C$ of row-label pairs whose totals are prescribed.
To \emph{float}, choose a nonzero direction supported on the positive
coordinates in $F$ that preserves vector sums and all prescribed
totals. Keep weights fixed. Move as far as nonnegativity permits.
Some coordinate decreases since each vector's direction sums to
zero. Thus the minimum ratio of a positive coordinate to the
magnitude of its negative direction gives a finite positive step.
It creates a new zero, preserves every old zero and leaves all
integral vectors unchanged.

Write $F_{\rm frac}$ for the fractional intervals in $F$.
Before imposing row constraints the dimension is
$D=\sum_{j\in F}(s_j-1)$, since each support has one sum
constraint. Define the effective constraint bound
\[
 c_{\rm eff}=
 \sum_{i:\,\exists j\in F_{\rm frac},\ w_{ij}>0}
 \min\bigl\{|\{y:(i,y)\in\mathcal C\}|,k-1\bigr\}.
\]
Only the indicated rows can vary. For each, the label totals
sum to a fixed quantity, so at most $k-1$ constraints are
independent. Hence $D>c_{\rm eff}$ guarantees a direction.
Each maximal step strictly decreases $D$. Continue until there
is no direction, equivalently until reaching a vertex, since
any segment through the current point would preserve its zero
coordinates. At every such vertex,
\[
 |F_{\rm frac}|\le D\le c_{\rm eff}\le n(k-1).
\]
Each fractional interval contributes at least one dimension,
the absence of a direction gives the middle inequality, and the
last bound counts at most $k-1$ constraints per row.

\begin{procedure}{Refining fractional intervals to a common tolerance}
\label{alg:query-tolerance}
\textbf{Input.} Single-measure quantile access to the $n$ measures,
$k$ labels and rational tolerance $\varepsilon$ as in
Theorem~\ref{thm:relaxed}(i).
\begin{enumerate}
\item Set $R=\lceil16/\varepsilon\rceil$, $G=4nR$ and $N=kRG$.
In each row query $j/N$ for $1\le j<N$ and use endpoint $1$
for the last mark. Sort all marks, indexing tied occurrences
separately. Place each interior separator at the preceding mark,
with exterior separators $0,1$. Give each mark empirical mass
$1/N$ in its row alone. Form consecutive primitive blocks of
$G$ marks, then intervals of $R$ consecutive blocks.
\item Initialize each vector to the uniform distribution on labels.
Float by maximal steps to a vertex, preserving all empirical
row-label totals at $1/k$.
\item While any fractional interval contains at least two blocks,
split every such interval of $b$ blocks into consecutive parts
of $\lfloor b/2\rfloor$ and $\lceil b/2\rceil$ blocks. Leave
the other intervals intact. Inherit the parent vectors, use
the children's empirical weights and float as in Step~2.
\item Round by maximal floating steps as in the small-aggregate
argument of Theorem~\ref{thm:exponent}, with $a=1/R$. Keep
a row-label total fixed whenever the row's mass on fractional
intervals supporting the label exceeds $2/(kR)$. Once integral,
return the division at the terminal separators, discarding
empty intervals and merging adjacent intervals of equal label.
\end{enumerate}
\end{procedure}

\paragraph{Equal tolerances and query complexity.}
Put $R=\lceil16/\varepsilon\rceil$, $G=4nR$ and
$N=kRG$. As in Section~\ref{sec:transfer}, take $N$ ordered
marks per row, with empirical mass $1/N$ per mark and total
one per row. Such marks exist by continuity. The bounds hold
for every execution with any valid marks and separators.
Form consecutive primitive blocks of exactly $G$ marks, so
there are $nkR$ of them. Every primitive block has aggregate
mass $1/(kR)$. Group them initially into $nk$ intervals of
$R$ blocks each.

Float to a vertex and then halve the number of blocks in each
fractional interval as equally as possible, omitting intervals
of one block. Repeat. This takes at most $\lceil\log_2 R\rceil$
rounds of splitting and at most $n(k-1)$ cuts per round in
addition to the initial $nk-1$. Thus the terminal partition and
the reduced division each use at most
$(nk-1)+n(k-1)\lceil\log_2 R\rceil$ cuts. Once every fractional interval
has one block, round the vectors by the small-aggregate argument
in Theorem~\ref{thm:exponent}, with $a=1/R$. The absolute error from $1/k$ per
empirical row and label is at most $2/(kR)$.

Summing over rows, a label holds at most $n(R+2)$ primitive
blocks because they have equal aggregate empirical mass.
Each such block is contiguous, so its true mass in any row
differs from its empirical mass by at most $1/N$ when separators
are placed between consecutive marks. Indeed, the two cumulative
errors lie in $[0,1/N]$ and are subtracted, even for empty blocks. Thus for each share the
absolute error from $1/k$ is at most
\[
 \frac{2}{kR}+\frac{n(R+2)}{N}\le\frac{3}{kR}
 \le \frac{\varepsilon}{k}.
\]
The first term bounds the empirical error. The second sums
the errors on blocks assigned to the label, and is at most
$1/(kR)$ by $N=4nkR^2$ and $R+2\le4R$. The last inequality
uses $R\ge16/\varepsilon$.
The total number of calls is $n(N-1)\le nN\le
4\cdot17^2 n^2 k/\varepsilon^2$ since $R\le17/\varepsilon$.
The two shares of any two recipients in any row therefore differ
by at most $2\varepsilon/k$.

\paragraph{Different tolerances.}
For the rational densities in part~(ii), begin with $nk$
intervals of aggregate mass $1/k$ and uniform label vectors.
Find the $nk-1$ interior endpoints by interpolating in the sum
of the densities. At integer scale $t\ge0$ maintain that every
fractional interval has aggregate mass at most $2^{-t}/k$.
After floating at that scale, split each remaining fractional
interval in half by aggregate mass, inheriting its vector.
This uses one cut per such interval and gives the bound at
scale $t+1$. Integral intervals are never split.

Call row $i$ tight at scale $t$ if $\varepsilon_i<4\cdot2^{-t}$,
and let $a_t$ count the tight rows. Keep all their label totals
fixed. For another row, permanently release a label constraint
as soon as the row's mass on fractional intervals supporting
that label is at most $\varepsilon_i/k$. This mass bounds the
total's variation from its current value under \emph{all}
subsequent refinements. Only descendants of those intervals
can change the contribution, their weights sum to the parent
weights, and their label coordinates remain in $[0,1]$. The
bound never increases because supports only shrink. Thus all
unreleased totals equal $1/k$ and all released totals stay within
$\varepsilon_i/k$ of $1/k$ before and after every step.

Take $F$ to be all intervals. At scale $t$ the sum of variation
bounds over all pairs is at most $2D\cdot2^{-t}/k$, since each
fractional interval contributes its aggregate mass once per
supported label and $s_j\le2(s_j-1)$ for $s_j\ge2$.
Each unreleased constraint outside the tight rows contributes
more than $\varepsilon_i/k\ge4\cdot2^{-t}/k$ by the release
rule and the definition of tightness. Thus these rows have at
most $D/2$ unreleased constraints. Whenever $D>2(k-1)a_t$,
a direction exists because the rank is at most
$D/2+(k-1)a_t<D$. Take maximal steps until $D\le2(k-1)a_t$.

Put $T=\max_i\lceil\log_2(4/\varepsilon_i)\rceil$.
At and beyond scale $T$ no row is tight by the defining
inequality, so floating finishes with all intervals integral.
The total cut count is at most
\[
 (nk-1)+2(k-1)\sum_{t=0}^{T-1}a_t
 \le (nk-1)+2(k-1)\sum_{i=1}^n
            \lceil\log_2(4/\varepsilon_i)\rceil .
\]
The first expression charges the initial partition and one cut
per surviving fractional interval, whose count is at most $D$.
The inequality counts the integer scales of tightness separately
for each row.

\paragraph{Exact discrete counts.}
A common refinement scale based on the largest multiplicity
would charge every color for splitting a long run of some other
color. To avoid this, normalize the length of each color to one
and freeze each singleton. The argument then charges a scale
only to colors whose beads still fit. Algorithm~\ref{alg:query-beads}
gives the steps.

\begin{procedure}{Refining a necklace and rounding individual beads}
\label{alg:query-beads}
\textbf{Input.} An explicitly listed necklace with $n\ge1$ colors
of positive multiplicities $m_i$ and $k\ge2$ labels.
\begin{enumerate}
\item Set aside colors with $m_i<k$, retaining the order of all
other beads. Give a retained bead of color $i$ length $1/m_i$.
Cut at interior grid boundaries $g/k$ between beads, for integer
$g$. Isolate each bead strictly straddling a boundary as a singleton.
\item Use color counts as row weights and uniform vectors on all
intervals. While a nonsingleton is fractional, float by maximal
steps on the nonsingletons to a vertex, fixing all singleton vectors
and all row-label totals. Bisect each still fractional nonsingleton
at its length midpoint, isolating any bead strictly straddling
the midpoint. Copy each parent vector to its children and leave
integral intervals and singletons intact.
\item For each color send one unit of integral flow per fractional
singleton to a label in its support, with label flows between
the floors and ceilings of their fractional totals on these
singletons. Keep all integral labels. Reinsert omitted beads at
their original positions, using distinct labels within each omitted
color. Merge equal consecutive labels and return the indices at
which the label changes, together with the labels.
\end{enumerate}
\end{procedure}

Let $p_t$ count the colors with $m_i\ge 2^t k$ at integer
scale $t\ge0$ and put $p=p_0$. An absent color, if listed,
can simply be omitted. Reinserting a bead costs at most two
cuts, one on each side. If $p=0$, the reinsertion rule gives the
entire assignment. Otherwise the retained sequence has total
length $p$, one per retained color. Step~1 uses at most $2pk$
cuts, at most two per interior grid boundary, and leaves all
nonsingletons of length at most $1/k$.

Until rounding, the totals per label stay at $m_i/k$ for
retained colors and zero for omitted colors by initialization,
floating and inheritance. At scale $t$, each fractional
nonsingleton has length at most $2^{-t}/k$. Its colors must
satisfy $m_i\ge2^t k$ since even a single bead must fit.
Thus at any vertex reached by floating on nonsingletons, at
most $(k-1)p_t$ of them remain fractional by the effective
constraint bound. Bisection costs at most two cuts per such
interval. Every resulting nonsingleton fits in one half, proving
the length invariant at the next scale.

Eventually $p_t$ vanishes, so only individual beads can remain
fractional. The supported integral flow of Section~\ref{sec:transfer}
exists because the singleton vectors supply a feasible fractional
flow. Adding the fixed integer contributions to the rounded counts
gives the required floors or ceilings in every execution. Omitted
colors also meet these bounds since their beads get distinct labels.
The cut count is at most
\[
 2\sum_{m_i<k}m_i+2pk+
 2(k-1)\sum_{m_i\ge k}(1+\lfloor\log_2(m_i/k)\rfloor).
\]
The terms charge reinsertion, the initial grid and at most two
cuts per surviving fractional nonsingleton. In the last term
color $i$ contributes exactly one charge for each integer
$t\ge0$ with $2^t k\le m_i$. This gives the discrete bound, using
$\log(1+x)=\Theta(x)$ for $0\le x\le1$ and
$\log(1+x)=\Theta(1+\log x)$ for $x\ge1$.

\paragraph{Arithmetic.}
First bound the sizes of the interval data, independently of the
floating steps. For part~(ii), let $L$ be the binary input length
of the densities and tolerances. The scale bound $T$ is $O(L+1)$
since every positive input tolerance is at least $2^{-L}$.
The cut bound above is therefore polynomial in $L+k$. At scale
$t$ every endpoint is an aggregate quantile at a target of the form
$m/(2^t k)$ for some integer $0\le m\le 2^t nk$, by induction
on bisection. Use the leftmost such quantile except that the two
extreme targets use $0$ and $1$. On the common refinement of
the input breakpoints, cumulative masses and aggregate slopes
are sums of polynomially many rational terms of polynomial bit
length. Each requested interior quantile is either a breakpoint
or obtained by one linear interpolation on a piece of positive
slope. Thus every such quantile at any scale up to $T$, and
every row mass between two such quantiles, has polynomial bit
length in $L+k$. Including endpoints does not change the mass.
Only the endpoints actually used need be computed.

For Algorithm~\ref{alg:query-tolerance}, $nN$ and $nkR$ are
polynomial in $n,k,1/\varepsilon$ by Step~1. Every contiguous
range has empirical row masses in $[0,1]$ with denominators
dividing $N$. There are at most $nkR$ intervals and at most
that many rounds, since every refinement adds an interval.
For Algorithm~\ref{alg:query-beads}, let $M$ be the number of
beads. A retained color implies $k\le M$, and otherwise the
algorithm just assigns distinct labels within each color, using
binary indices without enumerating all $k$ labels. In the retained
sequence each sublist has integer counts, normalized row masses
with denominators dividing $m_i$ and total length with denominator
dividing $\prod_i m_i$. These numbers and all grid points
$g/k$ with $0\le g\le pk$ have polynomial bit length in $M$,
since $pk\le M$ and the product has at most $1+n\log_2 M$
bits. There are at most $M$ intervals and at most $M$ rounds,
since every nonfinal round increases the interval count.

For a floating step form the homogeneous matrix on coordinates
$(j,y)$ with $j\in F$ and $y\in S_j$. It has one sum equation
per interval of $F$ and one equation per pair of $\mathcal C$.
Only the weights, supports and choices of $F,\mathcal C$ matter.
If the weights have bit length at most $b$, multiply each
row-label equation for row $i$ by the product of the denominators
of $w_{ij}$ over $j\in F$. The resulting integer matrix has
entries of absolute value at most $2^{b|F|}$, since each
nonzero coefficient uses at most one numerator and all the other
denominators. Let $s$ be the smaller of its row and column counts.
When a nonzero null vector exists, choose independent columns
spanning the column space and express one further column in their
span. Restrict to independent rows and use Cramer's rule, clearing
the common determinant. This gives a nonzero integer direction
$d$ whose nonzero entries are signed minors. By determinant
expansion their absolute values are at most $s!(2^{b|F|})^s$,
so their magnitudes need at most $s^2+b|F|s+1$ bits by
$s!\le 2^{s^2}$. Rank tests and these determinants take polynomial
bit time by exact elimination.

If $D_0$ is a common denominator of the vectors and coordinate
$(j_0,y_0)$ blocks the step, the step size is
$x_{j_0y_0}/|d_{j_0y_0}|$ with $d_{j_0y_0}<0$. Thus
$D_0|d_{j_0y_0}|$ is a new common denominator. Subdivision
preserves it and adds at most $k$ positive entries per new
interval. At any stage with $m$ intervals following $f$ maximal
steps, we have $f\le m(k-1)$, since the vectors began uniform,
every step removed a positive entry, and at least $m$ remain.
For a common bound $\Delta\ge1$ on the direction magnitudes,
a common denominator is therefore at most
$k\Delta^f\le k\Delta^{m(k-1)}$, of polynomial bit length.
This also bounds the work of updating totals and testing release.
Use fixed index orders in elimination, ties and integral flow.
All work is polynomial on a deterministic multitape Turing
machine in the parameters stated in the theorem. In part~(i)
the real registers start empty and only store and compare
query answers, with the endpoints available as in
Theorem~\ref{thm:main}. All rational arithmetic and control
are charged to the machine.
\end{proof}

\section[Queries for two-sided guarantees]{Query complexity for two-sided guarantees}
\label{sec:twoqueries}

An upper bound on each share changes the dependence on large
numbers of recipients. Here we allow a constant factor in the
cut budget. All lower bounds in this section allow both interval
values and cuts, on individual measures or on their sum.
The upper bounds need only single-measure quantiles.

\begin{theorem}\label{thm:twoqueries}
Let $n\ge1$ and $k\ge2$ count the nonatomic probability
measures on $[0,1]$ and recipients, respectively. Fix
$0<\varepsilon<1$. For shares in
$[(1-\varepsilon)/k,(1+\varepsilon)/k]$ the following query
orders are attainable with $O_\varepsilon(nk)$ cuts. The upper
bounds use uniform algorithms in the pure comparison model
with any valid adaptive single-measure quantile oracle.
\begin{enumerate}[leftmargin=1.8em]
\item The deterministic order is $\Theta_\varepsilon(n^2k)$,
attainable in time polynomial in $n,k$.
The lower bound allows any finite number of output cuts and
also holds in worst-case expectation for zero-error algorithms.
\item For failure probability at most $0<\zeta\le1/3$, the
randomized order with $O_\varepsilon(nk)$ cuts is
\[
 \Theta_\varepsilon\!\left(
 nk\min\left\{\log\frac{nk+2}{\zeta},\,n\right\}\right).
\]
Given $n,k$ and $z=\lceil\log_2(1/\zeta)\rceil$ in unary, the
algorithm uses polynomial time and polynomially many fair bits
in $n,k,z$. The time, query and cut bounds hold on every tape.
The lower bound holds for the worst-case expected count under
any fixed cut allowance $Dnk$ with $D>0$, with its constant also
depending on $D$.
\end{enumerate}
The constants and polynomial exponents in the upper bounds may
depend on $\varepsilon$. Both lower bounds apply to shares in
$[c/k,C/k]$ for any fixed $0<c\le1\le C$, with constants allowed
to depend on $c,C$. They allow unrestricted computation and
the stronger oracle of Section~\ref{sec:queries}, with interval
values and rightward cuts on individual measures or their sum.
It returns the leftmost valid endpoint or reports unattainability.
For randomized lower bounds assume on each instance that the
query count is measurable up to a null set and, in part~2, that
the success event is measurable in the completed probability space.
Count nontermination as failure with infinite cost.
\end{theorem}

The upper constraint serves two distinct purposes in the converse
results. For deterministic algorithms it limits how much length a
single recipient may occupy on cells whose density could still
change. For randomized algorithms it bounds the chance that a
fixed label receives the hidden mass in any one slot.

\subsection{The deterministic bound}

The upper bound follows from Theorem~\ref{thm:relaxed}.
In every call to that theorem in this section we may use a fixed
positive rational tolerance below $\varepsilon$.
For the lower bound fix $c,C$ as in the theorem and put
$b=\lfloor n/2\rfloor$, $h=\lceil4C/c\rceil$.
Suppose first that $b\ge1$ and $n-b\ge h$.
Take $b$ rows uniform on successive intervals
$I_j=[j/b,(j+1)/b]$, $0\le j<b$, and all remaining rows
uniform on $[0,1]$. Form as many disjoint groups of $h$
whole-line rows as possible. There are $\Omega_{c,C}(n)$
groups for large enough $n$.

Fix a group $G$. On a halting transcript put marks at $0,1$
and at all endpoints specified or returned in queries to
individual members of $G$, including the starting point of
an unattainable cut. Ignore aggregate queries and queries outside
$G$. Let $\mathcal J$ be the closed cells between consecutive
distinct marks. Their interiors are disjoint. For each label $y$
let $Y_y$ denote its output region, assigning common endpoints
to just one region, and write $Y=Y_y$ when $y$ is fixed. As
before, $|E|$ denotes length. A deterministic algorithm correct
on every instance must satisfy, simultaneously for all labels,
\begin{equation}\label{eq:saturated}
 \sum_{J\in\mathcal J} \min\{h|Y\cap J|,|J|\}\le C/k .
\end{equation}
Indeed, on each cell one can give the first row as much of
the group density on $Y$ as possible, up to that row's required
total $|J|$ there. Fill any balance from the complement and
split the remaining density equally among the other rows.
This attains the indicated sum. Mixing in an arbitrarily small
amount of the original densities keeps each group row strictly positive,
preserving the private answers and the aggregate pointwise.
A strict violation would thus contradict the upper share bound.
To cover any zero-error algorithm that halts correctly almost
surely on each instance, fix a tape correct on every rational
instance, as in Section~\ref{sec:querylb}. A strict violation would
persist after the rational approximation there, since its
integral error can be made smaller than the excess. Thus on
the fixed uniform instance almost every tape halts and satisfies
\eqref{eq:saturated} for every label. This argument needs no
measurability of the query count until we take expectations.

The following count uses only \eqref{eq:saturated} and the
lower bounds $|Y_y\cap I_j|\ge c/(bk)$, which follow from
the density $b$ on $I_j$. It applies to any disjoint measurable
sets satisfying those inequalities. Suppose $k\ge8C$. Call
a cell short if $|J|<8C/(bk)$ and long otherwise. Call it
saturated for $y$ when $h|Y\cap J|\ge |J|$.
The total $y$-length in nonsaturated cells is at most
$C/(hk)\le c/(4k)$ by~\eqref{eq:saturated} and the choice of $h$.
Saturated cells have total length at most $C/k$ by the same
inequality. Among them those of length at least $8C/(bk)$ number
at most $b/8$. As a cell of length $v$ meets at most $bv+2$
of the partition intervals in positive length, these long
saturated cells together meet at most $bC/k+b/4$ intervals.
At least $b/2$ partition intervals therefore have zero-length
intersection with every long saturated cell, since $C/k\le1/8$.
In each, the lower share bound requires $y$-length at least
$c/(bk)$. Summing over these intervals gives at least $c/(2k)$ and
subtracting the nonsaturated contribution leaves at least
$c/(4k)$ of $y$-length in short saturated cells. Summing over labels and using disjointness, we find that
the short cells cover length at least $c/4$. Their lengths sum
to the measure of their union since endpoints have measure zero. If $R_G$ counts private queries
to $G$, then
\[
 \frac{cbk}{32C}\le |\mathcal J|\le 1+2R_G .
\]
The first bound divides the covered length by the maximum
short-cell length. The second charges at most two marks to
each query. Also $R_G\ge1$, since with no private queries the
sole cell would have length one and would not be short. Thus
$R_G\ge cbk/(96C)$ by $1+2R_G\le3R_G$. Summing over the
disjoint groups gives the required quadratic dependence on $n$.
For bounded $k$ or bounded $n$ the earlier
quadratic and linear lower bounds of Theorem~\ref{thm:tradeoff}
suffice.

\subsection{The randomized upper bound}

For the prescribed error probability $0<\zeta\le1/3$ put
$K=nk+2$, $z=\lceil\log_2(1/\zeta)\rceil$ and
$L=\lceil\log_2 K\rceil+z$. When $L\ge n$ use
Theorem~\ref{thm:relaxed}. Otherwise choose a fixed power of two
$a\in[\varepsilon/2048,\varepsilon/1024]$ and put
\[
 \tau=2^{-40}a^6,\qquad N=2^{60}a^{-6}kL .
\]
There is such a dyadic choice since the two endpoints differ by
a factor of two. As in Section~\ref{sec:randomqueries}, take $N$
marks per row, using the right endpoint for the last mark and
the earlier mark for each interior separator. Set
$B=N\tau/k=2^{20}L$ by substitution and group the $nN$ ordered
marks into $M=\lceil nN/B\rceil$ consecutive blocks of $B$ marks,
with a possibly shorter last block. Giving each block one label
uses at most $M-1\le nk/\tau$ cuts by the ceiling bound.

For a block with $h$ marks of a row and true mass $w$ in that
row, write
\[
 w=u+v,\qquad u=\max(0,h-1)/N,\qquad 0\le v\le2/N .
\]
The $u$ entries are known and have column sums at most $\tau/k$.
The hidden entries $v$ are each at most $\tau/(kL)$, since
$2kL/N=2^{-59}a^6\le\tau$.
Unlike the one-sided guarantee, we now need to account for both
parts of every row. Do not normalize them.

Start with all $k$ labels and all blocks. Recursively split the
labels into children as equally as possible, independently sending
each block to the first child with probability $p$ equal to its
proportion of the labels, and otherwise to the other child.
Use fresh randomness at every instance. At a split with $r\ge2$
current labels put $\rho=a\,2^{-\lfloor(\log_2 r)/4\rfloor}$.
For each part of each row in the instance form classes
$(h_j/2,h_j]$ with
\[
 h_j=\frac{\tau}{kg}2^{-j},\qquad
 g=1\text{ for known entries},\quad
 g=L\text{ for hidden entries},\qquad j\ge0 .
\]
Ignore classes with mass below $\rho r/(16k(j+1)^2)$.
For every retained class let $W$ be its mass in the given part.
A bad event is a first-child contribution differing from $pW$
by more than $\rho W$. The same absolute error applies to the
other child. Only the known events are tested and resampled.
Algorithm~\ref{alg:query-two-sided} summarizes this randomized
branch. The restarts are specified below.

\begin{procedure}{Assigning blocks with two-sided error}
\label{alg:query-two-sided}
\textbf{Input.} The ordered quantile marks and parameters above
for $L<n$, and $k$ labels in a fixed order.
\begin{enumerate}
\item Form the $M$ blocks and compute the unnormalized entries
$u=(h-1)_+/N$ for each row and block. Begin each attempt
at the root with all blocks and labels.
\item At a singleton label set give the label to all current
blocks. Otherwise split the $r$ current labels into the first
$r_1=\lfloor r/2\rfloor$ labels and the remaining
$r_2=\lceil r/2\rceil$. Set $p=r_1/r$.
\item Form the retained known classes with the thresholds above.
With fresh independent randomness send each block to the first
child with probability $p$ and to the second otherwise.
While any known class violates its bound, take the first such
class in lexicographic order of row and scale. Independently
redraw the choices of all its blocks with the same probabilities.
\item Recurse in both children. Allow $2(k-1)nM$ resamplings
over the whole attempt. If this cap or a rejection limit below
would be exceeded, restart with independent randomness on the
same marks, allowing $z+2$ attempts in total. If all attempts
abort, give every block the first label.
\item Return the labels and the interior block separators at
which they change, dropping empty pieces and redundant cuts.
\end{enumerate}
\end{procedure}

\paragraph{Simultaneous control.}
The next estimate holds on any set of at most $nk/\tau+1$
blocks with nonnegative known entries of column sum at most
$\tau/k$ and hidden entries in $[0,\tau/(kL)]$. Take any subset
of current blocks and any positive child sizes $r_1,r_2$ with
sum $r$, using $p=r_1/r$. A retained class of $t$ entries has
\[
 t\ge \frac{\rho r g 2^j}{16\tau(j+1)^2}.
\]
This divides the retention threshold by the maximum entry $h_j$.
Its independent failure probability is at most $2e^{-\rho^2t/2}$
by Hoeffding's inequality, since $W\ge th_j/2$ and each
contribution has range at most $h_j$.
For the known events take $x=\exp(-\rho^2t/8)$ as the weight.
The estimate below places each such weight in $(0,1/2]$.
At one block there are at most $2^{j+1}$ incident known events
at scale $j$, by the column sum bound. With $\xi=r^{1/4}/a$,
\[
 \frac{\rho^2 t}{8}
 \ \ge\ \frac{a^3r^{1/4}g(j+1)}{2048\tau}
 \ \ge\ 2^{29}\xi g(j+1).
\]
The first inequality uses $\rho\ge a r^{-1/4}$ and
$(j+1)^3\le16\cdot 2^j$, and the second substitutes
$\tau=2^{-40}a^6$ and $a\le1$.
Thus the sum of incident weights at one variable is at most
$\sum_{j\ge0}2^{j+1}e^{-2^{29}\xi(j+1)}
 <1/(100\xi^2)\le\rho^2/100$.
For the strict bound, the series is at most
$4e^{-2^{29}\xi}$ by its geometric ratio, and
$400\xi^2e^{-2^{29}\xi}<1$ for $\xi\ge1$. The last inequality uses
$\rho\ge1/\xi$. The sum of $-\ln(1-x)$ is then at most $\rho^2/50$
by $x\le1/2$. The local lemma condition follows since
\[
 2e^{-\rho^2t/2}\le e^{-\rho^2t/3}
 \le x e^{-\rho^2t/50}.
\]
The first bound uses $\rho^2t/8\ge2^{29}$, the second uses
$1/8+1/50<1/3$, and $e^{-\rho^2t/50}$ lower bounds the product
over neighbors by the scope size $t$.

For any valid Moser--Tardos choice of violated known event,
resampling terminates almost surely, and the probability of
terminating with a given retained hidden event violated is at
most $e^{-\rho^2t/4}$ by~\eqref{eq:unseen}, as
$1/3-1/50>1/4$.
The bounds are valid conditional on the previous instances,
since they require no lower bound on a row's mass in an instance.
Any balanced binary splitting tree with each label appearing
once has $k-1$ internal nodes. There are at most
$2kn(nk/\tau+1)$ hidden tests in the recursion since each
nonempty class contains a block.
Since their exponents $\rho^2t/4$ are at least $2^{30}L/a$,
a union bound gives probability below $(\zeta/K)^{10}$ that the
uncapped run terminates with any hidden violation.
Indeed $2kn(nk/\tau+1)\le 4K^2/\tau$, by $nk\le K$ and $\tau\le1$. The logarithm of this last bound is at most
$42\ln 2+2L\ln 2+6\ln(1/a)$ by the definitions of $L,\tau$.
Adding $10\ln(K/\zeta)\le10L\ln 2$ leaves a value below
$2^{30}L/a$ for $L\ge1$ and $0<a\le1$.

\paragraph{Accuracy.}
If no test fails, a child of size $r'$ receives true mass $W'$
from a current row of true mass $W_0$ satisfying
\[
 |W'-(r'/r)W_0|
 \le \rho W_0+\rho r/(4k).
\]
Indeed ignored classes lose less than $\rho r/(8k)$ in each
of the two parts by $\sum_{j\ge0}(j+1)^{-2}<2$. The retained
classes together contribute error at most $\rho W_0$.
As long as $W_0\le2r/k$, we obtain
\[
 \left|\frac{kW'}{r'}-\frac{kW_0}{r}\right|\le9\rho
\]
because $r'/r\ge1/3$ and $3(2+1/4)<9$. Each dyadic size range
occurs at most twice on a descending path. Thus at most eight
sizes contribute to each fixed value $a2^{-j}$ of $\rho$, giving
a sum of at most $8a\sum_{j\ge0}2^{-j}=16a$. The scaled mass starts at one. Since
$144a<\varepsilon$, induction proves the assumed upper bound
and gives the required two-sided interval at every leaf.

\paragraph{Time and confidence.}
Each instance has at most $nM$ retained classes of each type,
since a block enters at most one class of each type per row.
The expected number of resamplings at a split is at most $nM$
under every valid selection rule, because each known event
contributes at most $x/(1-x)\le1$ by the weight bound. Summing
conditionally over $k-1$ internal nodes gives expectation at most
$(k-1)nM$ per uncapped run, uniformly over the marks.

Define the resampling cap $R_{\rm cap}=2(k-1)nM$ and the attempt
limit $A=z+2=\lceil\log_2(4/\zeta)\rceil$, the last equality
following from the integer shift in the logarithm. By Markov's
inequality an independent uncapped run exceeds the cap with
probability at most $1/2$. Thus the chance that all attempts
exceed it is at most $2^{-A}\le\zeta/4$ by the choice of $A$.
The probability of a hidden violation in any of their uncapped
versions is below $\zeta/4$, since
$A\le8/\zeta$ by rounding up and
$(8/\zeta)(\zeta/K)^{10}<\zeta/4$ for $K\ge4$.

For each draw at a node with $r$ labels, draw a uniform binary
integer of width $\lceil\log_2 r\rceil$. Reject integers at least
$r$ and send the block to the first child if the accepted integer
is less than $r_1$. This realizes $p$ and rejects with probability
at most $1/2$ since the range has size less than $2r$.
At most
\[
 D_{\max}=A(k-1)M(R_{\rm cap}+1)
\]
draws can be used, counting one initialization and at most
$R_{\rm cap}$ redraws per block and internal node in each
attempt. Set $\zeta_0=2^{-z}$, so $\zeta_0\le\zeta$ by the
definition of $z$. Allow
$\lceil\log_2(4D_{\max}/\zeta_0)\rceil+1$ trials per draw.
A union bound on the geometric tails gives an extra abort
probability below $\zeta/4$. Coupling to the uncapped runs,
total failure is below $3\zeta/4$. Even the fallback uses
at most $nk/\tau$ cuts, since it assigns one label everywhere.

All queries precede the random choices and are reused on every
restart. The calculated weights $u$ are multiples of $1/N$, so
only polynomially many nonempty scales need be tested and all
known tests use rational data of polynomial bit length. The caps
give worst-case polynomial time and bit consumption in $n,k,z$
for fixed $\varepsilon$. The query count is at most
$nN=O_\varepsilon(nkL)$ in this branch, by the definition of $N$.
With the deterministic branch for $L\ge n$ this gives
$O_\varepsilon(nk\min\{\ln(K/\zeta),n\})$ queries since $L$ is
within a constant factor of $\ln(K/\zeta)$.

\subsection{The randomized lower bound}

We use the permutation experiment of
Section~\ref{sec:randomlower}. The upper share constraint now
allows a single group of random rows for all numbers of labels.
Fix $0<c\le1\le C$ and $D>0$. For $n\ge1$, $k\ge2$ and
$0<\zeta\le1/3$ write
\[
 K=nk+2,\quad L_*=\min\{\ln(K/\zeta),n\},\quad
 \delta=\min\{1/(48C),c/64\},\quad M=\lfloor\delta kL_*\rfloor .
\]
Suppose first that $n$ exceeds a threshold depending only on
$c,C,D$, large enough in particular for $M\ge1$.
Take $b=\lfloor n/2\rfloor$ deterministic rows uniform on
successive intervals of length $1/b$ partitioning the line,
and one group of $h=n-b$ random rows on $M$ slots.
For $k\ge8C$ the slots partition the entire line into $M$ equal
intervals. For $k<8C$ use the first $M$ of the $b$ partition
intervals as the slots, possible since $M\le n/6$ in this case.
In each slot permute its $h$ equal cells among the random rows.
Each random row puts mass $1/M$ uniformly on its cell in each
slot. Thus all rows are nonatomic probabilities, and the
aggregate density is known in advance.

Fix a random tape and a terminating transcript of $R$
revelations in the permutation experiment. Suppose that the output respects the cut budget $Dnk$
and the $[c/k,C/k]$ bounds on the deterministic rows, since
otherwise it already fails. Expose owners of cells containing
an output cut in their open interior, then complete every
slot with more than $\alpha h$ revealed cells, with $\alpha=c/16$.
The total count, including these extra revelations, is at most
$(1+1/\alpha)(R+Dnk)$. The remaining permutations are independent
and uniform on their unexposed parts. Let $p_{Jy}$ be the fraction of unexposed cells in slot $J$
whose open interiors belong to label $y$, taking zero if no cells
remain. By~\eqref{eq:slot-hit} we have
$(1-\alpha)p_{Jy}|J|\le |Y\cap J|$. We also have
\[
 p_{Jy}\le 1-c/3
 \qquad\text{for every slot and label}.
\]
Indeed for $k\ge8C$ a slot meets at most $b/M+2$ deterministic
intervals in positive length, giving
\[
 (1-\alpha)p_{Jy}
 \le \frac{|Y\cap J|}{|J|}
 \le \frac Ck+\frac{2CM}{bk}
 \le \frac14 .
\]
The first inequality is~\eqref{eq:slot-hit}. The second charges
length at most $C/(bk)$ per deterministic interval and divides
by $1/M$. For the third use $b\ge n/3$, $M\le\delta kn$ and
$1/8+6C\delta\le1/4$.
For $k<8C$ each slot is an entire deterministic interval,
on which the other labels receive at least $c/2$ in total,
so $(1-\alpha)p_{Jy}\le1-c/2$. Both cases give the claimed
bound since $1-c/2\le(1-c/16)(1-c/3)$ and $c\le1$.

If $R<\nu nM$ for some sufficiently small constant
$\nu>0$ depending only on $c,C,D$,
there are fewer than $hcM/16$ revelations even after the extra
exposures, since $M/k$ tends to infinity with $n$ uniformly over
$k,\zeta$. At least $h/2$ rows thus have at most $cM/8$
revelations apiece. In each such row at least $k/2$ labels have
revealed mass at most $c/(2k)$ and sum of hit probabilities over
the hidden slots at most $4M/k$, since each condition excludes
at most a quarter of the labels.

For each such row and label consider the event that all hidden
slots of the row miss that label. This implies failure, and
the conditional probability is at least
\[
 \exp(-12M/(ck))\ge(\zeta/K)^{3/16}.
\]
Indeed the negative log of a miss probability in slot $J$ is
at most $p_{Jy}/(1-p_{Jy})\le3p_{Jy}/c$. Sum over slots and use
$M\le(c/64)k\ln(K/\zeta)$.
As in Section~\ref{sec:randomlower}, retain a subfamily with a
common row or a common label of size at least $\max(h,k)/4$.
The indicators of these events have pairwise nonpositive
conditional covariance. Their sum $Z$ has mean
$\mu\ge(\max(h,k)/4)(\zeta/K)^{3/16}$ and variance at most $\mu$.
By Cauchy--Schwarz,
\[
 \Pr(Z>0)\ \ge\ \frac{\mu^2}{\mathbb E Z^2}
 \ \ge\ \frac{\mu}{1+\mu}\ \ge\ 2\zeta .
\]
The first inequality applies Cauchy--Schwarz to
$Z\mathbf1_{\{Z>0\}}$, and the next uses the variance bound.
For the last inequality note that $\mu/\zeta$ tends to infinity
uniformly for $0<\zeta\le1/3$, by $\max(h,k)\ge\sqrt{nk/2}$.
In particular $\mu\ge6\zeta$ suffices in this range.
Thus at least a $2\zeta$ fraction of the permutation inputs
consistent with any such cheap transcript fail the cut or share
guarantee, also after averaging out the extra exposures. This
statement holds for each fixed tape. Averaging first over the finite
input family and then over tapes, failure probability at most
$\zeta$ allows $R<\nu nM$ with probability at most $1/2$.
This argument requires only measurability up to null sets of the
cost and of the success event on each input.

Each leftmost-oracle query is simulated as in
Section~\ref{sec:randomlower} by at most two revelations,
including when the requested cut is unattainable. Pad to exactly
two by repeated or unused queries, ignoring the extra answers.
The simulation preserves the output and halting behavior. With
infinite cost on nontermination, its cost is exactly twice the
original cost and hence measurable up to a null set. Therefore
some permutation input forces at least $\nu nM/4$ expected
ordinary queries. This is $\Omega_{c,C,D}(nkL_*)$, since
rounding down loses at most half of $\delta kL_*$ for large $n$.

For the remaining values of $n$ we use a construction valid for
every $n$. Give the first row $\lfloor k/2\rfloor$ equal slots
and place its mass uniformly on one independently chosen uniform
cell per slot, with equal mass per slot and
$T=\lceil100(D+1)K^4\rceil$ equal cells in each. Make the other
rows uniform on $[0,1]$. As in Section~\ref{sec:randomlower},
two revelations per query suffice even for the aggregate.
On a transcript with fewer than $c\lfloor k/2\rfloor/4$
revelations and at most $Dnk$ cuts, the probability of a cut
inside any selected hidden cell is at most
$\lfloor k/2\rfloor Dnk/T<1/10$ by a union bound and the
choice of $T$. Otherwise at least half the labels must be
served entirely by revealed mass, which is below $c/4$ while
their combined requirement is at least $c/2$. The same averaging
argument gives $\Omega_{c,D}(k)$ expected queries on some input,
independently of $C$. Since $L_*\le n$, for bounded $n$ this
gives the desired lower bound after decreasing its constant by a
factor depending only on $c,C,D$. This completes the proof of
Theorem~\ref{thm:twoqueries}.
\hfill$\square$

\section[Cut budgets near the optimum]{Two-sided shares with arbitrarily little cut slack}
\label{sec:slack}

We can approach the sharp cut budget while keeping an absolute
lower fraction and an upper fraction of order $1/k$. The price
is in the constant in the upper fraction.

\begin{theorem}\label{thm:slack}
Fix $0<\sigma\le1$. For any $n\ge1$ nonatomic probability
measures on $[0,1]$ and $k\ge2$ labels, one can give each
label a share in
\[
 \left[\frac{2^{-66}}{k},\,\frac{2^{95}}{\sigma k}\right]
\]
of every measure using at most $(1+\sigma)n(k-1)$ cuts.
A uniform deterministic algorithm on unary $n,k$ uses
$O(n^2 k)$ single-measure quantile queries. For failure probability
$0<\zeta\le1/3$, a uniform randomized algorithm also given
$z=\lceil\log_2(1/\zeta)\rceil$ in unary uses
$O(nk\min\{n,\log((nk+2)/\zeta)\})$ such queries. Both work in
the pure comparison model against any valid adaptive oracle
whose strategy is fixed independently of the random bits.
The query constants are absolute. Time and fair-bit consumption
are polynomial in the unary input length for fixed $\sigma$.
The time, cut and query bounds hold on every tape.

For fixed $\sigma$ both query orders are optimal, even for
the stronger oracle and measurability conventions of
Theorem~\ref{thm:twoqueries}. The deterministic lower bound
also holds in worst-case expectation for zero-error algorithms
allowing any finite number of cuts. The bounded-error lower
bound holds in worst-case expectation under the stated cut budget.
\end{theorem}
\begin{proof}
For $k=2$ use the deterministic algorithm of Theorem~\ref{thm:main}
or the randomized one of Theorem~\ref{thm:randomqueries} with the
confidence adjustment below. In this case the upper bound exceeds
one, so the one-sided guarantee suffices. In the deterministic
case the binary construction of Section~\ref{sec:transfer}
uses $O(n)$ marks per row, since the tree has height one.
For $k\ge3$ use the consecutive mark cells from
Section~\ref{sec:randomqueries}. In the randomized case put
$L=\lceil\log_2(nk+2)\rceil+\lceil\log_2(1/\zeta)\rceil$.
Take $N=2^{110}nk$ marks per measure in the deterministic case,
and $N=2^{110}kL$ in the randomized case. When $L\ge n$ take
the deterministic version, also for $k=2$.

The key is to continue monitoring a row even after all its labels
are served by ports. We do this first in the scan, then by
adding auxiliary rows in the label recursion. A successful split
gives a lower bound on the mass of each child, so it automatically
gives an upper bound on the mass of its sibling.

\paragraph{Charging extra cuts.}

For $k\ge3$ the following count applies to any $N\ge2^{110}k$.
Fix $B=\lceil2/\sigma\rceil$ in the algorithm. We have
$2/\sigma\le B\le3/\sigma$ by rounding up and $\sigma\le1$.
Index the marks from zero, so the gaps are disjoint half-open
ranges of indices in $[0,nN)$. In each scan with individual
threshold $\tau=2^{-65}/k$ and active aggregate threshold $2/k$,
impose a third threshold $B/k$ on the aggregate
empirical mass of \emph{all} rows, including those already served.
An extra boundary occurs at a nonfinal block of a gap with no
individual trigger and active aggregate strictly below $2/k$.
Each such block consumes at least $B/k$ of the total mass $n$,
so there are at most $nk/B$ extra boundaries per scan before
pairing.
Let $s$ and $q=n-s$ count the served and residual rows respectively.
At the stopping scan, the number of internal boundaries is at most
$q(k-1)+qk/2+nk/B$, so the total number of changes after
pairing and the tree attachments, for any labeling of the
real items, is at most
\[
 n(k-1)+nk/(2B)\le(1+\sigma)n(k-1).
\]
Indeed pairing at most halves the number of internal boundaries
and $qk/2\le q(k-1)$. The tree contributes at most $s(k-1)$
further changes. The inequality uses $B\ge2/\sigma$ and
$k/4\le k-1$. The thresholds hold with overshoots at most $1/N$.
Thus the number of real items is at most $4nk$ (there are
$sk$ ports, at most $sk+1$ gaps and at most
$q(k-1)+nk/(2B)$ paired internal boundaries).
The real items are the port groups with their attachments and
the remaining free gap blocks. On residual rows each item has
individual empirical mass at most $60\tau$ and aggregate at most
$90/k$, as in Section~\ref{sec:randomqueries}. In addition, each item's aggregate empirical mass on
all rows is at most $60B/k$, by pairing and the limit of
fifteen units per item.

\paragraph{Bounding shares from above.}
For $k\ge3$ consider a nonnegative row of total one. Suppose
each internal split gives each child of size $r'$ at least
$(1-\rho)(r'/r)W_i$. The tests of Section~\ref{sec:recurse}
imply this whenever the weight classes cover all positive entries,
as they do below. Then every final share is at most $2^{20}/k$,
without any terminal test. Indeed, by the lower bound for the other child,
a child of size $r'$ gets at most
\[
 \left(\frac{r'}r+\rho\frac{r-r'}r\right)W_i
 \le (1+2\rho)\frac{r'}r W_i .
\]
The first expression subtracts the sibling's lower bound from
$W_i$. The inequality uses $r-r'\le2r'$. The path sum of $\rho$
at internal splits is at most five, so
the inherited mass at a terminal instance is at most
$e^{10}\cdot32/k<2^{20}/k$. This uses $1+2\rho\le e^{2\rho}$,
the telescoping product of child-to-parent size ratios and the
terminal size bound $r<32$. No terminal label can get more.
We use this observation on auxiliary rows with private free
items. Such items participate in the recursion, carry no mass
in other rows and have no physical extent. They introduce no
output cuts.

Let $h_{iu}$ count the marks of row $i$ in real item $u$, and
put $a_{iu}=(h_{iu}-1)_+/N$, $\theta=2^{-63}/k$ and
$\gamma=2^{-71}/B$. Algorithm~\ref{alg:query-slack}
describes the changes to the earlier procedures. The scan uses all
rows for the third threshold regardless of their status, and the
label recursion runs even if there are no residual lower rows.

\begin{procedure}{Adding upper bounds with a small increase in cuts}
\label{alg:query-slack}
\textbf{Input.} The $N$ ordered marks of each of the $n$
measures, $k\ge3$ labels and the parameters above. Use
$N=2^{110}nk$ deterministically and $N=2^{110}kL$ for the
randomized branch, switching to the deterministic branch if $L\ge n$.
\begin{enumerate}
\item Construct ports and real items as in
Algorithm~\ref{alg:query-resample}. End scan blocks also when
the total empirical mass of all rows reaches $B/k$, even with
no active rows. Give individual triggers priority over aggregate
triggers, breaking ties by least index.
\item For each residual row with $\sum_u a_{iu}\ge1/2$, retain
its normalized $a$ entries. Regardless of how many remain,
add an auxiliary row per original row with real entries
$\alpha_{iu}=\gamma(h_{iu}+1)/N$ in the deterministic case and
$\alpha_{iu}=\gamma a_{iu}$ in the randomized case.
\item Give each auxiliary row $2^{63}k$ private free items, each
of mass $(1-\sum_u\alpha_{iu})_+/(2^{63}k)$ in this row and
zero elsewhere. Use the batch threshold
$T=100F\lceil\log_2(nk+2)\rceil$ of Section~\ref{sec:recurse}.
Run the deterministic recursion of Algorithm~\ref{alg:many},
using first domain values if there are no tests, or the randomized
recursion of Algorithm~\ref{alg:query-resample}, with the global
cap and at most $z+2$ independent attempts specified below.
Reuse all marks and items.
\item Delete private items and cut only at label changes between
consecutive real cells, discarding empty pieces. If all attempts
abort, give the whole interval to the first label.
\end{enumerate}
\end{procedure}

\paragraph{Deterministic upper bounds.}
In the deterministic case $N=2^{110}nk$, for each residual row the known lower
entries $(h_{iu}-1)_+/N$ have sum at least $1-4nk/N>1/2$.
Use these entries normalized as in the known-row algorithm.
For every original row also add a row with entries
\[
 \gamma(h_{iu}+1)/N .
\]
Their sum is at most $\gamma(1+4nk/N)<1$ since every row has
$N$ marks. Complete this row to total one with
private free items of mass at most $\theta=2^{-63}/k$.
On a real item these new rows add at most
$\gamma(60B/k+n/N)<\theta$ in aggregate, using
$n/N=2^{-110}/k$ and $60\cdot 2^{-71}<2^{-63}$.
Normalization costs a factor of at most two, so the retained
entries are at most $120\tau=30\theta$, and the combined
aggregate is at most $180/k+\theta\le181/k$. As before even a factor of sixteen is harmless in the
incidence bound of Section~\ref{sec:derand}. There are at most
twice the original number of rows, covered by the factor of
two allowed in its second summand. The deterministic local lemma therefore supplies valid
choices. For every such choice the added rows dominate $\gamma$ times each true share, by contiguity.
The preceding upper estimate therefore gives a true upper bound
of $2^{20}/(\gamma k)$. Each residual row retains at least
$2^{-31}/k$ in true mass, and every port supplies
$\tau-1/N\ge2^{-66}/k$.

\paragraph{Randomized upper bounds.}
For $N=2^{110}kL$ the following analysis holds even without
the restriction $L<n$. The real item count and port guarantee
are unchanged. Use the normalized known or hidden lower row
of Section~\ref{sec:randomqueries} for each residual row.
For every original row write its true item mass as
$a_{iu}+b_{iu}$ with $0\le b_{iu}\le2/N$ by contiguity.
The known auxiliary entries sum to at most $\gamma<1$ per
row, since $a_{iu}\le h_{iu}/N$. Private entries of mass
at most $\theta$ again complete each row to one. On every
real item the auxiliary rows sum to at most
$\gamma\,60B/k<\theta$, and all known recursion rows together
have aggregate at most $181/k$ by the same normalization bound.

For the analysis alone, complete each hidden upper row
$(b_{iu})_u$ to total one by $N$ further private free items
of equal mass in $[0,1/N]$. The missing mass lies in $[0,1]$
because $b_{iu}$ is part of the true mass. Use independent
fair coins for these items only at splits with $r\ge32$.
They affect no real item or known event. Each hidden upper row
has at most $4nk+N$ nonzero entries.

Suppose the resampling terminates, all hidden lower tests pass
at splits and terminal assignments, and all hidden upper tests
pass at splits. A finite cap then suffices to reproduce this run,
and every cap permitting its completion gives the same bounds.
The known part contributes at most $2^{20}/(\gamma k)$ per
label by its scaled auxiliary row, and the hidden part at most
$2^{20}/k$ by its completion. In both versions we may thus use
\[
 \frac{2^{20}}{\gamma k}
 \le \frac{2^{20}}{k}(\gamma^{-1}+1)
 \le \frac{2^{95}}{\sigma k}.
\]
The first inequality adds a nonnegative term, and the second
uses $\gamma^{-1}=2^{71}B$ and $B\le3/\sigma$.
The lower tests give $2^{-31}/k$ per residual row and label
as before. Together with the port bound this gives at least
$2^{-66}/k$ for every row and label.

\paragraph{Confidence.}
Condition on the history up to an instance with $r\ge3$ labels,
$r$ positions per served color and mass at least $2^{-12}r/k$
in each monitored row. This holds until the first failure by
\eqref{eq:weight-invariant}. With $x(A)=(1-1/F)^t$ for a known
event on $t$ items, Section~\ref{sec:derand} and the enlarged
bounds above give incident weight below $1/(100F)$ and sum of
$-\ln(1-x(A))$ at most $2/(100F)$ per variable. Resampling
terminates almost surely by the finite expectation bound.
For hidden lower tests at every node and hidden upper tests at
splits, use whole retained classes as batches. All entries
are at most $4/N$ by normalization or private completion. Thus
the hidden-class calculation of Section~\ref{sec:randomqueries}
gives
\[
 t/F\ge2^{-51}N/k=2^{59}L,\qquad
 \Pr(\text{a specified hidden test fails})\le e^{-63t/F}.
\]
The equality substitutes $N$. For the last inequality use
\eqref{eq:unseen} with at most $3t$ variables, charging
$6t/(100F)$ against the independent exponent $64t/F$.
Put $K=nk+2$. Fewer than $2k$ instances, at most $2n$ hidden
rows, at most $4nk+N$ nonempty classes per row and at most
$k$ tests per class give a total failure bound
\[
 4nk^2(4nk+N)\exp(-63\cdot 2^{59}L)<(\zeta/K)^{10}.
\]
Indeed $K/\zeta\le2^L$, $L\le2^L$ and $N=2^{110}kL$ bound
the prefactor by $2^{114+4L}$. The union bound conditions up
to the first failure and includes nontermination, of probability
zero. It also bounds failure of the actual uncapped algorithm
after averaging over the extra private coins, since any successful
extension certifies its real output.

For two labels the same replacement in
Section~\ref{sec:randomqueries} increases the number of samples. Use prefix
threshold $2000L$ for the unobserved residual only, leaving
the explicit tests at their original lengths so that the atom
list is still polynomial in $n$. With the larger $N=2^{111}L$
the estimation bound is $4n\,2^N\exp(-2\cdot2^{20}N)<(\zeta/K)^{10}$.
The residual analysis now gives error at most
$34n e^{-124.6L}$, below $(\zeta/(nk+2))^{10}$ because
$2^L\ge(nk+2)/\zeta$. The residual mass loss remains at most
$1000/2^{111}$.
Use the capped independent restarts of
Section~\ref{sec:twoqueries}, reusing the marks. For two labels
reuse the complete deterministic localization and learning step,
and draw the sign estimates once. Its error is charged once.
The bound on resampling cost is uniform in those estimates.

For $k\ge3$ each known row has at most
$4nk+2^{63}k$ positive entries. Thus
$8nk^2(4nk+2^{63}k)$ bounds the expected resamplings over
the recursion, by the same event count and $x/(1-x)\le1$.
For $k=2$ use the atom count bound $B_{10}(n)$ in
Section~\ref{sec:query-caps}, which bounds the expectation
uniformly over the estimates. Cap each attempt at twice
the respective bound. Use independent resampling tables in
$A=z+2$ attempts, keeping all queried data fixed. The chance
that all attempts exceed the cap is at most $\zeta/4$.
The combined estimation and hidden failure probability is at
most $(A+1)(\zeta/K)^{10}<\zeta/4$ by $K\ge4$ and
$A\le8/\zeta$. Let $R$ be the chosen cap. For $k\ge3$ use
$D=A(2k+R)(n+nk+4nk+2^{63}nk)$ as an upper bound on the
number of draws. Indeed each attempt initializes fewer than
$2k$ instances and resamples at most $R$ times. At a node
there are at most $n$ shifts, $nk$ position coins and
$4nk+2^{63}nk$ free-item choices. For $k=2$, take
$D=2^{60}nN+2nA(1+R)$ by the sample count and the bound of
$2n$ active blocks in Section~\ref{sec:query-caps}. In either
case use at most $\lceil\log_2(4D)\rceil+z+1$
rejection trials per draw. The geometric tails add less than
$\zeta/4$ failure, returning a constant label if estimation
aborts. This gives the stated error and worst-case polynomial running
time in $n,k,\log(1/\zeta)$ for fixed $\sigma$. Query counts follow from $O(nN)$ calls with
the stated branch choice, independently of $\sigma$.
\end{proof}

\parttitle{Online splitting}
\part{Online splitting}\label{part:online}

\section{The cost of online halving}\label{sec:online}

In the offline problem the algorithm sees the entire necklace and can
coordinate distant cuts. How much does that information save? In the
online model of Alon and Graur~\cite{AG,AGfull}, a cut commits the
algorithm to the owner of the interval just completed. Even two colors,
which admit an exact offline bisection with two cuts, can force the cost
of online halving to grow with the length of the necklace. We first
determine this cost, then study how it depends on the number of recipients.

\paragraph{Information and guarantees.}
Throughout this part $n$ is the number of colors or probability
measures and $k$ is the number of recipients, both at least two.
All online algorithms are deterministic.
A \emph{cell} is one bead or one interval of a given grid on $[0,1]$.
A finite grid $0=t_0<\cdots<t_L=1$ gives cells $[t_j,t_{j+1})$,
with $1$ included in the last. When a cell arrives, the algorithm
learns its contents. After the first cell it may cut
immediately \emph{before} this cell, in which case it must irrevocably
assign the preceding unassigned interval to one recipient. Otherwise it
extends that interval. At the end it assigns the last interval. Since masses
are nonnegative, it can take the longest next interval satisfying a fixed list of mass caps
by testing the very next cell. We call this a maximal interval under
those caps. Any ties in our algorithms are broken in a fixed order.
The number of cuts is one less than the number of nonempty intervals,
even if some consecutive intervals have the same owner. An empty
stream uses no cuts.

For beads the algorithm knows the positive multiplicities $m_i$ and
their maximum $m$. Each recipient must get the floor or ceiling of
$m_i/k$ in each color $i$. This gives exact equality whenever the
multiplicity is divisible by $k$. For every upper bound one can even
prescribe which recipients get the larger counts, subject to the
correct sum for each color. Our lower bounds allow the algorithm itself
to decide this.

For measures each cell gives $n$ nonnegative real masses.
The grid is nonempty and the masses in each measure sum to one.
Let $0<\varepsilon\le1$ be the tolerance. Each pair of recipients must differ by
at most $2\varepsilon/k$ in each measure. The allowed mass in any one
cell under any one measure is at most
\[
 \frac{\varepsilon^2}{100\log_2 n}\quad\text{for halving},\qquad
 \frac{\varepsilon^2}{100k\log_2(nk)}\quad\text{on the general grid}.
\]
These are the two grid assumptions of Alon and Graur
\cite[Section~2]{AGfull}. For two recipients the first allows a coarser
grid. Storing the prefix sums gives access to every interval query
allowed in that model. Every upper bound holds on all finite admissible grids,
without advance knowledge of their length. For a lower bound we
allow the algorithm to know the grid, including its length, and to
use unrestricted computation.

\paragraph{Uniform computation on a prefix.}\label{par:prefix-model}
Let $t$ be the number of cells seen so far. For beads, each decision,
including the final assignment, takes polynomial time and space on
a deterministic multitape Turing machine in the length of the
binary quota table and the revealed prefix. A prescribed table
has one entry per color and recipient.

For measures, two deterministic multitape controllers implement
the cut decision for $t\ge2$ and the final assignment for $t\ge1$.
They receive $n,k,t$ in unary and the previous decisions. An
append-only list of real registers initially holds $\varepsilon$
and the masses of the prefix. The controllers can load rational
constants, perform exact field operations and make $\le$ comparisons,
as in Theorem~\ref{thm:main}. There are absolute positive integers
$C_{\rm ops},d$ such that each decision takes at most
$C_{\rm ops}(n+k+t+1)^d$ steps, counting controller and register
operations. In particular the bound is independent of $1/\varepsilon$
and the unrevealed length. For rational inputs all register values
have bit length polynomial in the encoded input length, with
$\varepsilon$ and cell masses given as binary rationals. Exact
rational simulation therefore gives the same decisions in
polynomial Turing time.

We require the step bounds and well-defined operations on all real
prefixes of the stated dimensions with $0<\varepsilon\le1$.
Accuracy and cut bounds concern admissible streams. To implement
these conventions one may replay the prefix, which multiplies the
work by at most a polynomial in $t$. Check indices and divisors
before use. On a failed check, a negative mass, a processed mass
above one, or a cell that cannot fit in a fresh interval under the
specified caps, use a fixed default decision (extend, or assign to
the first recipient at the end). The proofs below show that these
exceptions never arise on admissible inputs.

\begin{theorem}[Online halving]\label{thm:online-orders}
With two recipients the optimal worst-case cut counts for deterministic
algorithms are given in the last column below. The bounds hold uniformly
in $n$ as $m$ grows or $\varepsilon$ tends to zero. All four upper bounds
are attained in polynomial time.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Input & Upper bound in~\cite[p.~6]{AGfull} & Optimal order\\
\midrule
Two colors & $O(m^{2/3})$ & $\Theta(\sqrt m)$\\
At least three colors & $O(nm^{2/3}(\log n)^{1/3})$ & $\Theta(nm^{2/3})$\\
Two measures & $O(1/\varepsilon^2)$ & $\Theta(1/\varepsilon)$\\
At least three measures & $O(n\log n/\varepsilon^2)$ & $\Theta(n/\varepsilon^2)$\\
\bottomrule
\end{tabular}
\end{center}
The upper bounds hold with absolute constants for every positive
multiplicity vector and every prescribed floor or ceiling quota table
with the correct row sums, or for every $0<\varepsilon\le1$ on the
halving grid, in the uniform model above. For beads the lower bounds
hold for all sufficiently large $m$ even with all multiplicities
equal to $m$ and the choice of ceiling recipients left to the
algorithm. For measures they hold for all sufficiently small
$\varepsilon>0$ on a halving grid of length polynomial in
$1/\varepsilon$ for two measures and in $n/\varepsilon$ otherwise.
In each case an adaptive adversary can force the bound against
every deterministic algorithm. The constants, thresholds and grid
length polynomials are independent of $n$.
\end{theorem}

The four upper bounds answer the questions in
\cite[Section~5.3]{AG} and \cite[Section~6.2]{AGfull}. We include the
lower bounds of \cite[Section~5]{AGfull} because their information
constraints matter in our extensions to several recipients. An adaptive
adversary here specifies one input for each deterministic algorithm.
The lower bounds make no assertion about randomization against an
oblivious adversary.

\subsection{Two coordinates and the unassigned suffix}\label{sec:online-two}

Use signs $+1$ and $-1$ for the two recipients. A common procedure handles
two colors and two measures. Take a finite sequence of cells with two nonnegative
coordinates and known totals $W_1,W_2\ge0$. Either total may vanish,
and the sequence may be empty if both vanish. For $\eta>0$ assume
each cell has combined mass, the sum of its coordinates, at most
$\eta/32$.

Initially and after each nonempty assigned interval, let $R,S$
denote the two remaining amounts and $X,Y$ the signed amounts
already assigned. Use $T$ for the sum of $R,S$
and $H$ for the sum of $X,Y$. When $T$ is positive, define the error $D$ by
\[
 D=X-\frac{R}{T}H=\frac{SX-RY}{T}.
\]
For $T\le0$ set $D=0$ by convention. When $T>0$,
the first expression subtracts the first coordinate of the vector
$(H/T)(R,S)$ from $X$. Expanding the sums $T,H$ gives the second.
The error in the other coordinate is $-D$. In particular, the part
of the signed vector left to control after this subtraction is
one-dimensional, even though the two remaining masses can have
arbitrary proportions.

\begin{procedure}{Halving two quantities}\label{alg:on-projection}
\textbf{Input.} The two totals, the tolerance $\eta$ and arriving cells.
Start with both signed amounts zero. Repeat until all cells are assigned.
\begin{enumerate}
\item If $T-|H|\le\eta/2$,
assign the suffix one sign opposite to $H$ and stop. Either sign works
when $H$ vanishes. Keep this sign across any interruptions.
\item Take the maximal next interval of combined mass at most $\eta/16$.
A prescribed interruption may close it earlier. Denote its two masses
by $a,b$.
\item Assign the sign opposite to the sign of $D(aS-bR)$, choosing
either sign for a zero product. Update the two signed amounts and
subtract $a,b$ from the remaining amounts.
\end{enumerate}
\end{procedure}

\begin{lemma}\label{lem:online-two}
For every such input and every finite set of prescribed interruption
boundaries, let $W=W_1+W_2$ be the combined input mass.
Every execution of Algorithm~\ref{alg:on-projection}, allowing either
choice on zero ties in Steps~1 and~3, leaves absolute signed
discrepancy at most $3\eta/4$ in each coordinate and assigns at most
$32W/\eta+1$ nonempty intervals plus one per interruption.
\end{lemma}

\begin{proof}
We keep $|H|$ at most $T$ and $|D|$ at most $\eta/4$ before the final
step. Initially the signed amounts vanish. An empty input needs no assignment.
If the initial $T$ is zero on a nonempty input, both coordinates
vanish throughout. The first branch then gives zero discrepancy
with at most one interval plus one per interruption. Henceforth the
initial total is positive.
For a regular interval write $l$ for its combined mass, $\sigma$ for
its sign and primes for the quantities after assignment. Then
\[
 T'-|H'|\ge T-|H|-2l>0.
\]
The remaining total falls by $l$ and the signed total changes by
$\sigma l$, giving the first bound by the triangle inequality. The
strict bound uses the failed stopping test and the cap $\eta/16$.
The projected error satisfies
\[
 D'=D+\frac{aS-bR}{T-l}\left(\sigma+\frac HT\right).
\]
Indeed the updated first signed amount is $X+\sigma a$, and the new
first fraction is $(R-a)/(T-l)$. Subtracting the old error and
collecting the coefficients of $\sigma$ and $H/T$ gives the common
numerator $aT-Rl$, which expands to $aS-bR$.

The parenthesis has sign $\sigma$ since the current $|H|$ is strictly
less than $T$. Thus the increment opposes the current error whenever
both are nonzero. Its magnitude is bounded by
\[
 \frac{2lT}{T-l}\le\frac{16l}{7}<\frac{\eta}{4}.
\]
The initial bound uses $lT$ for the absolute numerator and two for the
parenthesis. The failed stopping test and the interval cap make $l$
less than one eighth of $T$, giving the first inequality. Substituting
the interval cap once more gives the strict bound. An opposing increment
cannot increase the absolute error past the larger of the old magnitude
and the increment's magnitude. This also covers a zero old error.

For the final sign $\sigma$, the signed total has magnitude
$|H+\sigma T|=T-|H|\le\eta/2$. The equality uses the sign choice and the
first invariant, and the inequality is the stopping test. The resulting
signed amounts are
\[
 D+\frac{R}{T}(H+\sigma T),\qquad -D+\frac{S}{T}(H+\sigma T).
\]
This decomposition follows from the definition of $D$. Each magnitude
is at most $3\eta/4$ by the second invariant and the final total bound.
A maximal regular interval cannot be the last because $T$ exceeded
$\eta/2$ at its start. It consumes more than $\eta/32$, as adding one
cell of mass at most $\eta/32$ would exceed $\eta/16$. Summing these
masses and counting interruptions proves the lemma.
\end{proof}

For two probability measures and two recipients take
$W_1=W_2=1$ and $\eta=\varepsilon$, with no interruptions and
zero ties resolved in favor of the first recipient.
On the halving grid each cell has mass at most
$\varepsilon^2/100$ in each measure, since $\log_2 2=1$.
Its combined mass is thus at most
$\varepsilon^2/50\le\varepsilon/32$ for $0<\varepsilon\le1$.
Lemma~\ref{lem:online-two} gives discrepancy at most
$3\varepsilon/4$ and at most $64/\varepsilon$ cuts, since the
total mass is two and the last interval requires no cut.
The controller needs only prefix sums and comparisons of rational
expressions in those sums. It can test the sign in Step~3 with
$SX-RY$ in place of $D$ because $T$ is positive there.

\paragraph{Correcting the final counts.}
For two colors and two recipients, let $m_1,m_2$ be the known
positive multiplicities and $m=\max\{m_1,m_2\}$. Prescribe any
two quotas per color $i$, each equal to $\lfloor m_i/2\rfloor$ or
$\lceil m_i/2\rceil$ and together summing to $m_i$.
Let $h$ be the ceiling of $\sqrt m$. Reserve the last
$\min\{h,m_i\}$ occurrences of each color $i$, recognized by counting
arrivals. If $h$ is below 32, assigning singletons suffices because
$m$ is bounded. Otherwise apply Algorithm~\ref{alg:on-projection} to
the unreserved beads with unit masses and tolerance $h$, using the
known unreserved totals. Isolate every reserved bead. This closes any
pending regular interval. If the final sign has already been chosen,
keep it for all remaining unreserved beads across the interruptions.

At the first reserved occurrence of a color, all its unreserved beads
have already been assigned. Their signed difference is final for that
coordinate and thus has magnitude at most $3h/4$ by the lemma, even
if the other coordinate is still being processed. With $h$ reserved
beads of color $i$, each recipient has at most
$(m_i-h+3h/4)/2\le m_i/2$ unreserved beads of this color, since
the discrepancy is smaller than the reserve. This integer count is
at most the floor of half the multiplicity. A smaller reserve means
every bead of that color is reserved. In either case assign the
reserved beads singly to fill the unfilled quotas. The regular
intervals cost $O(m/h)$ cuts, and the at most $2h$ reserved beads
cause at most two extra boundaries each. Both terms are $O(\sqrt m)$
by our choice of $h$. This gives an absolute constant for every
pair of multiplicities. Integer square root by binary search,
arrival counts and the signed comparisons above use polynomial
time in the quota encoding and the revealed prefix.

\subsection{Many colors and the total cost of completing quotas}
\label{sec:online-many}

An individual color may require a large correction. The number of
cuts is governed by the \emph{sum} of these corrections. The next
argument estimates that sum even though different colors need
correction at different times.

\begin{proposition}\label{prop:online-energy}
For two recipients a uniform deterministic online algorithm meets
the prescribed quotas with $O(\sum_i m_i^{2/3})$ cuts. The constant
is absolute. Each decision takes polynomial time and space in
the binary quota table and the revealed prefix.
\end{proposition}

For each color $i$ take $b_i$ to be the ceiling of $m_i^{1/3}$.
We freeze a color as soon as either recipient has fewer than $b_i$
places left in its quota for that color. A bead of a frozen color
is assigned individually. Call all other beads ordinary, and write
$D_i$ for the signed count of ordinary beads of color $i$ assigned
so far. At freezing this count stops changing. In the following rule
$a_i$ denotes the count of color $i$ on the current interval and
$\sigma$ a candidate sign.

\begin{procedure}{Halving by the sum of squared discrepancies}\label{alg:on-energy}
\textbf{Input.} The multiplicities and two quotas per color.
Initialize all signed counts to zero. Repeat until the input ends.
\begin{enumerate}
\item Freeze every color for which either remaining quota is below
its threshold. If the next bead has a frozen color, assign it alone
to a recipient with room in its quota and repeat.
\item Extend an ordinary interval until some count reaches $b_i$,
the next bead is frozen, or the input ends.
\item Choose the sign minimizing $\sum_i(D_i+\sigma a_i)^2/b_i^2$.
Assign the interval and update all signed counts and remaining quotas.
\end{enumerate}
\end{procedure}

\begin{proof}[Proof of Proposition~\ref{prop:online-energy}]
The freezing test and the caps imply that both choices in the last
step of Algorithm~\ref{alg:on-energy} respect the quotas. Averaging the
two choices cancels the cross terms in the squares. The increase in
the sum of squares for the minimizing sign is therefore at most
\[
 \sum_i\frac{a_i^2}{b_i^2}\le\sum_i\frac{a_i}{b_i}.
\]
The inequality holds term by term because the ratios are in the unit
interval. Frozen coordinates keep their last value in the sum. Hence
at termination $\sum_i D_i^2/b_i^2\le\sum_i m_i/b_i$ by summing the
increases over ordinary intervals, which use at most $m_i$ beads of
color $i$.

The remaining quotas at freezing differ by at most $1+|D_i|$, since
the prescribed counts differed by at most one. Their smaller value
is below $b_i$. Thus color $i$ contributes at most $2b_i+1+|D_i|$
singletons. The sum of the error terms satisfies
\[
 \sum_i |D_i|
 \le \left(\sum_i b_i^2\right)^{1/2}
      \left(\sum_i m_i/b_i\right)^{1/2}
 \le 2\sum_i m_i^{2/3}.
\]
The first step applies Cauchy--Schwarz to $b_i$ and $|D_i|/b_i$
and uses the terminal bound. The second uses that $b_i$ lies between
the cube root of $m_i$ and twice that root. The number of intervals
reaching a cap is at most $\sum_i m_i/b_i$, by charging one color
reaching its cap. Every other ordinary interval except the last
precedes a singleton. Counting these intervals and the singletons
proves the bound. The comparisons use sums of rational numbers
with denominators dividing $\prod_i b_i^2$, of polynomial bit length.
\end{proof}

\subsection{Many measures and the cost of a short interval}
\label{sec:online-barrier}

In the measure model a small residual mass can appear in every
remaining cell, so there is no analogue of paying for its beads one
by one. We let the allowed mass of the next interval depend on each
current discrepancy. If some measure forces a cut after very little
mass, its discrepancy is already close to a moving bound. The potential
then decreases steeply enough to pay for the cut.

\begin{proposition}\label{prop:online-barrier}
For $n\ge2$ measures, two recipients and $0<\varepsilon\le1$,
a uniform deterministic online algorithm achieves discrepancy at
most $\varepsilon$ in each measure with at most $Cn/\varepsilon^2$
cuts on every halving grid. The constant $C$ is absolute.
The prefix computation and rational bit bounds of
Section~\ref{sec:online} apply.
\end{proposition}

Let $\ell$ be the floor of $\log_2 n$, let $u$ be $1/(6\ell)$
and take the integer exponent $P$ to be $8\ell$. Define
\[
 h(s)=
 \begin{cases}
  1/s & s\ge u,\\
  u^{-1}\bigl(1+(u-s)/(uP)\bigr)^P & s<u .
 \end{cases}
\]
This positive decreasing function uses a reciprocal down to the
threshold $u$ and a polynomial below it. The values at the junction
agree at $1/u$ and the derivatives agree at $-1/u^2$. The continuation
allows the argument to pass through zero with controlled curvature.

For measure $i$ let $t_i$ be the mass already assigned and $D_i$ the
signed difference between the two shares so far. Define
\[
 s_i^\pm=\tfrac12+\tfrac14t_i\pm D_i/\varepsilon,\qquad
 \Phi=\sum_{i=1}^n\bigl(h(s_i^+)+h(s_i^-)\bigr).
\]
The two arguments measure the distances from the two moving bounds
in units of $\varepsilon$. The potential sums the penalties for both
directions over all measures. Initially $\Phi$ is $4n$ because every
argument is one half. If a discrepancy ever reaches $\varepsilon$ in
magnitude, its smaller argument is at most $-1/4$, since the processed
mass is at most one. But
\[
 h(-1/4)\ge 6\ell(19/16)^{8\ell}>4n.
\]
In the polynomial branch, substituting $u,P$ makes the base at
least $1+3/16$. For the strict inequality, the eighth power of
$19/16$ exceeds three and $n$ is below $2^{\ell+1}$.

At the start of each interval define
\[
 U_i=\max\{u,\min(s_i^+,s_i^-)\},\qquad
 g_i=\varepsilon^2 U_i/10.
\]
The first formula floors the smaller distance at the junction of
the two branches. The second uses this scale for the cap in measure
$i$. The scales range from $u$ to $3/4$ because processed mass is
at most one. A single cell has $i$-mass at most $3g_i/5$, by the grid
bound and the choice of $\ell$.

\begin{procedure}{Halving with caps determined by discrepancies}
\label{alg:on-barrier}
\textbf{Input.} The grid stream and tolerance $\varepsilon$.
Initialize processed masses and signed differences to zero.
\begin{enumerate}
\item Compute all caps $g_i$ at the left endpoint of the pending interval.
Keep them fixed while taking the maximal interval satisfying every cap.
\item Evaluate the new $\Phi$ for both signs, using the newly processed
masses in both evaluations. Assign the sign giving the smaller value.
\item Update all $t_i,D_i$. Repeat if cells remain.
\end{enumerate}
\end{procedure}

\begin{proof}[Proof of Proposition~\ref{prop:online-barrier}]
Let $a_i$ be the mass in measure $i$ of the next interval of
Algorithm~\ref{alg:on-barrier}. To bound the smaller of the two
potentials, compare with a uniform sign $\sigma$. For either argument
$s$ of measure $i$, its increment $d$ satisfies
\[
 d=a_i/4\pm \sigma a_i/\varepsilon,\qquad
 |d|\le(5/4)a_i/\varepsilon\le U_i/8.
\]
The formula updates both terms in the moving distance. The first
inequality uses that $\varepsilon$ is at most one, and the second
substitutes the cap and again uses this tolerance bound. For every
$q$ between $s$ and $s+d$, the larger of $q,u$ is therefore at
least $7U_i/8$.

On each smooth piece,
\[
 0\le \frac{h''(q)}{|h'(q)|}\le\frac{2}{\max(q,u)} .
\]
Indeed, both branches are convex. Differentiating the reciprocal
gives the ratio $2/q$, and differentiating the polynomial gives
$(P-1)/(uP+u-q)$, at most $1/u$ on its branch. Integration of the
logarithmic derivative of $|h'|$ over a distance at most $U_i/8$
thus gives $|h'(q)|\le e^{2/7}|h'(s)|$, since the integrand has
magnitude at most $16/(7U_i)$. These bounds imply
$h''(q)\le 4|h'(s)|/U_i$ by multiplication. The first derivative
is continuous at $u$, so the resulting Taylor bound applies also
to a step across the junction.

The mean of $d$ is $a_i/4$ and its second moment is at most
$17a_i^2/(16\varepsilon^2)$, by cancellation of the random linear
term in the square. We obtain
\[
 \mathbb E[h(s+d)-h(s)]
 \le |h'(s)|\left(-\frac{a_i}{4}
             +\frac{17a_i^2}{8\varepsilon^2 U_i}\right)
 \le -\frac{3}{80}a_i |h'(s)|.
\]
The first bound inserts the two moments in the Taylor estimate,
using the negative first derivative. The second substitutes the
cap for one factor of $a_i$. After summing the bounds, the smaller
potential is at most the average. This keeps $\Phi$ below its
initial value or equal to it, giving the discrepancy guarantee.

Except at the end of the stream, maximality supplies a measure $i$
with $a_i>2g_i/5$, since the next cell accounts for at most three
fifths of the cap. At its smaller argument the derivative magnitude
is at least $U_i^{-2}$, with equality on the reciprocal branch and
the lower bound from monotonicity of the magnitude below the junction.
This term alone guarantees a decrease of at least
$3\varepsilon^2/(2000U_i)$, by substitution of the cap. This is at
least $3\varepsilon^2/2000$ because the scale is below one. The initial
potential and positivity now give the cut count. All comparisons can
be made from prefix sums. The integral exponent $P$ grows only
logarithmically in $n$, giving polynomial bit complexity for rational
inputs.
\end{proof}

\subsection{What the adversary can force at a cut}\label{sec:online-lower}

We give one proof of the halving lower bounds of Alon and Graur
\cite[Sections~5.1 and~5.2]{AGfull}. In both models the first
coordinate can be monitored by holding a second one in reserve.
A third coordinate enables the adversary to make a quadratic
potential grow for either assignment, which accounts for the change
in the exponent.

Use $M$ occurrences per color with mass $q$ equal to $1/M$.
For beads take $M$ to be $m$ and allow absolute signed error $\tau$
equal to $q$. For measures take $\tau$ to be $\varepsilon$ and
choose the least positive integer $M$ for which
\[
 q\le \min\{\varepsilon^3,\ \varepsilon^2/(100\log_2 n)\}.
\]
The first term controls the rounding losses below, while the second
is the required grid cap. The resulting $M$ is polynomial in $n$
and $1/\varepsilon$. For measures each occurrence is one cell with
constant density of its own color and zero mass in all others.
We can take equal-width cells. In these common arguments we also
refer to each measure as a color.

For two colors use one segment. For at least three use
$\lfloor n/3\rfloor$ disjoint consecutive segments on fresh triples,
then append any remaining colors. Each segment has a color $C$ which
is withheld at first. No earlier segment carries any of the new colors.

\paragraph{Testing a discrepancy.}
Consider a cut leaving signed imbalance $x$ in a color $A$ before
the first appearance of $C$. Assume the already revealed occurrence
following the cut is also different from $C$. Preserve this occurrence,
then put all remaining occurrences of $A$ and $C$ in one block,
followed by the other required occurrences.
Figure~\ref{fig:on-test} shows this continuation. Let $\gamma$ denote
the fraction of $C$ in the block, at least one half because all of $C$
is available. For $j\ge1$, choose $C$ in position $j$ precisely when
$\lfloor\gamma j\rfloor>\lfloor\gamma(j-1)\rfloor$, and $A$
otherwise. For any real $\gamma\in[0,1]$ the floor increments
are zero or one. Thus for integers $0\le a\le b$ within the block,
the number of occurrences of $C$ in positions $a+1,\ldots,b$ is
$\lfloor\gamma b\rfloor-\lfloor\gamma a\rfloor$, by telescoping.
This differs from $\gamma(b-a)$ by less than one, since the
difference is the difference of two fractional parts.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.88cm,y=.79cm,font=\small]
  \fill[navy!10] (0,0) rectangle (3.7,1);
  \fill[copper!25] (3.7,0) rectangle (4.4,1);
  \fill[ink!12] (4.4,0) rectangle (10.7,1);
  \draw[navy] (0,0) rectangle (12.6,1);
  \draw[navy] (4.4,0)--(4.4,1) (10.7,0)--(10.7,1);
  \draw[navy,very thick] (3.7,-.15)--(3.7,1.24);
  \node[above] at (3.7,1.24) {cut};
  \node at (1.85,.5) {assigned prefix};
  \node at (4.05,.5) {$A$};
  \foreach \x/\c in {4.75/A,5.45/C,6.15/C,6.85/A,7.55/C,8.25/C,8.95/A,9.65/C,10.35/C}
     \node at (\x,.5) {$\c$};
  \foreach \x in {5.1,5.8,6.5,7.2,7.9,8.6,9.3,10.0}
     \draw[ink!65] (\x,0)--(\x,1);
  \node at (11.65,.5) {rest};
  \draw[-{Stealth[length=1.6mm]},copper] (4.05,-.62)--(4.05,-.07);
  \node[below] at (4.05,-.62) {already visible};
  \draw[decorate,decoration={brace,amplitude=4pt},ink] (4.4,1.11)--(10.7,1.11);
  \node[above] at (7.55,1.35) {proportional continuation};
\end{tikzpicture}
\caption{Testing the imbalance of color $A$. Here the next bead has
already been revealed as $A$. The new block uses three remaining $A$'s
and all six $C$'s. Within this block, even a long interval changes the
count of $A$ minus half the count of $C$ by at most one in magnitude.}
\label{fig:on-test}
\end{figure}

Write $X_A,X_C$ for the signed masses. At the cut the linear form
$\gamma X_A-(1-\gamma)X_C$ has value $\gamma x$, and its final
absolute value is at most $\tau$. The visible occurrence contributes
at most $q$ in magnitude. Within the block the unsigned contribution
of a piece is $q$ times its length times $\gamma$ minus $q$ times
its count of $C$. Its magnitude is at most $q$ by the floor rule,
regardless of the sign assigned. With $r$ cuts strictly inside the
segment, there are at most $r+1$ pieces of the block. Hence
\[
 |x|\le 2\tau+2(r+2)q .
\]
This adds the final error and the possible changes on the visible
occurrence and the block, and divides by $\gamma$, at least one half.
For a threshold $D$ of at least $8\tau$ with $q$ negligible relative
to $D$, exceeding $D$ in magnitude therefore forces $\Omega(D/q)$
interior cuts.

\paragraph{Two colors.}
Choose $D$ to be $\sqrt q$ for beads and $8\varepsilon$ for measures.
Reveal $A$ alone. At each interior cut of this run use the preceding
continuation if the imbalance exceeds $D$ in magnitude. Otherwise the
mass completed between successive such cuts, including the initial
interval, is at most $2D$ by subtracting the signed imbalances.
The part completed by interior cuts has mass at least
$1-(1+\tau)/2$ since one interval can give a single recipient at most
$(1+\tau)/2$ of this color. Thus absent a violation, the algorithm
needs $\Omega(1/D)$ cuts. A violation costs at least this order
since $q$ is at most $D^2$ in both models.

\paragraph{Three colors.}
Use colors $A,B$ in the first $J$ positions, with $J$ the floor
of $M/3$. Take $D$ to be $q^{1/3}$ for beads and $8\varepsilon$ for
measures. These choices give $q\le D^3$ by the grid construction or
the cube root identity. For small enough $D$ each choice also
exceeds or equals $8\tau$.

Let $x,y$ be the signed masses of $A,B$ in completed intervals,
starting at zero even if the first interval crosses the segment's
left endpoint. After each cut use the previous test if either absolute
imbalance exceeds $D$. Otherwise define
\[
 F(x,y)=x^2+y^2+5D(x-y),\qquad
 \gamma=\frac{5D-2y}{10D+2(x-y)} .
\]
The shift in this quadratic makes the two gradient components have
opposite signs throughout the square of radius $D$. The fraction
$\gamma$ makes the vector $(\gamma,1-\gamma)$ orthogonal to that
gradient. Both $5D-2y$ and $5D+2x$ are positive, so this is a valid
mixing fraction.

Until the next cut, use the floor rule for $A,B$ with $A$-fraction
$\gamma$, changing the first occurrence if necessary to respect the
one already announced. This incurs prefix error at most two occurrences
in each coordinate. Restart the rule after each cut. If the portion
newly assigned within this phase has mass $l$, let $p$ be its mass
vector and $e$ its error from $l(\gamma,1-\gamma)$. Each coordinate
of $e$ has magnitude at most $2q$. For either sign $\sigma$ the gain
in $F$ satisfies
\[
 F((x,y)+\sigma p)-F(x,y)
 =\|p\|_2^2+\sigma\nabla F(x,y)\cdot e
 \ge l^2/2-28Dq .
\]
The identity expands the quadratic and cancels the component orthogonal
to the gradient. The inequality uses the sum $l$ of the two entries
of $p$ and bounds each of the two gradient entries by $7D$ in magnitude.

Reveal $A$ at position $J+1$ to obtain the decision after position
$J$. If cuts through position $J$ have completed fewer than half
the positions in the phase, extend by a run of $A$ of length
$\lfloor3M/5\rfloor$, including the visible occurrence. This fits
since the phase used at most one third of the supply. The run alone
exceeds an individual's allowed share for small $\tau$, so an interior
cut is forced. At the first such cut the newly assigned interval
contains at least $J/4$ occurrences of one of the two colors from the
unfinished part of the phase. They all have the same sign. Their mass
exceeds $2D$ for small enough $D$, so the previous imbalance of
magnitude at most $D$ cannot prevent a violation. The next occurrence
is still $A$. The adversary keeps that occurrence and can use the
test, since it has committed to the extension only up to that point.

Otherwise write $r_0$ for the number of positive-length portions
completed through $J$. Their total mass is at least $qJ/2$, hence
at least $1/7$ for large $M$. Summing the gains gives
\[
 12D^2\ge \frac{1}{98r_0}-28r_0Dq .
\]
The upper bound on the last potential uses two squared terms of at
most $D^2$ and a linear term of at most $10D^2$. The lower estimate
uses Cauchy--Schwarz on the portion masses. Multiplying by $r_0$ and
bounding $Dq$ by $D^4$ gives
$12(r_0 D^2)+28(r_0 D^2)^2\ge1/98$ after rearrangement. The left
side vanishes at zero, so we need $\Omega(D^{-2})$ cuts. A violation
costs at least this many since $q$ is at most $D^3$. Summing over
the disjoint segment interiors proves the lower bounds of
Theorem~\ref{thm:online-orders}.
\section{Two colors and any number of recipients}
\label{sec:two-k}

The two-color order extends uniformly to all $k$. The main issue is
to control all $k$ errors simultaneously, even when some recipients
exhaust their quotas much sooner than others.

\begin{theorem}\label{thm:two-k}
For two colors whose maximum multiplicity $m$ is at least two,
the worst-case number of cuts in deterministic online necklace splitting
is
\[
 \Theta\bigl(\min\{m,\sqrt{km}\}\bigr).
\]
The implied constants are absolute, uniformly in $k\ge2$ and $m\ge2$.
The polynomial-time upper bound holds for every pair of positive
multiplicities of maximum $m$ and every prescribed floor or ceiling
quota table with the required sums. The lower bound holds for some
such pair even if the algorithm chooses who receives the extra beads.
\end{theorem}

\subsection{Comparing the remaining quotas in pairs}
\label{sec:online-pairwise}

The two-recipient projection controlled the error in a single
ratio. With $k$ recipients we can no longer fix a preferred direction
for all the errors at once. Instead, compare the composition wanted
by each \emph{pair} of recipients. When an interval arrives, we can
choose one recipient whose updated composition stays compatible with
all the others. The comparison must be less restrictive for recipients
with little capacity left.

\begin{proposition}\label{prop:online-pairwise}
For two colors, a deterministic polynomial-time online algorithm meets
prescribed floor and ceiling quotas using $O(\min\{m,\sqrt{km}\})$ cuts.
\end{proposition}

\begin{proof}
When there are more recipients than the largest multiplicity, use
singletons. Otherwise take $h$ to be the ceiling of $\sqrt{m/k}$.
Our aim is to assign intervals of $h$ beads until at most $O(kh)$
beads of one color remain. The two contributions to the cost,
$m/h$ for the long intervals and $kh$ for exceptions, then have the
same order. Write $Q_{jA},Q_{jB}$ for the prescribed
quotas of recipient $j$ for the two colors $A,B$. Once the number
of beads still unassigned of either color is at most $6kh$, finish
as follows. Isolate all remaining beads of this less frequent color
and assign them individually to fill their remaining quotas. Assign
beads of the other color in order of recipient, moving to the next
recipient after a quota is filled. This uses at most $12kh+k$ cuts.
It remains to reach this stage without exceeding any quota.

Initially suppose both multiplicities exceed $6kh$. For each recipient
$j$ reserve $h$ beads of each color and an additional
$\rho_j\in\{0,\ldots,h-1\}$ beads of color $A$ to make the total
unreserved quota a multiple of $h$. These are margins in the quotas.
They do not refer to specific occurrences. Set
\[
 p_{jA}=Q_{jA}-h-\rho_j,\qquad p_{jB}=Q_{jB}-h,
 \qquad q_j=p_{jA}+p_{jB}.
\]
These targets subtract the two margins and record the total unreserved
capacity. Initially they are positive, since every quota is at least
$6h$ and each margin is less than $2h$. Subtract the assigned amounts from
the corresponding targets. Targets may become negative while the
actual remaining quotas stay nonnegative. Retire a recipient once the
total target $q_j$ reaches zero. For an active recipient write $r_j$
for the ratio $p_{jA}/q_j$. For a full interval with $A$-fraction $p$
let $z_j$ denote $p_{jA}-p q_j$. Assigning this interval to $j$
leaves $z_j$ unchanged relative to this fixed $p$, since the first
target drops by $ph$ and the total drops by $h$.

\begin{procedure}{Assigning intervals of two colors}\label{alg:on-pairwise}
\textbf{Input.} Remaining counts and quotas, the size $h$ and initial
targets as above. Repeat while both counts exceed $6kh$.
\begin{enumerate}
\item Take the next $h$ beads and compute $p$, the active ratios
$r_j$ and the errors $z_j$.
\item If $p$ is below all active ratios, choose a recipient with
minimum ratio. If it is above all active ratios, choose a maximum.
Otherwise minimize $|z_j|$ among active recipients.
\item Assign the interval, update the targets and quotas, and retire the
chosen recipient if its total target vanishes.
\end{enumerate}
Finish by isolating the less frequent color as described above.
\end{procedure}

\noindent
In Algorithm~\ref{alg:on-pairwise}, each active total remains a positive
multiple of $h$ by the initial margins and the interval length.
Our invariant for distinct active recipients is
\begin{equation}\label{eq:online-pair}
 \frac{q_i q_j}{q_i+q_j}|r_i-r_j|\le h
 \quad\text{for all distinct active }i,j.
\end{equation}
This bounds the difference in desired proportions weighted by the
two remaining capacities. Initially the $A$-targets differ by at most
$h$ since the original quotas differ by at most one and the additional
margins by at most $h-1$. The $B$-targets differ by at most one.
In detail,
\[
 |p_{iA}q_j-p_{jA}q_i|
 =|(p_{iA}-p_{jA})p_{jB}-(p_{iB}-p_{jB})p_{jA}|
 \le hq_j.
\]
The identity expands the total targets and cancels the common
products. The inequality uses the bounds on the two differences
and positivity of the initial targets. Division by $q_i+q_j$ proves
the initial invariant. On retirement the two targets sum to zero,
and we also require each to have magnitude at most $h$.

\paragraph{Why the margins suffice.}
At the start and after every full interval of $h$ beads, at least
$5kh$ beads of each color remain. From these quantities subtract the
initial margins, at most $2kh$ per color, and the residual targets
of retired recipients, at most $kh$ in absolute value. Thus the sums
$P_A,P_B$ of active targets are each at least $kh$ whenever the
retirement bound holds. In particular, at least one recipient is active.
Let $T$ be the sum of $P_A,P_B$, equivalently the sum of the active
total targets. Summing
\eqref{eq:online-pair} after multiplying by $q_i+q_j$ gives
\[
 |p_{jA}T-q_jP_A|\le h\bigl(T+(k-2)q_j\bigr).
\]
Indeed, summing the cross products and applying the triangle inequality
gives the left side as a lower bound on their total absolute value.
The sum of $q_i+q_j$ over all active $i$ other than $j$ is at most
$T+(k-2)q_j$, giving the right side. Transposition and the lower
bound $kh$ on $P_A$ now give $p_{jA}\ge-h$ because $T$ is positive
and the coefficient of $q_j$ in the lower estimate is nonnegative.
The same holds for $B$ since the cross products differ only in sign.
Adding back the margins shows that every remaining quota is nonnegative.
The weighted average of the ratios, with weights $q_i/T$, is $P_A/T$
and lies in the unit interval since both aggregate targets are positive.
Individual ratios may lie outside this range.

\paragraph{Why the selected recipient works.}
When $p$ lies among the ratios, coincidence with a ratio gives zero
error for that recipient. Otherwise choose active recipients $i,j$
whose ratios straddle $p$ in increasing order. Then
\[
 \frac{q_j|z_i|+q_i|z_j|}{q_i+q_j}
 =\frac{q_iq_j}{q_i+q_j}(r_j-r_i)\le h.
\]
Expanding the two absolute values with their respective signs
cancels $p$, and the invariant gives the inequality. Thus at least one
candidate has error of magnitude at most $h$. The minimizing choice
does too. If $p$ is below all ratios, the smallest ratio exceeds $p$
by at most one, since the smallest ratio is at most the weighted
average and $p$ is nonnegative. Interchanging $A$ and $B$ treats $p$
above all ratios.

Rename the chosen recipient $j$. On its last full interval the
remaining $A$-target becomes $z_j$. This has magnitude at most $h$
in the interior case by the preceding average. In the exterior cases
the old total target is $h$ and the ratio differs from $p$ by at
most one, giving the same retirement bound. Otherwise let $q'_j$
be the new positive total target $q_j-h$. For any other active
recipient $a$, let $d'$ be the new signed expression inside the
absolute value of~\eqref{eq:online-pair}, using the difference
of the new ratio for $j$ and the ratio for $a$. Then
\[
 d'=\frac{q_a z_j-q'_j z_a}{q_a+q'_j}.
\]
This replaces each first target by its deviation from the fraction
$p$, which cancels in the cross product. The result is a convex
combination of $z_j$ and $-z_a$, with more weight on $z_j$ than
before. When $|z_j|$ is at most $h$, the new expression lies between
the old one and $z_j$, proving the invariant. If $p$ is below all
ratios, the old expression is nonpositive by the minimum-ratio rule
and $z_j$ is positive. Thus $d'$ is at least $-h$. Also
\[
 d'\le \frac{h q_a(r_j-p)}{q_a+q'_j}\le h.
\]
The first inequality replaces $r_a$ by the smaller $r_j$ in the
subtracted term. The second uses the upper bound one on $r_j-p$.
Swapping the two colors reverses the signed expression and treats
the other exterior case. This proves both invariants by induction,
so every full assignment is feasible.

At most $2m/h$ full intervals precede the final stage. The total
cut count is $O(\sqrt{km})$ since both $m/h$ and $kh$ have this
order. All decisions use only
the completed interval and integer counts, with ratio comparisons by
cross multiplication.
\end{proof}
\subsection{A matching lower bound uniform in the number of recipients}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:two-k}]
Take $m$ beads of each of two colors, $A$ and $B$.
For more recipients than beads of either color, a run of $m$ beads
needs $m-1$ internal cuts because no recipient can take two of them.
Suppose now $k$ is at most $m$. If the number of cuts is $r$, then $r\ge k-1$
since every recipient needs at least one bead of $A$.

Reveal $A$ alone. At a cut after $t$ beads strictly inside this run,
let $x_j(t)$ be the count assigned to recipient $j$ minus $t/k$.
If the vector $x(t)$ has $\ell_1$ norm above $\sqrt{km}$, preserve the
visible next bead $A$, then place the rest of $A$ and all $B$'s
in one block with $B$-fraction $p$. This fraction is at least one
half, since no $B$ has yet appeared. Use the floor rule of
Section~\ref{sec:online-lower} so that each subinterval's $B$-count
differs from $p$ times its length by at most one.

Write $e_j$ for the $j$th unit vector and $\mathbf{1}$ for the vector
of ones.
For each color $i$ let $x^i$ be its vector of assigned counts centered
by subtracting its assigned total divided by $k$ in every coordinate.
At the triggering cut the vector $p x^A-(1-p)x^B$ is $p x(t)$,
and its final $\ell_1$ norm is at most $k$ by fairness.
The promised bead changes this vector by norm at most two.
Each assigned interval restricted to the block changes it by a scalar
of magnitude at most one times $e_j-\mathbf{1}/k$ for its recipient
$j$. Indeed the scalar is $p$ times its length minus its count of $B$.
There are at most $r+1$ such pieces. Thus
\[
 \tfrac12\sqrt{km}< k+2+2(r+1).
\]
Indeed, the left side is strictly smaller than the triggering
norm times $p$. The right side adds the final error and the cost
of the promised bead and each piece, since $e_j-\mathbf{1}/k$
has norm less than two. The bound of at least $k-1$ cuts already
proved lets us absorb $k$ into $O(r)$. This gives the claimed lower
bound in this case.

Otherwise the full initial run of $m$ beads of $A$ is revealed.
Interpolate each $x_j(t)$ linearly on the assigned intervals restricted
to this run. Its final value has magnitude at most one by fairness.
The norm stays at most $\sqrt{km}$ throughout, by convexity on each
linear piece and because $k$ is at most $m$.
For recipient $j$ let $r_j$ count the pieces of the run assigned
to that recipient. Off these pieces $x_j$ has slope $-1/k$ on at most
$r_j+1$ gaps of total length at least
$m-\lceil m/k\rceil\ge m/3$, using at least two recipients and
at least two beads. On a gap of length $l$ the integral
of its absolute value is at least $l^2/(4k)$, minimized when its zero
is at the midpoint. Cauchy--Schwarz first over gaps, then over
recipients, yields
\[
 m\sqrt{km}\ \ge\ \int_0^m\|x(t)\|_1\,dt
 \ \ge\ \sum_{j=1}^k\frac{m^2}{36k(r_j+1)}
 \ \ge\ \frac{m^2 k}{36(r+1+k)} .
\]
The first bound integrates the uniform norm estimate. The second
sums the squared-length bounds using Cauchy--Schwarz on each
recipient's gaps. The third applies Cauchy--Schwarz to the reciprocals
of $r_j+1$, since the $r_j$ sum to at most $r+1$. Rearranging gives
a lower bound of order $\sqrt{km}$ on $r+1+k$, and hence on $r$
because there are already at least $k-1$ cuts.
\end{proof}

\section{Many colors and many recipients}
\label{sec:on-many-beads}
We give two extensions of the freezing rule of
Algorithm~\ref{alg:on-energy}. The first adapts to the individual
multiplicities. The second removes the dependence on $\log k$ in the
worst case by varying the interval length.

\subsection{Taking the individual multiplicities into account}
\label{sec:online-k}

\begin{proposition}\label{prop:online-k}
Let $L$ be the ceiling of $\log_2 k$.
There is a deterministic polynomial-time online algorithm meeting
prescribed floor and ceiling quotas for every color with
\[
 O\!\left(\sum_i\min\{m_i,\ (kL)^{1/3}m_i^{2/3}\}\right)
\]
cuts. For each color the $k$ prescribed quotas must sum to its multiplicity.
\end{proposition}
\begin{proof}
Immediately freeze any color of multiplicity below $kL$, assigning
its beads singly. For every other color take $b_i$ to be the floor
of $(m_i/(kL))^{1/3}$, which is at least one.
Use the same interval and freezing rules as in
Proposition~\ref{prop:online-energy}, now freezing when any of the $k$
remaining quotas drops below $b_i$. All recipients are eligible for
an ordinary interval when it starts.

Restrict the sums over colors to those with multiplicity at least $kL$.
For such a color write $z_i$ for $1+1/b_i^2$.
Let $A_{ij}$ denote the number of ordinary beads of color $i$ assigned
to recipient $j$. For each past ordinary interval $I$, let $a_i(I)$
count its beads of color $i$. Use the rational scores
\[
 M_{ij}=\frac{z_i^{A_{ij}}}
 {\displaystyle\prod_I\left(1+\frac{z_i^{a_i(I)}-1}{k}\right)},
 \qquad S_i=\sum_{j=1}^k M_{ij}.
\]
Each numerator records a recipient's count exponentially. Its
denominator is the product of the expected multipliers under a uniform
assignment of each interval, with its actual counts fixed. The sum
$S_i$ combines these normalized scores over all recipients.
The scores of a frozen color stay fixed. For each new ordinary interval,
choose a recipient minimizing the new $\sum_i b_i^2 S_i$.
Under a uniform choice the expected multiplier of each numerator
equals the new denominator factor. Therefore
$\sum_i b_i^2 S_i\le k\sum_i b_i^2$ throughout, since the minimizing
choice does at least as well as the average and initially each score
is one.

At freezing let $R_i$ be the number of beads remaining in color $i$.
Some $j$ then has $A_{ij}\ge m_i/k-1-b_i$, since fewer than $b_i$
places remain in its quota. Write $\lambda_i$ for $\ln z_i$. It lies
between $1/(2b_i^2)$ and $1/b_i^2$ by integrating $1/(1+x)$ from zero
to $1/b_i^2$. For an interval with $a$ ordinary beads of this color,
$\lambda_i a$ lies in the unit interval because $a$ is at most $b_i$.
Thus
\[
 \ln\left(1+\frac{z_i^a-1}{k}\right)
 \le \frac{\lambda_i a+\lambda_i^2 a^2}{k}.
\]
This first bounds the logarithm by its argument minus one and then
uses $e^y\le1+y+y^2$ on the unit interval, by summing the exponential
series from its quadratic term. The interval counts sum to $m_i-R_i$,
and their squared sum is at most $b_i m_i$ by the cap. Hence
\[
 \ln S_i\ge\ln M_{ij}\ge
 \lambda_i(R_i/k-1-b_i)-\lambda_i^2 b_i m_i/k.
\]
The first inequality keeps just one score. The second uses the
lower bound on the assigned count and subtracts the denominator
estimate summed over the intervals. It follows that
\[
 R_i\le k(1+b_i)+m_i/b_i+2k b_i^2\ln(1+S_i).
\]
Here we multiply by $k/\lambda_i$, replace the logarithm by the
larger nonnegative one and apply both bounds on $\lambda_i$. Now
$\sum_i b_i^2\ln(1+S_i)\le\ln(1+k)\sum_i b_i^2$ by concavity of the
logarithm and the weighted score bound. By the floor defining $b_i$,
$kL b_i^3$ is at most $m_i$ and $b_i$ is at least half the unrounded
cube root. Thus both the sum of the first terms in the estimate for
$R_i$ and the weighted logarithmic contribution are $O(\sum_i m_i/b_i)$.
Counting singleton boundaries and ordinary intervals reaching a cap
as before proves the stated bound.

All scores involve only a polynomial number of rational factors with
exponents at most the number of beads. For $k$ larger than the number
of beads every color can be treated singly, with the quota lists read
in their input representation. Otherwise direct comparison over
all recipients is polynomial.
\end{proof}
\subsection{Removing the logarithm for arbitrarily many recipients}
\label{sec:online-k-sharp}

\begin{theorem}\label{thm:online-k-sharp}
For $n$ colors of maximum multiplicity $m$ and $k$ recipients, there is
a deterministic online algorithm using
\[
 O\!\left(n\min\{m,\, k^{1/3}m^{2/3}\}\right)
\]
cuts. For each color $i$, it meets any prescribed list of $k$ floor
or ceiling quotas for $m_i/k$ that sum to $m_i$. The algorithm runs
in polynomial time.
\end{theorem}

The preceding proof allows a common interval cap for each color,
even if an individual recipient is close to exhausting its quota.
Here we use the reciprocal of the distance to a bound on that
recipient's discrepancy. The same potential will both limit the
number of remaining beads at freezing and control the number of
intervals needed before freezing.

\begin{proof}
Take $b$ to be the ceiling of $(m/k)^{1/3}$ and take $c$ to be
$1/64$. If there are more recipients than the largest multiplicity
or $b$ is below $4096$, individual assignment suffices. In the
first case the minimum in the theorem is $m$, and in the second
case the ratio of $m$ to the minimum is at most $4096$. Below we
work in the complementary range.

At the start and after each assignment, freeze every color for which
any remaining quota is below $b$. Each subsequent bead of such a
color gets its own interval and goes to any recipient with positive
remaining quota. For every color $i$, let $A_{ij}$ count beads assigned
to recipient $j$ before freezing. Write $t_i$ for their sum over
recipients. The counts stop changing upon freezing. Maintain
\[
 s_{ij}=1+\frac{t_i}{kb^3}-\frac{A_{ij}-t_i/k}{b^2}>0,\qquad
 \Phi=\sum_{i,j}\frac{b^2}{s_{ij}}.
\]
The argument $s_{ij}$ is the difference between a growing bound and
the scaled excess over the current average. Positivity of every
argument is our invariant, and $\Phi$ sums the reciprocal penalties.
The initial potential is $nkb^2$ since every argument starts at one.
For each color the average argument lies between one and two, since
the excesses sum to zero and $t_i$ is at most $m$, itself at most
$kb^3$ by the ceiling choice. At freezing some recipient has
$A_{ij}\ge m_i/k-1-b$ because fewer than $b$ places remain in its
quota. Positivity of the argument gives $A_{ij}<t_i/k+2b^2$ by the
upper bound on the average. Combining these two bounds leaves at most
$k(1+b+2b^2)$ beads of this color after freezing.

For each unfrozen color $i$ define the weight
\[
 v_i=\frac1k\sum_j s_{ij}^{-2}\ge \frac14.
\]
This is the average sensitivity of the reciprocal to a change of
argument. The lower bound is Jensen's inequality applied to the
inverse square, using the upper bound two on the mean argument.
For candidate counts $a_i$ let $T$ denote $\sum_i a_i v_i$.

\begin{procedure}{Deciding the next interval by its total weight}\label{alg:on-reciprocal}
\textbf{Input.} The current quotas and accumulated counts.
Repeat the following steps until no bead remains.
\begin{enumerate}
\item Freeze colors with any remaining quota below $b$. If the next bead has a
frozen color, assign it alone to an eligible recipient, update its
quota and repeat.
\item Otherwise compute the weights. If the first bead has color $i$
of weight at least $cb/8$, assign this bead alone to a recipient
maximizing $s_{ij}$.
\item In all other cases take the maximal interval of unfrozen beads
of weight at most $cb$, using these same weights throughout.
Assign it to minimize the new potential, giving infinite cost to
any nonpositive argument.
\item Update the appropriate counts and quotas.
\end{enumerate}
\end{procedure}

Every color count in a capped interval is at most $4cb$ by the
weight lower bound. This fits all quotas by the choice of $c$.
We next verify that Algorithm~\ref{alg:on-reciprocal} always has a
finite choice and pays for its cuts.

\paragraph{Decrease for a capped interval.}
For each $i$ write $w_i$ for $a_i/b^2$ and $\delta_i$ for
$(1+1/b)w_i/k$. On increasing the processed count, each argument
of color $i$ first increases by $\delta_i$. Assigning the interval
then subtracts $w_i$ from the chosen recipient's argument. For a
current argument $s$ of color $i$ and recipient $j$, let $L_{ij}$
be the decrease from the first operation and $L$ its sum over all
pairs. Then
\[
 L_{ij}=\frac{b^2\delta_i}{s(s+\delta_i)},
 \qquad L=\sum_{i,j}L_{ij}\le 2T.
\]
Subtracting the new reciprocal from the old gives the first formula.
Summing defines $L$, and replacing $s+\delta_i$ by $s$ and $1+1/b$
by two gives its upper bound. For each color present, $s^{-2}$
is at most $k v_i$, which in turn is at most $kcb/a_i$ by the cap.
Consequently
\[
 \frac{\delta_i}{s}\le
 \frac{2\sqrt{a_i c}}{\sqrt{k}\,b^{3/2}}
 \le \frac{4c}{\sqrt{k}\,b}<1.
\]
The first inequality substitutes this inverse-square bound and
uses at most two for $1+1/b$. The second uses the count bound
$4cb$, and the last uses the choice of $c$ and positivity of $b,k$.
For an absent color the shift is zero. Replacing $s+\delta_i$
by $2s$ in the denominator now gives $L\ge T/2$, since $1+1/b$ is
at least one.

For candidate $j$ the second operation must leave each argument
positive. If $s+\delta_i$ exceeds $w_i$, the cost for color $i$ is
\[
 C_{ij}=\frac{b^2w_i}{(s+\delta_i)(s+\delta_i-w_i)}
\]
by subtracting its two reciprocal penalties. Otherwise declare
the cost infinite. The crucial step is to compare costs only up to
the \emph{total} decrease $L$. We claim
\[
 \min\{C_{ij},L\}\le
 \left(1-\frac1{2b+1}\right)kL_{ij}.
\]
To verify this, ignore absent colors because both sides vanish.
If $s$ is at least $2(b+1)w_i$, then
\[
 \frac{C_{ij}}{kL_{ij}}=
 \frac{s}{(1+1/b)(s+\delta_i-w_i)}
 \le\frac{1}{(1+1/b)(1-1/(2(b+1)))}=
 1-\frac1{2b+1}.
\]
The first equality divides the two reciprocal differences. The
inequality drops $\delta_i$ and uses the assumed bound on $w_i/s$.
The last equality cancels $b+1$ in the denominator. Otherwise
$s$ is less than $4bw_i$ and $s+\delta_i$ is at most $5bw_i$,
since the shift is at most $w_i$. In this case
\[
 kL_{ij}\ge\frac{b^2}{20a_i}
 \ge\frac{b}{80c}> 4cb\ge2L.
\]
The first inequality substitutes both denominator bounds and
$w_i=a_i/b^2$ from the scaling of the counts. The next uses the cap
on $a_i$. The strict inequality follows from $c$ being $1/64$, and
the last uses the upper bound on $L$ and the cap on $T$. This proves
the claim even for infinite costs.

Averaging the claim over $j$ and summing over $i$ gives a recipient
whose total truncated cost is at most $(1-1/(2b+1))L$. This is
strictly below $L$ since an interval of positive length has positive
weight. A single truncated summand would alone cost $L$. Hence this
recipient has the very same true cost. In particular, the minimizing
choice preserves positivity and decreases $\Phi$ by at least
$L/(2b+1)\ge T/(6b)$ by the lower estimate on $L$ and the fact that
$2b+1$ is at most $3b$.

\paragraph{A single unfrozen bead.}
If the next bead has weight at least $cb/8$, take the first operation
with unit count in its color $i$. When every argument of $i$ is at
least $\delta_i$, its decrease is at least $v_i/2$ by the reciprocal
calculation above. This is at least $cb/16$ by the weight test, hence
at least four by the lower bound on $b$. Otherwise an argument below
$\delta_i$ alone contributes a decrease greater than
$b^2/(2\delta_i)\ge kb^4/4$ by the upper estimate $2/(kb^2)$ on the
unit shift. A maximum argument is at least one by the mean bound.
Thus the second operation costs at most $1/(1-1/b^2)$, at most
$4/3$ since $b$ exceeds two. The net decrease is at least one and
all arguments stay positive.

\paragraph{Counting intervals.}
An interval using at least half the weight cap pays at least $c/12$
of potential by the decrease just proved. Any lighter maximal interval
except the last precedes a frozen bead or a bead whose weight at the
start exceeded $cb/2$. In the latter case every updated argument
is at most twice the old one since the shift was bounded by the
argument. Therefore the next bead retains at least one quarter of
its old weight if unfrozen. It is assigned alone whether it freezes
or passes the singleton weight test. This charges each short interval
to a distinct singleton. The initial potential $nkb^2$ and the
$O(nkb^2)$ frozen beads now give $O(nkb^2)$ intervals. Substituting
$b$ gives the claimed order because the ceiling increases the cube
root by at most a factor two in our range.

The arguments can be recomputed directly from integer counts. All
scores are sums of polynomially many rationals of polynomial bit
length, so comparison takes polynomial time. If $k$ exceeds $m$,
singletons can be assigned directly from the quota lists.
\end{proof}

\section{Two measures and any number of recipients}\label{sec:two-measures-k}

For two measures the projected error in Section~\ref{sec:online-two}
has a useful extension. Plan a remaining share of the combined mass
for each recipient and predict its composition using the current
ratio of the remaining measures. Each new interval changes the
prediction errors in opposite directions for the two measures.
Thus we still have one error per recipient. The difficulty is that
recipients eventually fill their quotas and cease to be available.
We give an allocation rule that allows recipients to leave, then
show how to adjust the remaining shares at each departure.

Here we use the general grid, so each mass in a single cell is at
most $\varepsilon^2/(100k\log_2(2k))$. For two recipients the same
conclusion holds under the coarser grid assumption by
Theorem~\ref{thm:online-orders}.

\begin{theorem}\label{thm:two-measures-k}
For two probability measures, $k\ge2$ recipients and
$0<\varepsilon\le1$, a uniform deterministic online algorithm on
the general grid achieves pairwise discrepancy at most
$2\varepsilon/k$ in each measure with $O(k/\varepsilon)$ cuts.
It satisfies the prefix time and bit bounds of Section~\ref{sec:online}
without knowing the grid length.

There are absolute positive constants $c_L,C_L$ and an absolute
integer $D_L\ge1$ such that for $0<\varepsilon\le1/4$ one can
fix a grid of length at most $C_L(k/\varepsilon)^{D_L}$ on which
every correct deterministic algorithm makes at least
$c_L k/\varepsilon$ cuts on some input. This holds even with
advance knowledge of the grid and unrestricted computation.
\end{theorem}

\subsection{Balancing signed updates as recipients leave}

We first isolate the numerical rule. Consider a time interval starting
with $N_0$ active coordinates among $k$, all entries zero.
After each update some coordinates may leave the active set, keeping
their entries unchanged thereafter. For an update let $N$ be the
current number of active coordinates. We are given a probability
vector $p$ supported on them with maximum entry at most $\rho$, and
a real number $z$ with $|z|\le1$. The cap $\rho$ is fixed between
$1/k$ and one. Choose one active index $j$ and update the vector $d$
by
\[
 d'=d+z(p-e_j)
\]
where $e_j$ is the $j$th unit vector. We stop this process as soon as
$N<7N_0/8$, or earlier if desired.

\begin{lemma}\label{lem:signed-cups}
Suppose $s\ge0$ is an integer with $k\rho\le2^{s+1}$.
For positive $z$ choose a largest active entry of $d+zp$ and for
negative $z$ a smallest one. If $z=0$ any choice works. This rule keeps
$|d_i|\le9(s+2)$ for every coordinate.
\end{lemma}

\begin{proof}
Put $C=8(s+2)$ and
\[
 f_r=C+\sum_{a=r+1}^k\min\{\rho,1/a\}\qquad(1\le r\le k).
\]
We have $f_1\le C+1+\ln(k\rho)\le9(s+2)$, by bounding the sum by the
integral of $\min\{\rho,1/x\}$ from $0$ to $k$.

Our invariant bounds the absolute sum on every $r$-element active
set by $r f_r$. It holds initially and is preserved by removal.
In particular, each removed coordinate had absolute value at most
$f_1$ at its departure. Every update preserves the zero sum over
all coordinates because $p$ has sum one. Before each update the
mean $\mu$ on the active coordinates therefore satisfies
\[
 |\mu|\le (N_0-N)f_1/N\le f_1/7<C/5
\]
by the bound on removed entries, the stopping rule and the estimate
for $f_1$ in terms of $s$.

It suffices to check the upper bound, since negating $d$ and $z$
interchanges the rules. The zero update is immediate. Fix a set $S$
of $r$ active indices. For positive $z$ write $y$ for $d+zp$.
If $j$ belongs to $S$, the sum cannot increase because at most $z$
was added to the set before subtracting $z$. Otherwise
\[
 \sum_{i\in S}d'_i
 \le\frac{r}{r+1}\sum_{i\in S\cup\{j\}}y_i
 \le r f_{r+1}+\frac{r}{r+1}\min\{1,(r+1)\rho\}=r f_r.
\]
The first inequality uses that adding a largest entry cannot
decrease the average. The second applies the invariant to the
enlarged set and bounds the probability of that set using the
entry cap and total mass one. The equality follows by subtracting
the two adjacent values in the definition of $f_r$.

For $z=-w<0$ write $y$ for $d-wp$. A set omitting $j$ cannot gain.
Otherwise let $x$ be the sum of $y$ on $S$ with $j$ deleted. We have
$x\le(r-1)f_r+1$. For a singleton, $x$ vanishes. For larger sets
the invariant gives at most $(r-1)f_{r-1}$, and the difference of
successive bounds $f_{r-1}-f_r$ is at most $1/r$.
The minimum $y_j$ is at most the average on the complement of the
set defining $x$, whose sum is $N\mu-w-x$. Consequently
\[
 \sum_{i\in S} d'_i=x+w+y_j
 \le\frac{(N-r)(x+w)+N\mu}{N-r+1}
 \le r f_r .
\]
For the last inequality use $x+w\le(r-1)f_r+2$ and
$2(N-r)+N\mu\le Nf_r$. The latter follows from $\mu<C/5$ and
$f_r\ge C\ge16$. Thus the invariant holds after the update as well.
\end{proof}

\subsection{Allocating a short suffix}

Once little mass remains, we can afford to aim for fixed proportions
in each measure. Define the integer $H$ and two mass bounds $g,\delta$ by
\[
 H=\lceil\log_2(2k)\rceil,\qquad
 g=\frac{\varepsilon^2}{20 k H},\qquad
 \delta=\frac{2\varepsilon^2}{100k\log_2(2k)}\le\frac35 g.
\]
Here $g$ caps an interval, and $\delta$ bounds the combined mass
of a single cell. The inequality follows because rounding up a
number at least two increases it by a factor at most $3/2$.

\begin{lemma}\label{lem:online-tail}
Suppose a suffix of combined mass $T$ is to be allocated with given
nonnegative proportions $\pi_1,\ldots,\pi_k$ summing to one and
$\pi_j T\le 2.1/k$. In $O(1+T/g)$ intervals the algorithm can give
recipient $j$ an amount within $7\varepsilon/(10k)$ of $\pi_j$ times
the suffix mass of each measure.
\end{lemma}
\begin{proof}
Use maximal intervals of combined mass at most $g$. Each except the last
has mass greater than $2g/5$, giving the count.
Set $\lambda=4kH/\varepsilon$. For each measure $i$, recipient $j$ and
sign $\sigma\in\{-1,1\}$ maintain a score initially one. If an interval
of masses $a_i$ is given to recipient $J$, multiply this score by
\[
 1+\sigma\lambda a_i(\mathbf{1}_{J=j}-\pi_j).
\]
This factor lies between $4/5$ and $6/5$ because $\lambda g$
is $\varepsilon/5$. Choose $J$ from the support of $\pi$ to
minimize the new sum of all scores. Under the comparison distribution
$\pi$, each multiplier has mean one, so the new sum is at most the
old one. In particular, no individual score exceeds the initial sum
$4k$.

For fixed $i,j$ let $d=\sum a_i(\mathbf{1}_{J=j}-\pi_j)$ denote the
final error, with the sum over the assigned intervals. We have
\[
 \sum a_i(\mathbf{1}_{J=j}-\pi_j)^2
 =(1-2\pi_j)d+\pi_j(1-\pi_j)\sum a_i
 \le |d|+2.1/k.
\]
The identity expands the square, using that the indicator equals
its own square. The bound uses the hypothesis on $\pi_j T$ and
the bound $T$ on the sum of the $a_i$. For the score with sign
matching $d$, take logarithms and use
$\ln(1+x)\ge x-5x^2/8$ for $|x|\le1/5$. This estimate follows by
integrating $x/(1+x)$ between zero and the argument, with the
denominator bounded below by $4/5$. We obtain
\[
 \ln(4k)\ge \lambda |d|-\frac58\lambda^2g(|d|+2.1/k)
 \ge \frac{7kH}{2\varepsilon}|d|-1.05H .
\]
The first bound uses $a_i^2\le g a_i$ in the quadratic term.
The second substitutes $\lambda$ and $g$ and uses
$\varepsilon\le1$. Since $H$ is at least two, $\ln(4k)$ is at most
$(H+1)\ln2<1.1H$. Solving for $|d|$ gives the claim.
\end{proof}

\subsection{Retiring a recipient with little remaining capacity}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:two-measures-k}]
Let $\alpha=\varepsilon/H$. If $\alpha\ge10^{-12}$, use
Lemma~\ref{lem:online-tail} on the entire stream with $\pi_j=1/k$.
Its $O(kH/\varepsilon^2)$ intervals are then $O(k/\varepsilon)$.
Assume $\alpha<10^{-12}$ and put $B=\varepsilon/(10^6 k)$.
We use the signed rule of Lemma~\ref{lem:signed-cups} until the remaining
combined mass $T$ drops to at most $\alpha$.

The \emph{capacity} $r_j$ of an active recipient $j$ is its planned
share of the remaining combined mass $T$. Capacities sum to $T$.
Write $p$ for the fraction of that mass belonging to measure one
and $A_j$ for the mass of measure one already given to $j$. The
error in our prediction of the final allocation is
\[
 E_j=1/k-A_j-p r_j.
\]
Suppose the next interval has combined mass $l$ and mass $a$ of
measure one. Write $p'$ for the first fraction after removing the
interval, and write $\pi$ for the current capacity vector divided
by $T$. Giving the interval to $j$ and deducting $l$ from $r_j$
changes the vector $E$ by
\[
 (a-lp')(\pi-e_j).
\]
Indeed, the change in fraction contributes $(p-p')T\pi$ and the
assignment contributes $(lp'-a)e_j$. Conservation of the first mass
gives $pT=a+p'(T-l)$, which yields the stated change. The second
measure has the opposite change, because the two fractions sum to
one before and after assignment.

To keep the errors small we use shorter intervals as the remaining
mass falls. At a boundary with $T>\alpha$, the \emph{phase} is the
unique integer $s\ge0$ with $2^{-s}<T\le2^{1-s}$. Its interval
cap is $b_s=B/2^{\lfloor s/2\rfloor}$. Within a phase we keep
counters $d$ for the assignment changes divided by $b_s$. A reset
sets these counters to zero and records the current number of
active recipients as $N_0$.

\begin{procedure}{Assigning intervals from the remaining capacities}\label{alg:on-capacity}
\textbf{Input.} Two measures on the general grid, with
$\alpha<10^{-12}$. Start all recipients active with capacity $2/k$.
While $T>\alpha$ do the following.
\begin{enumerate}
\item Reset at the start of each phase and whenever the active count
falls below $7N_0/8$.
\item Take a maximal interval of combined mass at most $b_s$.
Compute $\pi$ and $z=(a-lp')/b_s$. Choose $j$ and update $d$ by
Lemma~\ref{lem:signed-cups} with probability vector $\pi$ and scalar $z$.
\item Give the interval to $j$, reduce $T,r_j$ by $l$ and update $p$.
If $r_j<b_s$, remove $j$ from the active set, divide its remaining
capacity equally among the others, and set $r_j$ to zero.
\end{enumerate}
Allocate the suffix by Lemma~\ref{lem:online-tail} with proportions
$r_j/T$.
\end{procedure}

\paragraph{Feasibility.}
Each interval in Algorithm~\ref{alg:on-capacity} can contain at least
one whole cell. Indeed,
\[
 b_s\ge B\sqrt{T/2}> B\sqrt{\alpha/2},\qquad
 \delta\le 0.03\varepsilon\alpha/k<b_s/2 .
\]
The first bounds use the upper endpoint of the phase and the
stopping test. The bounds on the cell mass follow from its comparison
with $g$ and the assumption $\alpha<10^{-12}$. In the other direction,
the lower endpoint of the phase gives $b_s/T\le B\sqrt{2/T}<1/4$,
where the strict bound follows by substituting $B$, using
$T>\varepsilon/H$ and $H\le k$. Thus a maximal interval has mass
greater than $b_s/2$ and leaves more than $3b_s$ unassigned.
In particular, $p'$ is defined. The numerator $a-lp'$ has absolute
value at most $l$, so the scalar in the update has magnitude at most
one.

At every step active capacities are at least $b_s$, initially by
construction and subsequently because the cap never grows and
redistribution can only increase the other capacities. The assignment
therefore fits. If there is just one active recipient, its capacity
after assignment is all the remaining mass, more than $3b_s$.
Hence retirement is possible only with at least two active recipients,
and redistribution preserves the required sum of capacities.

\paragraph{Cost of redistribution.}
We prove that every capacity is always at most $3/k$. Assume this holds
before each step up to and including the current one. At the start of
such a step in phase $s$ the number $N$ of active recipients satisfies
$N\ge kT/3>k/2^{s+2}$. At a retirement, $N-1\ge N/2>k/2^{s+3}$.
Each survivor receives at most $b_s/(N-1)$ additional capacity.
The values of $N-1$ at successive retirements are distinct decreasing
integers. Therefore each recipient gains at most
\[
 b_s\!\sum_{k/2^{s+3}<u\le k}\frac1u
 \le b_s(1+(s+3)\ln2)\le b_s(s+4)
\]
in a phase. The first bound uses the integral of $1/x$ after the
first term, and the second uses $\ln 2<1$. Summing over phases gives
at most $26B$, since the terms for phases $2h$ and $2h+1$ contribute
$(4h+9)B/2^h$ together. This proves the induction, since
$2/k+26B<2.1/k$. Counting also a recipient's own retirement, the
absolute changes in any one capacity due to redistribution total at
most $27B$. For either measure the changes in its projected error
caused by redistribution have the same bound, since the corresponding
remaining fraction lies in $[0,1]$.

\paragraph{Cost of assignments.}
Between resets in phase $s$, apply Lemma~\ref{lem:signed-cups}
with parameter $s+1$ and cap $\rho=\min\{1,2^{s+2}/k\}$.
The capacity estimate and the lower phase endpoint give
$\pi_i\le3/(kT)<2^{s+2}/k$ for each recipient $i$. We omit changes
from redistribution in these counters since we already bounded
their total cost. A retirement removes a coordinate exactly as in
the lemma.

There are at most $7(s+3)$ resets in phase $s$. Indeed, at the
$u$th reset the active count is at most $k(7/8)^{u-1}$ by the reset
condition and exceeds $k/2^{s+2}$ by the capacity estimate. Taking
logarithms gives the stated bound since $(7/8)^7<1/2$. On each
stretch starting at a reset the lemma bounds every coordinate's
net change by $9(s+3)b_s$ in original units. Thus the assignments
alone change each error by at most
\[
 63B\sum_{s\ge0}(s+3)^2 2^{-\lfloor s/2\rfloor}
 =63\cdot154 B.
\]
To evaluate the sum, pair phases $2h$ and $2h+1$. The paired
numerator is $8h^2+28h+25$, whose sum with weights $2^{-h}$ is
$8\cdot6+28\cdot2+25\cdot2$ by the geometric series and its
first two derivatives. The same bound applies to the second
measure by the opposite changes established above.

Both errors start at zero since $p$ starts at $1/2$. Adding at
most $27B$ for redistribution leaves each error below
$10^4B=\varepsilon/(100k)$ in magnitude.
Now apply Lemma~\ref{lem:online-tail} with $\pi_j=r_j/T$.
It applies because $r_j\le2.1/k$. The resulting error from the target
$1/k$ is at most $(1/100+7/10)\varepsilon/k$ for every recipient
and every measure. This implies the desired pairwise inequalities.

\paragraph{Cuts and running time.}
The initial procedure uses $O(2^{-s}/b_s)$ intervals at each $s$,
as $l>b_s/2$ and the entering mass is at most $2^{1-s}$.
Summation gives $O(1/B)$ intervals. The suffix uses
$O(1+\alpha/g)=O(k/\varepsilon)$ more. Every choice is made by the
time the corresponding interval closes. The algorithms use polynomially
many arithmetic operations. Indeed, before the suffix each completed
interval leaves more than $3T/4$ of its initial mass, so the phase
index increases by at most one. Starting from zero, it is bounded
by the prefix length. Testing and halving a dyadic threshold therefore
suffices independently of $1/\varepsilon$.
For rational inputs, capacity denominators
divide a common input denominator multiplied by $k$ and the product
of the successive nonzero active counts at retirements. Prefix sums,
the local counters and the suffix products also use only polynomially
many rational factors of polynomial bit size.
\end{proof}

\subsection{Why two measures can force this many cuts}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:two-measures-k}]
Choose an integer
$M\ge100k\log_2(2k)/\varepsilon^2$, polynomial in the parameters. Use $2M$ equal-width cells.
Give each cell combined mass $1/M$. Begin by revealing the first measure
alone. At a cut let $x^i$ be the vector of assigned masses of measure $i$
centered by subtracting its assigned total divided by $k$ in each coordinate.
A correct final output has $\|x^i\|_1\le 2\varepsilon$, since each
entry has magnitude at most $2\varepsilon/k$.

At every cut strictly inside the first $M$ cells we must have
$\|x^1\|_1\le8\varepsilon$. Otherwise honor the already revealed
next cell and give all further cells the same mixture of the two
measures with the required remaining totals. The proportion $p$ of
measure two in this mixture is at least $1/2$, since none has yet
appeared. At the triggering cut the vector $p x^1-(1-p)x^2$ has
norm greater than $4\varepsilon$, since $x^2$ is zero. The visible
cell changes its norm by at most $2/M$, using the norm bound two
on a centered unit vector. All subsequent contributions cancel
in this linear combination regardless of assignment. The final
norm would exceed $2\varepsilon$ by the choice of $M$, contradicting
the triangle inequality and the two final bounds. This continuation
uses the same grid with constant densities in each cell.

Thus the adversary can reveal all of measure one followed by all of
measure two. On the first run interpolate $x^1$ linearly in the assigned
mass $t$ of measure one. Its norm is at most $8\varepsilon$ throughout
by convexity between cuts and the final bound at $t=1$.
If there are $r$ cuts, let $r_j$ count the pieces of the first run
given to $j$. The other pieces form at most $r_j+1$ gaps for $j$ of
total length at least $1-(1+2\varepsilon)/k\ge1/4$.
The slope of $x^1_j$ on each gap is $-1/k$. Its absolute integral
on a gap of length $l$ is minimized when the zero falls at the
midpoint, giving at least $l^2/(4k)$ by the areas of the two
triangles. Consequently
\[
 8\varepsilon\ \ge\ \int_0^1\|x^1(t)\|_1\,dt
 \ \ge\ \sum_j\frac{1}{64k(r_j+1)}
 \ \ge\ \frac{k}{64(r+1+k)} .
\]
The first bound integrates the uniform norm bound. The second uses
Cauchy--Schwarz on the lengths of the gaps for each recipient.
For the last, apply Cauchy--Schwarz to the positive numbers $r_j+1$
and their reciprocals, noting that the pieces of the first run
number at most $r+1$. All recipients need a positive share because
$\varepsilon\le1/4$, so $r\ge k-1$. The denominator $r+1+k$ is
therefore at most $4r$, proving the lower bound.
\end{proof}

\section{Many measures and many recipients}
\label{sec:online-many-measures}

For $n$ measures a common mass cap of order
$\varepsilon^2/(k\log(nk))$ would give $O(nk\log(nk)/\varepsilon^2)$
cuts. We reduce this logarithm to the smaller of $\log n$ and
$\log k$. First we let the cap depend on the current discrepancy of
each measure. Then we show how a common cap can still be effective
when there are many more recipients than measures.

\subsection{A potential with constant slope near the target}

\begin{theorem}\label{thm:online-many-measures}
For $n,k\ge2$ and $0<\varepsilon\le1$, online consensus splitting
with $k$ recipients and $n$ measures can be done deterministically
in polynomial time with
\[
 O\!\left(\frac{nk\log k}{\varepsilon^2}\right)
\]
cuts. The grid has individual cell masses at most
$\varepsilon^2/(100k\log_2(nk))$. Each recipient's share of each
measure differs from $1/k$ by less than $\varepsilon/k$.
\end{theorem}

\begin{proof}
The potential penalizes the distance to each of the two discrepancy
limits. Near the target we keep its slope constant so the initial
value is small. Away from the target the slope grows quickly enough
to pay for a smaller cap. Very close to the limit the grid may
prevent further decreases of the cap. A final change of formula keeps
the slope finite there and makes the potential prohibitively large
just beyond the limit.

Set
\[
 p=1+\lfloor\log_2 k\rfloor,\quad
 H=\lfloor\log_2(nk)\rfloor,\quad
 P=8H,\quad u=p/(6H).
\]
Thus $2\le p\le H$ and $u\le1/6$. Use the continuous function
\[
 f(s)=
 \begin{cases}
  1,&s\ge 1/2,\\
  (2s)^{-p},&u\le s<1/2,\\
  (2u)^{-p}\bigl(1+(u-s)p/(uP)\bigr)^P,&s<u,
 \end{cases}
 \qquad h(s)=\int_s^1 f(t)\,dt.
\]
The function $f$ is nonincreasing and at least one. In particular
$h(s)\ge1-s$ on the whole line, including for $s>1$.
Indeed $H\ge p$ follows from $n\ge2$, and the lower bound on $h$
follows by integration up to one, with equality for $s\ge1/2$.

Write $t_i$ for processed mass of measure $i$ and $D_{ij}$ for the
amount given to recipient $j$ minus $t_i/k$. Define
\[
 s_{ij}^{\pm}=\tfrac12+\tfrac14t_i\pm kD_{ij}/\varepsilon,
 \qquad \Phi=\sum_{i,j}\bigl(h(s_{ij}^+)+h(s_{ij}^-)\bigr).
\]
The paired arguments encode the same discrepancy with opposite
signs. The linear lower bound for $h$ gives a contribution of at
least $1-t_i/2\ge1/2$ for each pair. Initially both arguments are
$1/2$ so $\Phi$ starts at $nk$. If any absolute discrepancy reaches
$\varepsilon/k$, the smaller argument in its pair is at most $-1/4$
because $t_i\le1$. The excess over the linear lower bound on that
term alone then exceeds $nk$. Indeed,
\[
 f(-1/8)=(3H/p)^p
    \left(\tfrac{35}{32}+\tfrac{p}{8H}\right)^{8H}
 \ge 9\left(\tfrac{35}{32}\right)^{8H}
         \left(1+\tfrac{32p}{35}\right)>9nk.
\]
The equality substitutes $u$ and $P$ in the last branch. The first
bound uses $H\ge p\ge2$ and Bernoulli's inequality after factoring
out $35/32$. For the strict bound, $(35/32)^8>2$ and the final
parenthesis exceeds two, while $nk<2^{H+1}$. By monotonicity,
integrating $f-1$ on $[-1/4,-1/8]$ gives more than $(9nk-1)/8$,
which exceeds $nk$. Thus it suffices to keep $\Phi$ at most $nk$.

At the start of an interval, define the smallest argument for each
measure, with a lower cutoff $u$, and the associated cap by
\[
 U_i=\max\{u,\min_{j,\pm}s_{ij}^{\pm}\},\qquad
 g_i=\frac{\varepsilon^2U_i}{10kp}.
\]

\begin{procedure}{Choosing interval caps from the current discrepancies}\label{alg:on-caps}
\textbf{Input.} The $n$ measures on the general grid. Start all
processed masses and discrepancies at zero. Repeat until the end.
\begin{enumerate}
\item Compute the $n$ caps $g_i$. Take the maximal next interval with
mass $a_i$ at most $g_i$ in every measure $i$.
\item Give this interval to a recipient minimizing the new potential
$\Phi$. Update all processed masses and discrepancies.
\end{enumerate}
\end{procedure}

A single cell has $i$-mass at most $3g_i/5$, because the cutoff
implies $g_i\ge\varepsilon^2/(60kH)$ and $H\le\log_2(nk)$.
Algorithm~\ref{alg:on-caps} can therefore always take the next cell.

\paragraph{Expected decrease.}
For comparison, consider a uniformly random recipient $J$.
The change to $s=s_{ij}^\pm$ is
\[
 d=a_i/4\pm (k a_i/\varepsilon)(\mathbf{1}_{J=j}-1/k).
\]
The first term comes from the increase in processed mass, and the
second from the excess received by $j$ over the average.
The indicator has mean $1/k$ and variance $(k-1)/k^2$, so
we have $\mathbb E d=a_i/4$ and
$\mathbb E d^2=a_i^2/16+(k-1)a_i^2/\varepsilon^2
\le k a_i^2/\varepsilon^2$.
Here the last bound uses $\varepsilon\le1$. Since the centered
indicator has magnitude at most $1-1/k$, the magnitude of $d$ is
at most $k a_i/\varepsilon$, which is at most $U_i/(10p)$ by the cap.
For $q$ between $s$ and $s+d$, we therefore have
$\max(q,u)\ge 19U_i/20$. This follows directly from the cutoff
if $U_i=u$ and from $s\ge U_i$ and $p\ge2$ otherwise.
On the smooth pieces, differentiation gives
\[
 \frac{|f'(q)|}{f(q)}\le\frac{p}{\max(q,u)}.
\]
Below $u$ the ratio is $p/(u+(u-q)p/P)$, and on the two other pieces
it is $p/q$ or zero. Integrating the logarithmic derivative bounds
the change in $\ln f$ by $2/19$, by multiplying the derivative
bound $20p/(19U_i)$ by the length bound $U_i/(10p)$. Hence
$f(q)\le e^{2/19}f(s)$, giving $|f'(q)|\le 2p f(s)/U_i$
throughout the smooth pieces. The derivative $h'=-f$ is continuous
across both junctions. Integrating its change bounds the remainder
after the linear term by $p f(s)d^2/U_i$. Taking expectations gives
\[
 \mathbb E[h(s+d)-h(s)]
 \le f(s)\left(-\frac{a_i}4+\frac{pk a_i^2}{U_i\varepsilon^2}\right)
 \le -\frac3{20}a_i f(s).
\]
The first bound substitutes the two moment estimates and the
second uses the cap on $a_i$. Summing over the arguments bounds the
expected change in $\Phi$. The minimizing recipient does at least
as well as this average.

\paragraph{Counting cuts.}
Each interval except the last has some $a_i>2g_i/5$, since a
further cell of mass at most $3g_i/5$ would exceed that cap.
For this measure
\[
 U_i\sum_{j,\pm} f(s_{ij}^{\pm})\ge k/4.
\]
If $U_i\ge1/4$, use $f\ge1$ on all $2k$ arguments. Otherwise the
smallest argument contributes at least $(2U_i)^{-p}$ by monotonicity.
Multiplication by $U_i$ gives at least $2^p/4$ since
$U_i^{1-p}$ decreases as $U_i$ increases. Our choice of $p$ gives
$2^p\ge k$. Substituting $a_i>2g_i/5$ into the decrease bound and
using the definition of $g_i$, we obtain a decrease of at least
$3\varepsilon^2/(2000p)$ per cut. Positivity and the initial value
$nk$ give the cut bound. Even on the last interval the potential
cannot increase, so the discrepancy guarantee holds after every
assignment.

The two exponents are integers and $p\ge2$. The antiderivatives
in $h$ therefore use only rational arithmetic at rational arguments,
with no logarithms. Computing from the prefix masses gives polynomial
bit complexity for rational input, and the number of arithmetic
operations and oracle calls is polynomial in the stated grid model.
\end{proof}

\subsection{A smaller logarithm for many recipients}
\label{sec:minlog}

When $k$ is very large compared with $n$, the grid is sufficiently
fine to use a fixed cap that depends on $\log n$. The assignment
decision then passes down a balanced binary tree of recipients.
Each internal node approximates the proportions of its two child
groups. The errors in these decisions, scaled per recipient,
decrease geometrically toward the root.

\begin{theorem}\label{thm:online-minlog}
For every $n,k\ge2$ and $0<\varepsilon\le1$, one deterministic
online algorithm splits any finite general-grid stream with at most
\[
 C\,\frac{nk\ln(\min\{n,k\})}{\varepsilon^2}
\]
cuts, for an absolute constant $C$. Every share differs from $1/k$
by at most $\varepsilon/k$. The one-cell lookahead, irrevocable
assignments, cut count and uniform prefix time and bit bounds are
those of Section~\ref{sec:online}. The grid length need not be given
in advance or bounded by a polynomial.
\end{theorem}
\begin{proof}
Put $H=\lceil\log_2(2n)\rceil$.
If $\log_2(nk)<400H$, Theorem~\ref{thm:online-many-measures}
already gives the result, because $H=O(\log n)$. Otherwise
we have $k>n$. Use the uniform cap
\[
 g=\frac{\varepsilon^2}{2^{14}kH}.
\]
The grid condition bounds every cell's mass in each measure
by $g/2$. Divide the stream into maximal successive intervals
of whole cells of mass at most $g$ in every measure.
This uses one-cell lookahead. Each interval except the last
has mass above $g/2$ in some measure, so the cut count is
at most $2n/g$.

Build a binary tree with one leaf per recipient. At each internal node
split the group of recipients into two of sizes differing by at most
one. For a node with $r$ recipients, let $p$ be the proportion in the
first child and take $\lambda=\varepsilon/(128\lceil\sqrt r\rceil)$.
Maintain two products per measure, initially one. For an arriving
interval of masses $a_i$, write $X$ for the indicator of sending
it to the first child. The two multipliers for measure $i$ are
\[
 1+\lambda(X-p)a_i/g,\qquad 1-\lambda(X-p)a_i/g ,
\]
one per sign.

\begin{procedure}{Routing an interval to a leaf}\label{alg:on-route}
\textbf{Input.} A completed interval of mass at most $g$ in each
measure. Start at the root.
\begin{enumerate}
\item At an internal node choose $X$ minimizing the new sum of the
$2n$ products there.
\item Apply the chosen multipliers and proceed to the selected child.
Repeat until reaching a leaf. Assign the whole interval to its recipient.
\end{enumerate}
\end{procedure}

The cap in Algorithm~\ref{alg:on-route} is fixed before routing, so
the algorithm can take all these decisions at the cut. Each multiplier
is positive since $a_i/g\le1$ and $\lambda<1$. Under a Bernoulli
choice of mean $p$, each multiplier has mean one, so minimization
keeps the sum of the products at each node at most $2n$.

Write $t_i$ for the mass received so far in this node and $D_i$
for the first child's excess over $pt_i$.
For the sign of the product corresponding to the sign of $D_i$,
use $\ln(1+z)\ge z-z^2$ for $|z|\le1/2$ and
$\sum a_i^2\le g t_i$ over the arrivals. This gives
\[
 \ln(2n)\ \ge\ \lambda |D_i|/g-\lambda^2 t_i/g .
\]
Here the linear terms in the log estimate sum to the signed
discrepancy times $\lambda/g$, while $|X-p|\le1$ bounds the
quadratic terms. The logarithm estimate applies since $\lambda$
is below $1/2$.
At the end, if $t_i\le2r/k$, either child of size $r'$ therefore
has mass $t'_i$ satisfying
\[
 |t'_i-(r'/r)t_i|
 = |D_i|
 \le \frac{gH}{\lambda}+\frac{2\lambda r}{k}
 \le \frac{\varepsilon\sqrt r}{32k}.
\]
The equality holds because the two excesses are opposites. The first
bound follows from $\ln(2n)\le H$ and the assumed bound on $t_i$.
For the second, use $\lceil\sqrt r\rceil\le2\sqrt r$ in the first
term and $\lceil\sqrt r\rceil\ge\sqrt r$ in the second. Substituting
$g$ and $\lambda$ bounds each term by $\varepsilon\sqrt r/(64k)$.
Multiplying through by $k/r'$ and using $r'\ge r/3$ gives
\[
 \left|\frac{k t'_i}{r'}-\frac{k t_i}{r}\right|
 \le \frac{3\varepsilon}{32\sqrt r}.
\]
The root starts with scaled mass one. On a descending path each
dyadic range $[2^j,2^{j+1})$ of internal sizes occurs at most twice,
since two successive roundings up after halving yield a size below
$2^j$ for $j\ge1$. Hence $\sum r^{-1/2}\le2\sum_{j\ge1}2^{-j/2}<5$
by the geometric series. The accumulated error on each path is
below $\varepsilon$, inductively justifying $t_i\le2r/k$ at every
node and proving the leaf guarantee.
There are fewer than $k$ internal nodes, and for rational data
the bit lengths of the products are polynomial in the grid
description, since each factor uses only the current interval
and fixed rational parameters.
\end{proof}

\section{Lower bounds for many recipients}
\label{sec:lowerk}

The two-color and three-color obstructions persist for arbitrary
numbers of recipients. Together they determine the orders for every
fixed $k$.

\begin{theorem}\label{thm:lowerk}
For $n\ge3$, $k\ge2$ and $m\ge2$, the worst-case number of cuts
in deterministic online necklace splitting is at least
\[
 \Omega\!\left(n\max\{m^{2/3},\min\{m,\sqrt{km}\}\}\right).
\]
For $n\ge3$ measures, $k\ge2$ and $0<\varepsilon\le1/4$,
the corresponding bound on the general grid is
\[
 \Omega\!\left(n\max\{\varepsilon^{-2},k/\varepsilon\}\right).
\]
All implied constants are absolute. For every fixed $k$, the
orders are therefore $\Theta_k(nm^{2/3})$ and
$\Theta_k(n/\varepsilon^2)$, respectively.
\end{theorem}

\begin{proof}
Use the two-color adversary of Theorem~\ref{thm:two-k} separately
on $\lfloor n/2\rfloor$ consecutive fresh pairs, counting only cuts
strictly inside each segment. A pending interval from the preceding
segment contains no earlier occurrence of either new color.
An interval going beyond the segment end still has just one owner,
so the local restriction of all assignments gives a division into
at most one more piece than there were interior cuts. A trigger
in the two-color adversary occurs inside the first run with its
visible next occurrence still in that run. Nothing in the argument
requires a decision at the end of the segment. The same reasoning
applies to Theorem~\ref{thm:two-measures-k}, increasing the common
grid denominator to meet the cap with $\log_2(nk)$ and keeping all
segment lengths fixed in advance. Append any unused color or measure.
This proves the terms involving $\sqrt{km}$ and $k/\varepsilon$.

For the remaining terms use fresh triples as in
Section~\ref{sec:online-lower}. Divide the recipients into two
groups of sizes $a=\lfloor k/2\rfloor$ and $b=\lceil k/2\rceil$.
Replace the signs in that argument by the weights $+1$ for an
interval given to the first group and $-a/b$ for one given to the
second. They have magnitude between $1/2$ and $1$. At termination
the weighted sum in any coordinate is $a$ times the difference
between the two groups' average shares per recipient. It is
therefore bounded in magnitude by
\[
 \tau=a/m \quad\text{for beads},\qquad
 \tau=2a\varepsilon/k\le\varepsilon\quad\text{for measures}.
\]
In the first case all multiplicities here equal $m$ and shares
are measured as fractions of $m$.

The continuation of Section~\ref{sec:online-lower} using the
withheld color is unchanged, since every weight has magnitude
at most one. To see the effect on the three-color argument,
let $\sigma$ denote the weight of the newly assigned portion
of mass $l$. Its vector $p$ and the error $e$ from the chosen
mixing fraction are as before. The increase in the quadratic is
\[
 \sigma^2\|p\|_2^2+\sigma\nabla F(x,y)\cdot e
 \ \ge\ l^2/8-28Dq.
\]
The first term is at least one quarter of the previous bound
$l^2/2$ since $|\sigma|\ge1/2$. The second is bounded in absolute
value as before, using $|\sigma|\le1$.

At the end of the phase the extension by a single color still
forces a cut in its interior if the unfinished portion is long.
Indeed the maximum possible share of an individual is at most
$1/k+1/m$ or $(1+2\varepsilon)/k$, respectively. This is less than
$\lfloor3M/5\rfloor/M$ for all sufficiently large $m$ or sufficiently
small $\varepsilon$, uniformly in $k$. The newly included portion
then contributes at least $qJ/8$ in absolute value to one coordinate,
which exceeds $2D$ in the asymptotic regime. Otherwise the same
Cauchy--Schwarz estimate gives
\[
  12D^2\ge\frac{1}{392r_0}-28r_0Dq .
\]
Here the first positive term uses total completed mass at least
$1/7$ and the new coefficient $1/8$ in the quadratic gain.

For measures choose $D=8\varepsilon$ and an inverse polynomial
$q=1/M\le\min\{\varepsilon^3,\varepsilon^2/(100k\log_2(nk))\}$.
For beads it suffices to consider $k\le m^{1/3}$, since otherwise
the two-color bound already gives the desired order. Put $q=1/m$
and $D=m^{-1/3}$. Then $D\ge8\tau$ for all sufficiently large $m$,
uniformly in this range of $k$. In both cases $q\le D^3$, and
the cut count is $\Omega(D^{-2})$ per triple by the same two
alternatives as before. The bounded remaining ranges follow from
the pair bounds. This proves the theorem.
\end{proof}

\section{Matching lower bounds when the number of recipients grows}
\label{sec:growing}

We next give lower bounds that grow with the number of recipients
even in the terms involving $\varepsilon^{-2}$ and $m^{2/3}$.
The new adversaries use additional measures or colors to offset the
advantage of choosing a recipient after seeing the interval.
In both constructions one auxiliary coordinate can be reused
until its full unit of mass runs out.

\begin{theorem}\label{thm:growing}
For deterministic online algorithms, $n\ge3$, $k\ge2$,
write $d_0=\min\{n,k\}$ and $d_1=\min\{k,\log_2(n+1)\}$.
\begin{enumerate}[leftmargin=1.8em,label=(\roman*)]
\item For $0<\varepsilon\le1/4$ there is a general grid of length
$1\le L\le C_L(nk/\varepsilon)^{D_L}$, fixed before the algorithm is chosen,
on which every deterministic online algorithm guaranteeing pairwise
discrepancy at most $2\varepsilon/k$ on all admissible real mass
streams makes at least
\[
 c_L\, n d_0\ln(d_0)/\varepsilon^2
\]
cuts on some such stream. Here $c_L,C_L>0$ and the positive integer
$D_L$ are absolute.
Consequently the order is $\Theta(nk\log k/\varepsilon^2)$
whenever $k\le n$.
\item For $n$ colors, each of known multiplicity exactly $m\ge2$,
the worst-case number of cuts is at least
\[
 \Omega\!\left(n\min\{m,d_1^{1/3}m^{2/3}\}\right).
\]
The implied constant is absolute. The algorithm may choose who
receives the ceiling counts, subject only to giving each recipient
$\lfloor m/k\rfloor$ or $\lceil m/k\rceil$ beads of each color.
Consequently the order is
$\Theta(n\min\{m,k^{1/3}m^{2/3}\})$ whenever $k\le\log_2(n+1)$.
\end{enumerate}
The upper bounds in these two conclusions are
Theorems~\ref{thm:online-many-measures} and~\ref{thm:online-k-sharp}.
The bounds can also be combined with Theorem~\ref{thm:lowerk}
by taking the larger lower bound.
\end{theorem}

In each construction we divide the recipients into $d\le k$
nonempty groups of nearly equal sizes. Let $w_j$ be the fraction
of the recipients in group $j$, so $1/(2d)\le w_j\le2/d$.
These bounds follow by rounding $k/d\ge1$ up and down to obtain
the two possible group sizes.
When an interval is assigned to a recipient, its group receives
that interval. We use different normalizations of the resulting
group imbalance in the two proofs.

\subsection{Measures and the logarithmic factor}

\begin{proof}[Proof of Theorem~\ref{thm:growing}(i)]
A primary measure with an uneven allocation would allow the
adversary to force a violation by testing it against a withheld
measure. An even allocation is more difficult to exploit, since
the algorithm can select a group with a low share of the primary.
We add reserve measures to the same cells. Each group has a reserve,
and the rate at which we supply it depends on how rapidly a smooth
maximum of the primary imbalances would increase if that group
received the interval. An interval can be given to only one group.
If the algorithm avoids cuts, the sum of all reserve rates grows
faster than the amount the receiving group can absorb.

Take $P=\lfloor n/512\rfloor$ and $d=\min\{P,k\}$.
We can suppose $d\ge 2^{16}$, since otherwise $d_0$ is absolutely
bounded and Theorem~\ref{thm:lowerk} suffices. Use $P$ primary
measures, one withheld measure $C$, one additional measure to
elicit a final cut, and a supply of reserve measures. Each reserve
measure is associated with a group $j$ when first used. Start a
fresh reserve measure for that group only when its previous one
is full.

For a measure of which mass $t$ has been assigned in completed
intervals, let $A_j$ be the amount given to group $j$. Put
\[
 Z_j=A_j/(d w_j)-t/d .
\]
At termination $|Z_j|\le2\varepsilon/d$, by comparing the group
average per recipient with the overall average.
Indeed $Z_j$ equals $k/d$ times the difference between these two
averages, and the pairwise guarantee bounds their difference by
$2\varepsilon/k$.

\paragraph{Control at all earlier cuts.}
Take a rational mesh size $q=1/M$, where
$M=\lceil 2^{30}(nk/\varepsilon)^6\rceil$. Every cell in the
construction will carry at most $q$ in each measure, meeting
the general grid cap by the choice of $M$. Use a grid of $10nM$
equal-width cells, with constant densities within cells.
Keep $C$ absent during the main phase, including the occurrence seen
just beyond each cut we examine. At each such cut, in each
measure other than $C$, a correct algorithm must satisfy
\begin{equation}\label{eq:prefix-groups}
 |Z_j|\le (2-t)\,2\varepsilon/d +2q .
\end{equation}
Indeed, honor the visible next cell. Its change in the coordinate
has magnitude at most $2q$, since $1/(d w_j)\le2$. Put all the
remaining mass $s\le1-t$ of this measure in exact proportion to
$C$, using $M$ further cells with masses $s/M$ and $1/M$,
respectively. Finish all other measures separately. The change
of the coordinate from the proportional block is exactly $s$ times
the final coordinate for $C$, even if an interval crosses a
boundary of the block. Adding the two final error bounds and the
cost of the visible cell gives~\eqref{eq:prefix-groups}.
A single withheld measure suffices, since at any one cut we need
the option to test any \emph{one} measure and group.

\paragraph{Rates in the main phase.}
Feed each primary measure in turn in $M$ cells of mass $q$.
Reserve measures appear simultaneously with it. After the
primaries, use the additional unit measure alone in $M$ cells.
The ordinary completion then gives each unfinished measure,
including $C$, a separate block of $M$ cells, spreading its
remaining mass evenly over that block. This takes at most
$(P+1+n)M$ cells in all, as does any test continuation above.
Fill unused cells with zeros. Some cut must occur strictly inside
the additional run, since a whole unit cannot go to one recipient
by the pairwise guarantee. At this cut every primary has been
fully assigned and its final error bound holds. We can also test
any reserve at this cut since the next cell is still part of the
additional run.

A \emph{portion} is the part of an assigned interval inside one
primary run, ignoring empty intersections. At the beginning of
a portion the vector $Z$ for this primary is known, either from
the preceding cut or because a new primary starts at zero.
Define
\[
 \lambda=\frac{d\ln d}{100\varepsilon},\qquad
 F(Z)=\lambda^{-1}\ln\left(d^{-1}\sum_j e^{\lambda Z_j}\right),
 \qquad p_j=\frac{e^{\lambda Z_j}}{\sum_i e^{\lambda Z_i}} .
\]
The function $F$ is a smooth approximation to the largest coordinate,
and $p_j$ is its derivative in coordinate $j$. At the beginning
of each portion we have $p_j\le d^{-0.9}$. In fact, the range of
$Z$ is at most $8\varepsilon/d+4q$ by~\eqref{eq:prefix-groups}
or the zero initial state. Bounding the denominator by $d$ times
the smallest exponential gives
\[
 p_j\le d^{-1}\exp\!\bigl(\lambda(8\varepsilon/d+4q)\bigr)
     \le d^{-0.9}.
\]
The last bound follows from $4dq\le2\varepsilon$ and the choice
of $\lambda$.
For cumulative primary mass $s$ in this portion, the ideal
rate of reserve $j$ per unit of primary mass is
\[
 v_j(s)=\frac{p_j u_j(s)}{1+p_j(u_j(s)-1)},\qquad
 u_j(s)=\min\{128,\exp(\lambda s/(d w_j))\}.
\]
The rates lie in $[0,1]$ and sum to at most $128$.
Indeed the denominator is at least one, bounding each rate by
$128p_j$, and differs from its numerator by the nonnegative
quantity $1-p_j$. If group $y$ receives the portion, then after
mass $s$ all coordinates have decreased by $s/d$ and coordinate
$y$ has gained an additional $s/(d w_y)$. Differentiating $F$
along this path gives
\[
 -\frac1d+\frac1{d w_y}
   \frac{p_y e^{\lambda s/(d w_y)}}{1+p_y(e^{\lambda s/(d w_y)}-1)}
 \ \ge\ -\frac1d+\frac{v_y(s)}{d w_y}.
\]
The fraction is the new derivative in coordinate $y$ after
cancelling the common exponential. It is increasing in the
exponential factor, so replacing that factor by its capped value
gives the inequality. This bounds the rate of reserve mass that
can reach its associated group in terms of the increase in $F$.

\paragraph{The data revealed to the algorithm.}
For each cell after the first of the current portion prescribe
the integral of $v_j$ over its primary mass interval, rounded
down to a multiple of $q^2$ for each $j$. The cell is chosen
before the algorithm decides whether to start a new portion
there. If a cut does start a new portion, keep this already
announced cell, then calculate the next prescription using the
new portion and its elapsed mass $q$. At the start of a primary
one may prescribe zero reserve mass in its first cell.
Hence in a portion of length $l$ the actual mass for any fixed
group differs from the ideal by at most $q+lq\le2q$.
The summed error over groups is at most $256q+dlq$.
For the first cell both prescriptions have mass at most $q$
per group and total mass at most $128q$ each. For the subsequent
cells the only discrepancy is the loss of less than $q^2$ per
group per cell from rounding, with at most $l/q$ cells.

Use the next reserve for a group if needed, splitting the
cell's prescribed reserve mass across the old and new measures
when necessary. The total reserve mass $R$ is at most $128P$,
and the number $H$ of reserves used is at most $R+d$.
Indeed each of the $PM$ cells contributes at most $128q$ reserve
mass, and at most one reserve per group remains partly used.
There are enough measures, since $P+128P+d+2\le n$.
Every number revealed is rational. The main phase uses multiples
of $q^2$, and the completions use multiples of $q^3$. Choosing
the floors of the real integrals is an existence argument for a
finite rational input to a given deterministic algorithm.

\paragraph{Total charge.}
Let $r$ be the number of portions and $Q$ the sum over all
reserve measures of the amount assigned to their associated
group $j$, divided by $dw_j$ for that group. Count only the
reserve mass supplied during the primaries. Integrating the
derivative bound and using $1/(dw_j)\le2$ gives
\[
 Q\le P/d+\sum_{\text{primaries}} F(Z_{\rm end})+4qr
 \le (1+2\varepsilon)P/d+4qr .
\]
The first bound sums over the portions. The derivative terms
telescope, each potential starts at zero, and the per-group error
of at most $2q$ per portion is scaled by at most two. For the
second bound each potential ends at most the largest final
coordinate, as follows by bounding every exponential by the largest.
Conversely, at the cut inside the additional run,
\eqref{eq:prefix-groups} gives
\[
 Q\ge R/d-(2H-R)\,2\varepsilon/d-2qH
 \ge (1-2\varepsilon)R/d-4\varepsilon-2qH .
\]
The first bound sums the lower bounds for the $H$ associated
coordinates, whose processed masses sum to $R$. The second uses
$H\le R+d$.

Suppose $r\le P d\ln d/\varepsilon^2$, since otherwise we
already have the requisite number of cuts up to the $P$ run
boundaries. By the mesh choice,
$d(4qr+2qH)\le\varepsilon P$ and
$256qr+dqP\le\varepsilon P$.
For instance $H\le129P$ and $r\le P d^2/\varepsilon^2$ bound
both left sides by $2^{10}qPd^3/\varepsilon^2$. This is below
$\varepsilon P$ by the choice of $M$. Combining the lower and
upper bounds on $Q$ now gives
\[
 (1-2\varepsilon)(R-P)
 \le 4\varepsilon P+4\varepsilon d+d(4qr+2qH)
 \le 9\varepsilon P.
\]
The first inequality multiplies by $d$ and collects the terms in
$P$. The second uses $d\le P$ and the first mesh error bound.
Since $1-2\varepsilon\ge1/2$,
\[
 R-P\le18\varepsilon P,\qquad
 \sum_{\rm portions}\int_0^l\left(\sum_jv_j(s)-1\right)ds
     \le19\varepsilon P .
\]
For the second inequality we replaced actual reserve mass by the
integrals of the rates, at total cost at most $256qr+dqP$. This
uses the error summed over groups, the total primary mass $P$
and the second mesh error bound.

On the other hand, $p_j\le d^{-0.9}$ and $u_j\le128$ give
\[
 v_j(s)-p_j
 =\frac{p_j(1-p_j)(u_j(s)-1)}{1+p_j(u_j(s)-1)}
 \ge \tfrac12 p_j\bigl(\min\{128,e^{\lambda s/2}\}-1\bigr).
\]
The equality subtracts $p_j$ from the rate, and the inequality
uses $dw_j\le2$ and $(1-p_j)/(1+127p_j)\ge1/2$ since
$d^{-0.9}\le1/129$. All these excesses are nonnegative.
Portions of length at least $P/(2r)$ have total length at least
$P/2$, since the shorter portions together have mass below $P/2$.
Consider the second halves of the long portions. Their length is
at least $P/4$ and $s\ge P/(4r)$ throughout. Summing the lower
bound over $j$ and integrating on just these halves gives
\[
 \frac P8\bigl(\min\{128,\exp(\lambda P/(8r))\}-1\bigr)
       \le19\varepsilon P .
\]
Since $152\varepsilon\le38$, the minimum cannot be attained at
the cap. Using $\ln(1+152\varepsilon)\le152\varepsilon$ gives
$r\ge P d\ln d\,/(121600\varepsilon^2)>2P$, upon substituting
$\lambda$ and using $d\ge2^{16}$. There are at least $r-P$ cuts
because each portion after the first in any one primary run
requires a cut within that run. This proves part (i), since
$P=\Theta(n)$ and $d=\Theta(d_0)$ in this range.
\end{proof}

\subsection{Beads and simultaneous rounding of the reserve amounts}

\begin{proof}[Proof of Theorem~\ref{thm:growing}(ii)]
In the preceding argument a single cell can carry several reserve
measures. Each bead, however, has just one color. Our substitute
is to pair each primary bead with one reserve bead whose color
encodes a vector of signs, one for each possible receiving group.
A linear function of the reserve imbalance will cancel the part
of the change in the primary potential that depends on the group.
A cut between the paired beads can defeat this cancellation, but
the loss will be bounded per such cut.

Let $P=\lfloor n/8\rfloor$. If $P<1$, Theorem~\ref{thm:lowerk}
suffices since $d_1$ is bounded. Otherwise put
$d=\min\{k,\lfloor\log_2 P\rfloor\}$. We may assume $d\ge8$
for the same reason. Use $P$ primary colors.
For each sign vector in $\{-1,1\}^d$ keep at most one reserve
color partly used in the main phase, opening another of the same
type only when the previous one fills. For each primary or reserve
provide a separate unused partner color, to be employed after
the main phase. There will be at most $Pm$ reserve beads in
that phase, hence at most $P+2^d\le2P$ reserve colors.
Including partners uses at most $6P\le n$ colors. Every color,
including unused ones, has exactly $m$ beads.

By the two-color term of Theorem~\ref{thm:lowerk} we can
assume $d/m$ is sufficiently small and $k<d^{2/3}m^{1/3}$.
Indeed otherwise $\min(m,\sqrt{km})$ already has the required
order. If $d/m$ is bounded below by a positive constant, the
pair bound is linear in $m$ per color since $k\ge d$. If
$k\ge d^{2/3}m^{1/3}$, then $\sqrt{km}\ge d^{1/3}m^{2/3}$.
In the remaining range write
\[
 q=1/m,\qquad x=(d/m)^{1/3},\qquad a=x/d .
\]
In this range $k/m\le x^2$, $q=o(x)$ as $d/m\to0$, and
$a/q=x^{-2}$. For any color let $t$ be its processed fraction,
$A_j$ its fraction given to group $j$, and
$D_j=A_j-w_jt$. We now use the unscaled vector $D$.
These parameter relations follow by substituting $m=d/x^3$
and the assumed upper bound on $k$.

\paragraph{Paying for the imbalances.}
The main phase uses only primaries and reserves.
For each such used color $i$ subsequently place its remaining
beads together with all $m$ beads of its partner in a separate
block, using the floor construction of
Section~\ref{sec:online-lower}. Complete all unused colors.
Let $D^i$ denote the imbalance of the main-phase beads of color
$i$, using their eventual owners even if one interval crosses
the end of the phase. Let $r$ be the total number of actual cuts.
Then
\begin{equation}\label{eq:charge-l1}
 \sum_i\|D^i\|_1=O\bigl(Pk/m+(r+P)/m\bigr).
\end{equation}
To see this, each final color has $\ell_1$ imbalance at most
$k/m$ because every recipient's count is within one of $m/k$.
Write $b\le1$ for the remaining fraction of color $i$ at the
start of its later block. On any interval inside this block
the number of its beads minus $b$ times the number of partner
beads has absolute value at most $1+b\le2$.
Indeed the partner fraction is $1/(1+b)$. Its count differs
from the length times that fraction by at most one, and multiplying
by $1+b$ gives the assertion.
Thus the final group allocation vector of $i$ minus $b$ times that
of its partner equals its main-phase allocation up to $\ell_1$
error $2q$ per intersecting piece. The corresponding target
vectors satisfy the same identity exactly. Summing proves
\eqref{eq:charge-l1}, since the later blocks are disjoint and
the total number of their pieces is at most $r+3P$.

\paragraph{Primary phases.}
For each primary in turn feed pairs consisting of one bead of
that color and then one reserve bead. A primary stops after $m$
pairs or on encountering a cut with $\|D\|_1>x/16$ for the
completed primary allocation. In the latter case complete the
pair already begun or already announced. Concretely, a cut after
a primary bead sees the reserve bead of its pair, and a cut
after a reserve bead may already see the next primary bead.
In the second case include that extra pair if it was announced,
using an arbitrary reserve sign for it. Ignore a cut at the end
of an already completed phase for stopping purposes.
A stopped primary therefore has final main-phase norm at least
$x/16-2q\ge x/32$. Only the primary bead in an extra pair could
change its allocation vector, by at most $2q$ in norm, and $q=o(x)$.
If at least $P/2$ primaries stop early, the left side
of~\eqref{eq:charge-l1} is at least $Px/64$. Since $k/m\le x^2$,
for sufficiently small $x$ this forces $r+P=\Omega(Pmx)$ and hence
$r=\Omega(Pmx)$, using $mx=d/x^2$. Otherwise the total primary
mass in the main phase is at least $P/2$, since at least half the
primaries run to completion.

For the sign choice, split each primary's paired sequence into
portions of consecutive primary beads that lie in the same
actual interval, starting a new portion after any intervening
cut. Omit the possible extra pair after a stopping decision
from this analysis, at a loss of at most $q$ mass per primary.
A cut before the first primary bead of a fresh phase is
irrelevant. Each portion starts with known $D$ and
$\|D\|_1\le x/16$. There are at most $r+P$ portions, with
total primary mass at least $P/3$.
Indeed each portion after the first for a primary requires an
intervening cut. A cut decides the owner of the previous portion,
so the primary imbalance for the new portion is known. The
stopping rule bounds its norm even when a second cut occurs between
the same two consecutive primary beads. At most $Pq$ primary mass
was omitted, so the mass bound follows for small enough $x$.

\paragraph{The compensation rule.}
Put $w=(w_1,\ldots,w_d)$ and let $e_j$ be the $j$th unit vector.
Use
\[
 h(z)=
 \begin{cases}
 z^2/2,&|z|\le a,\\
 a|z|-a^2/2,&|z|>a,
 \end{cases}
 \qquad F(D)=\sum_j h(D_j).
\]
This function is convex and $a$-Lipschitz in $\ell_1$.
Indeed $h'$ increases from $-a$ to $a$ on the central interval
and is constant beyond it on either side.
For a portion beginning at $D$ put
$f_j(s)=F(D+s(e_j-w))$ for all $j$.
Its changes over a step $q$ have magnitude at most $2aq$.
This uses the norm bound two on the vector $e_j-w$.

For the $b$th pair in a portion choose a sign vector $\sigma_b$
so that simultaneously in every coordinate
\begin{equation}\label{eq:sign-round}
 \left|2aq\sum_{u\le b}\sigma_{u,j}
            -(f_j(bq)-f_j(0))\right|\le2aq .
\end{equation}
This is possible by induction. Adding a new target increment
to the preceding residual gives magnitude at most $4aq$,
and choosing its sign reduces this to at most $2aq$.
Here the residual is the target change minus the signed sum in
\eqref{eq:sign-round}. Independent sign choices for the $d$
coordinates are possible because we provide all sign types.
Supply a reserve bead of this sign type. The choice uses only
the start $D$ and portion length so far. When a reserve bead
is to be revealed, the cut decision just before its primary
bead has already been made. Hence the rule respects the
one-bead lookahead. A cut immediately after that primary
bead can affect its reserve bead's ownership, but cannot
invalidate the choice of type.
Figure~\ref{fig:on-pairs} illustrates the effect of such a cut.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.99cm,y=.86cm,font=\small]
  \foreach \i in {1,2,3,4} {
    \pgfmathsetmacro{\p}{2.65*(\i-1)}
    \pgfmathsetmacro{\r}{\p+1.20}
    \draw[navy!70,fill=navy!10] (\p,0) circle(.45);
    \node at (\p,0) {$P_{\i}$};
    \draw[copper!80,fill=copper!10] (\r,0) circle(.45);
    \node at (\r,0) {$R_{\i}$};
    \draw[ink,thick] (\p,-.57)--(\p,-.74)--(\r,-.74)--(\r,-.57);
  }
  \draw[copper,line width=1.2pt] (3.25,-.98)--(3.25,1.2);
  \node[above,copper] at (3.25,1.2) {cut};
  \draw[navy,decorate,decoration={brace,amplitude=4pt}] (-.46,.56)--(3.04,.56);
  \draw[navy,decorate,decoration={brace,amplitude=4pt}] (3.46,.56)--(9.61,.56);
  \node[above] at (1.29,.77) {group $y$};
  \node[above] at (6.54,.77) {group $z$};
  \draw[ink,-{Stealth[length=1.5mm]}] (4.92,-1.34)--(3.86,-.82);
  \node[anchor=west] at (4.92,-1.34) {counted with $P_2$ in the proof};
\end{tikzpicture}
\caption{Four pairs for one primary color. Subscripts index pairs.
The cut separates $P_2$ from its already revealed reserve bead $R_2$.
In the analysis we count $R_2$ with group $y$ before correcting for
its actual assignment to $z$. The next portion starts with $P_3$,
so the choice of $R_3$ can use the imbalance after assigning $P_2$.}
\label{fig:on-pairs}
\end{figure}

Give a reserve color of type $\sigma$ the linear potential
$-2a\,\sigma\cdot D^i$. First count each reserve bead with the
group receiving its paired primary bead. A pair whose true group
differs contains an intervening cut. Moving a bead from group $y$
to group $z$ changes its contribution by $2aq(\sigma_y-\sigma_z)$,
of magnitude at most $4aq$. Restoring all actual assignments costs
at most $4aqr$.

For a portion of mass $l$ define $\Delta_j=f_j(l)-f_j(0)$. If group
$y$ receives the portion, the primary gain is $\Delta_y$. Counting
the reserve beads with group $y$ gives a contribution of
\[
 -2aq\sum_b\left(\sigma_{b,y}-\sum_j w_j\sigma_{b,j}\right)
 =-\Delta_y+\sum_j w_j\Delta_j+\xi,\qquad |\xi|\le4aq .
\]
The sum is over the pairs of this portion, each adding $q(e_y-w)$
to the imbalance of its reserve color. Applying~\eqref{eq:sign-round}
to coordinate $y$ and then to the weighted average gives the two
errors of at most $2aq$ each. Adding the primary gain leaves the
weighted average, up to the stated error.

To bound this average, consider the function $\sum_j w_j f_j(s)$.
Its derivative vanishes at zero because $\sum_j w_j(e_j-w)=0$. The number of
indices with $|D_j|>a/2$ is at most $d/8$ since the starting
norm is at most $x/16$ and $a=x/d$. These indices have total weight
at most $1/4$ by $w_j\le2/d$. For each other index $j$, its own
coordinate stays in the quadratic part for the first $a/2$ of its
path. Its contribution to the second derivative of $f_j$ is then
$(1-w_j)^2\ge1/4$, and all other terms are convex. Thus the weighted
average has second derivative at least $3/16$ on this stretch
wherever twice differentiable. The first derivatives are continuous,
so integration gives
\[
 \sum_j w_j\Delta_j\ge
 \begin{cases}
  3l^2/32,&l\le a/2,\\
  3(al-a^2/4)/32,&l\ge a/2
 \end{cases}
 \quad\ge\ \frac{1}{32}\min\{l^2,al\}.
\]
The second case extends the lower bound by its tangent at $a/2$,
using convexity. The last inequality uses $a^2/4\le al/2$ in
that case.

\paragraph{Counting the cuts.}
Each omitted extra pair changes the primary potential by at most
$2aq$ by the Lipschitz bound, and the reserve potential by at most
$4aq$ by linearity. This costs at most $6aqP$ altogether. All
other gains telescope. The final total potential is bounded above
by $2a\sum_i\|D^i\|_1$, using the Lipschitz bounds and the initial
zero vectors. Thus~\eqref{eq:charge-l1} and the accumulated rounding
errors give
\[
 \sum_{\rm portions}\min(l^2,al)
   =O\bigl(a(Px^2+(r+P)/m)\bigr).
\]
Here we used $k/m\le x^2$ for the final imbalance bound, and
at most $r+P$ portions for errors of at most $4aq$ each.

Write $z=(r+P)/(Pm)$. If portions of length at least $a$ carry
at least $P/6$ in total mass, their contribution on the left is
at least $aP/6$. Dividing by $aP$ gives $1=O(x^2+z)$, forcing
$r=\Omega(Pm)$ for sufficiently small $x$. Otherwise the shorter
portions have total mass at least $P/6$. Their squared lengths sum
to at least $P^2/(36(r+P))$ by Cauchy--Schwarz. Dividing the resulting
inequality by $aP$ and using $ma=x^{-2}$ gives
\[
 x^2=O(z(x^2+z)).
\]
If $z\le x^2$, the right side would be $O(x^4)$, impossible for
sufficiently small $x$. Otherwise the right side is $O(z^2)$, so
$z=\Omega(x)$. We obtain $r=\Omega(Pmx)$, since $mx=d/x^2$ tends
to infinity as $x$ decreases. Substituting $x=(d/m)^{1/3}$, with
$P=\Theta(n)$ and $d=\Theta(d_1)$ in this range, proves part (ii).
\end{proof}

\paragraph{Scope.}
For $n\ge3$ the bounds can still differ when $k>n$ for measures
or $k>\log_2(n+1)$ for beads. All the lower bounds concern
irrevocable assignments in the deterministic online model. They
leave open the offline question of finding an exact split with
linearly many cuts for unrestricted multiplicities.
\parttitle{Necklace splitting}
\section{Open questions}
For halving, the discrepancy guarantee with one cut per measure is
$23/25$. The hardness result of~\cite{DFHM} applies below $1/5$.
Which discrepancies in between admit polynomial-time algorithms?
Even a proof that one of the intermediate values is hard would
need to account for the freedom to reverse whole blocks used here.

For many recipients the corresponding question has an additional
dimension. A lower bound on all shares gives little control over
the largest share when the number of recipients grows. Can one
guarantee upper and lower bounds within universal factors of the
fair share while keeping the classical number of cuts?
Theorem~\ref{thm:slack} achieves this with any fixed positive
fraction of extra cuts. Removing the extra cuts would require
controlling the mass of a measure even after its own intervals have
been reserved.

Finally, can exact quotas for two recipients be obtained offline with
a linear number of cuts independent of the multiplicities?
Theorem~\ref{thm:relaxed} charges the number of successive refinements
to the multiplicities of individual colors. A single large
multiplicity is inexpensive in this accounting. The difficulty is
to avoid paying at many scales for many colors simultaneously.

There is a useful limitation on the possible improvement. Fix a rational
constant $\gamma$ strictly between zero and one. Finding an exact
two-recipient division of an explicitly listed even-multiplicity
necklace with $n\ge1$ colors ($n$ in unary, zero multiplicities
allowed) using at most
$n+\lfloor n^{1-\gamma}\rfloor$ cuts is still PPA-complete.
Membership follows by asking for a division with the classical
budget. For hardness, take an instance with $d$ colors of the
two-recipient problem of~\cite{FG} and concatenate $r$ copies
with disjoint color sets. Choose $r$ to be a sufficiently large
fixed integer power of $d+1$ that
\[
 (rd)^{1-\gamma}<r .
\]
Indeed any power with exponent larger than $(1-\gamma)/\gamma$
works, by dividing through by $r^{1-\gamma}$. The concatenated
instance has $rd$ colors. If every copy used at least $d+1$
internal cuts, the number of cuts would be at least $rd+r$,
by addition over copies. This exceeds the allowed budget by the
displayed inequality. Hence one copy gives an exact division with
at most $d$ cuts. The replication is polynomial for fixed $\gamma$.
It leaves open even the case of an arbitrarily small fixed
\emph{linear} allowance.

\medskip
\newcommand{\LeanGithubURL}{https://github.com/hajiaghayi/NecklaceSplitting}
\newcommand{\LeanGithubLink}{\href{\LeanGithubURL}{[Link]}}
\paragraph*{AI Use Statement.}
This work resulted from extensive interaction between the author and OpenAI
Astra, with the author providing suggestions and critically checking Astra's
responses through iterative exchanges. OpenAI Astra was also used in writing
and revising the manuscript through detailed prompts from the author, with
Gemini Neon assisting in some parts. The author directed the process and
evaluated the proposed ideas and arguments. Lean files formalizing the main
theorem are available on GitHub~\url{https://github.com/hajiaghayi/NecklaceSplitting}.
ubLink.
\begingroup\raggedright\setlength{\emergencystretch}{2em}
\bibliographystyle{plain}
\bibliography{NecklaceSplitting}
\endgroup
\end{document}